\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,booktabs,graphicx,fancyhdr}
\usepackage{array,tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\definecolor{inkblue}{HTML}{175582}
\definecolor{sage}{HTML}{BEDFD9}
\definecolor{warm}{HTML}{F6C779}
\definecolor{ruby}{HTML}{A12D46}
\definecolor{coal}{HTML}{263746}
\definecolor{fog}{HTML}{F3F6F7}
\definecolor{tealink}{HTML}{14675D}
\newcommand{\ind}{\mathbf 1}
\newcommand{\fp}{\operatorname{Fp}}
\newcommand{\Res}{\operatorname{Res}}
\DeclareMathOperator{\sgn}{sgn}

\usepackage[unicode,hidelinks,bookmarksdepth=1]{hyperref}
\hypersetup{
  pdftitle={Critical periods of quadratic centers on the full period annulus},
  pdfauthor={Yicheng Zhu},
  pdfkeywords={period function, quadratic center, Chicone's conjecture, bifurcation}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}\theoremstyle{plain}
\newcommand{\dd}{\mathrm d}

\newcommand{\ii}{\mathrm i}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\half}{\tfrac12}

\newsavebox{\eqbox}
\newcommand{\fitmath}[1]{\sbox{\eqbox}{$\displaystyle #1$}\ifdim\wd\eqbox>\linewidth\resizebox{\linewidth}{!}{\usebox{\eqbox}}\else\usebox{\eqbox}\fi}
\numberwithin{equation}{section}
\title{Critical periods of quadratic centers\\on the full period annulus}
\author{Yicheng Zhu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give an analytic proof of Chicone's conjecture that every planar
quadratic center has at most two isolated critical periods in its maximal
open period annulus. The known lower bound is realized here by an
explicit perturbation with two simple critical orbits. The argument
combines inverse branches, a comparison
of three curvature moments, and a duality between two period measures. For
the Loud systems with $-F<D<0$ and $7/32\le F\le1/3$, applying the duality
in both directions yields convolution identities on the logarithmic energy
axis. Within this sector, a normalized derivative is strictly convex in a
bounded coordinate for $F<1/4$, and every zero of the derivative is an upward
crossing for $1/4\le F\le1/3$.
We classify the Loud family throughout its parameter plane and identify
the endpoints of all three arcs of interior double zeros. We determine
outer criticality on $\{-1\}\times[0,1]$ and $\{0\}\times[0,2]$.
On the latter segment it equals two precisely for
$F_*\le F\le1/4$, where $F_*\simeq0.24545$. A neighborhood of the
parameter origin is free of critical periods, excluding both outer
criticality there and an interior bifurcation curve approaching it.
\end{abstract}
\begin{quote}\small
\textbf{Keywords.} Chicone's conjecture, period function, quadratic centers,
Abel transform, inverse branches, logarithmic convolution.

\textbf{2020 Mathematics Subject Classification.} 34C25, 34C07, 37C27.
\end{quote}
\section{The counting problem}
Let $o$ be a center of a real planar polynomial vector field of degree at most two. We count the periodic orbits surrounding $o$, that is, those orbits whose complement contains $o$ in its bounded component. By uniqueness, a nonconstant periodic solution traces a simple closed curve during its least positive period, so solutions that differ only by a shift of the initial phase represent the same orbit and are counted once. We work on the maximal open period annulus, with the center and the outer boundary excluded.

Let $T$ denote the least positive period, and let $N$ be the number of distinct isolated zeros of its derivative in a regular transverse coordinate; isolated tangencies are included in this count. On an interval of constant period no zero is isolated, so in particular an isochronous center has $N=0$. Near a periodic orbit that meets two analytic transversals, following the flow defines a local analytic diffeomorphism between the two sections by transversality. The zeros of the derivative correspond under this diffeomorphism on the common domain of the two sections. Under a change of parameter $s=\phi(t)$ and a constant rescaling of the clock, the new period satisfies
\[
 \widetilde T(t)=cT(\phi(t)),\qquad
 \widetilde T'(t)=cT'(\phi(t))\phi'(t),\qquad c>0,\quad\phi'(t)\ne0 .
\]

Hence the count is invariant, although the sign of the derivative may change with the orientation of the section. We keep the time element in every position-dependent transformation.

After translating $o$ to the origin, we note that a quadratic center has a nondegenerate linear part with purely imaginary eigenvalues, as follows from the classification cited in Section~\ref{general}. A linear change of coordinates and a constant rescaling of time therefore put the system into the form
$\dot x=-y+P_2,\ \dot y=x+Q_2$, where $P_2$ and $Q_2$ are real homogeneous quadratic forms, possibly zero. The linear case has constant period.

For the reversible family we shall use the dehomogenized Loud form \cite{loud,cj,mv}
\begin{equation}\label{sys}
 \dot x=-(1-x)y,\qquad \dot y=x+Dx^2+Fy^2 .
\end{equation}

\begin{theorem}[Global bound]\label{main}
The maximum of $N$ over all quadratic centers is two, and it is attained by
a reversible center with two simple critical orbits.
\end{theorem}
\begin{theorem}[Loud classification and outer criticality]\label{classification}
For \eqref{sys}, the table and three strip rules in Appendix~\ref{class}
determine $N(D,F)$ for every real pair $(D,F)$. The locus of isolated
interior double zeros consists of three regular analytic arcs.
A double zero contributes one to $N$.

In the sense of \cite[Def.~1.1]{outer}, the outer criticality vanishes
on $\{-1\}\times[0,1]$. On $\{0\}\times[0,2]$ it is
\[
 \operatorname{Crit}_{\rm out}(0,F)=
 \begin{cases}
  0 & 0\le F<F_*,\\
  2 & F_*\le F\le1/4,\\
  1 & 1/4<F\le2 ,
 \end{cases}
\]
where $F_*\simeq0.24545$ is defined in Section~\ref{axis}.
\end{theorem}

The distinction between the two counts matters on the vertical axis.
The fixed system has $N(0,F)=0$ there. Outer criticality counts
isolated critical orbits of nearby systems approaching the outer
polycycle in Hausdorff distance in the projective plane. The interval
$[F_*,1/4]$ gives two such orbits even though the limiting system
has none. These results establish part~(a) of the conjecture in
\cite[\S1]{outer} and contradict part~(b) on both
$0<F<F_*$ and $F_*\le F\le1/4$. Corollary~\ref{origin} addresses parts~(c) and~(d).

\paragraph{Prior work.}
We follow the formulation of Chicone's conjecture in
\cite[\S1]{mv} and \cite[\S1]{outer}, which attribute it to
his \emph{Mathematical Reviews} entry 94h:58072.
Chicone and Jacobs \cite[Thm.~3.1]{cj} proved that two critical
periods can bifurcate from a quadratic weak center of order two. Marde\v{s}i\'c, Mar\'in and
Villadelprat \cite[Thms.~4.1, 4.3 and~5.2]{mv} describe the
weak-center branches and give regions with at least two critical
periods. Section~\ref{sec:sharp} gives a direct calculation of
simplicity along one explicit path. The global upper bound requires
control throughout the annulus. Its proof uses the subfamily
results specified in Section~\ref{general} and is independent of
Appendix~\ref{class}.

For the reversible family the diagram proposed in \cite[\S1]{mv},
the monotonicity regions of \cite{vill,bounded} and the boundary
analysis of \cite{rv,translated,outer,compensator} precede our classification. The outer germs for B and C below are known
\cite[Prop.~4.4 and \S5, item~8]{outer},
\cite[Thm.~C]{translated}. Mar\'in and Villadelprat discuss
the proposed connections in \cite[Rems.~4.5 and~5.1]{outer}.
Appendix~\ref{class} constructs the connections from the actual
period equations. The middle outer endpoint is obtained by convergence
of the negative-derivative threshold. The high corner uses the
translated half-periods of \cite[\S\S3--4]{translated} with estimates
for the actual period remainders, as detailed in
Appendix~\ref{app:actualproof}. For A it
determines the endpoint $(0,F_*)$ by a limiting minimum.
Section~\ref{axiscrit} compares the result on $D=-1$ with the
different bifurcation conclusion of \cite[Thm.~B]{diaz}.

\paragraph{Where two critical periods occur.}
Each exceptional strip contains a curve across which two simple
interior zeros coalesce and disappear. At the ends of a
double-zero arc, a pair coalesces at the center or escapes to the
outer boundary. The following table uses the notation of
Section~\ref{partition} and gives the endpoint coordinates in the
order $(D,F)$. The letters agree with Figures~\ref{plane} and~\ref{zooms}.

\begin{center}
\small\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}llll@{}}\toprule
 & Parameter strip & Center end & Outer end\\\midrule
A & $7/32<F<1/4$, $-F<D<0$ & $(D_+(F_2),F_2)$ & $(0,F_*)$\\
B & $5/4<F<4/3$, $-F<D<-1$ & $(D_-(F_3),F_3)$ & $(\mathcal G(4/3),4/3)$\\
C & $F>2$, $-F<D<-1$ & $(-3/2,5/2)$ & $(-2,2)$\\
\bottomrule\end{tabular}
\end{center}

In strip A, strict convexity of a normalized derivative in a bounded
coordinate gives a minimum test. In B and C, the cut representation
gives a corresponding test after multiplication by a positive weight.
These tests also decide the count at a tangency. In particular the
upper bound alone would not determine the three connections.

\clearpage\tableofcontents
\clearpage
\subsection{Guide to the estimates}\label{map}
Finite decimals in inequalities denote exact rational numbers. The following table gives the route to the global bound after the
reduction in Section~\ref{general}. The signs refer to increasing
energy. An upward crossing of $T'$ is a simple minimum of $T$,
and a downward crossing is a simple maximum. The rows describe
successive reductions, so their parameter ranges may overlap.

\begin{center}\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.40}\raggedright
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.315\linewidth}>{\raggedright\arraybackslash}p{.305\linewidth}>{\raggedright\arraybackslash}p{.322\linewidth}@{}}
\toprule
Parameters & Inputs & Conclusion used in the bound\\\midrule
$F\ge3/2$ or $F>1$, $D\ge0$
& Lemma~\ref{cut}, Section~\ref{high} & At most two changes of the cut density. No zero for $D\ge0$.\\
$1<F<3/2$, $D\le-1$ & Sections~\ref{high}, \ref{mom} and \ref{left}, Proposition~\ref{prop:left} & At most two. Two are possible only for $5/4<F<4/3$ and $-F<D<-1$.\\
$1<F<3/2$, $-1<D\le-1/2$ & Propositions~\ref{prop:left} and \ref{prop:ray} & At most one minimum up to $5/4$, then none.\\
$1<F<3/2$, $-1/2<D<0$ & Proposition~\ref{prop:ray} & At most one maximum.\\
$F=1/2$ or $F=1$ & Sections~\ref{mom}, \ref{log} and \ref{ext} & At most one, including the constant-period cases with $N=0$.\\
$F\le0$ or $0<F<1$, $D\notin(-1,0)$ & Section~\ref{sec:powerlaw}, Proposition~\ref{prop:ext} & At most one. Only $D>0$, $1/4<F<1$ can give a minimum.\\
$1/2<F<1$, $-1<D<0$ & Sections~\ref{mom}, \ref{dual} and Proposition~\ref{prop:below} & At most one minimum. The last estimate treats $-F<D<-1/2$ above $3/4$.\\
$0<F<1/2$, $-1<D\le-F$ & Section~\ref{dual} & Positive derivative.\\
$0<F\le7/32$, $-F<D<0$ & Proposition~\ref{prop:power}, Appendix~\ref{app:poly} & Positive derivative.\\
$7/32\le F\le1/3$, $-F<D<0$ & Equation~\eqref{eq:U19}, Lemma~\ref{eq:Hlemma}, Proposition~\ref{band} & At most two below $1/4$, at most one minimum otherwise.\\
$1/3\le F<1/2$, $-F<D<0$ & Sections~\ref{sec:powerlaw}, \ref{dual}, Proposition~\ref{prop:fold} & At most one minimum.\\
\bottomrule
\end{tabular}
\end{center}
For the exact count, Section~\ref{partition} gives the decision rules.
Section~\ref{signs} supplies the endpoint signs, Section~\ref{cuts}
treats the middle graph, and Sections~\ref{transverse}--\ref{topology}
establish regularity and connections. Section~\ref{axiscrit} then passes
from individual systems to perturbations of the two vertical segments.
\subsection{Coordinates and conventions}
For the potential reduction of the reversible family see
\cite{vill} and \cite[Lemma~2.3]{bounded}. We specify the time and energy conventions
used below. For \eqref{sys}, every orbit surrounding the origin lies in the half-plane $x<1$, because $x=1$ is invariant. We set $r=(1-x)^{-1}$ and $dq=r^{F-1}dr$. Then $\dot q=-yr^F$, $\ddot q=-g(q)$ and
\[
 g=r^{F-2}(r-1)((1+D)r-D),\qquad V_r=r^{2F-3}(r-1)((1+D)r-D).
\]

We normally normalize $V(1)=0$, where the argument $1$ refers to $r$; throughout, $g'$ denotes a derivative with respect to the mechanical variable. Let $(q_-,q_+)$ be the component containing the equilibrium $q_0=q(1)$ on which $r>0$ and $(1+D)r-D>0$. On this component the force $g(q)$ has the same sign as $q-q_0$. Consequently, the two inverse branches of $V$ exist simultaneously exactly for
\[
 0<E<E_*=\min\{V(q_-+),V(q_+-)\},\qquad E=\dot q^2/2+V(q),
\]

where an endpoint value is allowed to be infinite. Each such level set closes into an oval when the two graphs $\dot q=\pm\sqrt{2(E-V)}$ are joined at their simple turning points. Its period is finite and equals the first return time to the left turning point, since $q$ is strictly monotone on each open half of the orbit.

Conversely, a surrounding orbit attains its extrema on opposite sides of $q_0$. At its minimum we have $g<0$, and at its maximum $g>0$, because a zero of $g$ at a point at rest would be an equilibrium. The affine factor $(1+D)r-D$ is therefore positive at both turning points and between them, which proves exhaustion. The left turning point provides a regular section meeting each oval exactly once, since $V'=g\ne0$ there and the flow is vertical. The union of these ovals is open by the strict well and energy inequalities, and it is connected through the section and the flow. The same argument applies to the other single-well mechanical reductions below. We specify changes of scale locally; in particular, $m=2F-2$ above $F=1$, whereas $m=2F$ in Section~\ref{comp}.

We use Schaaf's criterion \cite{schaaf} in its strict derivative form
(see also \cite[Thm.~2.1]{rojas}). On the projection of the well one requires $5(g'')^2-3g'g'''>0$ wherever $g'>0$, and $gg''<0$ wherever $g'=0$. These conditions imply $T_E>0$. Monotonicity alone, without a derivative estimate, would still leave open the possibility of a horizontal tangent.

\section{Reduction to reversible centers}\label{general}
Translate the specified equilibrium to the origin. Arbitrarily small
surrounding periodic orbits force the linear part to have zero trace
and positive determinant. The obstruction proof and the coefficient
normalization are given in Appendix~\ref{app:actualproof}. A single
real linear coordinate change and a positive constant time scale
then give $\dot z=-iz+Az^2+Bz\bar z+C\bar z^2$ on the whole plane.
The following possibly overlapping forms result from the polynomial
center certificates. For the center conditions see \cite{zol}.
We use the normal forms of Iliev \cite[\S1]{iliev}, also listed in
\cite[\S1, Eq.~(1)]{liulong}.
\[
\begin{array}{ll}
\text{Hamiltonian}&-z^2+2|z|^2+(b+ic)\bar z^2,\ \text{or }\bar z^2\\
\text{reversible}&az^2+2|z|^2+b\bar z^2\\
\text{codimension four}&4z^2+2|z|^2+(b+ic)\bar z^2,\quad b^2+c^2=4\\
\text{generalized Lotka--Volterra}&z^2+\alpha\bar z^2 .
\end{array}
\]

Here $a,b,c$ are real. We apply the classification at the specified center. For the reversible form, setting $X=y$, $Y=x$ gives
\[\fitmath{\dot X=-Y+BXY,\qquad \dot Y=X+dX^2+fY^2,\qquad
 B=2(a-b),\quad d=2-a-b,\quad f=2+a+b .}\]

If $B\ne0$, scaling both coordinates by $B$ yields \eqref{sys}. The case $B=0$ is treated separately because
division by this coefficient would omit it. The monotonicity result for $B=0$ is due to
Gasull, Guillamon and Villadelprat \cite[Thm.~1]{ggv}.
In this case $d+f=4$ and $\ddot X=-X-dX^2-f\dot X^2$. We put
\[
 q(X)=\int_0^X e^{f v}\dd v,\qquad
 g(q(X))=e^{fX}X(1+dX),\qquad
 V(q(X))=\int_0^X e^{2fv}v(1+dv)\dd v .
\]

This change preserves time. The well is described by $1+dX>0$, and the energy is cut off at the smaller of the two endpoint values, as in Section~1.

Suppose first that $df<0$. We use the positive weight of Gasull,
Guillamon and Villadelprat \cite[Thm.~3, Rem.~4 and \S4]{ggv}. At an interior energy choose a strictly larger
regular level and work with both actual inverse branches on the
resulting compact window. In \cite[Eq.~(7)]{ggv} the coordinate is
$x=-dX$ and the parameter is $c=f/d\ne-1$ since $d+f=4$.
Their corrected weight $\mu^\star$, with coefficient $(c+2)/6$, is
strictly positive at both turns. Transporting the weight back to
the mechanical coordinate proves the strict turning-point
comparison. In particular, if $\ell(E)$ is the inverse width
on this window, then $\ell'(s)+2s\ell''(s)>0$ for $s>0$.
The Abel derivative formula gives $T_E>0$. The window can be
chosen around any energy of the actual open well.

Suppose next that $df\ge0$, so that $d,f\ge0$, and put $r=1+2dX$. Then
\[\fitmath{g'=r+fX(1+dX),\quad g''=e^{-fX}(2d+fr),\quad
 g'''=-f^2e^{-2fX}r .}\]

In the well we have $1+dX>0$ and $df\ge0$, so $g'>0$ implies $r>0$. At a point where $g'=0$, the identity $X(2d+fr)=-(1+r^2)/(1+r)$ holds. Since $d+f=4$, the two coefficients cannot both vanish, and Schaaf's criterion again gives $T_E>0$.

On the actual left section $(X_-,0)$, however, the parameter increases towards the center. In the original clock,
\[
 \frac{\dd}{\dd X_-} T(V(q(X_-)))
 =T_E\,e^{2fX_-}X_-(1+dX_-)<0,\qquad X_-<0 .
\]

Thus in both coordinates there are no isolated critical orbits.

\subsection{Weighted area}
Coppel and Gavrilov \cite[Thm.~1]{cop} proved $T'(h)>0$ throughout
the energy interval of a nonlinear quadratic Hamiltonian center.
Zhao \cite{zhao} proved monotonicity for the codimension-four family.
We derive the derivative signs for both families by a common
weighted area calculation.
In polar coordinates $(a,d)=r(\cos\theta,\sin\theta)$, suppose that
\[\fitmath{H=r^2+r^3P(\theta),\qquad W=1+rU(\theta),\qquad
 (\dot a,\dot d)=\frac{\varepsilon}{2W}(-H_d,H_a),\qquad
 \varepsilon\in\{-1,1\}.}\]

where $W>0$ and $P,U$ are odd under a half-turn. In the applications the coordinate domain is either the plane or the half-plane $W>0$. We justify the radial parametrization on the entire annulus. Any surrounding oval meets every ray, and on a ray with $P\ge0$ it meets that ray exactly once at a positive energy $E$. When $P<0$, the radial maximum of $H$ occurs at $r=-2/(3P)$, and its value must strictly exceed $E$: indeed, equality would force the maximal value, viewed as a function of angle, to attain a minimum, so that $P'=0$ and the corresponding point would be an equilibrium. The first positive root is therefore simple at every angle and lies in the domain, because some point of the oval lies on the ray in question. By regularity and connectedness, its graph coincides with the oval. Conversely, these graphs are regular periodic orbits provided all first roots remain simple and lie in the domain. The admissible energies form an open interval, since the first root increases with $E$ and the angles form a compact circle. A fixed ray gives a full transverse section.

We write $R=\sqrt E=r\sqrt{1+rP}$. Differentiating the weighted area yields
\[\fitmath{T(E)=2\frac{\mathrm d}{\mathrm dE}
 \int_0^{2\pi}\left(\frac{r^2}{2}+\frac{U r^3}{3}\right)\mathrm d\theta .}\]

By inversion, the coefficient of $R^n$ in the parentheses is
\[\fitmath{\frac{1}{n}[t^{n-1}](t+Ut^2)(1+tP)^{-n/2}.}\]

The inverse is analytic uniformly in the angle near zero, and odd powers integrate to zero. Using the binomial ratio $\binom{3m-1}{2m-1}/\binom{3m}{2m}=2/3$, we obtain
\begin{equation}\label{eq:G3}\begingroup\advance\linewidth by -3.7em\fitmath{T(E)=2\pi+\sum_{m\ge1}\binom{3m}{2m} E^m
 \int_0^{2\pi}P^{2m-1}(P-\tfrac23 U)\,\mathrm d\theta .}\endgroup\end{equation}

If the nonconstant coefficients have a common strict sign, then the derivative has that sign on the whole open annulus. Indeed, a series with nonnegative coefficients cannot have a finite radius of convergence $\rho$ and still be real analytic at $\rho$: monotone convergence expresses every derivative there as the sum of the differentiated series, and substitution into the Taylor series at $\rho$, together with nonnegative summation, would give convergence beyond $\rho$. We shall use this observation again below. For a nonlinear Hamiltonian quadratic center we have $W=1$, and the cubic term gives $\int P^{2m}>0$.

For the codimension-four form
\[\fitmath{\dot z=-iz+4z^2+2|z|^2+(b+ic)\bar z^2,\qquad
 z=x+iy,\qquad b^2+c^2=4 .}\]

we may assume $c\ne0$, since $c=0$ is reversible. We use $Y,\kappa,\psi$ as in Gavrilov and Iliev
\cite[\S2, p.~70]{gi} and introduce $u,v$ by
\[\fitmath{Y=cx-(2+b)y,\quad \kappa=\frac4{2+b}>1,\quad
 \psi=1-8y+\kappa Y^2,\qquad
 u=\psi^{-1/2},\quad v=(1+Y)u.}\]

Expansion gives $\dot Y=cy+(2+b)x+4xY$ and $\dot\psi=8x\psi$. Since the invariant parabola cannot contain a periodic orbit, we have $\psi>0$ throughout the annulus, and the inverse map is recovered by first setting $Y=v/u-1$ and then solving for $y$ and $x$. This gives
\[\fitmath{\dot u=\frac{(2-b)(u^2-1)-4(v^2-1)}{2cu},\qquad
 \dot v=\frac{2-b}{c}(u-v).}\]

Setting $q=1/\sqrt{\kappa-1}$, $a=(u-v)/q$ and $d=v-1$, we obtain
\[\fitmath{\dot a=-\frac{\operatorname{sgn}c}{2u}(2d+a^2+d^2),\qquad
 \dot d=(\operatorname{sgn}c)a .}\]

\[\fitmath{H=a^2+d^2+\tfrac13(2qa^3+3a^2d+d^3),\qquad W=u .}\]

Let $C=\cos\theta$ and $S=\sin\theta$, and write $A=3P=2qC^3+3C^2S+S^3$ and $U=qC+S$. Since $A-2U=\tan\theta\,A'/3$ and $(A^{2m}-1)\tan\theta$ vanishes at $C=0$,
\[\fitmath{\int_0^{2\pi}A^{2m-1}(A-2U)\,\mathrm d\theta
 =-\frac1{6m}\int_0^{2\pi}\frac{A^{2m}-1}{C^2}\,\mathrm d\theta .}\]

Using $t^m-1\ge m(t-1)$ for $t\ge0$ together with
\[\fitmath{\frac{A^2-1}{C^2}
 =3+4(q^2-1)C^4+4qCS(1+2C^2)}\]

we find that the integral on the right, before multiplication by the prefactor, is at least $3\pi m(1+q^2)$. Hence $T_E<0$.

\subsection{Generalized Lotka--Volterra centers}
For the reversible subfamily see Li, Li, Liu and Wang \cite{diag}.
Long, Liu and Wang \cite{llw} treat the case without complex
invariant lines. For the complementary case we use the preprint
of Liu and Long \cite{liulong}. We derive the coordinates of \cite[Eq.~(3)]{liulong}
and check the derivative signs on the full annulus.
We rotate $z=e^{i\theta}w$ so that $A=e^{i\theta}$ and $C=\alpha e^{-3i\theta}$ satisfy $\Im(A+C)=0$ and $\lambda=\Re(A-C)\ne0$. The first expression changes sign after a half-turn, and simultaneous vanishing requires $C=\bar A$. When $|\alpha|=1$, we choose $e^{4i\theta}=-\alpha$ with $\cos\theta\ne0$. Writing $A=a+is$, $C=d-is$ and $x+iy=\lambda w$ gives
\begin{equation}\label{eq:G15}\begingroup\advance\linewidth by -3.7em\fitmath{\dot x=y+2cxy+(1+b)(x^2-y^2),\qquad
 \dot y=-x+2xy,\qquad b=\frac{2d}{\lambda},\quad c=-\frac{2s}{\lambda}.}\endgroup\end{equation}

When $c=0$, exchanging the coordinates produces a reversible system. Assume therefore that $c\ne0$, and put $Z=1-(1+b)y$ and $u=x/Z$. Along each orbit we have $1-2y>0$ by invariance. At the positive maximum and the negative minimum of $y$, we have $x=0$ and $\ddot y=-(1-2y)yZ$, so $Z>0$ at both endpoints and in between. Direct differentiation gives
\[\fitmath{\dot y=-P(y)u,\qquad \dot u=yL(u),\qquad
 P(y)=(1-2y)(1-(1+b)y),\quad L(u)=1+2cu+(1-b^2)u^2 .}\]

By invariance, the component through zero satisfies $L>0$. We define
\begin{equation}\label{eq:G17}\begingroup\advance\linewidth by -3.7em\fitmath{q=\int_0^y\frac{\dd v}{P(v)},\quad r=\int_0^u\frac{\dd v}{L(v)},\qquad
 V(q)=\int_0^q y(s)\dd s,\quad W(r)=\int_0^r u(s)\dd s .}\endgroup\end{equation}

Then $\dot q=-W'$ and $\dot r=V'$, and both potentials are strictly
convex. For $b^2+c^2<1$ we use the balance calculation of
Liu and Long \cite[proof of Thm.~3.2, Eq.~(21), \S4.1
and Rem.~3]{liulong}. The version used here applies on a compact
window of the two actual inverse branches that contains the chosen
energy in its interior. Write $k=1-b^2$,
\[
 F_L(Z)=\frac{Z^2}{(2Z+b-1)^{1+b}},\qquad
 a=F_L(1),\qquad h=a\bigl(e^{2k(V+W)}-1\bigr).
\]
The signed variables $p,q$ satisfy $p^2=F_L(Z)-a$ and
$q^2=e^{2kW}-1$. Choose their signs from $Z-1$ and $u$,
respectively. Their actual inverse branches are denoted by $Z(p)$
and $u(q)$. The physical period is the full angular integral of
$A(p)B(q)$ with
\[
 p=\sqrt h\cos\theta,\qquad
 q=\frac{\sqrt h\sin\theta}{\sqrt{a+p^2}},\qquad
 A(p)=\frac{Z'(p)\sqrt{a+p^2}}{Z(p)(2Z(p)+b-1)},\qquad B(q)=q/u(q).
\]
At $q=0$ the last quotient is filled in by $1/u'(0)$.
The two branches are regular through the origin in signed
square-root energy. The exponential reparametrization also gives
\[
 \frac{d}{d(V+W)}h=2ka e^{2k(V+W)}>0 .
\]

For the derivative, put $d_p=\sqrt{a+p^2}$,
$g(p)=1/[Z(p)(2Z(p)+b-1)]$,
$L(p)=-(a+p^2)/((1+b)Z(p))$, and $K(p)=pA(p)d_p/2$.
Use the two coefficients
\[
 Q=\frac{K'}{Z'}-\frac{g d_p^2}{2}
                  -\frac{Lp}{2Z'd_p^2},
 \qquad C=g-\frac{Lp}{Z'd_p^4}.
\]
Twice $h$ times the derivative of the angular density is
\[
 \frac{2Q}{a+h}Z'd_p B+C Z'd_p qB'(q)
 +\partial_\theta\!\left(\frac{(L-2K)q B(q)}{a+h}\right).
\]
This identity follows from $p_\theta=-d_pq$,
$q_\theta=p(a+h)/d_p^3$ and the product rule. All terms have
their regular values at the coordinate crossings on the circle.
The total angular derivative integrates to zero. Pairing the first
term under $p\mapsto-p$ uses
$(QZ')(p)+(QZ')(-p)\ge0$. Pairing the second under $q\mapsto-q$
uses $CZ'>0$ and $B'(q)>B'(-q)$ for $q>0$ when $c\ne0$.
These are the two branch balance inequalities. Their proof uses
the paired roots of the same $F_L$ on the left and the corresponding
pair for $e^{2kW}$ on the right. At $b=0$ the first pair contributes
zero. The second is strict on an open angular subinterval.
The compact window justifies differentiation under the integral,
so the physical period has strictly positive energy derivative.

For the range treated in \cite{llw} we give the following
direct argument. Suppose that $b^2+c^2\ge1$, and let $f=U'$ for $U=V,W$. Then $f'=p(f)>0$, where $p(\xi)=1+B\xi+C\xi^2$ has nonnegative discriminant. Therefore
\[\fitmath{S=5(f'')^2-3f'f'''=2(f')^2\{p'(f)^2-3Cp(f)\}\ge0.}\]

Indeed, the expression in braces equals $B^2-4C+Cp(f)$ when $C>0$, and is manifestly nonnegative when $C\le0$. Equality can occur only for a constant polynomial. With $s=\operatorname{sgn}(x)\sqrt{2U(x)}$ and inverse $x=\xi(s)$, we set
\[\fitmath{K=6U(f')^2-2Uff''-3f^2f' .}\]

Differentiation yields
\[\fitmath{\xi'''(s)=\frac{s}{f^5}K,\qquad
 \left(\frac{K}{(f')^{5/3}}\right)'=\frac{2Uf}{3(f')^{8/3}}S ,}\]

Integrating from zero shows that $K\ge0$ and that $A_U(s)=\xi'(s)+\xi'(-s)$ has nonnegative derivative for $s>0$, strictly positive for $V$. The two signed square-root coordinates map the component of the separated system onto a product of intervals about zero. Each periodic orbit maps onto a whole circle of radius $R=\sqrt{2E}$, because its image is open and closed in that circle, and conversely every circle contained in the product pulls back to a regular oval. The admissible radii therefore run from zero up to the first encounter with an endpoint of either interval, and a fixed positive coordinate ray meets every such circle transversely exactly once. The time element is the product of the two inverse derivatives times the angular measure, so
\[\fitmath{T(E)=\int_0^{\pi/2} A_V(R\cos\theta) A_W(R\sin\theta)\dd\theta .}\]

This has positive derivative. The preceding circle argument for the section and the energy range uses only strict convexity, and therefore also applies to the case $b^2+c^2<1$ treated above. In all these reductions, the inverse spatial maps carry the sections back to the original plane. By uniqueness of the flow, the time for one circuit is the least positive return time for every initial phase. Thus the transverse parameters enumerate the actual surrounding orbits bijectively. Every non-Loud alternative has $N=0$, and the two suprema coincide.

\section{Two successive cuts for high exponents}\label{high}
For $F>1$ we use the variables $z=r$, $q=z^F/F$ and $p=yz^F$, and set
\begin{equation}\label{eq:A0}\begingroup\advance\linewidth by -3.7em\fitmath{h=p^2+H(z),\quad H(z)=W(1)-W(z),\qquad
 W(z)=z^m(A+Bz-Cz^2),}\endgroup\end{equation}

\[\fitmath{(A,B,C)=\left(-\frac{2D}{m},\frac{2(1+2D)}{m+1},\frac{2(1+D)}{m+2}\right).}\]

Then $W'=-2z^{m-1}(z-1)((1+D)z-D)$. Let $0<h<c$ be the full energy interval, let $L=q(z_r)-q(z_l)$ be the width, and put $G=L/\sqrt h$. We have
\[\fitmath{T(h)=2\int_0^h\frac{L'(s)}{\sqrt{h-s}}\,\mathrm ds .}\]

\begin{lemma}\label{cut}
Assume that $G$ is real symmetric and holomorphic off $[c,\infty)$, bounded at finitely many junctions and continuous on both lips elsewhere, and satisfies $G(h)=O(1+|h|^\delta)$ for some $\delta<1$. Put $J(t)=\sqrt t\,\Im G(t+i0)$. Then
\begin{equation}\label{eq:A3}\begingroup\advance\linewidth by -3.7em\fitmath{T'(h)=\frac32\int_c^\infty \frac{J(t)}{(t-h)^{5/2}}\,\mathrm dt,\qquad 0<h<c .}\endgroup\end{equation}

Unless $J$ vanishes almost everywhere, the number of distinct zeros of $T'$ is bounded by the number of sign changes of $J$.
\end{lemma}
\begin{proof}
Applying Cauchy's formula to $(G-G(0))/h$ gives
\[\fitmath{G(s)=G(0)+\frac1\pi\int_c^\infty\Im G(t+i0)
       \left(\frac1{t-s}-\frac1t\right)\mathrm dt .}\]

The period operator applied to $(t-s)^{-1}$ gives $\pi\sqrt t/(t-h)^{3/2}$ by the beta integral. The subtraction and one differentiation leave tails of order $O(t^{\delta-2})$, locally uniformly. For $I_\nu=\int_c^\infty f(t)(t-h)^{-\nu}\,dt$ with $\nu>0$, choose a point $a$ at which the sign changes. Then
\[\fitmath{\frac{\mathrm d}{\mathrm dh}\big[(a-h)^\nu I_\nu(h)\big]
 =\nu(a-h)^{\nu-1}\int_c^\infty\frac{(a-t)f(t)}{(t-h)^{\nu+1}}\,\mathrm dt .}\]

This removes one sign change, and induction by Rolle's theorem also counts tangencies.
\end{proof}

\subsection{One contributing branch}
First assume that $-1\le D<0$ and $m>1$. We write $W=Cz^m(R-z)(z+S)$ with $R,S>0$, omitting the last factor and adjusting the constant when $D=-1$. Here $c=W(1)$, since the left barrier is at zero. In the upper half-plane we use
\[\fitmath{\Phi=m\theta+\arg(R-z)+\arg(z+S)}\]

with $\theta=\arg z$ and principal arguments of the factors. The physical left and right germs extend in the bands $(0,\pi)$ and $(-\pi,0)$ of $\Phi$, respectively. On each connected component the map to the corresponding half-plane is proper and unramified: the critical points are real, a compact target excludes zero, infinity and the factor roots, and the negative boundary phases are $m\pi$ or $(m+1)\pi$. Each component therefore maps bijectively. We reflect the left inverse for $\Im h>0$. For $h<0$ the roots form a conjugate pair, by continuation from the center, and they cannot meet the positive axis above the maximum or the negative boundary. The square-root exchange cancels in $G$ at zero and across the negative axis, so on the cut only the reflected left branch contributes. In the notation of \eqref{eq:A3}, before reflection $\Phi=\pi$, and hence $0<F\theta<2\pi$ because $\arg(R-z)>\theta-\pi$. The jump $|z|^F\sin(F\theta)/F$ vanishes only at $\theta=\pi/F$, where $2A\cos\theta+B|z|=0$. This gives at most one radius, except when $m=2$ and $D=-1/2$, which corresponds to a quadratic potential in $q$. At infinity $z=O(|h|^{1/(m+2)})$, with $m+1$ replacing $m+2$ when $D=-1$, and the endpoint is bounded. Lemma~\ref{cut} therefore gives $N\le1$.

For $D=0$ the factorization has exponent $m+1$ and one linear factor, and the same argument gives $F\theta<\pi$ for all $m>0$. For $D>0$ we rescale to
\[\fitmath{W=-z^m(1-2kz+z^2),\qquad
 k=\frac B{2\sqrt{-AC}}>k_0=\frac{\sqrt{m(m+2)}}{m+1}.}\]

Let $\sigma<R$ be the two critical points, with $R$ the center. For $k>1$ we factor the polynomial as $z^m(S-z)(z-r_0)$ with $0<r_0<S$. The previous bands then apply with negative boundary phase $(m+1)\pi$. Since $\arg(z-r_0)>\theta$, the left jump is positive. Here $c=W(R)-W(\sigma)$, and the right branch stays real beyond the cut. At a fixed nonreal target, continuation in $k$ is governed by
\[\fitmath{\partial_k z=\frac{2z^2}{(m+2)z^2-2k(m+1)z+m}.}\]

The poles have real targets, and the negative axis is invariant by uniqueness for this real differential equation. Since the modulus stays bounded away from zero and infinity on compact parameter segments, the inverses extend to $k>k_0$ and are holomorphic in the target. On $W>W(R)$ the upper root stays below $\theta_0=\pi/(m+1)$, because the only real value on that ray occurs at radius one and equals $2(\cos\theta_0-k)<-2(1-k)\le W(R)$, where we use $\sin(\theta_0/2)>1/(m+1)$. At target zero the root cannot shrink to zero, since $|z|^{-m}\Im W=-\sin(m\theta)+O(|z|\theta)<0$ there. This proves gluing across the negative axis even for $k<1$. On $W=W(\sigma)-\epsilon$ with $\epsilon>0$, we continue the branch from the saddle. A negative real root is impossible for nonintegral $m$ and is excluded by local real uniqueness for integral $m$, while no positive critical value is met. On this part of the cut we have $W<W(\sigma)<0$. At $\theta=\pi/F$ a real target requires $k|z|=\cos\theta$, which is possible only for $m>2$, with $|z|<1$ since $\sin\theta>1/(m+1)$; but then $W=|z|^m(1-|z|^2)>0$. Thus $J>0$ for all $m>0$.

\subsection{Two contributing branches}
For $D<-1$ and $m>1$, we scale $z$ by $\sqrt{A/(-C)}$ and divide the potential by the resulting positive leading factor. With $k=-B/(2\sqrt{-AC})$ this gives
\[\fitmath{W(z)=z^m P(z),\qquad P(z)=z^2-2kz+1 .}\]

\[\fitmath{W'=z^{m-1}[(m+2)z^2-2k(m+1)z+m],\qquad
 0<s<R,\quad a=W(s)>0,\quad b=W(R)<a .}\]

Here $k>k_0$, $s$ is the center, and $h=a-W$ ranges up to $a-\max(0,b)$. Write $u=-W$ and $U=\max(0,-b)$. For real $u>U$, let $M$ leave $R$ upwards and let $P_*$ leave zero at angle $\pi/m$ as their respective thresholds are crossed. Set $O=\overline M$ and $I=\overline{P_*}$, and define
\begin{equation}\label{eq:A11}\begingroup\advance\linewidth by -3.7em\fitmath{S(u)=\frac{M^F+P_*^F-O^F-I^F}{2i}.}\endgroup\end{equation}

For $k>1$ we use $P=(1-z/r_1)(1-z/r_2)$ with $r_1<r_2$, $\omega=\arg(-u)\in(-\pi,0)$, and
\[\fitmath{\Phi=m\theta+\arg(1-z/r_1)+\arg(1-z/r_2)}\]

The four continuations into $\Im u>0$ are specified by
\[\fitmath{\begin{array}{c|c|c}
 \text{branch}&\theta\text{  region}&\Phi\\ \hline
 M&(0,\pi)&\omega\\
 O&(-\pi,0)&2\pi+\omega\\
 I&(-\pi,0)&\omega\\
 P_*&(0,2\pi)&2\pi+\omega
\end{array}}\]

Each band maps properly as before. At the upper edge $2\pi-$ the last branch has phase at least $2m\pi>2\pi$. The critical projections are positive and absent from the open strips, and the germs at $R$ are distinguished by $M=R+i c_1\sqrt{u+b}+O(u+b)$ with $c_1>0$. The repeated factor at $k=1$ does not affect the compact-target argument. We continue to $k<1$ by the same parameter equation. Only $P_*$ could meet a critical point on a second sheet. If initially $\theta>\pi$, then at $k=1$ both factor arguments are positive, forcing $2\pi+\omega>m\pi$ and hence $1<m<2$. At $\theta=2\pi$ and $k<1$, $P$ is positive on that ray, and the only possible phase in $(\pi,2\pi)$ would be $2(m-1)\pi<m\pi$. The negative axis is invariant, so continuation holds. The labels persist by the implicit function theorem on real targets chosen continuously between $\max(0,b)$ and $a$, and by the disjoint local germs at zero and $R$ when $b=0$.

For $u=-t+i0$,
\[\fitmath{2\Im S(-t+i0)=\Re\big(O^F-M^F+I^F-P_*^F\big).}\]

For $\max(0,b)<t<a$, the roots $O,M,I$ are the outer, middle and inner positive roots. When $0<t<b$, the terms $O$ and $M$ cancel in the real part; when $t>a$, the terms $M$ and $I$ cancel; and when $b<t<0$, the terms $I$ and $P_*$ cancel. These pairings follow from the square-root exchanges and the small-root expansion. A nonreal pair cannot reach a regular real inverse by uniqueness. On the negative ray, either the phase excludes a real target or the local real inverse again excludes contact. This also proves gluing of $(M^F-I^F)/\sqrt h$ across $h<0$.

For $t>0$, the branch $\zeta=P_*$ starts at angle $2\pi/m$. When $m>2$,
\[\fitmath{2\pi/(m+2)<\theta<\pi.}\]

Indeed, at the lower bounding angle a real value requires $k|z|=\cos\theta$ and gives $W=|z|^m(|z|^2-1)<0$. For $m=2$ the root is negative. For $1<m<2$ the angle stays in $(\pi,2\pi)$ by the boundary phases. For $3/2<m<2$ it is below $2\pi/m$, since the initial correction is $(2k/m)t^{1/m}\sin(2\pi/m)$ and that ray has $\cos\theta<0$ and $\Im P\ne0$. Thus, for $1<m<2$, we have $3\pi/2<F\theta<7\pi/2$ and
\[\fitmath{\Re P_*^F>0\ \Longrightarrow\ \theta<5\pi/(m+2)<5\pi/3.}\]

To prove $\Im S(-t+i0)>0$, we observe that
\begin{equation}\label{eq:A20}\begingroup\advance\linewidth by -3.7em\fitmath{|P(re^{i\theta})|^2-P(r)^2
 =4r(1-\cos\theta)\,[k(1+r^2)-r(1+\cos\theta)] .}\endgroup\end{equation}

For $0<t<a$ we take an inner radius $r<s$. The two critical radii satisfy
\[
 sR=\frac{m}{m+2},\qquad
 0<s^2<sR<1,\qquad 2k(m+1)s=(m+2)s^2+m .
\]

and in particular $s<\sqrt{m/(m+2)}$. Substituting for $k$ gives
\[\fitmath{k-\frac{2s}{1+s^2}
 =\frac{(1-s^2)(m-(m+2)s^2)}{2(m+1)s(1+s^2)}>0 .}\]

Since $2r/(1+r^2)$ increases for $0<r<1$, we have $2r<k(1+r^2)$ on every inner circle, including when $k<1$. Thus the right side of \eqref{eq:A20} is strictly positive there off the positive ray. Initially $|\zeta|<r$ by the inversion $z=v+(2k/m)v^2+O(v^3)$ with $v=t^{1/m}e^{2\pi i/m}$, compared with $t^{1/m}$. Contact is therefore impossible, and the other pair contributes a nonnegative difference. For $t>a$ we use the outer radius $r>R$. If $\Re\zeta^F>0$, then $1+\cos\theta<2k$ by the bounds above, using $\sin(\pi/(m+2))\ge2/(m+2)$ when $m>2$. At any radius $v\ge r$ the modulus identity would then give $|W(\zeta)|>W(v)\ge t$. For $b<t<0$ only the positive outer-minus-middle difference remains. Reflection gives a single left cut for $S$, and all finite junctions are bounded by the local inverse expansions.

For any continued solution of $W(z)=-u$, the real exponents give $|u|=|z|^m|P(z)|$ and $|z^F|=|z|^F$ on every sheet. When $|z|\ge 8k+2$,
\[
 |P(z)|\ge |z|^2-2k|z|-1\ge \tfrac12 |z|^2,\qquad
 |z^F|^2=|z|^{m+2}\le 2|u| .
\]

The remaining radii are bounded, so $S(u)=O(1+\sqrt{|u|})$. Set $j(v)=\Im S(v+i0)$ and fix $u_0>U$. Applying Cauchy's formula with a subtraction at $u_0$ gives
\[
 S(u)-S(u_0)=\frac1\pi\int_{-\infty}^{U}
 j(v)\left(\frac1{v-u}-\frac1{v-u_0}\right)\dd v,\qquad u>U .
\]

The outer arc is $O(R_0^{-1/2})$ at radius $R_0$, and the small junction arcs vanish by boundedness. The differentiated integrand is $O(|v|^{-3/2})$ at $-\infty$, locally uniformly in $u>U$. Thus
\begin{equation}\label{eq:A22}\begingroup\advance\linewidth by -3.7em\fitmath{S'(u)=\frac1\pi\int_{-\infty}^{\max(0,-b)}
          \frac{\Im S(v+i0)}{(u-v)^2}\,\mathrm dv>0
 \qquad (u>\max(0,-b)).}\endgroup\end{equation}

The first jump on the double-branch interval is $S$. If $b>0$, the preceding single branch is positive, since the ray $\pi/F$ admits only a negative real value. If $b<0$, then $k>1$, because $b=W(R)=R^mP(R)$ and $W(R)\ge0$ for $k\le1$. On the single branch, $\Phi=\pi$ therefore gives $0<F\theta<3\pi/2$, and its sole possible zero ray $\pi/F$ has at most one radius. If the single branch ends at a zero jump, no earlier zero on that branch is possible, since it would require a second radius on the same ray, and the strictly increasing double-branch jump has no further zero in this case. Otherwise the two open pieces each account for at most one change.

For $m=1$ fix $D<0$ and take $m_j\downarrow1$ in the original
normalization. Extend $J_j$ by zero below its threshold $c_j\to c$.
To make the bound uniform even at $D=-1$, put $F_j=(m_j+2)/2$
and let $d$ be the degree of the polynomial factor in \eqref{eq:A0}.
Thus $d=1$ if $D=-1$ and $d=2$ otherwise. Its leading coefficient
stays bounded away from zero in modulus and all coefficients are
bounded. For sufficiently large $|z|$, each inverse on the cut
therefore satisfies $|z|^{m_j+d}\le C(1+t)$, with $C$ independent of $j$.
The normalization of Lemma~\ref{cut} gives
\[
 J_j(t)=\sqrt t\,\Im G_j(t+i0)=\Im L_j(t+i0),\qquad
 |J_j(t)|\le C(1+t)^{F_j/(m_j+d)}\le C(1+t)^{3/4}.
\]
Indeed the exponent is $1/2$ for $d=2$ and
$1/2+1/(2(m_j+1))$ for $d=1$. This also gives the linear bound
$|J_j(t)|\le C(1+t)$.

Pass to a subsequence with fixed initial sign and number of sign
changes, treating identically zero densities separately. By diagonal
extraction the densities converge locally weak-star in $L^\infty$,
and the change locations converge in $[0,\infty]$. Testing with
nonnegative functions between consecutive limiting locations
preserves the signs almost everywhere. Removing empty intervals and
merging adjacent intervals of the same sign cannot increase the count.
For $h$ in a compact subinterval of $(0,c)$, the supports eventually
stay a positive distance to its right. The integrands in \eqref{eq:A3}
are uniformly $O(t^{-7/4})$ at infinity. Truncation and local
weak-star convergence thus identify the limiting integral.
On the physical side the simple turns depend smoothly on $m$ and $h$.
Factoring out both endpoint zeros and mapping the turning interval
affinely to $[-1,1]$ leaves a smooth factor against the fixed arcsine
weight, also after differentiation in $h$. The limit is the physical
period derivative. Lemma~\ref{cut}'s sign-change argument applies
to this integral. In particular for $-3/2<D<0$ the bound
is one. For $1<m_j<2$ the jump starts negative because
$\sin(F_j\pi/m_j)<0$. The single-branch interval allows at most
one change, and any such change leaves a nonnegative jump at
the junction. The second piece, when present, is strictly increasing. If the limiting density vanishes almost everywhere,
the period is constant and there are no isolated zeros.
This argument transfers a bound on sign changes. The local value
of the limiting density at the first cut requires a separate
identification, given in Section~\ref{signs} for the exact counts.

\subsection{Sharpness}\label{sec:sharp}
The two-period phenomenon near $L_1$ is part of the center
bifurcation theory of \cite{cj,mv}. For an explicit calculation
along a single path, take $D=-3/2$, $F=5/2-\varepsilon$ and $m=3-2\varepsilon$. Set
\[\fitmath{H(1+x)=2\int_0^x v(1+v)^{m-1}(1-v/2)\,dv,\qquad
 U(x)=H(1+x)/x^2,\quad U(0)=1 .}\]

Invert $w=x\sqrt{U(x)}$ and write $Q(w)=q(1+x(w))$. The beta integral and Lagrange inversion give
\begin{equation}\label{eq:a1}\begingroup\advance\linewidth by -3.7em\fitmath{\mathcal T(h):=\frac{T(h)}{2\pi}
  =\frac1\pi\int_{-1}^1\frac{Q'(\sqrt h\,t)}{\sqrt{1-t^2}}\,dt
  =\sum_{k\ge0}\frac{\binom{2k}k}{4^k}G_k h^k,\quad
 G_k=[x^{2k}](1+x)^{m/2}U^{-k-1/2}.}\endgroup\end{equation}

Write $U(x)=\sum u_jx^j$. For the coefficients $c_j$ of $U^{-k-1/2}$ we use the logarithmic derivative identity $U(U^{-k-1/2})^{\prime}=-(k+1/2)U^\prime U^{-k-1/2}$. Thus, for $j\ge1$,
\[\fitmath{u_j=\frac{2}{j+2}\left(\binom{m-1}j-\tfrac12\binom{m-1}{j-1}\right),\quad
 c_0=1,\quad
 c_j=\frac1j\sum_{i=1}^j\left[(\tfrac12-k)i-j\right]u_i c_{j-i}.}\]

Consequently $G_k=\sum_{j=0}^{2k}\binom{m/2}{2k-j}c_j$, and
\[\fitmath{G_1=\varepsilon^2/3,\quad
 G_2=\varepsilon(25\varepsilon^3-72\varepsilon^2+93\varepsilon-36)/54,\quad
 G_3(0)=63/200 .}\]

The inverse is jointly analytic near the center. Uniformly on compact $u$ intervals, together with one derivative,
\begin{equation}\label{eq:a5}\begingroup\advance\linewidth by -3.7em\fitmath{\varepsilon^{-2}\mathcal T'(\varepsilon u)
  =\frac16-\frac u2+\frac{189}{640}u^2+O(\varepsilon).}\endgroup\end{equation}

The discriminant is $17/320$ and both roots are positive. By the locally uniform derivative estimate in \eqref{eq:a5}, choose disjoint compact intervals about the two roots where the
limiting polynomial has opposite endpoint signs and its derivative
has constant strict sign. The same inequalities hold for the scaled
period derivative for small positive $\varepsilon$. Continuity gives
one root in each interval and the derivative bound makes both simple. Together with the preceding bound, this gives exactly two simple critical orbits.

\section{Inverse width and three curvature moments}\label{mom}
Let $y(x)-x$ and $y(x)+x$ be the two mechanical turning points, and let $h=H(x)$ be their common energy above the minimum. Put $L(h)=2x$, $A_1=L'$, $Y=-L''$, $Z=L'''$, $R=1-xH''/H'$ and $J=4hA_1-4h^2Y-L$.
\begin{lemma}\label{width}
If $R\ge0$ implies $H'''<0$, then the derivative of the period has at most one zero, which is necessarily a simple minimum of the period.
\end{lemma}
\begin{proof}
Inverse differentiation gives
\[\fitmath{A_1^2-LY=A_1^2R=\frac{(2hA_1-L)^2+LJ}{4h^2},\qquad
 A_1 Z-3Y^2=-4H'''/(H')^5.}\]

Thus $J\ge0$ implies
\[\fitmath{J'=\frac{3(A_1-2hY)^2+4h^2(A_1 Z-3Y^2)}{A_1}>0 .}\]

Differentiating $T=\sqrt2\int_0^h L'(v)(h-v)^{-1/2}\,dv$ after the substitution $v=ht$, and then integrating $2vL'-L$ by parts, we obtain
\begin{equation}\label{eq:e22}\begingroup\advance\linewidth by -3.7em\fitmath{2\sqrt2 h^2 T'(h)=\int_0^h \frac{J(v)}{\sqrt{h-v}}\,dv .}\endgroup\end{equation}

The endpoint terms vanish because $L/\sqrt h$ is analytic at zero. Each root of $J$ is an upward crossing. Beyond its only possible root $v_0$, the negative part of the integral has positive derivative, and the positive part equals $2\int_{v_0}^h J'(v)\sqrt{h-v}\,dv$, which also has positive derivative. The same argument works with the weaker implication $J\ge0\Rightarrow J+2hJ'>0$, by substituting $v=ht$ in the positive part and differentiating $\sqrt v\,J(v)$.
\end{proof}
We write $g=V'$, $v=y'$, $D_0=(g_+-g_-)/2>0$ and $k(r)=-g''(y+xr)$. Differentiating the equal-energy identity gives
\[\fitmath{v=-\frac{g_++g_-}{2D_0}\in(-1,1),\quad H'=D_0(1-v^2),\quad
 2D_0v'=(1-v)^2g'_- -(1+v)^2g'_+ .}\]

\[\fitmath{2H''=(1+v)^3g'_++(1-v)^3g'_- .}\]

\[\fitmath{-2H'''=(1+v)^4 k_+-(1-v)^4 k_-+6D_0(v')^2 .}\]

In particular, $k_-\le0<k_+$ suffices. When $k>0$ we define
\[\fitmath{\langle b\rangle=\tfrac12\int_{-1}^1 b(r)\,dr,\quad
 K=\langle k\rangle,\quad \tau=-\langle rk\rangle/K,\quad
 U=\langle(1-r^2)k\rangle,\quad W(z)=\langle(r+z)^2 k\rangle,}\]

\[\fitmath{A(z)=\langle(r+z)(1+z^2+2zr)k\rangle
     =2zW(z)+(1-z^2)(z-\tau)K.}\]

Integration by parts, using $\langle g(y+xr)\rangle=0$, gives
\[\fitmath{v=\frac{x^2U}{2D_0}>0,\quad
 g'_\pm=D_0/x\mp x(1\mp\tau)K .}\]

Substitution yields $D_0v'=xW(v)$ and
\begin{equation}\label{eq:14}\begingroup\advance\linewidth by -3.7em\fitmath{R\ge0\ \Longleftrightarrow\ A(v)\ge0,\qquad
 -2H'''=B(v):=(1+v)^4 k(1)-(1-v)^4 k(-1)+12vW(v)^2/U .}\endgroup\end{equation}

Since $A'=3W+U>0$ and the endpoint signs are opposite, there is a unique root $z_0\in(-1,1)$. For $z\ge\max(0,z_0)$ with $z<1$,
\[\fitmath{\left(\frac{zW(z)^2}{(1-z)^4}\right)'
 =\frac{W(z)}{(1-z)^5}[(1+3z)W(z)+4z(1-z)(z-\tau)K]
 \ge\frac{W(z)^2(1+5z)}{(1-z)^4(1+z)}>0 .}\]

where the last inequality follows from $A(z)\ge0$. Hence $B(z)/(1-z)^4$ increases strictly.

\begin{lemma}\label{match}
At the specified energy level, the implication of Lemma~\ref{width} holds if $f=k^{-2/5}$ satisfies $f'''<0$. It also holds if $f'''$ changes sign exactly once, from negative to positive, has no other zero, and
\begin{equation}\label{eq:19}\begingroup\advance\linewidth by -3.7em\fitmath{k(-1)>k(1),\qquad A(z_c)<0,\qquad
 z_c=\frac{k(-1)^{1/5}-k(1)^{1/5}}{k(-1)^{1/5}+k(1)^{1/5}} .}\endgroup\end{equation}

\end{lemma}
\begin{proof}
Set $z=z_0$, $a_0=1-z^2$, $d=2W(z)/U$ and
\[\fitmath{Q(r)=(r+z)^2+d(1-r^2),\qquad k_0(r)=C Q(r)^{-5/2},\qquad C=3d a_0 W(z).}\]

We use $h=(r+z)/(1+zr)$ and $P(h)=d+(a_0-d)h^2$, so that $Q=a_0P/(1-zh)^2$. By parity and integration of the derivatives of $h^3P^{-3/2}$ and $h(1-h^2)P^{-3/2}$,
\[\fitmath{\int_0^1 h^2 P^{-5/2}dh=\frac1{3d a_0^{3/2}},\qquad
 \int_0^1(1-h^2)P^{-5/2}dh=\frac2{3d^2\sqrt{a_0}}}\]

\[\fitmath{A_0(z)=0,\quad W_0(z)=C/(3d a_0),\quad U_0=2C/(3d^2 a_0).}\]

The three weights in $A,W,U$ are independent quadratics, as is seen by evaluating first at $-z$. Thus $k-k_0$ annihilates every quadratic and changes sign at least three times, since otherwise the product of its sign-change factors would separate it. The sign of $k-k_0$ is opposite to that of $G=f-C^{-2/5}Q$. Since $k_0(\pm1)=C/(1\pm z)^5$, we have $B_0(z)=0$.

If $G'''<0$, third divided differences give $G(-1)>0>G(1)$. Hence $B(z)>0$ when $z>0$; if $z\le0$, then $k_-<k_+$ and $B(v)>0$ directly. In the second case we have $z>z_c>0$ and
\[\fitmath{(1+z_0)^5k(1)>(1-z_0)^5k(-1)}\]

There are at most four zeros of $G$. If there are four, three applications of Rolle's theorem and the sign of $G'''$ give positive exterior signs, with equality allowed at the endpoints. If there are three, they are all crossings, and the inequality just displayed excludes $G(-1)<0<G(1)$. Hence $(1-z)^5k(-1)\le C$, which gives
\[\fitmath{(1+z_0)^4 k(1)-(1-z_0)^4 k(-1)>
 \left(\frac1{1+z_0}-\frac1{1-z_0}\right) C .}\]

Consequently $B(z)>0$, and monotonicity proves the assertion.
\end{proof}
A useful test for $A(z_c)<0$ is as follows. Write $L,S$ for the mechanical endpoints, put $j=(k(L)/k(S))^{1/5}>1$, and let $q(Y)$ map $1/j,j$ affinely to $L,S$. With $Y=(1+z_c^2+2z_cr)/(1-z_c^2)$, reflection gives, up to a positive multiplier,
\[\fitmath{\int_{1/j}^{j}(Y-1)Y k(q(Y))dY
 =\int_1^j (Y-1)Y[k(q(Y))-Y^{-5}k(q(Y^{-1}))]dY<0 .}\]

It therefore suffices that $5t+\log k(q(e^t))-\log k(q(e^{-t}))<0$ for $0<t<\log j$.

\section{The strip above one on the left}\label{left}
\begin{prop}\label{prop:left}
Let $1<F<3/2$. For $D\le-F$ the period derivative is positive.
For $1<F\le5/4$ and $-F<D\le-1/2$ there is at most one zero,
necessarily a simple upward crossing. For $5/4<F<3/2$ and
$-F<D\le-1$ there are at most two zeros, and at most one if
$F\ge4/3$ or $D=-1$.
\end{prop}

Here $0<m=2F-2<1$. We first take $a=-1-D\ge0$ and $q=r^F/F$. Then
\begin{equation}\label{eq:B0}\begingroup\advance\linewidth by -3.7em\fitmath{\begin{aligned}
 g(q)&=r^{F-2}d(r),\quad d(r)=(r-1)(1-a(r-1)),\\
 V(r)&=\int_1^r t^{m-1}d(t)\,\dd t=W(1)-W(r),\\
 W(r)&=r^m\left(\frac{1+a}m-\frac{1+2a}{m+1}r+\frac a{m+2}r^2\right).
\end{aligned}}\endgroup\end{equation}

With $R=1+1/a$ (infinite at $a=0$) and $A=W(1)$, the sign of $W(R)$ for $a>0$ is that of $a-m/2$. The upper energy is $A-\max(0,W(R))$, interpreted as $A$ when $a=0$. Write $\delta=(V/g^2)'$, $B=m(1+2a)/2$ and $C=(1-m/2)(1+a)$. We have
\[\fitmath{g'=-Fa+B/r+C/r^2,\qquad g''=-r^{-F-2}(Br+2C)<0 .}\]

\[\fitmath{\delta'=\frac{2VJ-3g^2g'}{g^4},\qquad
 \left(2V-\frac{3g^2g'}J\right)'=\frac{g^3\mathcal S}{J^2}.}\]

Here $J=3(g')^2-gg''$ and $\mathcal S=5(g'')^2-3g'g'''$. Whenever $\mathcal S>0$ and $g'>0$ starting from the center, we have $J>0$. On the left, a first zero would force the second parenthesis to tend to $-\infty$, although it increases away from zero; on the right the same conclusion follows from $g''<0$. Thus $\delta'>0$ there, and also on the right when $g'\le0$. For fixed $l<1<s<R$, integration of $(g^2-2Vg')'=-2Vg''$ gives
\[\fitmath{\delta(r)=\frac{2}{|g(r)|^3}
 \left|\int_1^r V(t)\frac{Bt+2C}{t^3}\,\dd t\right|.}\]

Since $\partial_a\log(Bt+2C)$ increases in $t$, writing its value at one as $H$ and setting $u=1-l$, $v=s-1$ gives
\begin{equation}\label{eq:B9}\begingroup\advance\linewidth by -3.7em\fitmath{\partial_a\log\delta(s)\ge H+\frac{2v}{1-av},\qquad
 \partial_a\log\delta(l)\le H-\frac{2u}{1+au}.}\endgroup\end{equation}

Indeed, the logarithmic derivative of $V$ is bounded below on the right by $-v/(1-av)$ and above on the left by $u/(1+au)$. A positive difference of $\delta$ at paired points implies $T'>0$, since it equals $L'+2EL''$ in the differentiated Abel integral.

\subsection{The saddle side}
At $a=m/2$ we normalize $W=z^m(1-z)^2$, $A=4m^m/(m+2)^{m+2}$, $E\in(0,1)$, $x=-\log(1-E)$ and $e=Ae^{-x}$. Up to a constant, the period and its Laplace transform are
\[\fitmath{P(x)=2\int_{W(z)>e,\ 0<z<1}\frac{z^{m/2}\,\dd z}{\sqrt{W(z)-e}} .}\]

\[\fitmath{M(s)=\int_0^\infty e^{-sx}P(x)\,\dd x
 =2A^{-s}\mathrm B(s,\half)\mathrm B(1+ms,2s)
 =(4/A)^s\frac{\Gamma(s)^2\Gamma(1+ms)}{\Gamma(1+(m+2)s)} .}\]

Stirling's formula gives $sM(s)\to c_0>0$. Differentiating twice and using the trigamma integral gives
\[\fitmath{\log(sM(s)/c_0)=\widehat f(s),\quad f(y)=K(y)/y,\quad
 K(y)=\coth(y/2)+\frac1{e^{y/m}-1}-\frac1{e^{y/(m+2)}-1}.}\]

Both sides tend to zero at infinity, which fixes the affine ambiguity. With $H(t)=(t/\sinh t)^2$ decreasing,
\[\fitmath{y^2K'(y)=(m+2)H\left(\frac{y}{2(m+2)}\right)
 -2H(y/2)-mH\left(\frac{y}{2m}\right)>0}\]

Thus $K(0)=0$ and $K$ increases. For $\mathcal R_0=\sum_{n\ge1}f^{*n}/n!$ we have
\[\fitmath{y f^{*n}(y)=\int_{\substack{t_i\ge0,\ \sum_{i<n}t_i\le1\\t_n=1-\sum_{i<n}t_i}}
 \prod_{i=1}^n\frac{K(yt_i)}{t_i}\,\dd t_1\cdots\dd t_{n-1}.}\]

and hence $y\mathcal R_0(y)$ increases. The integrands and their derivatives on compact intervals are bounded by exponential factors in $n$ times a polynomial in $n$, with simplex volume $1/(n-1)!$. Write $U(E)=\sqrt E L'(E)$ and $Z(x)=e^{-x/2}L'(1-e^{-x})$. The period is proportional to $Z*(1-e^{-x})^{-1/2}$. We convolve with $(e^x-1)^{-1/2}$, whose transform times that of the preceding kernel is $\pi/s$. Laplace uniqueness yields
\begin{equation}\label{eq:B15}\begingroup\advance\linewidth by -3.7em\fitmath{U(E)=c_1\left[1+\int_0^x
 \sqrt{\frac{e^x-1}{e^{x-v}-1}}\,\mathcal R_0(v)\,\dd v\right]
 =c_1\left[1+\int_0^1\frac{(e^v-1)\mathcal R_0(v)}{t\sqrt{1-t}}\,\dd t\right],}\endgroup\end{equation}

where $v=-\log(1-Et)$ in the last integral. Since $(e^v-1)/v$ increases strictly, we have $U'>0$. This proves the desired difference on the diagonal.

For $a\ge m/2$ the right branch satisfies $\mathcal S>0$, as is seen by expanding
\[\fitmath{r^{2F+4}\mathcal S=5(Br+2C)^2
 -3(-Fa r^2+Br+C)((F+1)Br+2(F+2)C).}\]

in powers of $r-1$ and $t=a-m/2$. The coefficients, in increasing row and column order, are
\[\fitmath{\begin{array}{c|ccc}
 &t^0&t^1&t^2\\ \hline
0&2(m+1)^2&2(5m+11)&20\\
1&m(11m^2+94m+128)/8&3(4m^2+15m+12)&4(5m+9)\\
2&m(23m^3+88m^2+164m+144)/16&(55m^3+178m^2+240m+144)/8&8m^2+21m+18\\
3&3m^2(m+1)(m+2)(m+4)/16&3m(m+2)(m+4)(2m+1)/8&3m(m+2)(m+4)/4
\end{array}}\]

At the same left root the paired right root increases with $a$, by the integral for $V$. Applying first right-branch monotonicity on the diagonal and then the fixed-point ratio inequality above proves $T'>0$.

\subsection{The other side}
When $a<m/2$, the radial roots satisfy $s<1+2/m$ and $l<1/s$. Indeed, on the diagonal the square root of $W$ is proportional to $r^{a_0}(1-a_0(r-1))$ with $a_0=m/2$, and its difference at $1/s,s$, with $s=e^v$, equals
\[\fitmath{2[a_0\sinh((1+a_0)v)-(1+a_0)\sinh(a_0v)]>0 ,}\]

which is positive. Lowering $a$ increases the right potential and decreases the left one.

For $m\le m_0=31/100$ it suffices, by the ratio inequality, to take $a=0$. Then $r^{2F+4}\mathcal S$ decreases to $2m^2-7m+2>0$ at one, so $\delta_0$ increases on the left. Directly,
\[\fitmath{\delta_0(r)=\frac{r^{1-3m/2}}{m(m+1)(r-1)^3}
 \left[(mr^2-3mr+2m+2)r^m-mr-2+m\right].}\]

Multiplying the difference at $s,1/s$ by $m(m+1)(s-1)^3s^{-3/2}/2$ gives, for $w=(\log s)/2$,
\[\fitmath{\begin{aligned}
 &m\cosh((3-m)w)-3m\cosh((1-m)w)+2(1+m)\cosh((1+m)w)\\
 &\hspace{25mm}{}-m\cosh((1-3m)w)-(2-m)\cosh((1+3m)w).
\end{aligned}}\]

Replacing each $\cosh(cw)$ by $c^t$ and denoting the resulting sum by $P(t)$, we see that in increasing base order the signs are $-,-,+,-,+$. Descartes' rule for exponential sums follows by division by the smallest base power and Rolle induction, counting an extra derivative zero before the first zero if the two initial signs agree. Thus there are at most three real roots, counted with multiplicity. Now
\[\fitmath{P(0)=P(2)=0,\qquad P(4)=32m(m+1)(2m^2-7m+2)>0 .}\]

Positivity of the largest coefficient excludes further zeros beyond four, since if $P(4)>0$ at least two additional zeros would be needed. The even power series is positive.

For $m_0<m\le1/2$ and $a\ge.09$, divide the expression for $\mathcal S r^{2F+4}$ by $C^2$. In the variable $t=Br/C$ it becomes
\[
 8-6F-(9F-5)t-(3F-2)t^2+\rho t^2(6(F+2)+3(F+1)t),\;
 \rho=FaC/B^2\ge15\cdot9\cdot109/118^2>21/20 .
\]

At $\rho=21/20$ we interpolate in $F$ between $1$ and $5/4$. At $F=1$ the quadratic part is positive. At $F=5/4$ we use $t^3\ge2\eta t^2-\eta^2t$ with $\eta=4/25$ on $1/2-25t/4+749t^2/40+567t^3/80$, and the resulting discriminant is negative.

\subsection{Reflection for the two remaining rectangles}
We treat simultaneously the rectangles $m_0<m\le1/2$, $0\le a<.09$ and $0<m\le1/2$, $-1<D\le-1/2$. Put $c=(1+D)/(-D)$, $b=1-c$, $\lambda=1/F$ and $q=r^F$. Up to positive factors,
\[\fitmath{g(q)=cq+bq^{1-\lambda}-q^{1-2\lambda},\qquad
 k(q)=q^{-1-2\lambda}(1+\eta q^\lambda),\qquad
 \eta=\frac{(1-\lambda)b}{2(2\lambda-1)}.}\]

\[\fitmath{\delta=(4\lambda-3)/5,\quad f(q)=q^{1+\delta}(1+\eta q^\lambda)^{-2/5},
 \qquad Z=\eta q^\lambda .}\]

\[\fitmath{f'''(q)=\frac{2q^{\delta-2}P_\lambda(Z)}{125(1+Z)^{17/5}},}\]

\begin{equation}\label{eq:117}\begingroup\advance\linewidth by -3.7em\fitmath{\begin{aligned}
 P_\lambda(Z)={}&4(\lambda-2)(2\lambda+1)(4\lambda-3)
 -(\lambda+1)(37\lambda^2+62\lambda-72)Z\\
 &+(\lambda+1)(19\lambda^2-64\lambda+72)Z^2
 +2(\lambda-4)(\lambda+1)(2\lambda-3)Z^3 .
 \end{aligned}}\endgroup\end{equation}

The signs in ascending powers are $-,-,+,+$, so there is exactly one positive root. In the second rectangle we have $s<1+1/m$ by comparison at $c=0$, and $ls<1$ as above. For $\lambda\ge.87$ only this rectangle occurs, and
\[\fitmath{Z<\frac{2-\lambda}{4(2\lambda-1)}<.4 .}\]

Here $P_\lambda(.4)=42(61\lambda^3-357\lambda^2+28\lambda+196)/125<0$, which proves the strict sign for $\lambda\ge.87$. For $\lambda<.87$ and $b=0$ the test is immediate. Otherwise $\eta\le1.09/6$ and $P_\lambda(.195)<0$ on $[.8,.87]$ by decreasing coefficients, so $f'''$ starts negative. For the second case of Lemma~\ref{match}, set $L=l^F$, $S=s^F$ and
\[\fitmath{p_0=1+2\lambda,\quad j=(k(L)/k(S))^{1/5},\quad T=\log j,\quad
 q(Y)=C_0(Y+d_0),\quad C_0=(S-L)/(j-1/j)>0 .}\]

Since $Z<1.09/[2(2\lambda-1)]<1$,
\[\fitmath{2.2\le p_0-\lambda Z/(1+Z)=-d\log k/d\log q<3,\qquad
 .44\le \gamma:=\log j/\log(S/L)<.6 .}\]

We have $d_0=(jL-S/j)/(S-L)<1$, which is negative exactly when $\gamma<1/2$. Write
\[\fitmath{\phi(t)=5t+\log k(q(e^t))-\log k(q(e^{-t})),\qquad 0\le t\le T .}\]

Both endpoint values vanish. If $d_0\ge0$, set $\theta=Y/(Y+d_0)$ and $Y=e^t$. Then
\[\fitmath{\frac{d^2}{dt^2}\log k(q(e^t))
 =-\theta(1-\theta)\left(p_0-\frac{\lambda Z}{1+Z}\right)
   +\lambda^2\theta^2\frac Z{(1+Z)^2}.}\]

For $t>0$ the factor $\theta(1-\theta)$ is no larger than at $-t$, the bracket decreases, and the last term increases. Hence $\phi''>0$.

For $d_0<0$ we put
\[\fitmath{u=\tfrac12\log(s/l),\quad R_0=\sqrt{sl},\quad X=2(\cosh(u/2)-1),
 \quad M=1+.85 X+.1X^2 .}\]

and claim that
\begin{equation}\label{eq:124}\begingroup\advance\linewidth by -3.7em\fitmath{bR_0<1.09/M .}\endgroup\end{equation}

Indeed, with $S_h=\sinh(hu)/(hu)$, $G=S_{m+2}/S_m$ and $H=S_{m+1}/S_m$, we have $cR_0^2G+bR_0H=1$. Here $-c/b^2\le.071$ and $G/H^2<(1+m)^2/[m(m+2)]\le25/9$. The small root of $wH-.071w^2G=1$ bounds $bR_0$ from above by continuation from $u=0$. This root decreases in $m$, since
\[\fitmath{\int_{-u}^u e^{m t}(w e^t-.071w^2 e^{2t}-1)\,dt=0.}\]

The integrand changes sign only upwards because
\[\fitmath{w e^u=\frac{2e^u/H}{1+\sqrt{1-.284G/H^2}}
 \le\frac{2(1+m)/m}{1+\sqrt{1-.284\cdot25/9}}<7 ,}\]

and the larger root exceeds seven. Subtracting the crossing location from $t$ in the partial derivative proves the assertion. This auxiliary comparison remains valid down to $m=1/4$. At $m=1/4$,
\[\fitmath{H=1+X+X^2/5,\qquad G=1+10X/3+3X^2+X^3+X^4/9.}\]

and the coefficients of $1.09HM-.071(1.09)^2G-M^2$ exceed $.005,.035,.077,.039,.002$, which proves the claim.

At $0<t\le T$ we put
\[\fitmath{q_\pm=q(e^{\pm t}),\quad a_1=\tfrac\lambda2\log(q_+/q_-)\in(0,u],
 \quad \beta=\eta(q_+q_-)^{\lambda/2},\qquad
 w=\frac{1}{2a_1}\log\frac{1+\beta e^{a_1}}{1+\beta e^{-a_1}} .}\]

\[\fitmath{\beta=\frac{\sinh(w a_1)}{\sinh((1-w)a_1)} .}\]

At any positive zero of $\phi$, we set $g_0=a_1/\lambda-t>0$, using $d_0<0$. Substitution gives
\[\fitmath{g_0=\frac25 a_1(w-w_*),\qquad w_*=(p_0-5/2)/\lambda\ge1/8 .}\]

At $T$ this implies
\[\fitmath{\frac{\sinh(u/8)}{\sinh(7u/8)}<\frac{1.09}{6M}.}\]

Hence $u<2$, because otherwise $z=2(\cosh(u/4)-1)\ge1/4$ and $X=z(z+4)$ would give
\[\fitmath{6M-1.09\,\sinh(7u/8)/\sinh(u/8)
 =.6z^4+3.71z^3+7.07z^2+5.14z-1.63>0\quad(z\ge1/4).}\]

Since $q_+q_-\le q(1)^2$ and $q(1)=(S+jL)/(1+j)$, integrating $\tanh y\le y$ yields
\[\fitmath{\beta\le \eta R_0
 \left(\frac{\cosh((1-\gamma)Fu)}{\cosh(\gamma Fu)}\right)^\lambda
 <\frac{1.09}{6M}e^{.075u^2}.}\]

Integrating $\coth y-1/y\le y/3$ gives
\[\fitmath{\frac{\sinh(5a_1/6)}{\sinh(a_1/6)}
 \le5e^{a_1^2/9}\le5 e^{u^2/9},}\]

For $r=u^2\le4$,
\[\fitmath{(1.09\cdot5/6)e^{(.075+1/9)r}
 < 1+.2125r+.010r^2\le M .}\]

by log concavity of the quadratic, endpoint comparison and $X\ge r/4+r^2/192$. Thus, at a positive zero,
\[\fitmath{0<a_1<2,\qquad 1/8\le w_*<w<1/6 .}\]

Put $a=a_1$ and $h=1-2w$ locally. Then
\[\fitmath{U_\pm=\frac{\beta e^{\pm a}}{1+\beta e^{\pm a}},\quad
 \bar U=(U_++U_-)/2,\qquad \Delta=(U_+-U_-)/2 .}\]

\[\fitmath{\bar U-w=\tfrac12(h-\sinh(ha)/\sinh a),\qquad
 \Delta=\frac1{\coth(wa)+\coth((1-w)a)}\le w(1-w)a\le5a/36 .}\]

Using $e^{\pm t}/(e^{\pm t}+d_0)=e^{\mp g_0}\sinh(a/\lambda)/\sinh t$ gives
\[\fitmath{\phi'(t)>0\quad\Longleftrightarrow\quad
 \bar U-w_*>
 \left(\frac{5}{2\lambda}\coth(a/\lambda)+\Delta\right)\tanh g_0 .}\]

Since $\tanh g_0<g_0$, it suffices that
\[\fitmath{\bar U-w>\frac1{24}\left(\frac{5a}4\coth(5a/4)-1+\frac{a^2}{18}\right).}\]

The left side decreases in $h\in[2/3,3/4]$ by $\sinh a/a\le1+.21a^2<\cosh(2a/3)$. Taking $h=3/4$ gives
\[\fitmath{\bar U-w\ge\frac38\frac{(7/96)a^2+(175/30720)a^4}{1+.21a^2}>
              a^2\frac{.027+.002a^2}{1+.21a^2}.}\]

For $0<y\le5/2$,
\[\fitmath{y\coth y-1\le\frac{y^2}{3+y^2/(5+y^2/7)}\le\frac{y^2}{3+y^2/6}.}\]

by expanding $(105+45y^2+y^4)\sinh y-(105+10y^2)y\cosh y$ in nonnegative powers. With $r=a^2$,
\[\fitmath{\frac{.027+.002r}{1+.21r}
 -\frac1{24}\left(\frac{25/16}{3+25r/96}+\frac1{18}\right)
 =\frac{8175r^2-56024r+185616}{2160(21r+100)(25r+288)}>0 ,}\]

Thus every positive zero crosses upwards, including $T$, and therefore $\phi<0$ in the interior. Lemmas~\ref{match} and \ref{width} give $N\le1$.

\subsection{The remaining two-branch interval}\label{sec:two}
We now take $1/2<m<1$ and $0<a<m/2$, and normalize
\[\fitmath{W(z)=z^m P(z),\qquad P(z)=z^2-2kz+1=(z-p)(z-q),\quad 0<p<1<q,\quad k>1.}\]

\[\fitmath{0<s<p<R<q,\quad A=W(s)>0,\quad W(R)=-u_0<0,\quad
 W'=(m+2)z^{m-1}(z-s)(z-R).}\]

The upper half-plane bands of
\[\fitmath{\Omega=m\arg z+\arg(z-p)+\arg(z-q)}\]

between $0,\pi,2\pi$ cover the two target half-planes by the properness argument of Section~\ref{high}. The left branch uses $0<\theta<2\pi$ with
\[\fitmath{0<m\theta+\arg(1-z/p)+\arg(1-z/q)<\pi ,}\]

The two factor arguments in the left band are taken continuously from zero on the positive axis below $p$. The upper boundary phase is at least $2m\pi>\pi$. Gluing at the center as before, with $Z$ leaving zero at angle $\pi/m$ and $M$ leaving $R$ upwards, gives the jump up to scale
\[\fitmath{J(A+u):=\im L(A+u+\ii0)=
 \begin{cases}
 \im Z(u)^F,&0<u\le u_0,\\
 \im (Z(u)^F+M(u)^F),&u>u_0.
 \end{cases}}\]

We show that
\begin{equation}\label{eq:b5}\begingroup\advance\linewidth by -3.7em\fitmath{\frac{\dd\,\im M(u)^F}{\dd\sqrt u}>1,\qquad u>u_0 .}\endgroup\end{equation}

Set $W=-u_0+v^2$ and $f(v)=z^F$, starting at $v>0$, $z>R$. We use the two bands successively in the upper quadrants. At the positive imaginary axis the inverses glue by the germ at $R$. Reflection leaves only the cut $v\le-\sqrt{A+u_0}$. There $\Omega=2\pi$, $z^{m/2}\sqrt P=-\sqrt W$, and
\[\fitmath{f'(v)=\frac{|v|}{\sqrt W}\,\frac{z\sqrt P}{(z-s)(z-R)} .}\]

Since $s<k<R$ and $\Re z<k$ (on the vertical line $P<0$ and $W$ is nonreal), the angles $\theta_t=\arg(z-t)$ satisfy
\[\fitmath{(\theta_p+\theta_q)/2\le\theta_k<\theta_R .}\]

by integrating $\Im z/|z-t|^2$ on symmetric intervals about $k$. Hence
\[\fitmath{-\pi<\theta_0+\tfrac12(\theta_p+\theta_q)-\theta_s-\theta_R<0 ,}\]

where we use $\theta_p>\theta_s$ and $\theta_q>\theta_R$ for the lower bound. Thus the imaginary part is negative. As $f'=1+O(|v|^{-1/F})$ at infinity and has at most an inverse square-root singularity at the endpoint, Cauchy's formula gives
\[\fitmath{\re f'(\ii y)=1+\frac1\pi\int_{-\infty}^{-\sqrt{A+u_0}}
 \frac{t\,\im f'(t+\ii0)}{t^2+y^2}\,\dd t>1 .}\]

Take $y=\sqrt{u-u_0}$. For the other branch we write $\theta=\pi+\delta_0$ with $0<\delta_0<\pi$, and set
\[\fitmath{t=-Z=r e^{\ii\delta_0},\quad H=\sqrt{1+2kt+t^2},\quad
 \phi=\arg H=\frac{\pi-m\theta}{2},\qquad \alpha=\frac{m}{m+2}.}\]

The two principal factor arguments give $0<\phi<\min(\delta_0,\pi/4)$, and hence
\[\fitmath{F\theta=3\pi/2+\delta_0-\phi\in(3\pi/2,5\pi/2).}\]

The sole possible zero ray $2\pi/F$ requires $kr=\cos\theta$. When $\Im Z^F\le0$, we claim that
\[\fitmath{\frac{\dd\,\im Z^F}{\dd\sqrt u}>-1.}\]

The derivative equals $-\Re B_*$, where
\[\fitmath{B_*=\frac{tH}{D_*},\quad D_*=t^2+(1+\alpha)kt+\alpha,\qquad
 \frac1{B_*}=\alpha\frac Ht+(1-\alpha)\frac{t+k}H .}\]

For $\delta_0\le\pi/2$ we have $\Re(H/t)\ge1$, since for $1/t=x+iy$ the identity $U+iV=(H/t)^2$ gives $U+V^2/4=1+2kx+x^2+((k+x)^2-1)y^2$. Also $(t+k)^2/H^2=1+(k^2-1)/H^2$ has real part above one, with the positive-real-part square root. Thus $|B_*|<1$.

Otherwise we put $\delta_0=\pi/2+d_0$. Then $m<2/3$, $1/5<\alpha<1/4$ and
\[\fitmath{0<d_0\le\pi/10,\qquad d_0\le\phi\le\pi/8-d_0/4 .}\]

The argument of $H^2$ increases with radius, reaching $\delta_0$ at one, and below one it increases with $k$. Comparing with $k=1$ gives
\[\fitmath{r\le\frac{\sin\phi}{\cos(\phi-d_0)}\le\tan(\pi/8)<0.42,\qquad
 x=-\re t=r\sin d_0\le\sin^2(\pi/10)<0.1 .}\]

For the last estimate we maximize first in $\phi$ and then in $d_0$, using the positive logarithmic derivative $\cot d_0-\frac14\cot\phi_*-\frac54\tan(\phi_*-d_0)$ with $\phi_*=\pi/8-d_0/4$. For $.1\le r\le.42$, the expression $|D_*|^2-r^2|H|^2$ equals $(\alpha^2-2\alpha x)|1+t|^2>0$ at $k=1$, and its derivative in $k$ is at least
\[\fitmath{2[(1+\alpha)^2kr^2-(1+\alpha)x(r^2+\alpha)-r^3]
 \ \ge\ 2r[1.2^2r-1.25\cdot0.31(r^2+0.25)-r^2]>0 .}\]

by $x\le.31r$ and concavity. For $r\le.1$, we bound $|D_*|/r$ from below by $1.9\cos(\pi/10)$ for $k\le2$, using $\Im(D_*/t)$, or by $(1.2k-.2)\cos(\pi/10)$ for $k\ge2$, using $\Im D_*$. Both bounds exceed $\sqrt{1+2kr+r^2}$. This proves the claim.

By \eqref{eq:b5} the sum therefore increases wherever it is nonpositive. The single branch has at most one crossing, and at a zero junction the right square-root term is positive. There are at most two changes, and at most one when $m\ge2/3$, since then $F\theta<F\pi/m\le2\pi$. For $a=0$ the same left band with only one linear factor applies, the right branch stays real, and on the unique possible zero ray
\[\fitmath{\sin(m\theta)-r\sin((m+1)\theta)=0.}\]

has at most one positive solution. We conclude by Lemma~\ref{cut}.

\section{Logarithmic and power-law potentials}\label{log}
\subsection{A reference oscillator}
For $V(x)=x^2-1-2\log x$ with $x>0$, denote the period at mechanical energy $E$ by $P(E)$. The Laplace transform of the period integral gives
\[\fitmath{\frac{s\widehat P(s)}{\pi}
 =\frac{\sqrt{2\pi s}}{\pi}\int_0^\infty e^{-sV(x)}\,\mathrm dx
 =\frac{e^s s^{-s}\Gamma(s+1/2)}{\sqrt{2\pi}}.}\]

Define
\[\fitmath{f(y)=\frac{1-y/(2\sinh(y/2))}{y^2},\qquad f(0)=1/24.}\]

Then $\log(s\widehat P(s)/\pi)=-\widehat f(s)$. Both second derivatives equal the transform of $y/(2\sinh(y/2))-1$ by the trigamma integral, and both functions tend to zero by Stirling's formula. In fact,
\[\fitmath{\frac1{24+y^2}\le f(y)\le\frac{6}{5(24+y^2)}.}\]

The first bound follows by truncating $\sinh x$ after degree three for $x=y/2$. For the second, $(6-x^2/5)\sinh x-(6+x^2)x$ has nonpositive coefficients above degree seven and truncation $x^3(-1/5+x^2/60-x^4/2100)<0$. For $g(y)=(24+y^2)^{-1}$, using $y^2\le2t^2+2(y-t)^2$ gives
\[\fitmath{(g*g)(y)\le4 g(y)\int_0^\infty g(t)\,\mathrm dt
 =\frac{2\pi}{\sqrt{24}}g(y).}\]

Thus $f*f\le\rho f$ with $\rho=72\pi/(25\sqrt{24})<2$. In the absolutely and uniformly convergent series $R=\sum_{n\ge1}(-1)^{n-1} f^{*n}/n!$, each odd term dominates the following term in modulus for $y>0$. Inverting $1-\widehat R=\exp(-\widehat f)$ gives
\begin{equation}\label{eq:C5}\begingroup\advance\linewidth by -3.7em\fitmath{P(E)=\pi\left(1-\int_0^E R(y)\,\mathrm dy\right).}\endgroup\end{equation}

and hence $P'<0$.

\subsection{The line $F=1/2$}
Take $-1<D\le0$, $z=(1-x)^{-1}$, $q=2\sqrt z$, $a=1+D$, $d=-D$ and $B=a-d$. The potential in $q$ and the parameters for the two roots $l<b$ of $H=h>1$ are
\[\fitmath{H(z)=az+d/z-B\log z,\qquad H'(z)=\frac{(z-1)(az+d)}{z^2}.}\]

\[\fitmath{r=\sqrt{lb},\qquad u=\tfrac12\log(b/l),\qquad S=\sinh u,\qquad w=\coth u.}\]

Equal energies give
\[\fitmath{ar-d/r=B u/S,\qquad \kappa=\frac{Bu}{arS}=1-\frac d{ar^2}\le1 .}\]

Thus $u_h>0$, $\kappa$ has the sign of $B$, and $B\kappa_u\le0$ because $u/S$ decreases while $ar-d/r$ increases. Here $\kappa=1$ when $d=0$. We have
\[\fitmath{T=\sqrt2\int_l^b\frac{\mathrm dz}{\sqrt{-az^2+hz-d+Bz\log z}}.}\]

Factor the radicand as $(z-l)(b-z)\{a-B[l,z,b](z\log z)\}$. The integral for $\log z$ gives
\[\fitmath{[l,z,b](z\log z)=\int_0^\infty\frac{v\,\mathrm dv}{(v+l)(v+z)(v+b)}.}\]

Write $d\mu=dy/\sqrt{1-y^2}$ and put $z=rS(w+y)$, $v=rS(t-w)$. Then
\[\fitmath{T=\sqrt{2/a}\int_{-1}^1(1-\kappa K)^{-1/2}\,\mathrm d\mu(y),\qquad
 K=K(y,u)=\frac1u\int_w^\infty\frac{t-w}{(t^2-1)(t+y)}\,\mathrm dt .}\]

\[\fitmath{K_u=\frac1{u^2}\int_w^\infty
 \frac{w+u/\sinh^2 u-t}{(t^2-1)(t+y)}\,\mathrm dt.}\]

Here $K$ decreases in $y$ and satisfies $0<K<1$, by the case $d=0$, which realizes every $u>0$ with simple turning points. Differentiation is local with $w>1$. For $y_2>y_1$ the weight ratio $(t+y_1)/(t+y_2)$ increases, so $K_u$ can change sign only from positive to negative as $y$ increases. The reference oscillator at $d=0$ gives
\[\fitmath{\int_{-1}^1 K_u(1-K)^{-3/2}\,\mathrm d\mu<0 .}\]

Multiplying by $((1-K)/(1-\kappa K))^{3/2}$ preserves the negative integral, since this factor is nondecreasing; compare with its value at the change of sign. Thus
\begin{equation}\label{eq:C14}\begingroup\advance\linewidth by -3.7em\fitmath{\frac{\mathrm dT}{\mathrm du}
 =\frac1{\sqrt{2a}}\int_{-1}^1
        \frac{\kappa' K+\kappa K_u}{(1-\kappa K)^{3/2}}\,\mathrm d\mu}\endgroup\end{equation}

has sign $-B$, including the case of equality.

\subsection{The line $F=1$}
In the variable $z$ the force is
\[\fitmath{g(z)=(1+D)z-(1+2D)+D/z .}\]

The oscillator is linear for $D=0$. For $D\le-1$ or $D>0$, the Schaaf expression is $2D^2/z^6+18D(1+D)/z^4>0$, and at any positive zero of $g'$ we have $gg''=-2D(1+D)(z-1)^2/z^3<0$. Hence $T'>0$.

For $-1/2\le D<0$ we rescale space and time to obtain
\[\fitmath{U(r)=r^2/2+b r-\log r,\qquad
 b=-\frac{1+2D}{\sqrt{(-D)(1+D)}}\le0 .}\]

Writing the roots as $s(1\pm t)$ with $t=\tanh u$ gives
\[\fitmath{s(s+b)=u/t,\qquad d=1+b/s\in(0,1].}\]

so $s_u>0$ and $d_u\ge0$. Taking divided differences of $-\log r$ and then changing variables $r=s(1+ty)$ yields
\[\fitmath{T=2\int_{-1}^1(1+dK)^{-1/2}\,\mathrm d\mu,\qquad
 K(y,u)=\frac{2}{ut}\int_{1/t}^\infty\frac{\mathrm dv}{(v^2-1)(v+y)} .}\]

\[\fitmath{K_u=\frac{2}{ut(1/t+y)}-\left(\frac1u+\frac{t'}t\right)K .}\]

Since $(1/t+y)/(v+y)$ increases in $y$ for $v>1/t$, the product $(1/t+y)K_u$ decreases. At $b=0$ the reference oscillator gives $\int K_u(1+K)^{-3/2}\,d\mu>0$. The ratio $((1+K)/(1+dK))^{3/2}$ decreases weakly in $y$, preserving positivity, so $T_u<0$.

For $-1<D\le-1/2$, put $c=(1+D)/(-D)$ and $b=1-c$. We use the notation of Lemma~\ref{width}, writing $s,l$ for the roots and $\mathcal D=x\,d/dx$. After scaling,
\[\fitmath{V(r)=r-1-\log r+\tfrac c2(r-1)^2,\qquad V'=cr+b-1/r .}\]

\[\fitmath{u=\tfrac12\log(s/l),\quad S=\sinh u,\ C=\cosh u,\ t=S/C,\quad
 A=S^2,\ k=cx^2,\ K=A+k,\ N=SC-u .}\]

\[\fitmath{u=bx+k\coth u,\qquad
 xV'(s)=K-N,\qquad -xV'(l)=K+N.}\]

\[\fitmath{n=\frac{u\coth u-1}{A},\quad e=\frac{An+k}{A+k},\quad w=Ae .}\]

Here $0<n\le e<1$ follows from $\tanh u<u<SC$ and $N/K=t(1-e)$. Adding reciprocal slopes and differentiating the equal-energy relation gives
\[\fitmath{X=xH'=K-N^2/K
 =\frac{A(1-n)}{1-e}\frac{1+2Ae-Ae^2}{1+A}.}\]

\[\fitmath{\mathcal D u=t(1+Ae),\quad
 \mathcal D A=2A(1+Ae),\quad
 \mathcal D n=(1+Ae)\left(\frac{1-n}{1+A}-2n\right),}\]

\[\fitmath{\mathcal D e=-\frac{(1-e)(2A^2e^2+2Ae^2+Aen-Ae+2An+3n-1)}
 {(1+A)(1-n)} .}\]

Moreover,
\[\fitmath{n\ge n_0=\frac5{15+6A},\qquad 15e+6w\ge5 .}\]

Indeed, $2An_A=(1-n)/(1+A)-2n$. Substituting $n_0$ gives the residual (right minus left) $4A^2/[(1+A)(2A+5)^2]>0$. We use the integrating factor $A^{3/2}/\sqrt{1+A}$ and the common initial value $1/3$. Now $R=2-\mathcal D X/X$ gives
\[\fitmath{R=\frac{2A(1-e)[\,2n-(1+2n)e-Ae^3\,]}{(1-n)(1+2Ae-Ae^2)}.}\]

Suppose that $R\ge0$, and define
\[\fitmath{d=n-\frac{e(1+we)}{2(1-e)}\ge0,\qquad U=15e+6w,\qquad
 B=(1+we)U-10(1-e).}\]

Differentiating and collecting powers of $d$ gives
\begin{equation}\label{eq:217}\begingroup\advance\linewidth by -3.7em\fitmath{\begin{aligned}
 -\frac{x^2 H'''}{H'}&=\mathcal D R+R(1-R)\\
 &=\frac{2A(1-e)}{(1+A)(1-n)^2(1+2Ae-Ae^2)}
 \left[\frac{Q}{2(1-e)}+W d+6(1+A)(1-e)d^2\right],                 \\
 W&=10e+6w-1+2ew(9-e)+12w^2+2ew^2+3e^2w^2+4ew^3,\\
 Q&=2-(11+9w+4w^2-4w^3)e+(15+21w+24w^2)e^2\\
 &\quad +(10w+3w^2+11w^3+4w^4)e^3+(7w^2+3w^3)e^4.
 \end{aligned}}\endgroup\end{equation}

To check the substitution, put $F_0=2n-(1+2n)e-Ae^3$ and $P_0=1+2Ae-Ae^2$. We use
\[\fitmath{\mathcal D F_0=2(1-e)\mathcal Dn-(1+2n+3Ae^2)\mathcal De-e^3\mathcal DA,
 \quad \mathcal D P_0=(2e-e^2)\mathcal DA+2A(1-e)\mathcal De .}\]

The bracket before collection equals
\[\fitmath{(1+A)(1-n)\!
 \left\{\mathcal D F_0+
 F_0\left[\frac{\mathcal DA}{A}-\frac{\mathcal De}{1-e}
 +\frac{\mathcal Dn}{1-n}-\frac{\mathcal DP_0}{P_0}+1-R\right]\right\}.}\]

Since $U\ge5$, we have $W\ge2U/3-1>U/10$. Also $n\ge n_0=5e/U$ gives $d\ge-eB/[2(1-e)U]$. As $d\ge0$, we obtain
\[
 \frac{Q}{2(1-e)}+Wd\ \ge\
 \frac{Q}{2(1-e)}+\frac{U}{10}d\ \ge\
 \frac{Q-eB/10}{2(1-e)} .
\]

This estimate works for either sign of $B$. Put
\[
 \lambda=10+258w/25+4w^2-4w^3,\qquad
 \mu=25/2+129w/5+117w^2/5 .
\]

Expanding the difference gives a nonnegative remainder:
\[
\begin{aligned}
 Q-eB/10-(2-\lambda e+\mu e^2)
 &=\frac{2ew}{25}(10e-3)^2\\
 &\quad+\frac{e^3w}{2}(6ew^2+14ew+8w^3+22w^2+6w+1)\ge0 .
\end{aligned}
\]

For $w\ge5/2$ we have $\lambda<0$, since $\lambda(5/2)=-17/10$ and $\lambda$ decreases there. Otherwise,
\[\fitmath{8\mu-\lambda^2=w^2\!\left[
 436/625-64w/25+w^2(1664/25+32w-16w^2)\right]>0 .}\]

because the inner quadratic coefficient is at least $1664/25-20>46$ and $436/625-64w/25+46w^2>0$. This proves $H'''<0$ whenever $R\ge0$, as required.

\subsection{A power-law comparison}\label{sec:powerlaw}
Castelli \cite{castelli} proved monotonicity of the apsidal angle
in the eccentricity for $-2<\alpha<1$. Rojas \cite[Thm.~1.1]{rojas}
used potential oscillators to determine the sign of the energy
derivative for $\alpha<-2/3$ and $1/2<\alpha<2$ apart from
the constant cases $\alpha=-2,1$.
We give the calculation in the energy normalization needed below. On $x>0$ we write
\[
 V_\alpha(x)=\frac{x^2}{2}-\frac{x^\alpha}{\alpha},\qquad
 T_\alpha(h)=\sqrt2\int_{x_-}^{x_+}\frac{\dd x}{\sqrt{h-V_\alpha(x)}} .
\]

At $\alpha=0$ we use $V_0=x^2/2-\log x$. We work on the full interval above the minimum at $1$, with upper endpoint $0$ for $0<\alpha<2$ and $+\infty$ for $\alpha\le0$. We claim that
\[
 T_\alpha'(h)<0\quad(-2<\alpha<1),\qquad
 T_\alpha'(h)>0\quad(\alpha<-2\ \text{or}\ 1<\alpha<2).
\]

At $\alpha=1$ the potential is a translated quadratic. At $\alpha=-2$ the substitution $y=x^2$ gives $T_{-2}=\int_{y_-}^{y_+}(2hy-y^2-1)^{-1/2}\dd y=\pi$.

For $\alpha=0$ the reference oscillator of this section applies after an affine change of energy and a constant change of time. For $0<\alpha<2$ we put $g=x-x^{\alpha-1}$. If $1<\alpha<2$, then $g''>0$, $g'''<0$, and $g<0$ at the zero of $g'$, so Schaaf's criterion applies. For $1/2\le\alpha<1$ we have $g'>0$ and
\[
 5(g'')^2-3g'g'''=(1-\alpha)(2-\alpha)x^{\alpha-4}
 \big[(1-\alpha)(1-2\alpha)x^{\alpha-2}-3(3-\alpha)\big]<0.
\]

The inverse-coordinate calculation in Section~\ref{general}, with $U=V_\alpha-V_\alpha(1)$ and $f=g$, now gives $\xi'''<0$ away from the minimum. Indeed, $K/(g')^{5/3}$ vanishes at $1$ and its derivative has the sign of $Ug$ times the negative expression above. Hence $\xi'(s)+\xi'(-s)$ has strictly negative derivative for $s>0$, and integration against the fixed angular weight gives $T_\alpha'<0$.

\paragraph{The range $0<\alpha<1/2$.}
Here $-g''=(1-\alpha)(2-\alpha)x^{\alpha-3}$. Its power $(-g'')^{-2/5}$ is a positive multiple of $x^{(6-2\alpha)/5}$, with exponent strictly between $1$ and $2$. Lemmas~\ref{match} and \ref{width} show that any zero of $T_\alpha'$ must be an upward crossing and that there is at most one. We compute a one-sided slope at the outer end to exclude it.

Put $R=(2/\alpha)^{1/(2-\alpha)}$, $C=R^2/2$, $t=(x/R)^{2-\alpha}$ and $e=-h/C$. With $\nu=1/(2-\alpha)$, $\gamma=\alpha/(2-\alpha)$ and $W(t)=t^\gamma(1-t)$, we get
\[
 T_\alpha(-Ce)=\frac{2}{2-\alpha} I(e),\qquad
 I(e)=\int_{\{0<t<1:\ W(t)>e\}}\frac{t^{\nu-1}\dd t}{\sqrt{W(t)-e}} .
\]

We show that $I'(0+)>0$, defining $I(0)$ by the same convergent integral. Split the integral into two endpoint intervals and a compact middle interval, using $w=W(t)$ on each endpoint interval, from $0$ to a fixed small $a>0$. For $A(w)=t^{\nu-1}|dt/dw|$, integration by parts yields
\[
 \int_e^a\frac{A(w)}{\sqrt{w-e}}\dd w
 =2A(a)\sqrt{a-e}-2\int_e^a A'(w)\sqrt{w-e}\dd w .
\]

At the left endpoint $A(w)=O(w^{1/\alpha-1})$ and $A'(w)=O(w^{1/\alpha-2})$ by the formula for $W$. At the right endpoint $A$ is smooth and $A(0)=1$. Thus $|A'(w)|/\sqrt w$ is integrable at both ends. The difference quotient of $\sqrt{(w-e)_+}$ at zero is bounded by $1/\sqrt w$ in absolute value, so dominated convergence gives the right derivative
$-A(a)/\sqrt a+\int_0^a A'(w)/\sqrt w\,\dd w$.
Integrating this expression by parts with a lower cutoff, and differentiating directly on the middle interval, gives
\[
 2I'(0+)=\lim_{\eta\downarrow0}
 \left[\int_0^{1-\eta} t^{s-1}(1-t)^{-3/2}\dd t
       -\frac{2}{\sqrt\eta}\right],\qquad
 s=\nu-\tfrac32\gamma=\frac{1-3\alpha/2}{2-\alpha}.
\]

Indeed, the left boundary term vanishes, and at the right
$A(W(1-\eta))/\sqrt{W(1-\eta)}=\eta^{-1/2}+O(\sqrt\eta)$.
Using
\[
 t^{s-1}(1-t)^{-3/2}
 =2\frac{\dd}{\dd t}\frac{t^s}{\sqrt{1-t}}
   +(1-2s)t^{s-1}(1-t)^{-1/2}
\]

we obtain $2I'(0+)=(1-2s)\int_0^1t^{s-1}(1-t)^{-1/2}\dd t>0$, since $0<s<1/2$. Consequently $T_\alpha(h)>T_\alpha(0-)$ for $h<0$ close to zero. The mean value theorem gives negative derivatives arbitrarily near that endpoint, which rules out every upward crossing and proves strict negativity throughout.

\paragraph{Negative exponents.}
Write $\alpha=-\beta$ with $\beta>0$, and put
\[
 \lambda=\frac{2\beta}{\beta+2},\quad d=\frac{2}{\beta+2},\quad
 L=(\lambda h)^{1/(2-\lambda)},\qquad H=-\frac1{\beta L^2}.
\]

Under $x=(Lt)^d$ we have
\[
 h-V_{-\beta}(x)=L^2(Lt)^{-\lambda}\bigl(H-V_\lambda(t)\bigr),
 \qquad T_{-\beta}(h)=d\,T_\lambda(H).
\]

The substitution is increasing and carries the two turning points to the corresponding pair. As $h$ increases from $V_{-\beta}(1)$ to infinity, $H$ increases from $V_\lambda(1)$ to zero with $H'(h)>0$. The positive-exponent cases therefore give the asserted signs.

\section{Transverse comparison and duality}\label{dual}
For $-1<D<0$, $0<p=2-2F<2$ and $p\ne1$, put
\[\fitmath{A=-2D/p,\quad B=2(1+2D)/(1-p),\quad C=2(1+D)/(2-p),\quad b=B/\sqrt{AC}.}\]

Up to a constant, twice the potential in the coordinates $q=r^F/F$ and $r=(1-x)^{-1}$ is $r^{-p}(A-Br+Cr^2)$. Scaling $r=\sqrt{A/C}\,z$ and rescaling energy and period by positive constants gives
\begin{equation}\label{eq:U1}\begingroup\advance\linewidth by -3.7em\fitmath{H_b(z)=z^{-p}(1-bz+z^2),\quad
 T_b(h)=2\int_l^s\frac{\mathrm dz}{\sqrt{h z^p-1+bz-z^2}},\qquad h>h_b=\min H_b .}\endgroup\end{equation}

There is exactly one positive stationary point, since $z^{p+1}H_b'=(2-p)z^2-(1-p)bz-p$. Denote its minimum by $h_b$. For $h>h_b$ write the roots as $R e^{\pm u}$, and put $c=\cosh u$, $S=\sinh u$, $w=c/S$ and $X=c+Sy$. Subtracting the root equations, first after division by the root, and interpolating the radicand gives
\[\fitmath{\kappa=1-\frac1{R^2}=h R^{p-2}\frac{\sinh((p-1)u)}{S},\qquad
 \frac bR=2c-\kappa\frac{\sinh(pu)}{\sinh((p-1)u)} .}\]

\[\fitmath{K=K_p(y,u)=\frac{S}{\sinh((p-1)u)}[e^{-u},X,e^u]\,z^p .}\]

\begin{equation}\label{eq:U4}\begingroup\advance\linewidth by -3.7em\fitmath{T_b=2\int_{-1}^1 (1-\kappa K)^{-1/2}\,\mathrm d\mu .}\endgroup\end{equation}

The final integrand has positive denominator even at the endpoints by simplicity, locally uniformly in energy.

\subsection{The sign at nonnegative $b$}\label{sec:nonneg}
Let $p<1$ and $f=\sinh(pu)/\sinh((1-p)u)$. Then
\[\fitmath{b=(2c+\kappa f)/\sqrt{1-\kappa}.}\]

\[\fitmath{(2c+f)'>0,\qquad [f(2c+f)]'>0.}\]

The right side of the first identity increases from $-\infty$ to $\infty$ as $\kappa$ ranges over $(-\infty,1)$. For the inequalities we use $2c+f=\sinh((2-p)u)/\sinh((1-p)u)$ and the strict increase and convexity of $x\coth(xu)$ for $x>0$. The Stieltjes integral of $z^p$ with kernel $zv^{p-1}/(z+v)$ yields
\[\fitmath{K=\frac{\sin(\pi p)S^{p-1}}{\pi\sinh((1-p)u)}
 \int_w^\infty\frac{(t-w)^p}{(t^2-1)(t+y)}\,\mathrm dt .}\]

Here $K$ decreases in $y$ and satisfies $0<K<1$ by setting $A=0$ and $B,C>0$ before scaling, which realizes all separations and gives $\kappa=1$. Also $H=-K_u/K$ increases in $y$. Indeed, the nonconstant term of $(\log K)_u$ is $p/S^2$ times the weighted mean of $(t-w)^{-1}$, which decreases since the weight ratio increases in $t$. The differentiated exponent $p-1$ is integrable. Thus
\[\fitmath{G(\kappa,u)=\frac{\int H K(1-\kappa K)^{-3/2}\,\mathrm d\mu}
                   {\int K(1-\kappa K)^{-3/2}\,\mathrm d\mu}.}\]

\[\fitmath{G(\kappa,u)\ge G(1,u)>0.}\]

The mean decreases with $\kappa$ by the same weight comparison. To verify the strict sign at $\kappa=1$, we set $A=0$ before scaling. In the mechanical coordinate proportional to $r^F$, the two powers in $Cr^{2-p}-Br^{1-p}$ have exponents $2$ and $\alpha=2(1-p)/(2-p)\in(0,1)$. Positive rescalings put the potential in the form of Section~\ref{sec:powerlaw}. Its turning-point eccentricity is $\tanh(Fu)$, with strictly positive energy derivative because the simple turns move apart. Thus differentiation at fixed $\kappa=1$ gives
\[
 0>\frac{\dd}{\dd u}\,2\int_{-1}^1(1-K)^{-1/2}\dd\mu
 =-G(1,u)\int_{-1}^1 K(1-K)^{-3/2}\dd\mu .
\]

For $b=0$ the powers in $Cr^{2-p}+Ar^{-p}$ instead give $\alpha=-2p/(2-p)\in(-2,0)$, again yielding $T_b'<0$.

Differentiation gives
\[\fitmath{\operatorname{sgn}T_b'(h)=\operatorname{sgn}(\kappa'-\kappa G),\qquad
 \kappa'=-\frac{2(1-\kappa)(2S+\kappa f')}{2c+(2-\kappa)f}.}\]

and hence $T_b'<0$ for $\kappa\ge0$. For $\kappa=-\rho<0$,
\begin{equation}\label{eq:U11}\begingroup\advance\linewidth by -3.7em\fitmath{\operatorname{sgn}T_b'=\operatorname{sgn}(G(-\rho,u)-J),\qquad
 J=\frac{\rho'}{\rho}
   =\frac{2(1+\rho)(2S-\rho f')}{\rho[2c+(2+\rho)f]} .}\endgroup\end{equation}

Where $J>0$, the function $J$ decreases in $\rho$ by inspection if $f'\ge0$. Otherwise the numerator of its derivative, up to a positive factor and with $L=2c+2f$, is
\[\fitmath{-2SL-4Sf\rho+\big[-(2c+f)f'-2Sf\big]\rho^2 .}\]

which is negative by $[f(2c+f)]'>0$. Where $J\le0$ the sign is positive and stays positive for larger $\rho$. Thus, at fixed $u$, the sign can only pass from negative to positive as $b$ decreases. This proves negativity for $b\ge0$.

For $p>1$ and $b\ge0$, put $t=\tanh u$ and $M=Rc$. We have
\[\fitmath{L_j(t)=\frac{(1+t)^j-(1-t)^j}{2t},\qquad \lambda=hM^{p-2}.}\]

\[\fitmath{\lambda L_{p-1}=\kappa,\qquad \lambda L_p=2-b/M,
 \qquad b=\frac{2-\kappa L_p/L_{p-1}}{\sqrt{(1-\kappa)(1-t^2)}}.}\]

By the binomial expansion, $L_p$ decreases and $L_{p-1}$ increases, both being positive, with $L_p-2L_{p-1}=-(1-t^2)L_{p-2}>0$. For $h>0$ we have $\kappa>0$, and the right side for $b$ decreases in $\kappa$ and increases in $t$ where it is nonnegative. Thus $\kappa,M,\lambda$ increase. Write
\[\fitmath{T_b=2\int_{-1}^1(1-\lambda U)^{-1/2}\,\mathrm d\mu,\qquad
 U=\frac{(1+y)(1+t)^p/2+(1-y)(1-t)^p/2-(1+ty)^p}{t^2(1-y^2)} .}\]

For $0\le y\le1$, $U(\pm y)=P\mp Q$ with
\[\fitmath{\begin{aligned}
 P&=\sum_{n\ge1}\binom p{2n}t^{2n-2}\sum_{j=0}^{n-1}y^{2j},\\
 Q&=\sum_{n\ge1}\left|\binom p{2n+1}\right|t^{2n-1}y\sum_{j=0}^{n-1}y^{2j}.
 \end{aligned}}\]

Both are nonnegative and nondecreasing in $t$, with $P>0$. The paired kernel increases strictly in $\lambda P$ and weakly in $\lambda Q$. Hence $T_b'>0$, also at $h=0$ by $\lambda_h=M^{p-2}$. If $h<0$, then $\rho=-\kappa>0$, $b=(2c+\rho f_+)/\sqrt{1+\rho}$ and $f_+=\sinh(pu)/\sinh((p-1)u)>2c$. Both partials are positive, so $\rho'<0$. The integral for $K$ persists by using $z^2v^{p-2}/(z+v)$, and hence $-K_u/K$ still increases in $y$. We have
\[\fitmath{\int K\,\mathrm d\mu=\frac{\int P\,\mathrm d\mu}{L_{p-1}} .}\]

and the ratios of coefficients of $t^{2n-2}$ are
\[\fitmath{\frac p{2n}\int_{-1}^1(1+y^2+\cdots+y^{2n-2})\,\mathrm d\mu ,}\]

which are strictly decreasing. Pairing indices in the differentiated quotient gives $\int K_u\,d\mu<0$. Tilting by the increasing factor $(1+\rho K)^{-3/2}$ preserves negativity, which proves $T_b'>0$.

\subsection{The dual measure}\label{sec:dualmeasure}
For $b\le0$ and $h>\max(0,h_b)$, we extend $T_{-b}$ by zero below its minimum energy, including the initial atom in its derivative. Then
\begin{equation}\label{eq:U19}\begingroup\advance\linewidth by -3.7em\fitmath{T_b'(h)=-\frac{\sin(\pi p)}{\pi}
  \int_{[h_{-b},\infty)}\frac{E\,\mathrm dT_{-b}(E)}
  {E^2-2hE\cos(\pi p)+h^2}.}\endgroup\end{equation}

To fix the branch, set $Y(z)=z^2-bz+1-hz^p$ and choose a positive root $x$. For $0<\nu<1$ and $\Im z>0$, the principal power satisfies
\[
 \Im\frac{z^\nu-x^\nu}{z-x}
 =\nu\int_0^1\Im\bigl(x+t(z-x)\bigr)^{\nu-1}\dd t<0.
\]

If $p<1$, it follows that $\Im(Y(z)/(z-x))>0$, because the quadratic term contributes $\Im z$. If $p>1$, we apply the same argument to $Y(z)/z$ with $\nu=p-1$. Its divided difference is $1-1/(xz)-h(z^{p-1}-x^{p-1})/(z-x)$ and again has positive imaginary part. Thus $Y$ has no zero in the open upper half-plane. With $\sqrt Y\sim z$, the upper inverse square root between positive roots is $-i/\sqrt{-Y}$, and
\[\fitmath{Y(-r+i0)^{-1/2}=-(1+br+r^2-h e^{i\pi p}r^p)^{-1/2},}\]

We subtract the integrands at nearby energies before deforming. The difference is $O(|z|^{p-3})$ at infinity, and small root arcs contribute $O(\sqrt{\epsilon})$. Taking imaginary parts and then differentiating gives
\[\fitmath{T_b'(h)=-\Im\int_0^\infty
   \frac{e^{i\pi p} r^{-p/2}}{(H_{-b}(r)-h e^{i\pi p})^{3/2}}\,\mathrm dr .}\]

which is dominated at the ends by multiples of $r^p$ and $r^{p-3}$. For $z_0=h e^{i\pi p}$ we use
\[\fitmath{\int_0^\infty\frac{t^{-1/2}}{(t+H-z_0)^2}\,\mathrm dt
 =\frac\pi2(H-z_0)^{-3/2}.}\]

to rewrite this as $-\pi^{-1}\Im\int_{h_{-b}}^\infty e^{i\pi p}T_{-b}(E)(E-z_0)^{-2}\,dE$. Absolute convergence follows by replacing $|E-z_0|$ with the comparable quantity $1+E-h_{-b}$. To integrate by parts, we scale $r=E^{1/(2-p)}x$ and set $\epsilon=E^{-1/(2-p)}$. The radicand becomes $x^p-x^2-b\epsilon x-\epsilon^2$, with a uniformly simple upper root near one and derivative at least $px^{p-1}/2$ near zero. The lower contribution on $x<\eta$ is $O(\eta^{1-p/2})$ by integration from the lower root. Thus $T_{-b}$ is bounded and monotone above the atom, and integration by parts proves the formula.

To apply \eqref{eq:U19}, note that $h_b>h_{-b}\ge0$ for $-2\le b<0$. For $p>1$ the positive measure gives $T_b'>0$. For $p<1$ and $b=-2$ the atom drops out and the remaining measure is negative, again giving $T_b'>0$, hence also for $b<-2$ by transverse comparison. For $1/2\le p<1$ and $-2<b<0$, put $a=h_{-b}$, $d=\cos(\pi p)$ and $D_E=E^2-2hEd+h^2$. Then
\[\fitmath{\partial_h(D_a/D_E)
 =\frac{2(E-a)}{D_E^2}\big[h(E+a)-d(h^2+aE)\big].}\]

is positive for $E>a$. Thus $D_aT_b'$ increases strictly with positive derivative, since the atom contributes a constant. This gives at most one zero.

\section{The remaining strip below one}\label{below}
\begin{prop}\label{prop:below}
For $3/4\le F<1$ and $-F\le D\le-1/2$ there is at most one zero
of the outward period derivative. Any such zero is a simple upward crossing.
\end{prop}

Suppose that
\[\fitmath{0<p=2-2F\le\tfrac12,\qquad
 -1<D\le-\tfrac12,\qquad
 c=\frac{1+D}{-D}\ge \frac{p}{2-p}.}\]

In the coordinate $Q=r^F/F$ the scaled potential and force are
\begin{equation}\label{eq:Y1}\begingroup\advance\linewidth by -3.7em\fitmath{V(r)=\frac{r^{-p}-1}{p}
       +(1-c)\frac{r^{1-p}-1}{1-p}
       +c\frac{r^{2-p}-1}{2-p},\qquad
 g=V_Q=r^{F-2}(r-1)(1+cr).}\endgroup\end{equation}

Let $V(l)=V(s)=E$ with $l<1<s$. We use $J$ from Lemma~\ref{width} and set $C=J+2EJ'$. In the following branch formulas, subscripts indicate the argument. Put
\[\fitmath{\begin{aligned}
 d&=(r-1)(1+cr),& z&=V r^p/d^2,\\
 P&=(1+p/2)-\tfrac p2(1-c)r+Fcr^2,&
 S&=2+p-\tfrac p2(1-c)r,\\
 U&=(F+2)(2+p)-(F+1)\tfrac p2(1-c)r .
\end{aligned}}\]

Then $g_Q=P/r^2$, $g_{QQ}=-S/r^{F+2}$ and $g_{QQQ}=U/r^{2F+2}$. Replacing the width by one branch and using $dQ/dE=1/g$ yields
\[\fitmath{\begin{aligned}
 B(r)&=\frac{r^{2-F}}d\big[3(1-2zP)^2+4z^2dS\big],\\
 M(r)&=\frac{r^{2-F}}d\big[-3-18zP+36z^2(3P^2+dS)\\
       &\hspace{35mm}{}+8z^3(-15P^3-10dPS-d^2U)\big],\\
 J_r&=r^F[4zd(1-zP)-1/F],\qquad C_r=J_r+2E B(r).
\end{aligned}}\]

Here $J=J_s-J_l$, $J'=B(s)-B(l)$ and $C=C_s-C_l$.

\subsection{Estimates at the left endpoint}
Put $a=p/2$. We claim that $V(e^{7/3})>V(e^{-7/2})$ and $V(15)>V(e^{-17/4})$. For $(x,y)=(7/3,7/2)$ and $(27/10,17/4)$, the difference $V(e^x)-V(e^{-y})$ increases in $c$, since $\partial_c V(e^x)\ge 9/4$ and $\partial_c V(e^{-y})\le 4/3$, by integrating $r^{-p}(r-1)$. At $c=a/(1-a)$ the potential, up to scaling and translation, is
\[\fitmath{[(1-a)r^{-a}+ar^{1-a}]^2.}\]

For $z=(x+y)/2$ we need
\[\fitmath{\frac{\sinh((1-a)z)/((1-a)z)}{\sinh(az)/(az)}>e^{(y-x)/2}.}\]

The left side decreases to $(1+2\cosh(z/2))/3$ at $a=1/4$. With $v=(y-x)/2$ and $u=z/2$, we use
\[\fitmath{1+\frac{u^2}3+\frac{u^4}{36}
 >\begin{cases}9/5\\11/5\end{cases}
 >1+v+\frac{v^2}{2}+\frac{v^3}{6(1-v/4)}.}\]

and $e^{27/10}<15$.

Take $r=e^{-x}$ with $x\ge7/2$, and define
\[\fitmath{D_0=|d|=(1-r)(1+cr),\quad
 W=V(r)r^p=\int_0^x e^{-pt}(1-re^t)(1+cre^t)\,dt,\qquad
 G=\frac{D_0^2}{2W}=\frac1{2z}.}\]

Since $W_x=D_0-pW$ and the nonexponential factor is at most $D_0$,
\[\fitmath{\frac{W_x}{W}\ge\frac{p}{e^{px}-1}\ge\frac1{2(e^{x/2}-1)}
 >\frac{2}{e^x-1}\ge2\frac{(D_0)_x}{D_0}.}\]

Thus $G$ decreases in $x$. It is convex in $c$ by the quadratic perspective and also convex in $p$. We normalize the integrand of $W$ as a density $f$ for $X$. Since
\[\fitmath{(\log f)''(t)=-\frac{re^t}{(1-re^t)^2}+\frac{cre^t}{(1+cre^t)^2}\le0 ,}\]

the ratio $f(t+v)/f(t)$ decreases on the support with zero continuation. Averaging conditionally on $t\ge u$ gives $S(u+v)\le S(u)S(v)$ for the survival function. Hence
\[\fitmath{\tfrac12\mathbb E X^2=\int_{u,v>0}S(u+v)\,du\,dv\le(\mathbb E X)^2.}\]

which gives $WW_{pp}\le2W_p^2$. The corner values at $p=0,1/2$ and $c=0,1$ are
\[\fitmath{\frac{(1-r)^2}{2(x-1+r)},\quad
 \frac{(1-r^2)^2}{2x-1+r^2},\quad
 \frac{(1+y)^2}{4},\quad
 \frac{3(1+y)^2(1+y^2)^2}{4(y^2+2y+3)} .}\]

Bounding $10^5\sqrt r$ as indicated gives upper bounds for $10^3G$ at the corners, and hence for $G$ by bilinear interpolation. For $e^{x/2}$ we use the degree fifteen sum with remainder at most $(x/2)^{16}/[16!(1-x/34)]$ at the listed endpoints.
\[\fitmath{\begin{array}{c|c|rrrr|l}
x&10^5y&00&01&\tfrac12\,0&\tfrac12\,1&10^3G\text{  common bound}\\\hline
7/2 &(17377,17378)&186&167&345&326&186+636a-19c\\
15/4&(15335,15336)&172&154&333&315&172+644a-18c\\
17/4&(11943,11944)&149&134&313.5&298.5&149+658a-15c
\end{array}}\]

Put $H=1+a$ and $\xi=(1-c)r$. Since $P\ge H-a\xi$, $S\le2H$ and $D_0\le1-\xi$, proving $B(r)<0$ reduces to proving that
\[\fitmath{P-G>\sqrt{D_0 S/3}.}\]

The difference is bounded below by
\[\fitmath{H-G-\sqrt{2H/3}+(0.408-a)(1-c)r .}\]

using $\sqrt{1-\xi}\le1-\xi/2$. We replace the radical by $H/2.7+.45$. On $[7/2,15/4]$ we use row one and $r>.023$; thereafter we use row two and drop the last positive term. Both bounds increase in $c$. Substituting $a/(1-a)$ and multiplying by $1-a$ gives two quadratics of negative discriminant,
\[\fitmath{\frac{176750a^2-76842a+10171}{3375000},\qquad
 \frac{194a^2-54a+103}{13500}.}\]

For $x\ge17/4$ put $u=G/P$. The tangent $c\ge(25a-1)/16$, the last row and $P\ge H-a\xi\ge1$ imply
\[\fitmath{G\le0.15+0.635a=:G_0,\quad
 u\le u_0+0.08\xi,\qquad u_0=G_0/H.}\]

\[\fitmath{\frac{D_0 S}{P^2}\le\frac2H\frac{1-\xi}{(1-\xi/5)^2}
 \le\frac2H(1-3\xi/5).}\]

In fact, if
\[\fitmath{h=\frac{2-(1-c)r}{d},\qquad t=1-2zP .}\]

then
\begin{equation}\label{eq:Y10}\begingroup\advance\linewidth by -3.7em\fitmath{(F+h)C_r/r^F
 =-h/F+(2-3t)t^2+(1-t)^3\frac{S}{d(F+h)^2},}\endgroup\end{equation}

Since $r<.015$, multiplying the right side by $u^3$ gives at least
\[\fitmath{f(u)-\frac{D_0 S}{P^2},\qquad
 f(v)=3-7v+5v^2+\left(\frac{1.985}{1-a}-1\right)v^3 .}\]

Using $-7\le f'<0$ on $[0,1/3]$ gives the lower bound
\[\fitmath{f(u_0)-2/H+(1.2/H-0.56)\xi.}\]

This is positive, since with $t=1/4-a$ we have
\[\fitmath{\begin{aligned}
102400000000(1-a)H^3\big(f(u_0)-2/H\big)
={}&128848081-3229740452t+137644222928t^2\\
 &-67694723264t^3-32263897600t^4\\
>{}&128000000-3300000000t+118000000000t^2>0 .
\end{aligned}}\]

by $t\le1/4$ and the quadratic discriminant. Thus $C_r<0$, because $P/d<0$.

If $l<e^{-7/2}$ and $B(s)\ge0$, then $J'>0$. In the remaining outer case $l<e^{-7/2}$ and $B(s)<0$, the assumption $B(s)<0$ forces $S(s)<0$ and
\[\fitmath{s>\frac{4+2p}{p(1-c)}\ge\frac{4-p^2}{p(1-p)}\ge15 .}\]

Thus $l<e^{-17/4}$ and $C_l<0$. At $s$ we have $d>cs^2$. With $H=(1-p)^2/(2-p)$, maximizing $(\alpha v-\beta)/v^2$ gives
\[\fitmath{0<-h<\frac{p(1-c)^2}{4c}\le H,\qquad
 0<-\frac S d\le\frac{p^2(1-c)^2}{16(2+p)c}\le\frac{pH}{8}.}\]

As $F-H\ge1/2$, the inequality $B(s)<0$ yields
\[\fitmath{\frac{|t|}{1-t}<\frac{\sqrt{pH/24}}{F-H}<\frac2{15},}\]

so $2-3t>0$ and $1-t<15/13$. Since $-S/d<-ph/2$, the negative term in the identity for $C_s$ is dominated by $-h/F$, because
\[\fitmath{\left(\frac{15}{13}\right)^3\frac{pF}{2(F-H)^2}<1 .}\]

We use $pF\le5/18$ below $p=1/3$, and $pF\le3/8$, $F-H\ge17/30$ above it. Thus $C_s>0$.

\subsection{Interior comparison}
For $l\ge e^{-7/2}$ we have
\[\fitmath{u=\tfrac12\log(s/l)<35/12,\qquad R_0=\sqrt{sl}.}\]

Write $\lambda=1/F$, $b=1-c$ and $q=(r/R_0)^F$. Up to a positive factor,
\[\fitmath{k(q)=q^{-1-2\lambda}(1-z q^\lambda),\qquad
 z=\frac{(\lambda-1)bR_0}{2(2\lambda-1)}.}\]

We first show that $ze^u<1$ and that
\[\fitmath{w=\frac{1}{2u}\log\frac{1-z e^{-u}}{1-z e^u}
 \quad\text{satisfies}\quad 0\le w<.2,\qquad u\le2.3\ \Longrightarrow\ w<.14 .}\]

The case $b=0$ is immediate. Write $S_j=\sinh(ju)/(ju)$, with continuous extension. Equal energies give
\[\fitmath{c R_0^2\, S_{2-p}/S_p+bR_0\, S_{1-p}/S_p=1 .}\]

The ratios are at least $G=(1+2\cosh u)/3$ and $1$ by $p\le1/2$. With $v=1/(\lambda-1)\ge3$ and $c/b^2\ge v/(v-1)^2$,
\[\fitmath{2(v+2)z+4A(v)G z^2\le1,\qquad
 A(v)=\frac{v(v+2)^2}{(v-1)^2}=v+6+\frac{15}{v-1}+\frac9{(v-1)^2}.}\]

For $r_h=\sinh(hu)/\sinh((1+h)u)$ it suffices to show that
\[\fitmath{2(v+2)r_h+4A(v)G r_h^2>1 .}\]

since this implies $z<r_h<e^{-u}$ and $w<h$. Both $r_h$ and $Gr_h^2$ decrease, because
\[\fitmath{(1+h)\coth((1+h)u)-h\coth(hu)
 \ge\coth u-1/u\ge \sinh u/(1+2\cosh u).}\]

Here we use convexity of $x\coth(xu)$ and, after clearing denominators, the coefficients $(2n-3)2^{2n-1}+2n\ge0$ for $n\ge1$ in the exponential series. We use the bounds
\[\fitmath{\begin{array}{c|c|c|c}
 h&u\ \text{ upper}&r_h>&G r_h^2>\\\hline
 1/5&35/12&.0371&.009\\
 7/50&23/10&.047&.0084
\end{array}}\]

which come from the degree seventeen sums with first omitted terms multiplied by $1/(1-3.5^2/(19\cdot20))$. For each pair of lower bounds $L,M$, the expression $2(v+2)L+4A(v)M$ is convex, with positive tangent slope at $11/3$ and tangent value at $3$ exceeding one.

Now $k$ decreases. For the polynomial $P_\lambda$ of \eqref{eq:117}, $P_\lambda(-y)$ increases on $[0,1)$ by the coefficient bounds $54,47,-12$ from below in degrees one through three. As $R_0\le1$, we have $ze^{-u}\le1/15$. Here the value is bounded above by $-12+123/15+54/225$ for $\lambda\le6/5$, and by $-19+179/15+54/225$ otherwise. Hence the third derivative has the required sign pattern. In Lemma~\ref{match} the threshold is
\[\fitmath{H=(F+2+w)/5,\qquad v_c=\tanh(Hu).}\]

For $r=(q-\cosh(Fu))/\sinh(Fu)$, the factors $r+v_c$ and $1+v_c^2+2v_cr$ are positive multiples of
\[\fitmath{q-Q,\quad q-d,\qquad
 Q=\frac{\cosh((F-H)u)}{\cosh(Hu)},\qquad
 d=\frac{\sinh((2H-F)u)}{\sinh(2Hu)} .}\]

Thus we need $(Q+d)M_1-M_2-QdM_0>0$ with $M_i=\int_{e^{-Fu}}^{e^{Fu}}q^ik(q)\,dq$. For $k_i=2-iF$ write
\[\fitmath{N_i=\frac{\sinh((1+w)u)\sinh(k_i u)}{k_i}
    -\frac{\sinh(wu)\sinh((k_i-1)u)}{k_i-1}\quad (i=0,1,2).}\]

Then $M_i=2FN_i/\sinh((1+w)u)$. By product identities with $s(a)=\sinh(au)$, the required inequality becomes
\begin{equation}\label{eq:411}\begingroup\advance\linewidth by -3.7em\fitmath{\begin{aligned}
 P(u)={}&-\tfrac12[s(H)+s(3H-2F)]N_0\\
   &+\tfrac12[s(H+F)+s(H-F)+2s(3H-F)]N_1\\
   &-\tfrac12[s(H)+s(3H)]N_2>0 .                               
 \end{aligned}}\endgroup\end{equation}

Keep $F,w$ fixed, and write $P(u)=\sum c_nu^n$ for odd $n$. The first three coefficients vanish. With $r=4F-3$ and $t=5w$ in $[0,1]$, put for $n=7,9,11,13$
\[\fitmath{B_n=\frac{10^6 c_n}{F^2}=\sum_{i+j\le n-4} b^{(n)}_{ij} r^i t^j,
 \qquad b_n(t)=\sum_j b^{(n)}_{0j}t^j .}\]

Replacing $s(a)$ by $a^k$ in the multiplier of $N_i$ gives $D_{ik}$. For positive odd $k$ and integers $a,b\ge0$,
\[\fitmath{c_n=\sum_{i=0}^2\ \sum_{k+2a+2b+2=n}
 \frac{D_{ik}\big[(1+w)^{2a+1} k_i^{2b}-w^{2a+1}(k_i-1)^{2b}\big]}
 {k!(2a+1)!(2b+1)!},}\]

For example,
\[\fitmath{-1125 c_7/F^2=24F^3+2F^2 w+4F^2-63Fw^2-117Fw-72F
                  +84w^3+189w^2+133w+32 .}\]

With $D_i^-=\sum_j\max(0,-b_{ij}^{(n)})$, collection yields
\[\fitmath{\begin{array}{c|rrr|r|l}
 n&b_n(0)>& b_n(.7)>& b_n(1)>&b^{(n)}_{10}>&
      D_2^-,D_3^-,\ldots,D_{n-4}^-\ \text{bounds}\\\hline
 7  &8555&109&-5327&5666&3245,\ 334\\
 9  &3548&1054&-922&2591&1461,\ 160,\ 50,\ 5\\
 11 &647&410&144&490&340,\ 18,\ 18,\ 3,\ .35,\ .024\\
 13 &70&66&49&52&46.88,\ 0,\ 3.49,\ .45,\ .12,\ .015,\ .002,\ .0001
\end{array}}\]

The same calculation gives $b_{0j}\le0$ for $j\ge2$ and $b_{1j}\ge0$ for $j\ge1$. To recover the entries, use $e_{ij}=[r^it^j]16\cdot10^6 c_n$ and $9b_{ij}=e_{ij}-6b_{i-1,j}-b_{i-2,j}$, with negative indices set to zero. Hence $B_n\ge b_n(t)$ by the last two columns, and $b_n$ is concave. For $u\le2.3$ we use $t<.7$. Otherwise, with $x=u^2>2.3^2$, the sum divided by $10^{-6}F^2u^7$ exceeds
\[\fitmath{-5327-922x+144x^2+49x^3>0 ,}\]

In both cases $c_{13}>0$.

Let $\alpha=1-F$, $\beta=2-F$ and $\chi=2F-1$. Expand
\[\fitmath{S_n=8\cdot5^n n! c_n=\sum_{i=1}^{24} d_i X_i^n .}\]

\[\fitmath{2N_i=\frac{\cosh((1+w+k_i)u)}{k_i}
 -\frac{\cosh((w+k_i-1)u)}{k_i-1}
 +\frac{\cosh((1+w-k_i)u)}{k_i(k_i-1)} .}\]

\[\fitmath{\begin{array}{c|r|rc|r|r}
 i&X_i&d_i&i&X_i&d_i\\\hline
 1&17+F+6w&F/(2\beta)&13&11-7F-2w&F^2(7-2F)/(2\alpha\beta\chi)\\
 2&21-7F+8w&-F^2/(2\alpha\beta)&14&11F-4w-3&-F/(\alpha\chi)\\
 3&9+7F+2w&1/2&15&13-11F+4w&F/(2\alpha\beta)\\
 4&13-F+4w&-F/(2\beta)&16&7F+2w-1&-1\\
 5&1+13F+8w&1/(2\alpha\chi)&17&3F+8w+1&2/(\alpha\beta)\\
 6&1+13F-2w&-1/\chi&18&7F-8w-1&1/2\\
 7&17-9F+6w&-F/(2\alpha\beta)&19&3F-2w+1&-2/\alpha\\
 8&7+F+6w&-F/\alpha&20&3-F+4w&F/\alpha\\
 9&7+F-4w&F(3-F)/(2\alpha\beta)&21&3-F-6w&-F(3-F)/(2\alpha\beta)\\
 10&9-3F+2w&-2/\beta&22&13F-2w-9&-1/(2\alpha)\\
 11&11-7F+8w&-2F^2/(\alpha\chi)&23&9F-6w-7&F/(\alpha\chi)\\
 12&11F+6w-3&3F/(2\alpha\beta\chi)&24&9F+4w-7&-3F/(2\alpha\beta\chi)
\end{array}}\]

For odd $n\ge13$, let $A=X_1$, $B=X_2$ and
\begin{equation}\label{eq:420}\begingroup\advance\linewidth by -3.7em\fitmath{M(X)=(B^2-X^2)X^n/A^{n+2},\qquad
 \frac{S_{n+2}-B^2 S_n}{A^{n+2}}=-\sum_i d_i M(X_i).}\endgroup\end{equation}

The first contribution is $L=d_1(1-B^2/A^2)>.048$, since $d_1\ge.3$ and $B/A\le17.35/18.95$. The second vanishes. The relative loss from term five is at most
\[\fitmath{\frac{20\beta}{F\chi(A-B)}
 \left(\frac{13F+8w+1}{F+6w+17}\right)^{13}<.38 .}\]

because $B-X_5=20\alpha$. The bound increases in $w$, and then at $w=.2$ it increases in $F$, since its logarithmic derivative times $F+.2$ exceeds
\[\fitmath{13-\frac{13\cdot1.2}{18.95}-1.2-\frac{.95}{.75}
       -\frac{2\cdot.95}{.5}-\frac{8\cdot.95}{1.6}>0 .}\]

We evaluate at $F=1$. Any relative loss from term three satisfies
\[\fitmath{\frac{\beta(B-X_3)}{F(A-B)}(X_3/A)^{13}<.29 .}\]

The respective upper estimates on either side of $.85$ are
\[
 \frac53\frac{2.7}{1.6}\left(\frac{14.95}{17.85}\right)^{13},
 \qquad
 \frac{1.15}{.85}\frac{1.3}{2.4}\left(\frac89\right)^{13}.
\]

Terms $4,6,10,16$ contribute nonnegatively. For $|X|\le12$,
\[\fitmath{|M(X)|\le (|X|/A)^n,\qquad 0\le M'(X)\le\frac nA(|X|/A)^{n-1}.}\]

With $D(\rho)=13\rho^{12}/17.75$, the remaining upper bounds on grouped sums of $d_iM(X_i)$ are
\[\fitmath{\begin{array}{c|c|c}
 i&\sum d_i\ \text{or sign}&\text{ upper}\\ \hline
 7,8,12&2F/\chi\le3&3(.52)^{13}\\
 9,14&<0&10D(.451)\\
 11,17&<0&0\\
 13,19,22&<0&30D(.325)\\
 15,20,24&-2F/\chi&20D(.325)+3(.015)^{13}\\
 21,23& F(7-2F)/(2\beta\chi)<4&4(.12)^{13}\\
 18&1/2&(.34)^{13}/2
\end{array}}\]

Indeed, $X_7\ge X_8\ge X_{12}$ and $X_{11}\ge X_{17}>0$, with negative leading coefficients. For the pairs $(9,14)$ and $(21,23)$ the gaps are $10\alpha$ and $\alpha d_9\le1$, with $d_{21}<0$. For the triples we subtract the values at $X_{13}$ and $X_{24}$, respectively. The gaps are $10\alpha,20\alpha$ and $20\alpha,10\alpha$, the absolute bases are at most $5.75,5.55$, and $X_{24}\ge-.25$. This gives the stated derivative bounds and a total below $.002$. Consequently,
\[\fitmath{\frac{S_{n+2}-B^2 S_n}{A^{n+2}}>(1-.38-.29)(.048)-.002>0 .}\]

Induction proves positivity of the tail. This proves \eqref{eq:411} and hence $J\ge0\Rightarrow C>0$ throughout, by Lemmas~\ref{match} and \ref{width}. Therefore $N\le1$.

\section{Ray integrals above one}\label{ray}
\begin{prop}\label{prop:ray}
For $1<F<3/2$ and $-1/2<D<0$ there is at most one zero of
the outward period derivative, necessarily a simple downward crossing.
For $5/4\le F<3/2$ and $-1<D\le-1/2$ the derivative is negative.
\end{prop}

For $-1<D<0$ we put
\[\fitmath{m=2F-2,\quad A=-2D/m,\quad B=2(1+2D)/(m+1),\quad C=2(1+D)/(m+2).}\]

Here $0<m<1$. With $z=(1-x)^{-1}$ we use $h=(yz^F)^2+h_*-z^m(A+Bz-Cz^2)$ and $h_*=A+B-C$. The potential derivative $2z^{m-1}(z-1)((1+D)z-D)$ gives $0<h<h_*$. Put $e=h_*-h$ and $W_e=Cz^2-Bz-A+ez^{-m}$. Then $T=2\int_l^s(-W_e)^{-1/2}\,dz$ between its positive roots. For $\beta=\pi m/(m+2)$,
\[
 T_h=-\Im\int_0^\infty r^{-m}U_e^{-3/2}\,dr,\qquad U_e=Cr^2+Be^{i\beta}r-Ae^{2i\beta}+er^{-m}.
\]

We next give a direct exclusion of zeros in the upper half-plane. For $x>0$, write $z=xt e^{i\theta}$ with $t>0$ and $0<\theta<\pi$. The imaginary part of $(z^{-m}-x^{-m})/(z-x)$ has the sign of
\[
 t^{-1}\sin(m\theta)+t^m\sin\theta-\sin((m+1)\theta).
\]

If $(m+1)\theta\ge\pi$, this is positive since $(m+1)\theta<2\pi$. Otherwise strict concavity of sine on $[0,\pi]$ gives
\[
 t^{-1}\sin(m\theta)+t^m\sin\theta>
 \frac{m/t+t^m}{m+1}\sin((m+1)\theta)\ge\sin((m+1)\theta),
\]

where the last inequality is the weighted AM--GM inequality. Taking $x=l$ gives
$\Im(W_e(z)/(z-l))>0$, since $C>0$ and $e>0$. Thus the required square root exists in the upper half-plane.

We subtract two inverse square roots with the determination $\sqrt{W_e}\sim\sqrt C z$ before rotating to $\arg z=\pi-\beta$. The difference is $O(r^{m/2})$ at zero and $O(r^{-3-m})$ at infinity, also after energy differentiation. Since $W_e=e^{-2i\beta}U_e$ and the imaginary part of $U_e$ can vanish only at $Br=2A\cos\beta$, where the real part is positive, comparison at infinity gives the principal inverse root after including $dz$. Taking imaginary parts and differentiating proves the representation.

\subsection{The left side}
For $1/2\le m<1$ and $B=-b\le0$, we have $T_h<0$. Indeed, if $b^2\le2AC$, then
\[
 \frac{b^2}{4AC}(\cos\beta-\sin\beta/\sqrt3)^2\le-\cos(2\beta)+\sin(2\beta)/\sqrt3
\]

by monotonicity from $\beta=\pi/5$. The quadratic part of $\Re U_e-\Im U_e/\sqrt3$ is nonnegative by its discriminant, so $-2\pi/3<\arg U_e<0$. Otherwise we take the negative bank to $-x_0=-b/(2C)$ and then the vertical ray upwards. On both parts $L=A-bz-Cz^2\ge A$ is real, $W_e=-L+ez^{-m}$ has negative imaginary part, and the square root is the negative principal one. Thus
\[\fitmath{T_h=-\Im\int z^{-m} W_e^{-3/2}dz .}\]

Set $x=m\arg z$, $\rho=e|z|^{-m}/L$ and $\delta=\arg(1-\rho e^{-ix})\in(0,\pi-x)$. On the bank the integrand, including $dz$, has angle $3\pi/2-x-3\delta/2\in(0,\pi)$. On the vertical segment $x_0>A/b$, so maximizing $r^m(A-br)$ gives
\[\fitmath{\rho < \frac{h_*}{A(A/b)^m}
 \le \frac{m^m}{(1+m)^{1+m}}<\frac12 .}\]

The angle $\pi-x-3\delta/2$ is less than $\pi$ and is positive, since for $x\le\pi/2$ one has $\delta\le\arcsin\rho<\pi/6$, and otherwise
\[\fitmath{\delta\le \frac{\rho\sin x}{1-\rho\cos x}\le \rho(\pi-x)<(\pi-x)/2 ,}\]

This proves the assertion.

\subsection{A common derivative test for $B>0$}
Define $d>0$ by $Bd+Cd^2=mA$, and put
\[\fitmath{\kappa=\frac{Cd^2}{mA}\in(0,1),\quad E=\frac{e}{Ad^m},\quad
\beta=\frac{\pi m}{m+2},\quad E_c=1+\tfrac3{10}m .}\]

Taking $r=dt$ gives
\begin{equation}\label{eq:R8}\begingroup\advance\linewidth by -3.7em\fitmath{T_h=-d^{1-m}A^{-3/2}I(E),\quad
 I(E)=\int_0^\infty t^{m/2}\operatorname{Im}(E+U(t))^{-3/2}\,dt,
\quad U=t^m[-e^{2i\beta}+m(1-\kappa)e^{i\beta}t+m\kappa t^2].}\endgroup\end{equation}

Put $s=E^{1/m}$ and
\[\fitmath{\beta=\frac{\pi m}{m+2},\quad t_0=\frac{2\cos\beta}{m(1-\kappa)},\quad
 q=1+\cos 2\beta,\quad b=\sin 2\beta,\quad
 k=m\kappa t_0^2,\qquad \delta=(s/t_0)^m .}\]

\[\fitmath{I(E)=t_0^{1-m}\mathcal I,\quad
 \mathcal I=\int_0^\infty x^{-m}\Im Z^{-3/2}\,dx,\quad
 Z=1+(q+ib)(x-1)+kx^2+\delta x^{-m}.}\]

For $z=X+iY$, $R=|z|$ and $v=X/R$, let
\[\fitmath{G(v)=\tfrac35(2v-1/(1+2v)),\qquad
 \mathcal L(X,Y)=R/G(v)-X .}\]

On $X,G>0$, the function $\mathcal L$ is nonnegative, homogeneous of degree one, increasing in $|Y|$ and nonincreasing in $X$, since $G'\ge1$ and $0\le v-G\le3(1-v)/5$ give
\[\fitmath{\partial_X(R/G)=\frac{vG-(1-v^2)G'}{G^2}\le1,}\]

For $z=E+U(t)$ and $K=U(t_0)=t_0^m(1+k)$, the triple-angle identity gives
\begin{equation}\label{eq:R14}\begingroup\advance\linewidth by -3.7em\fitmath{\frac{d}{dE}[(E+K)^{5/2}\operatorname{Im}z^{-3/2}]
 =\frac52(E+K)^{3/2}\operatorname{Im}z^{-3/2}
  [1-(E+K)G(v)/R].}\endgroup\end{equation}

Thus, if $G>0$ and $R/G<E+K$ below $t_0$, the weighted integral decreases with negative derivative. Above $t_0$ the opposite inequality follows from $\Re U>K$, and $\Im U$ changes from negative to positive. Local domination at both ends follows from the same powers as before. In the variable $x$ the corresponding threshold is $1+k+\delta$. It suffices to check the comparison at one initial $\delta=c$ and $k=0$ below $x=1$. Horizontal translation by $\delta-c+kx^{m+2}$ preserves the strict inequality by the derivative bound. If the integral is positive below that initial value, there is at most one zero, which is a simple maximum of $T$.

\subsection{Small exponents $0<m\le2/5$}
First take $E\ge E_c$. For $0<t<t_0$, set $(E+U)/(mt^m)=X-iY$. Using $t^{-m}\ge1-m\log t$ gives
\[\fitmath{X\ge \frac{1-\cos2\beta}m+\frac3{10}+
       \min\{t\cos\beta,t^2\}-(1+0.3m)\log t
 \ge X_0:=\frac{1-\cos2\beta}m+\frac{11}{10},
 \qquad Y=(1-t/t_0)Y_0,\quad Y_0=\frac{\sin2\beta}m.}\]

For $t\le1$ we minimize $(\sqrt3/2)t-\log t$ and $t^2-\log t$; for $t\ge1$ we minimize $(\sqrt3/2)t-1.12\log t$. All minima exceed $.8$. Write $R_0=|X_0+iY_0|$. We claim that
\[\fitmath{G(X_0/R_0)>\frac{mR_0}{2+11m/10}.}\]

Indeed, put $t=\tan\beta$ temporarily, $\eta=1+11m/10$ and $\delta_0=(\eta-1)/(\eta+1)$, writing $\delta_0$ as $\delta$ in the next estimates. Using $m/\beta<4/5$ and $\sin2\beta\le\pi m$,
\[\fitmath{\rho:=\frac{m R_0}{\eta+1}
 =\sqrt{\sin^2\beta+\delta^2\cos^2\beta}
 =\frac{t}{\sqrt{1+t^2}}\sqrt{1+(\delta/t)^2}.}\]

\[\fitmath{\frac{\delta}{t}\le\frac{11/25}{1+(11/25)t}.}\]

\[\fitmath{\frac{X_0}{Y_0}
 =\frac{11m}{10\sin2\beta}+\tan\beta>\frac7{20}+t.}\]

The function $g(x)=G(x/\sqrt{1+x^2})$ is increasing and concave for $x>0$. On $[0,1/3]$ we have $\rho\le1.1t<g(7/20+t)$ by the endpoint direction bounds $8/25,9/16$. For $t\ge1/3$, $\delta/t\le33/86$, so the tangent at $1/2$ gives
\[\fitmath{\rho<\frac{15}{14}\left(\frac1{5\sqrt5}+\frac8{5\sqrt5}t\right)
        <\frac{11}{100}+\frac{77}{100}t.}\]

Comparing at $1/3,3/5$ using $9/16,11/16$ proves the claim, which is equivalent to $m\mathcal L(X_0,Y_0)<q$. Hence
\[\fitmath{m\mathcal L(X,Y)\le m(1-t/t_0)\mathcal L(X_0,Y_0)<q(1-t/t_0).}\]

and $K-\Re U(t)\ge t^m q(1-t/t_0)$ proves the derivative test.

For $E\le E_c$ we have $s\le e^{.3}$. First let $s\le1/8$. We rotate instead to $\varphi=\pi/(m+2)$, so that
\[\fitmath{W_e(z)=e^{2i\varphi}L,\qquad
 L=Ae^{i\beta}+iBe^{i\beta/2}r+Cr^2-er^{-m}.}\]

\[\fitmath{T_h=\operatorname{Im}\int_0^\infty r^{-m}L^{-3/2}\,dr .}\]

Here $\Im L>0$. Put $r=dsy$, $a=(1-\kappa)s$ and $c=\kappa s^2$. Then
\[\fitmath{T_h=-\frac{(ds)^{1-m}}{(mA)^{3/2}}\,J,\quad
 J=\int_0^\infty y^{-m}\big[-\operatorname{Im} Z^{-3/2}\big]\,dy,
\quad Z=\frac{e^{i\beta}-y^{-m}}m+i a e^{i\beta/2}y+cy^2.}\]

Write $Z=X+iY$ and $K(y)=-\Im Z^{-3/2}$. We have $Y\ge\sin\beta/m\ge5/4$. For $y\ge4/5$,
\[\fitmath{\frac{\cos\beta+\sin\beta/\sqrt3-1}{m}
 =\frac{\sin\beta}{m}\left(\frac1{\sqrt3}-\tan(\beta/2)\right)
 \ge \frac54\left(\frac4{\sqrt3}-2\right)>\frac38.}\]

and $(y^{-m}-1)/m\le1/4$ imply $X+Y/\sqrt3>0$. If $K<0$, then $\alpha=\arg Z>2\pi/3$ and
\[\fitmath{|K|=Y^{-3/2}\sin^{3/2}\alpha\,[-\sin(3\alpha/2)].}\]

whose angular factor has maximum $\sin^{5/2}(\pi/5)$ at $4\pi/5$. Thus $|K|<1/5$ on the negative part and its total mass is less than
\[\fitmath{\frac15\int_0^{4/5}y^{-m}dy\le\frac13(4/5)^{3/5}<3/10 .}\]

For each interval below we put $z=u/8$ and bound $\log u<L_0$. Then
\[\fitmath{X\le L_0+\kappa z^2,\qquad Y\le11/7+(1-\kappa)z .}\]

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ccccc}\toprule
 $[l,u]$  &  $L_0$  &  $R$  &  $C_0$  &  $1000b$ \\\midrule
 $[1,3/2]$  &  $41/100$  &  $183/100$  &  $9/25$  &  33 \\
 $[3/2,2]$  &  $7/10$  &  $2$  &  $4/5$  &  53 \\
 $[2,3]$  &  $11/10$  &  $9/4$  &  $7/8$  &  74 \\
 $[3,4]$  &  $7/5$  &  $51/20$  &  $7/8$  &  48 \\
 $[4,6]$  &  $9/5$  &  $3$  &  $7/8$  &  54 \\
 $[6,8]$  &  $21/10$  &  $7/2$  &  $7/8$  &  33 \\
 $[8,12]$  &  $249/100$  &  $51/10$  &  $7/8$  &  22 \\
\bottomrule\end{tabular}\end{center}

Indeed, $(1-\cos\beta)/m<.35$. On $[2,4]$ and $[4,12]$, $(1-y^{-m})/m$ exceeds $.6,1$ respectively, while $ay\sin(\beta/2)$ is below $.15,.45$ respectively. Thus $X>0$ there and $\sin(3\alpha/2)/\sin\alpha\ge1/\sqrt2$. On the first two rows we have $-X\le13/32,11/200$ respectively by the same bounds (using $(1-y^{-m})/m>.37$ on the second). Thus, when $X<0$, the angle exceeds $\pi/2$ by at most $13/40,11/250$ respectively. This gives $K>C_0|Z|^{-5/2}$ by $\sin w\ge w-w^3/6$ for the lower angular bounds. Convexity of the sum of the squared affine bounds reduces $|Z|<R$ to $\kappa=0,1$. The row contributions exceed $b$ by $(C_0(u-l)/b)^{10}>u^4R^{25}$, and their sum exceeds $.317$.

For $1/8\le s\le e^{.3}$ we use the first ray. Write $X=\Re Z$ and $Y=-\Im Z=b(1-x)$ in the normalized $x$ integral. As $X\ge(1+k)[1+q(x-1)]$ above one, inversion there yields
\[\fitmath{\Im Z^{-3/2}=\tfrac32 Y |Z|^{-5/2}H(v),\qquad
 H(v)=\frac{\sqrt2(1+2v)}{3\sqrt{1+v}} .}\]

\begin{equation}\label{eq:64}\begingroup\advance\linewidth by -3.7em\fitmath{\frac{2(1+k)^{5/2}}{3b}\mathcal I\ \ge\ P-N,\qquad
 P=\int_0^1 x^{-m}(1-x)H(v)\left(\frac{1+k}{|Z|}\right)^{5/2}dx,\quad
 N=\int_0^1\frac{u^{m-1/2}(1-u)}{[q+(1-q)u]^{5/2}}\,du .}\endgroup\end{equation}

Here $q(m)$ is concave by $\tan(2\beta)\le2\pi/(m+2)$, so the tail integrand is log convex in $m$. For $Q\le q$ we substitute $y=u/[Q+(1-Q)u]$ and bound $[1+(Q-1)y]^{-m}$ by its chord,
\[\fitmath{N\le Q^{m-2}\left[\frac1{(m+1/2)(m+3/2)}
 +\frac{Q^{-m}-1}{(m+3/2)(m+5/2)}\right].}\]

Using $Q=2,1.94,1.5$ at $m=0,.1,.4$ respectively gives
\[\fitmath{N\le1/3\quad (0<m\le.1),\qquad N<.30\quad (.1\le m\le.4).}\]

Below one we put $t=t_0x$, $A_m=(1-\cos2\beta)/m$ and $B_m=\sin(2\beta)/m$. Then
\[\fitmath{\frac{X+\eta Y}{m}
 = A_m+\eta B_m+\frac{(s/t)^m-1}{m}
 +(1-\kappa)t(\cos\beta-\eta\sin\beta)+\kappa t^2.}\]

Here $A_m$ increases by $2m\beta'>\tan\beta$, $B_m$ decreases, and the exponential difference quotient increases in $m$. If $m\ge l$ and $\cos\beta-\eta\sin\beta\ge a$, minimizing separately with $at,t^2$ at $s=1/8,m=l$ bounds the last three terms below by
\[\fitmath{L_l(a)=\min\left\{
 \frac{(1+l)(a/8)^{l/(1+l)}-1}{l},\
 \frac{(1+l/2)(1/32)^{l/(2+l)}-1}{l}\right\}.}\]

At zero we use the limit. The following bounds use the left endpoint $l$, and the alternating trigonometric sums through degrees six and seven with $3.1415<\pi<3.1416$.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{cccccccc}\toprule
 $m$  &  $\eta$  &  $a$  &  $A_m$  lower  &  $B_m$  lower  &  $L_l(a)$  lower  &  $v$  lower  &  $b$  upper \\\midrule
 $(0,.1]$  &  .423  &  .9  &  0  &  2.94  &  $-1.235$  &  $-.39$  &  .30 \\
 $[.1,.2]$  &  .25  &  .8  &  .44  &  2.70  &  $-1.10$  &  $-.25$  &  .55 \\
 $[.2,.4]$  &  .1  &  .8  &  .79  &  2.16  &  $-.99$  &  $-.10$  &  $\sqrt3/2$ \\
\bottomrule\end{tabular}\end{center}

Each row gives $A_m+\eta B_m+L_l(a)>0$, hence $v>-\eta/\sqrt{1+\eta^2}$. For $v\ge2/3$ we have $H(v)>.85$. Otherwise $F(v)=H(v)(1-v^2)^{5/4}$ has derivative of sign $1-2v-4v^2$, giving successively
\[\fitmath{F(v)>.107,\qquad F(v)>.25,\qquad F(v)>.39.}\]

We now use the following three intervals $[l,M]$, the substitution $r=x^{-m}$, and
\[\fitmath{U(r)=1-Q(1-x)+dr,\qquad
 R(r)^2=U(r)^2+Q(2-Q)(1-x)^2 .}\]

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ccccc}\toprule
 $[l,M]$  &  $Q$  &  $d$  &  $\lambda$  &  $C$ \\\midrule
 $[0,.1]$  &  $7/4$  &  $1$  &  $.25$  &  $.70$ \\
 $[.1,.25]$  &  $5/3$  &  $5/6$  &  $.52$  &  $.90$ \\
 $[.25,.4]$  &  $3/2$  &  $2/3$  &  $.84$  &  $1.20$ \\
\bottomrule\end{tabular}\end{center}

We have $q\ge Q$, $\delta\le(.78m)^m\le d$ by convexity of $m\log(.78m)$, and $U\ge Qx\ge x^2$. Also
\[\fitmath{U(r)\ge\lambda(1-x),\qquad R(r)\ge C(1-x).}\]

by minimizing $dx^{-l}+(Q+\lambda)x$ (with lower bounds $1,1.23,1.41$) and using $\lambda^2+Q(2-Q)\ge C^2$. We claim that
\[\fitmath{H(v)\left(\frac{1+k}{|Z|}\right)^{5/2}\ge .85\, R(r)^{-5/2}.}\]

For $v\ge2/3$ we use $|Z|\le R+kx^2\le(1+k)R$, since $b\le\sqrt{Q(2-Q)}$. Otherwise we use $F(v)[b(1-x)]^{-5/2}$ as a lower bound for the left side. The four comparisons with $.85$ that are needed are
\[\fitmath{.107(.70/.30)^{5/2},\quad .25(.90/.55)^{5/2},\quad
 .39(.90/.65)^{5/2},\quad .39(1.20/.867)^{5/2}.}\]

The derivative of $rR^{-5/2}$ has the sign of
\[\fitmath{D=1-2Qx(1-x)-\tfrac12 dr(1-Q+Qx)-\tfrac32 (dr)^2.}\]

For $x\le.2$ we use $dr\ge.97$ and $1-Q+Qx\ge-.75$. Otherwise we substitute $dr=2/3$ by monotonicity, and then $Q=1.5$, since its coefficient is $(1-x)(1/3-2x)\le0$. The resulting convex quadratic is nonpositive at $.2,1$. Hence
\[\fitmath{P\ge .85\int_0^1 x^{-M}(1-x)R(x^{-M})^{-5/2}\,dx.}\]

For $0<u\le1$ we define
\[\fitmath{J(a)=\int_0^u x^a(1-x)\,dx=\frac{u^{a+1}}{a+1}-\frac{u^{a+2}}{a+2},
 \qquad W=J(p),\qquad h=p+\tfrac45(M+p).}\]

On $(0,u)$ we apply Jensen's inequality with density $x^p(1-x)/W$ to $z^{-5/4}$, where $z=x^{4(M+p)/5}R(x^{-M})^2$:
\begin{equation}\label{eq:617}\begingroup\advance\linewidth by -3.7em\fitmath{P\ge .85\,W\,\overline z^{-5/4},\quad
 W\overline z=
 \underbrace{J(h)-2QJ(h+1)+2QJ(h+2)}_{S_1}
 +\underbrace{2d[(1-Q)J(h-M)+QJ(h+1-M)]}_{S_2}
 +\underbrace{d^2J(h-2M)}_{S_3}.}\endgroup\end{equation}

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{cccccccccc}\toprule
 $M$  &  $u$  &  $p$  &  $h$  &  $W$  &  $S_1<$  &  $S_2<$  &  $S_3<$  &  $\overline z<$  &  $P>$ \\\midrule
 $.1$  &  $1/2$  &  $0$  &  $.08$  &  $3/8$  &  $.145$  &  $-.28$  &  $.474$  &  $.91$  &  $.35$ \\
 $.25$  &  $1$  &  $.1$  &  $.38$  &  $100/231$  &  $.1153$  &  $-.0449$  &  $.4198$  &  $1.14$  &  $.31$ \\
 $.4$  &  $1$  &  $.1$  &  $.50$  &  $100/231$  &  $.11429$  &  $.01862$  &  $.37349$  &  $1.17$  &  $.302$ \\
\bottomrule\end{tabular}\end{center}

These bounds follow by substitution, using $2^{-.08}<.947$, $2^{.02}>1$ and $2^{.12}<1.088$ in the first row. Thus $P>N$ in every case.

\subsection{The range $2/5\le m<1$}
Rename the normalized gap $\delta$ as $e$. Set $r_0=2A\cos\beta/B$ and $P=1+(q+ib)(x-1)$. Then
\[\fitmath{I(e)=\int_0^\infty x^{-m}\Im(P+kx^2+ex^{-m})^{-3/2}\,dx,\qquad
 T_h=-r_0^{1-m}A^{-3/2}I(e).}\]

For $0<x<1$ the derivative test requires $G(v)>|z|/(1+c)$ at $z=c+x^m P$ and $v=\Re z/|z|$. For $m\ge7/8$ we take $c=0$. Then $1/2<q<2/3$, since $\sin(5\pi/46)>1/3$. Write $u=1-q+qx$ and $g=G(1-q)\in[1/25,3/10]$. Since $|P|^2=1-2qx(1-x)$ and $G$ is concave,
\[\fitmath{v\ge u[1+q x(1-x)].}\]

\[\fitmath{G(v)\ge g+(1-g)\frac{v-1+q}{q}
 \ge x+\left(\frac1{25}+\frac7{30}x\right)(1-x).}\]

Above $x=2/5$ the bracket is at least $2/15>1/8$, and $x^{7/8}\le x+(1-x)/8$. Below we use
\[\fitmath{x^{7/8}\le\frac78\frac{13}{10}x+\frac18(10/13)^7
 <x+\frac{11}{80}x+\frac1{50}
 <x+\frac35\left(\frac1{25}+\frac7{30}x\right).}\]

Thus $G(v)>x^m$.

For $3/4\le m\le7/8$ we take $c=1/20$. By the alternating bounds for sine,
\[\fitmath{0.66\le q\le0.86,\qquad b>0 .}\]

If $e\le c$, we split at one and invert the tail. Since $|P|\ge\Re P\ge x$ and right translation improves the direction,
\[\fitmath{H(v)=\frac{\sqrt2(1+2v)}{3\sqrt{1+v}},\qquad u=\Re P,\quad v=u/|P|.}\]

\[\fitmath{\frac{2(1+k)^{5/2}}{3b}I(e)
 \ge \int_0^1\frac{x^{-m}(1-x)H(v)}{|P+cx^{-m}|^{5/2}}dx
 -\int_0^1\frac{t^{m-1/2}(1-t)}{[q+(1-q)t]^{5/2}}dt .}\]

For $q_0=.66$ the chord bound above gives tail at most
\[\fitmath{q_0^{-5/4}\int_0^1 y^{1/4}(1-y)[1-(1-q_0)y]^{-3/4}dy
 \le1.69\left(\frac{16}{45}+0.37\frac{16}{117}\right)<0.7 .}\]

Concavity gives $H(v)\ge(14+11x)/25$, since $v\ge.14+.86x$. The tangent to $x^{1/8}$ at $1/4$ yields
\[\fitmath{cx^{-m}\le cx^{-7/8}\le d:=\frac1{20}\left(\frac3{4x}+\frac{43}{100}\right).}\]

\[\fitmath{|P+cx^{-m}|^2\le B:=1-2q_0 x(1-x)+2d(1-q_0+q_0x)+d^2 .}\]

Keeping $x\ge1/16$ and using $B^{-5/4}\ge(9-5B)/4$ gives
\[\fitmath{\int_{1/16}^1 x^{-3/4}(1-x)\frac{14+11x}{25}\frac{9-5B}{4}dx
 =\frac{8570026014937}{11315200000000}>\frac34 .}\]

by integrating each power. For the derivative test we use
\[\fitmath{v\ge\frac{f}{\sqrt{f^2+(1-x)^2}},\qquad
 f=0.14+0.86x+0.05x^{-3/4}.}\]

The tangent to $x^{-3/4}$ at $(3/5)^4$ gives $.05x^{-3/4}+1.4x>.4$ and $v>19/42$. Thus
\[\fitmath{1-G(v)=\frac65(1-v)\left(1+\frac1{3(1+2v)}\right)\le1.41(1-v).}\]

For $x\ge1/2$,
\[\fitmath{1-v\le\frac{(1-x)^2}{2(0.19+0.86x)^2+(1-x)^2}\le(1-x)^2 ,}\]

so $1-G(v)\le.705(1-x)<(5/7)(1-x)\le1-|z|/(1+c)$. Below $1/2$ we take tangents to $x^{\pm3/4}$ at $(2/3)^4$ and use $|P|\le1-.66x(1-x)$,
\[\fitmath{f\ge a:=\frac{1393}{3200}+\frac{11227}{51200}x,\qquad
 |z|\le r:=\frac1{20}+\left(\frac2{27}+\frac98x\right)(1-0.66x(1-x)).}\]

\[\fitmath{J=(1.41a)^2-(0.41+20r/21)^2[a^2+(1-x)^2]>0 .}\]

For the last inequality we expand $J=\sum a_j(x-1/6)^j$. Direct multiplication gives
\[\fitmath{a_0>0.013,\quad |a_1|<0.011,\quad a_2>1,\qquad
 (|a_3|,\ldots,|a_8|)<(1.2,1,2,2.5,1.2,0.6)}\]

\[\fitmath{J>0.013-\frac{0.011}{3}
 +y^2\left(1-\frac{1.2}{3}-\frac1{9}-\frac2{27}-\frac{2.5}{81}
             -\frac{1.2}{243}-\frac{0.6}{729}\right)>0 .}\]

Thus $G(v)\ge1.41v-.41>|z|/(1+c)$.

For $2/3\le m\le3/4$ we take $c=3/25$ and $.85=q_0\le q\le1$. The tail bound becomes
\[\fitmath{q_0^{-4/3}\left(\frac{36}{91}+(q_0^{-2/3}-1)\frac{36}{247}\right)
 <1.25\left(\frac{36}{91}+0.12\frac{36}{247}\right)<0.52 .}\]

The positive integrand uses $H(v)\ge(47+53x)/100$ by concavity, and
\[\fitmath{|P+cx^{-m}|^2\le B:=1-1.7x(1-x)+0.24(0.15+0.85x)x^{-3/4}+0.0144x^{-3/2}.}\]

On $[1/16,1/8]$, $B<5/2$ gives a contribution above $.03$. On $[1/8,1]$ the tangent bound gives
\[\fitmath{\begin{aligned}
 &\int_{1/8}^1 x^{-2/3}(1-x)\frac{47+53x}{100}\frac{9-5B}{4}\,dx\\
 &\qquad=\frac{7640897514813}{11554816000000}
 -\frac{461457\sqrt2}{7000000}
 -\frac{68567391\sqrt[4]2}{1388800000}>\frac12 .
 \end{aligned}}\]

For the derivative test we set
\[\fitmath{f=x+cx^{-2/3},\qquad v\ge\frac f{\sqrt{f^2+(1-x)^2}} .}\]

The tangent at $(3/5)^3$ gives $f\ge a=5/9-7x/243>.54(1-x)$, so $v>19/42$. Above $1/2$,
\[\fitmath{1-G(v)\le1.41(1-x)^2\le0.705(1-x).}\]

whereas $1-|z|/(1+c)\ge(2/3+.85/4)(1-x)/1.12$ by $|P|\le1-.85x(1-x)$. Below $1/2$ the tangent at $(3/5)^3$ gives
\[\fitmath{|z|\le r=3/25+(3/25+10x/9)[1-0.85x(1-x)].}\]

\[\fitmath{J=(1.41a)^2-(0.41+25r/28)^2[a^2+(1-x)^2]=\sum_{j=0}^8 a_j y^j.}\]

In powers of $y=x-1/4$ the first three coefficients satisfy $a_0>.023$, $|a_1|<.006$, $a_2>.8$, and the absolute values thereafter are bounded by $(1.75,.58,.75,2.10,1.30,.72)$. Thus
\[\fitmath{J>0.023-\frac{0.006}{4}
 +y^2\left(0.8-\frac{1.75}4-\frac{0.58}{16}-\frac{0.75}{64}
 -\frac{2.10}{256}-\frac{1.30}{1024}-\frac{0.72}{4096}\right)>0 .}\]

which proves the comparison.

\subsection{The five intervals between $2/5$ and $2/3$}
We use the following bounds with $y=x^m$. They follow from $q-1=\sin(\pi(2-3m)/(2m+4))$ by the fifth and seventh degree bounds and the tangent to $x^{m_0}$ at $.18$.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{cccccccc}\toprule
Row & $m_0$ & $m_1$ & $q_0$ & $q_1$ & $c$ & $A$ & $B$\\\midrule
1 & .40 & .45 & 1.40 & 1.50 & .36 & .303 & 1.120\\
2 & .45 & .50 & 1.30 & 1.41 & .31 & .255 & 1.156\\
3 & .50 & .55 & 1.21 & 1.31 & .26 & .213 & 1.179\\
4 & .55 & .60 & 1.12 & 1.22 & .21 & .176 & 1.190\\
5 & .60 & $2/3$ & 1 & 1.13 & .16 & .143 & 1.192\\
\bottomrule\end{tabular}\end{center}

\[\fitmath{y\le x^{m_0}\le A+Bx .}\]

For $z=c+yP=X-iY$ and $R=|z|$, we have
\[\fitmath{X=c+y[1-q(1-x)],\qquad R^2=(c+y)^2-2qy(1-x)(c+xy).}\]

Then $X>.56y(1-x)$ by testing the endpoints in $y$. At the upper endpoint the quadratic
\[\fitmath{c+(A+Bx)[1-(q_1+0.56)(1-x)] .}\]

has minima exceeding $.004,.020,.030,.028,.019$ respectively. Thus $v>.488$ and
\[\fitmath{H(v):=\frac{\sqrt{2}(1+2v)}{3\sqrt{1+v}}>0.76,\qquad
 G(v):=\frac35\left(2v-\frac1{1+2v}\right)\ge1.41v-0.41 .}\]

Below $1/2$ we use $R\le R^2+1/4$. It suffices that
\[\fitmath{W=(1+c)[1.41X-0.41(R^2+1/4)]-R^2>0 .}\]

This is affine in $q$ and concave in $y$. At $y=0$ we check $c=.16,.36$ by concavity. At $y=A+Bx$ we write $W=a_0+a_1r+r^2Q(r)$ with $r=x-.18$. The quadratic $Q$ is concave with leading coefficient $-2qB^2[1+.41(1+c)]$. Bounds from below, above and below for $a_0$, $|a_1|$ and $\min(Q(-.18),Q(.32))$ are respectively
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ccc}\toprule
Row & $q=1$  triple & $q=q_1$  triple\\\midrule
1 & .141, .171, .24 & .035, .179, 1.34\\
2 & .132, .138, .40 & .033, .057, 1.40\\
3 & .112, .091, .53 & .030, .009, 1.35\\
4 & .083, .037, .65 & .022, .021, 1.26\\
5 & .046, .021, .76 & .009, .007, 1.13\\
\bottomrule\end{tabular}\end{center}

Each triple satisfies $4ad>b^2$. Above $1/2$ we use $2(1+c)R\le R^2+(1+c)^2$. It suffices that
\[\fitmath{W_+=1.41(1+c)X-0.205(1+c)^2-1.205R^2>0 .}\]

Writing $X=c+u$ gives $W_+=(1-u)(c+1.205u-.205)-1.205Y^2$. We reduce to $c=.16$ and test the endpoints in $x\le y\le(3+2x)/5$, $1\le q\le1.5$ as before. The values divided by $1-x$ are positive and increasing from $1/2$:
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ccc}\toprule
$q$ & $y=x$ & $y=(3+2x)/5$\\\midrule
$1$ & $(482x^3-9x-9)/200$ & $(964x^3+2892x^2+1401x-1197)/2500$\\
$3/2$ & $(723x^3-134x-9)/200$ & $(2892x^3+8676x^2+3721x-4269)/5000$\\
\bottomrule\end{tabular}\end{center}

This verifies the derivative test \eqref{eq:R14} after the change of scale. For $0<e\le c$ we use
\begin{equation}\label{eq:88}\begingroup\advance\linewidth by -3.7em\fitmath{\frac{2(1+k)^{5/2}}{3b} I(e)\ge
 \int_0^1 x^{-m}(1-x)\min(F_0,F_c)\,dx
 -\int_0^1\frac{t^{m-1/2}(1-t)}{[q+(1-q)t]^{5/2}}\,dt ,}\endgroup\end{equation}

\[\fitmath{F_a=\frac{H(\Re(P+a/y)/|P+a/y|)}{|P+a/y|^{5/2}} .}\]

Indeed, $|P+e/y|\ge x^2$ by $|P|^2-x^4\ge(1-x)[(1-x)^2+x^3]$ if $\Re P\ge0$, and by $b(1-x)$ if $\Re P<0$, where $x<1/3$. Translation by $kx^2$ improves the direction and multiplies the modulus by at most $1+k$. The derivative of $F_a$ has sign $-\sin(5\theta/2)$ with $\theta=-\arg(P+a/y)$ decreasing in $(0,2\pi/3)$, so the minimum is attained at an endpoint.

Write $v_q=(1-q+qx)/|P|$. It increases in $x$ and decreases in $q$ for $x\le1/2$. At $q=3/2$, put $r=\tan(-\arg P/2)/\sqrt3$. Then
\[\fitmath{x=\frac{1+2r-3r^2}{1+6r-3r^2},\qquad H(v_q)=\frac{1-r^2}{\sqrt{1+3r^2}}\ge x .}\]

by cancelling $1-r$ and squaring, which gives the numerator $r(1-r)(8+51r+69r^2+9r^3-9r^4)$. On $[.1,.3]$, we have $F_0\ge x+3x^2$ by
\[\fitmath{|P|^{-5/2}\ge1+\tfrac52 qx(1-x)+\tfrac{45}8 q^2 x^2(1-x)^2\ge1+\tfrac52 qx.}\]

for $q\ge1.2$, and otherwise by $H(v_q)>.38$. On $[.3,.5]$ the lower bounds for $H$ and upper bounds for $|P|^2$ are $(.4,.454)$ for $q\ge1.3$ and $(.54,.58)$ otherwise. On $[.5,.9]$ we use $v_q\ge1/2$ and $1+2.5x(1-x)\ge1.225$. Thereafter $v_q\ge.85$. Thus $F_0\ge.931$ on $[.3,1]$.

For $x\ge.1$ we have $F_c>.76Z^{-5/4}$, by decreasing $q$ to $q_0$ in the squared modulus and then increasing $c/y$ to $d$, since $c+1-.9q_0>0$. Here
\[\fitmath{Z=1-2q_0x(1-x)+2d(1-q_0+q_0x)+d^2,\qquad d=cx^{-m_1}.}\]

\[\fitmath{\frac{x^2 Z''}2=2q_0x^2+M(2M+1)d^2-M(M+1)(q_0-1)d-M(1-M)q_0xd
 \ge 2x^2+0.12d^2-0.35xd>0.}\]

with $M=m_1$, using $M[2M+1-(M+1)(q_0-1)/c]>.12$. At $.1,.2,.3,.5,.75,1$ the respective upper bounds on $d$ (with the last value $c$ omitted) and on $Z$ follow by integer powers.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ccc}\toprule
Row & $d$  bounds & $Z$  bounds\\\midrule
1 & 1.015, .743, .619, .492, .410 & 1.26, .93, .82, .84, 1.18, 1.85\\
2 & .981, .694, .566, .439, .358 & 1.40, 1.02, .88, .86, 1.13, 1.72\\
3 & .923, .631, .505, .381, .305 & 1.47, 1.06, .91, .85, 1.07, 1.59\\
4 & .837, .552, .433, .319, .250 & 1.49, 1.07, .91, .83, 1.01, 1.47\\
5 & .743, .468, .358, .254, .194 & 1.53, 1.09, .93, .82, .96, 1.35\\
\bottomrule\end{tabular}\end{center}

Hence, by convexity, $Z\le1.6,1.1$ on the first two segments respectively, so $F_c\ge x+3x^2$. We use linear interpolation $\bar Z$ of the last four values thereafter,
\[\fitmath{F_c\ge0.76(9-5\bar Z)/4,\qquad
 0.76(9-5\bar Z)/4\le0.931\le F_0.}\]

We take $W=x+3x^2$ on $[.1,.3]$ and $W=.76(9-5\bar Z)/4$ on the next three segments. At $t_j=.2,.4,.6,.8$ we take $T_j\le t_j^{-m_0}$ as below, so that
\[\fitmath{x^{-m}\ge T_j(1+m_0-m_0x/t_j).}\]

Integrating this positive lower bound times $(1-x)W$ gives $I_+$. The tail is bounded by
\[\fitmath{I_- = q_0^{m_0-2}\left[
 \frac1{(m_0+1/2)(m_0+3/2)}
 +\frac{q_0^{-m_0}-1}{(m_0+3/2)(m_0+5/2)}
 \right].}\]

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ccccc}\toprule
Row & $T_1,T_2,T_3,T_4$ & $q_0^{m_0-2},q_0^{-m_0}$  upper & $I_+>$ & $I_-<$\\\midrule
1 & 1.90, 1.44, 1.22, 1.09 & .584, .875 & .354 & .329\\
2 & 2.06, 1.51, 1.25, 1.10 & .666, .889 & .366 & .347\\
3 & 2.23, 1.58, 1.29, 1.11 & .752, .910 & .391 & .365\\
4 & 2.42, 1.65, 1.32, 1.13 & .849, .940 & .418 & .387\\
5 & 2.62, 1.73, 1.35, 1.14 & 1, 1 & .442 & .433\\
\bottomrule\end{tabular}\end{center}

For $W=\sum w_ix^i$, with $M_i=(\beta^{i+1}-\alpha^{i+1})/(i+1)$ on each segment $[\alpha,\beta]$, the contribution is
\[\fitmath{T_j\sum_{i=0}^2 w_i\big[(1+m_0)(M_i-M_{i+1})-(m_0/t_j)(M_{i+1}-M_{i+2})\big].}\]

Thus $I_+>I_-$ in every case. This completes the proof on the right.

\section{\texorpdfstring{Folding the negative bank for $1/3\le F<1/2$}{Folding the negative bank for 1/3 to 1/2}}\label{fold}
\begin{prop}\label{prop:fold}
For $1/3\le F<1/2$ and $-F<D<0$ the outward period derivative
has at most one zero. Each zero is a simple upward crossing.
\end{prop}

Assume that $-F<D<0$, and use $p=2-2F=1+\delta$, $s=1-\delta$ and $u=s/2$ in Section~\ref{dual}. Thus
\[\fitmath{q=\frac{(1+2D)\sqrt{p(2-p)}}{2(p-1)\sqrt{-D(1+D)}}>1,\qquad
 H(z)=z^{-p}(1+2qz+z^2),\quad h>\min H.}\]

For $Q=z^2-2qz+1$ we define
\[\fitmath{L(z)=z^{-p}Q(z),\quad P(z)=s z^2+2q\delta z-p,\quad
 M=-\min L>0,\quad \tau=h^{-1/s},\quad k=1/h,}\]

\[\fitmath{\mathcal K(t)=-\operatorname{Im}(t+e^{i\pi\delta})^{-3/2}.}\]

Since $L'=z^{-p-1}P$, we write $x<y$ for the two solutions of $L=v>-M$. Then
\begin{equation}\label{eq:d16}\begingroup\advance\linewidth by -3.7em\fitmath{T_\tau=-2\tau^{2-3p/2}I(k),\qquad
 I(k)=\int_{-M}^\infty J(v)\mathcal K(kv)\,dv,\qquad
 J(v)=g(x)+g(y),\quad g(z)=\frac{z^u(1-qz)}{|P(z)|}.}\endgroup\end{equation}

Indeed, scaling the period integral by $w=\tau z$ gives the radicand $w^p-w^2-2q\tau w-\tau^2$. As in Section~\ref{dual}, we take differences of inverse roots before deforming. The negative bank of $w^2+2q\tau w+\tau^2-w^p$ has positive imaginary part, and its square root is minus the principal one. Differences are bounded at zero and $O(|w|^{-2})$ at infinity, as are their parameter derivatives on that bank. Differentiating, putting $w=-\tau z$, and then changing variables on each branch to $L$ shows that $T_h$ is a positive multiple of $I(k)$.

\subsection{A direct comparison of the two densities}
Writing $G(v)=y^u-x^u$, the identity $2(1-qz)=sQ-P$ gives
\[\fitmath{J(v)=vG'(v)-G(v)/2.}\]

and hence $J<0$ for $v\le0$. For $v>0$ we write $x=e^{-t}$ and $y=e^w$, where $w>t>\operatorname{arcosh}q$ because $L(1/y)=y^{2\delta}L(y)>L(y)$. Put $B(t)=(\cosh t-q)/\sinh t$. Then $0<B<1$ and $2B'-(1-B^2)=(q^2-1)/\sinh^2t>0$. Directly,
\[
 g(x)=\frac{e^{-st/2}(1+B(t))}{2(1+\delta B(t))},\qquad
 -g(y)=\frac{e^{sw/2}(1-B(w))}{2(1-\delta B(w))}.
\]

The derivatives of $\log v$ with respect to $t$ and $w$ are $1/B(t)+\delta$ and $1/B(w)-\delta$. Hence
\[
 \frac{d\log g(x)}{d\log v}>
 -\frac{spB(t)^2}{2(1+\delta B(t))^2}>
 -\frac{spB(w)^2}{2(1-\delta B(w))^2}>
 \frac{d\log(-g(y))}{d\log v}.
\]

The ratio starts below one and tends to infinity, by the respective orders $v^{-s/(2p)}$ and $v^{-p/(2s)}$. Thus $J$ changes sign just once, at $v_0>0$.

Let $\theta=\pi\delta$, $c_\theta=\cos\theta$, $s_\theta=\sin\theta$, $R=|t+e^{i\theta}|$ and $w=(t+c_\theta)/R$. On $w>-1/2$,
\[\fitmath{\Lambda(t)=t\mathcal K'(t)/\mathcal K(t)
 =-\frac32\frac{t}{R}\left(2w-\frac1{1+2w}\right).}\]

For $t\ge0$ we have $w\ge1/2$, so $\mathcal K>0$ and $\Lambda$ decreases from zero to $-5/2$. If
\begin{equation}\label{eq:d21}\begingroup\advance\linewidth by -3.7em\fitmath{M/h\le c_\theta-s_\theta\cot(2\pi/5),}\endgroup\end{equation}

then on $[-M/h,0]$ we have $w\ge\cos(2\pi/5)$, $\mathcal K>0$ and $\Lambda\ge0$. Consequently, at a zero,
\[\fitmath{kI'(k)=\int_{-M}^\infty J(v)\mathcal K(kv)
                   [\Lambda(kv)-\Lambda(kv_0)]\,dv<0 .}\]

Differentiation is justified by the square-root fold and the $O(v^{-5/2})$ decay of the kernel and its Euler derivative. Thus each such zero gives a simple minimum.

\subsection{An interior exclusion}
Write the turning points of $H$ as $S(1\pm e)$, where $0<e<1$ and $e_h>0$. Put
\[\fitmath{U=\operatorname{arctanh} e,\quad b=\frac{\sinh(sU)}{\sinh(pU)},\quad
 \kappa=1-b,\quad L_e^*=\frac{2e}{1-e^2},\quad
 w=1+q/S,\quad t=1-1/w .}\]

With $M_e$ the mean of $(1\pm e)^p$ and $R_e$ their difference divided by $2e$, addition and subtraction give, locally with $M=M_e$ and $R=R_e$,
\[\fitmath{hS^{p-2}=2w/R,\quad S^{-2}=1-e^2+2w(M/R-1),
 \quad 2(M/R-1)=(1-e^2)\left(\frac{\sinh((2-p)U)}{\sinh(pU)}-1\right).}\]

\[\fitmath{(w-1)^2/q^2=(1-e^2)(1-\kappa w),\qquad
 0<t<b<1,\qquad t^2=q^2(1-e^2)(1-t)(b-t).}\]

The period is $2\int_{-1}^1(1-wf)^{-1/2}\,d\mu$ with
\[\fitmath{d\mu=\frac{dv}{\sqrt{1-v^2}},\quad R_e=\frac{(1+e)^p-(1-e)^p}{2e},\quad
 f=\frac{(1+e)^p+(1-e)^p+2R_e ev-2(1+ev)^p}{R_e e^2(1-v^2)}.}\]

The second divided difference of the power is positive and decreasing in $v$, since its second derivative is positive and decreasing. For $\lambda\ge0$, the function $f_e-\lambda f$ has the sign of $P=(\partial_e-2/e-R_e'/R_e-\lambda)(M_e+R_e ev-Y^p)$, where $Y=1+ev$. Here, with $R=R_e$,
\[\fitmath{P(\pm1)=0,\qquad P_{vv}=p(p-1)eY^{p-3}[(2-p+eR'/R+e\lambda)Y+p-2].}\]

Since all nonconstant coefficients of $R_e/p$ are negative, $-eR_e'/R_e$ increases to $(2-p)/2$. Thus $P_{vv}$ changes at most once from negative to positive. Rolle's theorem and the endpoint zeros imply at most one interior crossing, from positive to negative. Deleting the constant in $H$ gives $w_0=1/\kappa$ and the apsidal-angle exponent $2(1-p)/(2-p)\in(-2,0)$, so Section~\ref{sec:powerlaw} gives
\[\fitmath{\int (f_e-(\kappa'/\kappa)f)(1-w_0 f)^{-3/2}d\mu<0 .}\]

As $\kappa'>0$ and $w<w_0$, the weight ratio for $w$ relative to $w_0$ increases in $v$, which preserves negativity. Differentiation gives
\[\fitmath{-w'/w-\kappa'/\kappa
 =\frac{(1-\kappa w)[L_e^*(w-1)-2(\kappa'/\kappa)w]}{w(2-\kappa w-\kappa)} .}\]

Hence $T_e<0$ if
\begin{equation}\label{eq:d29}\begingroup\advance\linewidth by -3.7em\fitmath{t/b\ \ge r:=\frac{2\kappa'}{b\kappa L_e^*}
  =\frac{\delta\sinh(2U)-\sinh(2\delta U)}{2\sinh(sU)\sinh U\sinh(\delta U)},}\endgroup\end{equation}

Always $r\le2p/3$, since this is equivalent to
\[\fitmath{p\sinh(2sU)\le(3-2p)\sinh(2U)+(3-p)\sinh(2\delta U).}\]

The coefficients satisfy $ps^{2n+1}\le(3-2p)+(3-p)\delta^{2n+1}$ by equality at zero and comparison of increments using $s>\delta$. Put $X=(1-e)/(1+e)$ and $z_+=S(1+e)$. Then
\[\fitmath{b=X^\delta\frac{1-X^s}{1-X^p},\quad
 z_+^2=\frac{1-t}{X(b-t)},\quad
 h=\frac{1-X^2}{1-X^p}\frac{z_+^s}{1-t}.}\]

Dropping the quadratic term gives $M<(2q)^p\delta^\delta/p^p$, and hence
\[\fitmath{\frac M h
 <\frac{\delta^\delta}{p^p}
   \frac{(t/b)^p}{(1-t/b)^\delta}
   (1+X)^\delta\frac{1-X^s}{1-X}
 \le\frac{\delta^\delta}{p^p}\frac{(t/b)^p}{(1-t/b)^\delta}.}\]

by $X^s-X\ge\delta X(1-X)$ and $(1+X)^{-\delta}\ge1-\delta X$. At a stationary point we have $t/b<r$, which gives
\[\fitmath{M/h<\frac23\left(\frac{2\delta}{1-2\delta}\right)^\delta .}\]

For $\delta\le1/6$ the right side is at most $2/3$, and the kernel criterion holds by $\cot(2\pi/5)<1/3$. Up to $\delta=1/5$ the upper bound then increases to $(2/3)^{6/5}<.615<(\sqrt5-1)/2$, which is still sufficient.

\subsection{Normalized width for $1/5\le\delta\le1/3$}
Define
\[\fitmath{\lambda_0=\frac{s}{2p},\qquad \alpha=1-\lambda_0.}\]

We show that $G(v)/\sqrt{M+v}$ increases for $-M<v\le0$. Put $r=p/s\in[3/2,2]$, $z_*=\arg\min L$, $A=z_*^2<1$ and $w=(z/z_*)^u$. After multiplication by $z_*^p$ the potential is
\[\fitmath{V(w)=Aw^2-Bw^{1-r}+w^{-2r},\qquad
 B=\frac{2(r-A)}{r-1},\quad C=-V(1)=\frac{(r+1)(1-A)}{r-1}.}\]

Set $E=V+C$ and $V(w_R)=0$ for $w_R>1$, and put
\[\fitmath{\Phi(w)=\frac{w-1}{E(w)}-\frac{2}{V'(w)},\quad
 \kappa=-\frac{V'''(1)}{3V''(1)^2}=\frac{r(3r+2+A)}{6(r+1)(r+A)^2}.}\]

The removable value is $-\kappa$. We need $\Phi>-\kappa$ below one and $\Phi<-\kappa$ between one and $w_R$, since
\[\fitmath{2E\frac{d}{dE}(w_+-w_-)-(w_+-w_-)
 =E\big(\Phi(w_-)-\Phi(w_+)\big)>0.}\]

Let $R=(w-1+\kappa E)V'-2E$. It vanishes to order at least four at one, is positive at infinity, and has the following signs in powers of $1/w$ with $\sigma=\operatorname{sgn}(\kappa C-1)$:
\[\fitmath{\begin{array}{c|rrrrrrrrrrr}
\text{power}&-3&-1&r-2&0&r-1&r&2r-1&2r&2r+1&3r&4r+1\\ \hline
\text{sign}&+&\sigma&-&-&+&\sigma&-&-&-\sigma&+&-
\end{array}}\]

Combining equal powers and removing zeros gives at most five variations. The generalized Descartes rule follows by dividing by the lowest power and differentiating, using an extra derivative zero before the first root if the two lowest coefficients agree in sign. Thus $R(w_R)<0$ suffices, since it forces one more root beyond $w_R$.

Put $y=w_R^{r+1}$, $v=1-1/y$ and $\lambda=1/(r+1)\in[1/3,2/5]$. From $Ay^2-By+1=0$,
\[\fitmath{A=\frac{2ry-r+1}{y((r-1)y+2)},\qquad
 \frac{2C}{V'(w_R)}=\frac{y(y-1)}{w_R(ry+1)}.}\]

The desired sign is equivalent to $P_\lambda(v)>Q_\lambda(v)$, where
\[\fitmath{P_\lambda(v)=\frac{1}{\lambda(1-\lambda)}
 \left[\frac{\lambda v(1-v)^{\lambda-1}}{1-\lambda v}-(1-v)^{-\lambda}+1\right],
\quad
 Q_\lambda(v)=\frac{v^2}{2}\frac{1-2\lambda v-bv^2/3}{(1-2\lambda v-bv^2)^2},
\quad b=\lambda(1-2\lambda).}\]

Indeed, $\lambda(1-\lambda)Q_\lambda=\kappa C$. Writing $D=1-2\lambda v-bv^2$ gives $2Q_\lambda/v^2=D^{-1}+2bv^2/(3D^2)$, which increases in $\lambda$ by $-D'\ge7v/5$ and $b'\ge-3/5$. Put
\[\fitmath{a_k(\lambda)=\prod_{j=2}^k(1-\lambda/j),\quad
 b_k(\lambda)=\prod_{j=2}^k(1-(1-\lambda)/j).}\]

The binomial expansion gives $P_\lambda=\sum_{k\ge1}p_kv^k$ with $p_1=0$ and
\[\fitmath{p_{k+1}=\lambda p_k+a_k-\frac{k}{k+1}b_k.}\]

For $l=2/5$ and $H_k=\sum_{j=2}^k(j-l)^{-1}$, induction using
\[\fitmath{1-\frac{b_k(l)}{a_k(l)}=1-\prod_{j=2}^k\left(1-\frac{1-2l}{j-l}\right)
 \le (1-2l)H_k,}\]

and $k(1-2l)\le(k+1)(1-l)-l$ gives $p_k(l)\le a_k(l)H_k$. Since $a_k(\lambda)\ge a_k(l)[1+(l-\lambda)H_k]$ and $b_k(\lambda)\le b_k(l)$, a second induction gives $p_k(\lambda)\ge p_k(l)$. At $z=(1-v)^{-1/5}>1$ we obtain
\[\fitmath{P_l-Q_l=\frac{25(z-1)^3\sum_{j=0}^{25}d_jz^{25-j}}{6(3z^5+2)(3z^{10}+24z^5-2)^2},}\]

\[\fitmath{\begin{aligned}
 &(18,27,27,6,-36,171,177,-18,-104,-81,891,832,-258,\\
 &\quad -124,1234,2496,2822,2212,1536,794,186,-108,-88,-64,-36,-12).
\end{aligned}}\]

All initial sums of these descending coefficients are positive, so summation by parts proves the claim.

\subsection{A weighted estimate across the fold}
Suppose first that
\begin{equation}\label{eq:o14}\begingroup\advance\linewidth by -3.7em\fitmath{z_0=kM\le
 \begin{cases}2/3,&1/5\le\delta\le3/10,\\
 16/25,&3/10<\delta\le1/3.
 \end{cases}}\endgroup\end{equation}

Write $c=\cos\theta$, $\mathcal E=z\partial_z$ and $K_-(z)=\mathcal K(-z)$. For $0\le z\le2/3$ the angle $\gamma=\arg(e^{i\theta}-z)$ increases with both arguments and is at most $\pi/2+1/(3\sqrt3)<4\pi/7$. Thus $K_->0$. Define
\[\fitmath{\Psi(z)=(\tfrac32+\mathcal E)(\alpha+\mathcal E)K_-(z)
 =-\tfrac32\Im\frac{e^{i\theta}(\alpha e^{i\theta}+(5/2-\alpha)z)}
 {(e^{i\theta}-z)^{7/2}}.}\]

Its sign equals that of the sine of $7\gamma/2-\theta-\arg(\alpha e^{i\theta}+(5/2-\alpha)z)$. This angle increases from $3\theta/2$ and stays below $2\pi$. Integrating by parts gives
\[\fitmath{\int_0^M[-J(-x)](\alpha+\mathcal E)K_-(kx)\,dx
 =\int_0^M G(-x)\Psi(kx)\,dx .}\]

Since the ratio $G(-x)/\sqrt{M-x}$ decreases and $\Psi$ can change sign only from positive to negative, it suffices to check positivity for the square-root weight. Integrating back and using $t=1-y^2$ gives
\[\fitmath{\int_0^M\sqrt{M-x}\,\Psi(kx)\,dx
 =\frac{M^{3/2}}2(\alpha+\mathcal E)\mathcal B(kM),
\quad
 \mathcal B(z)=\int_0^1\frac{K_-(zt)}{\sqrt{1-t}}\,dt
 =2\sin(\theta/2)\frac{1+2c-z}{1-2cz+z^2}.}\]

Thus we need
\[\fitmath{\alpha-\frac{z}{1+2c-z}+\frac{2z(c-z)}{1-2cz+z^2}>0.}\]

If $z\le c$, the first two terms give at least $2/3-1/2$. Otherwise the expression increases in $c$ and decreases in $z$. For $\delta\le.3$ we use $c>7/12$ and $z\le2/3$ for the lower bound $2/3-4/9-1/6>0$. Otherwise we use $c\ge1/2$ and $z\le16/25$ to obtain $19/26-8/17-112/481>0$. Hence, for $a\ge\alpha$,
\[\fitmath{\int_{-M}^0 J(v)\mathcal K(kv)[a+\Lambda(kv)]\,dv<0 .}\]

On the left branch for positive $v$,
\[\fitmath{v^{\lambda_0}g(x)=Q(x)^{\lambda_0}\frac{1-qx}{1-x^2+\delta Q(x)}.}\]

increases in $v$, since the derivative numerator of the fraction in $x$ is $-(1-\delta)(q-2x+qx^2)<0$. The ratio comparison now gives strict increase of $v^{\lambda_0}J(v)$ above $v_0$. Choose $a=\max(\alpha,-\Lambda(kv_0))$. If the latter dominates, then $J(v)[a+\Lambda(kv)]<0$ for $v>0$ except at $v_0$. Otherwise this holds below $v_0$, and
\[\fitmath{\int_{v_0}^{\infty}J(v)\mathcal K(kv)[\alpha+\Lambda(kv)]\,dv
 =-\int_{v_0}^{\infty}\big[v^{\lambda_0}J(v)\big]'v^{\alpha}\mathcal K(kv)\,dv<0.}\]

Thus $aI+kI'<0$.

To verify \eqref{eq:o14} at all possible roots, put $T=-\log X$, $D_j=(1-X^j)/(1-X)$, $\rho=t/b$ and $A_0=(2q)^{-2}$. Substitution gives
\[\fitmath{N(A_0)=\max_{y>0}(y-1-A_0y^2)/y^p,\quad K=(1+X)^\delta D_s .}\]

\begin{equation}\label{eq:o23}\begingroup\advance\linewidth by -3.7em\fitmath{4A_0=\frac{(1-\rho)(b^{-1}-\rho)}{\rho^2}\operatorname{sech}^2(T/2),
 \qquad \frac Mh= N(A_0)\frac{\rho^p}{(1-\rho)^\delta}K.}\endgroup\end{equation}

By the contrapositive of the exclusion using \eqref{eq:d29},
\[\fitmath{\rho<\frac{2\delta\sinh T-2\sinh(\delta T)}{\sinh T-\sinh(\delta T)-\sinh(sT)}.}\]

For odd $j\ge3$ the coefficient ratios after division by $p$ are $2(\delta-\delta^j)/[p(1-\delta^j-s^j)]$, which decrease by the geometric sum inequality $s^{j-1}(1-\delta^{j-1})(1-s^2)\ge\delta^{j-1}(1-s^{j-1})(1-\delta^2)$. We retain the first three terms. Their ratios are at most $2/3,4/7,26/49$ by substitution at $\delta=1/3$ and relative weights $1,LT^2/12,L^2T^4/360$ with $L=1-\delta+\delta^2\ge7/9$. Thus $\rho/p$ is bounded above by
\[\fitmath{R(T)=\frac{2/3+(4/7)U+(26/49)V}{1+U+V},\qquad
 U=7T^2/108,\qquad V=49T^4/(81\cdot360).}\]

Moreover, $N(0)=\delta^\delta/p^p$ and
\[\fitmath{N(A_0)\le N(0)\left[1-\tfrac{14}3\min(A_0,1/16)\right].}\]

Indeed, $N$ is convex and decreasing, while $N(1/16)/N(0)$ increases with $\delta$ by the logarithmic derivative $\log(p/\delta)-\log y_*\ge0$, where $sA_0y_*^2+\delta y_*=p$. At $\delta=1/3$ we substitute $y_*=4(\sqrt3-1)$ for the upper bound $17/24$. The factor $K$ increases in $T$ by the binomial expansion in $e$ of $2^\delta[(1+e)^s-(1-e)^s]/(2e)$, and decreases in $\delta$ by $\partial_\delta\log K\le X+X\log X/(1-X)\le0$. Also $K\le1$, $b^{-1}\ge3/2$, and for $\delta\ge.3$,
\[\fitmath{b^{-1}\ge(13/7)(1+T^2/20).}\]

by comparing hyperbolic sine series at $.3$ and using $(13/7)^{2n}-1\ge(20/49)(2n)(2n+1)$ for $n\ge1$.

For $(l,d)=(.2,.3),(.3,1/3)$, bounding $\delta$ in groups I and II respectively, put $P=R(t_0)$, $r_0=(1+d)P$ and $b_*=3/2,(13/7)(1+t_0^2/20)$, respectively. On $[t_0,t_1]$,
\[\fitmath{\frac Mh\le A_*B_*(1-7C_*/6),\quad
 A_*=P\max\left(1,\sqrt[3]{\frac{dP}{1-r_0}}\right),}\]

\[\fitmath{B_*=(1+y^{10})^l\frac{1-y^{10(1-l)}}{1-y^{10}},\qquad
 C_*=\min\left(\frac14,\frac{1-r_0}{r_0^2}(b_*-r_0)\frac{4y^{10}}{(1+y^{10})^2}\right),}\]

Take $y=Y/10^4\le e^{-t_1/10}$. The following are upper bounds for $10^3A_*,10^3B_*$ and lower bounds for $10^3C_*$.
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{cccccc}\toprule
 Group  &  $[t_0,t_1]$  &  $Y$  &  $a$  &  $b_1$  &  $c_1$ \\\midrule
 I  &  $[0,1]$  & 9048 & 764 & 928 & 88\\
 I  &  $[1,2]$  & 8187 & 740 & 947 & 51\\
 I  &  $[2,3]$  & 7408 & 684 & 967 & 27\\
 II  &  $[0,1/2]$  & 9512 & 840 & 866 & 127\\
 II  &  $[1/2,1]$  & 9048 & 833 & 875 & 112\\
 II  &  $[1,3/2]$  & 8607 & 811 & 889 & 97\\
 II  &  $[3/2,2]$  & 8187 & 780 & 906 & 84\\
 II  &  $[2,5/2]$  & 7788 & 743 & 922 & 73\\
 II  &  $[5/2,3]$  & 7408 & 705 & 938 & 61\\
 II  &  $[3,7/2]$  & 7046 & 669 & 951 & 51\\
\bottomrule\end{tabular}\end{center}

They may be checked directly by
\[\fitmath{\begin{gathered}
 y=Y/10^4\le\sum_{j=0}^{7}\frac{(-t_1/10)^j}{j!}\le e^{-t_1/10},\qquad
 (a/1000)^3(1-r_0)\ge P^3\max(1-r_0,dP),\\
 [b_1(1-y^{10})/1000]^{10}\ge(1+y^{10})^{10l}(1-y^{10(1-l)})^{10},\\
 c_1 r_0^2(1+y^{10})^2\le 4000(1-r_0)(b_*-r_0)y^{10}.
 \end{gathered}}\]

Thus the bounds are below $.660,.640$ respectively. Beyond $3,7/2$ respectively, we use $K\le1$, $N\le N(0)$ and the decreasing $R$ at those endpoints to get $A_*<.624,.637$ respectively. This proves the assumed bounds and finishes the count.

\section{Real powers at low exponents}\label{pow}
\begin{prop}\label{prop:power}
For $0<F\le7/32$ and $-1/2<D<0$ the period derivative is
strictly positive throughout the open annulus.
\end{prop}

Suppose that $-1/2<D<0$. Let $0<F\le7/32$ and put
\[\fitmath{r=1/F-1\ge25/7,\qquad a=-D/(1+D)\in(0,1),\qquad X=(1-x)^{-F}.}\]

\[\fitmath{V(X)=X^2+\frac{2(1-a)}{r-1}X^{1-r}+\frac{a}{r}X^{-2r}.}\]

\[\fitmath{H=V(1)=\frac{(r+1)(r-a)}{r(r-1)},\quad E=V-H,\quad
 d=r+(3r+2)a,\qquad \ell=\frac{3(r+1)(1+a)^2}{d}.}\]

Indeed, $\dot X=-FXy$ and $\ddot X=-F(1+D)V'(X)/2$. The potential is strictly convex, has its minimum at one and diverges at both ends. For $E(X_\pm)=v$ and $G=X_+-X_-$, we have, up to a positive factor,
\[\fitmath{T(h)=\mathcal A[G'](h),\qquad \mathcal A[f](h)=\int_0^h f(v)\frac{dv}{\sqrt{h-v}}.}\]

We shall prove that
\begin{equation}\label{eq:c4}\begingroup\advance\linewidth by -3.7em\fitmath{W(X)=\left(X-\frac{2E}{V'}\right)\sqrt{E+\ell},\qquad W'(X)<0\quad (X>0,\ X\ne1).}\endgroup\end{equation}

Set $B(v)=2vG'(v)-G(v)$. Then
\[\fitmath{\sqrt{v+\ell}\,B(v)=W(X_-(v))-W(X_+(v)).}\]

is positive with positive derivative. Multiplication by $\sqrt{v/(v+\ell)}$ gives $(\sqrt vB)'>0$. As $G$ has a convergent odd expansion in $\sqrt v$ and $B=O(v^{3/2})$, differentiation gives
\[\fitmath{2hT'(h)=\mathcal A[B'](h)=(\mathcal A[B])'(h)>0,
 \qquad
 \mathcal A[B](h)=\int_0^1\frac{\sqrt{hu}B(hu)}{\sqrt{u(1-u)}}\,du.}\]

Put $m=2/(r+1)$, $t=X^{-r-1}$ and $t^m=X^{-2}$. Then, with
\[\fitmath{P=1+\frac{2(1-a)}{r-1}t+\frac a r t^2,\quad
 U=1-(1-a)t-at^2,\quad R=1+r(1-a)t+(2r+1)at^2 .}\]

we have $V=X^2P$, $V'=2XU$ and $V''=2R$. Therefore
\begin{equation}\label{eq:c8}\begingroup\advance\linewidth by -3.7em\fitmath{f(t):=-\frac{\sqrt{E+\ell}\,U^2}{X^2} W'(X)
 =2PU^2-U^3-P^2R-(\ell-2H)t^m(PR-U^2)+H(\ell-H)t^{2m}R .}\endgroup\end{equation}

The function vanishes at least to order four at one, since for $s=X-1$,
\[\fitmath{X-2E/V'=1+\frac{V'''(1)}{6V''(1)}s^2+O(s^3),\qquad
 \ell=-\frac{3V''(1)^2}{2V'''(1)}.}\]

so $W'=O(s^2)$ and $U^2=O(s^2)$. The frequencies are
\[\fitmath{(\nu_0,\ldots,\nu_{12})=(2m,1,1+m,1+2m,2,2+m,2+2m,3,3+m,4,4+m,5,6).}\]

Write $f_0(z)=\sum c_i e^{\omega_i z}$ and $f_{j+1}=f_j'-\omega_j f_j$. Then
\begin{equation}\label{eq:c11}\begingroup\advance\linewidth by -3.7em\fitmath{M_j=f_j(0)=\sum_{i=j}^{12} c_i\prod_{n<j}(\omega_i-\omega_n),\qquad
 f_j(z)=e^{\omega_j z}\Big(M_j+\int_0^z e^{-\omega_j u}f_{j+1}(u)\,du\Big).}\endgroup\end{equation}

Nonnegative initial values with the last strictly positive imply $f_0(z)>0$ for $z>0$. We use $\omega_i=\nu_i$ for $t=e^z$ and $\omega_i=-\nu_{12-i}$ with reversed coefficients for $t=e^{-z}$. The first four values vanish. Forward orders eleven and twelve use only
\[\fitmath{c_{11}=\frac{a^2(1-a)(r+1)(3r-7)}{r(r-1)},\qquad
 c_{12}=\frac{a^3(r-1)(r+1)}{r^2},}\]

and reverse order twelve uses $c_0=H(\ell-H)>0$ with
\[\fitmath{\ell-H=\frac{(r+1)[3a^2r^2+2a^2+3ar^2-7ar+2r^2-3r]}{r(r-1)d}>0 .}\]

Put $s=1/r\le7/25$. The positive factors $C_j$ in $M_j=C_jL_j(a,s)$ and the lower bounds on $L_j$ are
\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ccc}\toprule
Order & $C_j$ forward & $C_j$ reverse\\\midrule
4 & $12(1+a)^2r^2/[(r+1)d]$ & same\\
5 & $12(1+a)r^3/[(r+1)^2d]$ & same\\
6 & $8r^4/[(r+1)^3d]$ & same\\
7 & $8r^5/[(r+1)^4d]$ & same\\
8 & $48a(3r+1)r^4/[(r+1)^4d]$ & $8r^6/[(r+1)^5d]$\\
9 & $48a(3r+1)r^5/[(r+1)^5d]$ & $8r^7/[(r+1)^6d]$\\
10 & $96a^2(2r+1)(3r+1)r^4/[(r+1)^5d]$ & $16r^7/[(r+1)^6d]$\\
11 & above & $128r^8/[(r+1)^7d]$\\
\bottomrule\end{tabular}\end{center}

\begin{center}\small\setlength{\tabcolsep}{4pt}\begin{tabular}{ccc}\toprule
Order & $L_j$ forward lower & $L_j$ reverse lower\\\midrule
4 & $0.16-1.63a+12a^2$ & same\\
5 & $0.36-5.46a+84a^2$ & $2.8-24a+143a^2$\\
6 & $0.2-10.34a+484a^2$ & $36-242a+1379a^2$\\
7 & $0.06-0.34a+1495a^2$ & $208-1174a+3699a^2$\\
8 & $0.4$ & $798-3701a+7623a^2$\\
9 & $355a$ & $2019-7159a+14643a^2$\\
10 & $82$ & $1492-3801a+5070a^2$\\
11 & above & $200-283a+498a^2$\\
\bottomrule\end{tabular}\end{center}

For verification, expand the three ordinary polynomials of $f$ in the indicated frequency order. At each step multiply entry $i$ by $\omega_i-\omega_j$, then sum and divide by $C_{j+1}$. For instance,
\[\fitmath{L_4=1-3s+a(3-14s-9s^2)+a^2(12+9s+s^2).}\]

Bound each coefficient $\sum d_i s^i$ from below by $d_0+\sum_{i>0}\min(d_i,0)(7/25)^i$. For the constant terms of forward orders seven and nine, first factor as $(1-3s)^2(3-s)$ and $2(3-s)(3-11s+2s^2)$. For reverse orders ten and eleven, absorb negative cubic bounds into the quadratic using $a^3\le a^2$. Each quadratic has negative discriminant. Appendix~\ref{app:poly} gives the coefficient vectors, together with a multiplication rule for checking the entries. This proves \eqref{eq:c4} and hence $T'(h)>0$ throughout the stated range.

\section{\texorpdfstring{Exterior regions and positive $D$}{Exterior regions and positive D}}\label{ext}
\begin{prop}\label{prop:ext}
The outward period derivative is positive for $F\le0$ and arbitrary
$D$, for $0<F<1$ and $D\le-1$, and for $0<F\le1/4$ and $D>0$.
For $1/4<F<1$ and $D>0$ it has at most one zero, necessarily a
simple upward crossing. On $D=0$, $0<F<1$, its sign is that of
$1/4-F$, with constant period at equality.
\end{prop}

For $F<0$ we give a direct strict derivative proof of the increasing-period result in \cite[Theorem A]{bounded}. Put $f=-F>0$ and $A=(1+D)r-D>0$ in the well, and define
\[
 p=-f(1+D)r^2+(1+f)(1+2D)r-(2+f)D,\quad
 u=(2+f)D,\quad j=(1+f)(1+2D)r-2u .
\]

Mechanical differentiation yields
\[
 r^2g'=p,\qquad r^{F+2}g''=-j,\qquad
 r^{2F+2}g'''=-((f-1)j+2u).
\]

The scaled Schaaf expression is $\mathcal S=5j^2+3p((f-1)j+2u)$. At a zero of $p$ in the well we have $gg''<0$. Indeed, $p(1)=1$, and $p$ is concave or linear for $D\ge-1$, so a root left of $1$ has positive slope while a root on the right has negative slope. For $D<-1$, $p$ is convex and is negative at the right wall $r=D/(1+D)$, because $p=(1-f(r-1))A+D(r-1)$. Hence the sole root in the well lies on the right and has negative slope. Since $dq/dr>0$, the signs of the slopes give the claim.

Suppose that $p>0$. If $D\ge-1$, the right well extends to infinity. Every accessible radius satisfies $V(r)<V(\infty)$. Using the mechanical potential of Section~1, integration of $V_r$ gives
\[
 \begin{aligned}
 W&=2f(f+1)(2f+1)r^{2f+2}\bigl(V(\infty)-V(r)\bigr)\\
  &=(1+D)(2f+1)(f+1)r^2-2(1+2D)f(f+1)r+Df(2f+1)>0 .
 \end{aligned}
\]

With $b=7f+2$, expansion gives
\[
 \begin{aligned}
 20b^2\mathcal S={}&[10bj+3(f^2-19f-6)p]^2+120bp f(f+2)W\\
 &+(1671f^4+6702f^3+4419f^2+1308f+156)p^2>0 .
 \end{aligned}
\]

If $D<-1$, the factorization of $p$ above gives $1-f(r-1)>0$ (which is immediate for $r\le1$). Consequently,
\[
 \begin{aligned}
 j-2p &=r\{fA-(1+D)(1-f(r-1))-D\}>0,\\
 j^2+4up&=r^2\{(1+2D)^2+f(f+2)\}>0 .
 \end{aligned}
\]

Thus $\mathcal S>\tfrac72 j^2-3pj>0$, and Schaaf's criterion proves $T_E>0$ for every $F<0$.

For $F=0$ we put $q=\log r$, $t=1/r$ and $r=(1-x)^{-1}$. Then $g=(1-t)(1+D-Dt)$, and for $a=(1+2D)t$ and $b_1=Dt^2$,
\[\fitmath{5(g'')^2-3g'g'''=2a^2-10ab_1+32b_1^2>0 .}\]

At $g'=0$ we have $t=1+1/(2D)$ and $g''=2b_1$, so $gg''<0$ in the well. Schaaf's criterion gives $T'>0$.

For $0<F<1$ we use $q=r^F/F$ and
\[\fitmath{\ddot q+g(q)=0,\qquad g(q)=r^{F-2}(r-1)((1+D)r-D).}\]

If $a=-1-D\ge0$, set $B=(1+2a)(1-F)$ and $C=(2-F)(1+a)$. Then
\[\fitmath{g'=-Fa-B/r+C/r^2,\qquad g''=r^{-F-2}(Br-2C).}\]

When $g'>0$ we have $0<t=Br/C<1$ and
\[\fitmath{\begin{aligned}
 \frac{r^{2F+4}}{C^2}\left(5(g'')^2-3g'g'''\right)
 &=5(t-2)^2-3(1-t-Far^2/C)\big[2(F+2)-(F+1)t\big]\\
 &\ge (2-3F)t^2+(9F-5)t+8-6F>0 .
\end{aligned}}\]

The final polynomial is affine in $F$, with positive endpoint values $2t^2-5t+8$ and $-t^2+4t+2$. At $g'=0$ we have $r>1$ and $t\le1$, so $gg''<0$. Again $T'>0$. For $D=0$ we use $X=r^F$ and time $\sqrt F\,t$,
\[\fitmath{U(X)=\tfrac12 X^2-X^\alpha/\alpha,\qquad
  \alpha=2-1/F<1 .}\]

with the logarithmic interpretation at zero exponent. Half the period is the apsidal angle at unit angular momentum, with radial variable $1/X$ and eccentricity $(X_+-X_-)/(X_++X_-)$ of positive energy derivative. By Section~\ref{sec:powerlaw} the energy derivative is negative for $-2<\alpha<1$ and positive for $\alpha<-2$. At $\alpha=-2$ the period is constant, so again there are no isolated critical orbits.

\subsection{Positive $D$ with $0<F\le1/4$}
Put $p=2-2F$, $a=2p-2\in[1,2)$ and
\[\fitmath{A=\frac{1+D}{2-p},\qquad B=\frac{1+2D}{p-1},\qquad C=\frac Dp .}\]

The potential is $r^{-p}(Ar^2+Br-C)$, with positive minimum at one. We take the two greatest positive roots at energy $h$. With $L=(h/A)^{1/(2-a)}$ and $r=L^2X^2$,
\[\fitmath{\begin{aligned}
 T&=\sqrt2\int\frac{\mathrm dr}{\sqrt{hr^p-Ar^2-Br+C}}
     =2\sqrt{2/A}\, I_0(v,c),\\
 v&=-B/(AL^2),\qquad c=C/(AL^4)=ACv^2/B^2,\\
 U(X)&=X^2-X^a-c/X^2,\qquad
 I_j(v,c)=\int\frac{X^j\,\mathrm dX}{\sqrt{v-U(X)}}.
 \end{aligned}}\]

Along this curve $v$ increases and
\begin{equation}\label{eq:E8}\begingroup\advance\linewidth by -3.7em\fitmath{v\frac{\mathrm d}{\mathrm dv}I_0(v,c(v))
     =v\partial_v I_0+2c\partial_c I_0
     =-\frac{2-a}{2}\partial_v I_a .}\endgroup\end{equation}

Indeed, we use a fixed contour around the two simple roots avoiding zero. Then $\partial_c I_0=\partial_v I_{-2}$ and $U+2c/X^2=XU'/2-(2-a)X^a/2$. We integrate the term with $XU'$ by parts before differentiating in $v$. It suffices to show that $\partial_v I_a>0$.

Write
\[\fitmath{\beta=\frac a{2-a},\quad M=\max_{X>0}(X^a-X^2)
      =(1-a/2)(a/2)^\beta,\quad W=X^a-X^2 .}\]

For $-M<v<0$ we claim that for each $n\ge1$,
\[\fitmath{\partial_v^j I_{a-2n}(v,0)>0\qquad(j=1,2,\ldots).}\]

Set $J(\xi)=I_{a-2n}(-Me^{-\xi},0)$ and $d=n-1$. The minimum is nondegenerate, which gives real analyticity through zero and $J(0)>0$. For large real $s$ we use Tonelli and $X^{2-a}$ to obtain
\[\fitmath{\begin{aligned}
 \widehat J(s)&=M^{-s}\mathrm B(s,1/2)
       \int_0^1 X^{a-2n}W(X)^{s-1/2}\,\mathrm dX\\
 &=\frac{\sqrt{\pi}\,M^{-s}}{2-a}
   \frac{\Gamma(s)\Gamma(\beta s-(\beta+1)d-1/2)}
        {\Gamma((\beta+1)(s-d))}.
 \end{aligned}}\]

With $\lambda=1/\beta$, $\mu=1/(\beta+1)$, $z=e^{-\xi}$ and $y=1-z$, the trigamma integral and Stirling's formula give
\[\fitmath{-\partial_s\log(s\widehat J(s))=\widehat K(s),\qquad
 K(\xi)=\frac{z}{1-z}
   +\frac{z^{-d(1+\lambda)-\lambda/2}}{1-z^\lambda}
   -\frac{z^{-d}}{1-z^\mu}.}\]

Here $K(0)=0$. For $d=0$ we rewrite this as
\[\fitmath{K_0=\frac{z}{1-z}+\frac1{1-z^\lambda}-\frac1{1-z^\mu}
                  +\frac{z^{-\lambda/2}}{1+z^{\lambda/2}} .}\]

For $0<t<1$ the Laurent coefficient of $y^j$, $j\ge1$, in $1/[1-(1-y)^t]$ is
\[\fitmath{-\int_0^\infty\frac{\rho_t(R)}{(1+R)^{j+1}}\,\mathrm dR,\qquad
 \rho_t(R)=\frac{\sin(\pi t)}{2\pi(\cosh(t\log R)-\cos(\pi t))}.}\]

by deforming the coefficient circle onto the two banks of $[1,\infty)$, using boundedness at one and decay at infinity. At $t=1$ the coefficient vanishes. The density decreases in $t$, since its reciprocal divided by $2\pi$ equals
\[\fitmath{\tan(\pi t/2)+(\cosh(t\log R)-1)/\sin(\pi t).}\]

and both $(\cosh(t\log R)-1)/t$ and $t/\sin(\pi t)$ are nondecreasing. Thus the middle difference in $K_0$ has positive coefficients of positive degree. We use the geometric series in $(1-z^{\lambda/2})/2$ for the last term. More generally,
\[\fitmath{K=z^{-d}K_0+
   \sum_{i=1}^d\big(z^{-d-\lambda(i+1/2)}-z^{-(i-1)}\big).}\]

so the binomial series gives the same strict sign. Inverting the Laplace identity gives
\[\fitmath{\xi J(\xi)=\int_0^\xi J(t)\,\mathrm dt+(K*J)(\xi),
 \qquad \xi J'(\xi)=J(0)K(\xi)+(K*J')(\xi).}\]

In the $y$ coordinate this becomes
\begin{equation}\label{eq:E18}\begingroup\advance\linewidth by -3.7em\fitmath{\mathcal J'(y)=\frac{1}{(1-y)(-\log(1-y))}
 \left[J(0)\mathcal K(y)+\int_0^y
       \mathcal K\left(\frac{y-w}{1-w}\right)\mathcal J'(w)\,\mathrm dw\right].}\endgroup\end{equation}

The prefactor is $y^{-1}\int_0^1(1-y)^{-t}\,dt$. Putting $w=yv$ gives the argument $y(1-v)/(1-yv)$, with nonnegative coefficients and zero constant. Thus each coefficient of $\mathcal J'$ is positive, by induction from lower degrees and the first term. By Pringsheim's theorem the radius is at least one, since the function is real analytic up to every $y<1$. This proves the claim by $v=M(y-1)$.

Expansion on a simple-root contour gives
\[\fitmath{\partial_v I_a(v,c)=\sum_{n=0}^\infty
       \frac{c^n}{n!}\,\partial_v^{n+1}I_{a-2n}(v,0).}\]

The constant is nonnegative by the weighted identity and Schaaf's criterion for $X^2-X^a$: for $a>1$ the third derivative is positive, the fourth is negative, and the first derivative is negative at zeros of the second derivative, with the translated harmonic case at one. All higher coefficients are positive. For every intermediate parameter in $[0,c]$ the final saddle location retains potential above $v$, and the maximum point of $W$ to its right has potential below $v$. The critical equation $c=X^{a+2}(a/2-X^{2-a})$ has at most two positive roots, so the relevant roots stay simple. Analytic continuation along this real segment and Pringsheim's theorem again give positivity.

For $v\le-M$ we use $Z=X^{a+1}$. Now $I_a$ is proportional to the period for $\widetilde U(Z)=U(X)$. Put
\[\fitmath{z=X^{2-a},\quad t=cX^{-2-a}=c z^{-(2\beta+1)},\qquad
 z_*=\frac a2-\frac{a(2-a)}8 .}\]

The critical equation and its maximum give
\[\fitmath{c=z^{2\beta+1}(a/2-z).}\]

\[\fitmath{0<c<c_*:=z_*^{2\beta+1}\frac{a(2-a)}8,\qquad
 \frac{c_*}{M}=\frac a4 z_*^{\beta+1}
      \left(\frac{2z_*}{a}\right)^\beta<1 .}\]

On the closed projection $U\le-M$, hence $t\ge z-1+Mz^{-\beta}$. Therefore $z<1$, since otherwise $t<Mz^{-\beta}$. Put
\[\fitmath{w=\frac{z-a/2}{2-a},\qquad \tau=\frac{t}{2-a}.}\]

By $\log(1+s)\le s$ and Taylor bounds of degrees two and three on the negative and positive halves respectively,
\[\fitmath{\tau\ge w-\tfrac12+\tfrac12(1+2w/\beta)^{-\beta}
       \ge w-\tfrac12+\tfrac12 e^{-2w}\ge\tfrac23 w^2 .}\]

Write $\widetilde U^{(j)}=X^aP_j/[(a+1)^jZ^j]$. Then
\[\fitmath{P_1=2z-a+2t,\quad P_2=a-2(a-1)z-2(a+3)t,\quad
 P_{j+1}=(a-j(a+1))P_j+(2-a)z\partial_zP_j-(2+a)t\partial_tP_j .}\]

At fixed $c$, $P_2$ is concave in $z$ and positive at $z_*$ by $c<c_*$, and also at one since
\[\fitmath{\frac{2(a+3)c_*}{2-a}
 <\frac{a(a+3)}4 (a/2)^{2/(2-a)}
 \le\frac5{2e}<1.}\]

Thus, if $P_2=0$, then $z<z_*$ and
\[\fitmath{P_1=\frac{8(z-z_*)}{a+3}<0,\qquad
 P_3=(2-a)(3a-8(a-1)w)>0.}\]

If $b=P_2/(2-a)>0$, the recursion gives
\[\fitmath{\begin{aligned}
 \frac{5P_3^2-3P_2P_4}{(2-a)^2}
 &=2(a+2)(a+5)b^2+
   [40(a-1)(a+5)w-3a(4a+23)]b\\
 &\quad +5[3a-8(a-1)w]^2=:S(a,w,b).
 \end{aligned}}\]

Set $H=a-2(a-1)w-4(a+3)w^2/3$, $d=H-b\ge0$ and $a=(1+2x)/(1+x)$. Collecting powers gives
\begin{equation}\label{eq:E29}\begingroup\advance\linewidth by -3.7em\fitmath{9(1+x)^4 S(a,w,H-d)=\sum_{i=0}^4 x^i R_i,\qquad
 R_i=A d^2+(B w^2+Cw+D)d+Ew^4+Gw^3+Iw^2+Jw+K .}\endgroup\end{equation}

\[\fitmath{\begin{array}{c|rrrrrrrrr}
i&A&B&C&D&E&G&I&J&K\\\hline
0&324&3456&0&81&9216&0&432&0&0\\
1&1458&16416&-864&189&46080&-4608&1116&162&54\\
2&2448&29136&-2304&-171&86336&-13440&-912&576&288\\
3&1818&22896&-1944&-621&71840&-12288&-4044&522&504\\
4&504&6720&-504&-342&22400&-3360&-2424&36&288
\end{array}}\]

Row zero is positive, since $w=d=0$ would imply $\tau=0$. For rows one through four we take $\ell=0,1/40,1/25,1/14$ and subtract $E(w^2+Gw/(2E)-\ell)^2$. Completing squares gives, with $M_1=I-G^2/(4E)+2E\ell$,
\[\fitmath{R_i\ge K-E\ell^2-\frac{(J+G\ell)^2}{4M_1}
       -\frac{\min(0,D-C^2/(4B))^2}{4A}.}\]

Here $M_1$ exceeds $1000,2881,1177,649$, and the bound exceeds $47,224,328,96$ respectively. This proves the Schaaf inequalities on the projection and, by continuity, in a neighborhood. It follows that $\partial_v I_a>0$ throughout.

\subsection{The positive strip $1/4<F<1$}
Put $a=1-F$, $\rho=r$, $s=D/(1+D)$,
\[\fitmath{g=\rho^{-1-a}(\rho-1)((1+D)\rho-D),\quad V_q=g,\quad V(1)=0,\qquad
 P=A+B/\rho-Bx/(2\rho^2),}\]

\[\fitmath{A=F(1+D),\quad B=a(1+2D),\quad x=\frac{2(1+a)D}{a(1+2D)} .}\]

We use the energy $V$ above the minimum. First suppose that $D\ge a/2$. Write $J=3P^2-gg''$ and
\[\fitmath{\delta=(g^2-2VP)/g^3,\qquad \delta(1)=-(F+2D-1)/3\le0 .}\]

\[\fitmath{g''=r^{-F-2}\{2(2-F)D-(1-F)(1+2D)r\}.}\]

The positive-curvature interval extends to $r_0\ge1$, and $g'''<0$ there. Also $P>0$ on the right and changes sign at most once on the left. Where $J>0$,
\[\fitmath{\delta'=\frac{2VJ-3g^2P}{g^4},\qquad
 (2V-3g^2P/J)'=\frac{g^3(5(g'')^2-3Pg''')}{J^2}.}\]

For $P,g''>0$ the second parenthesis increases away from the center. On the right a first zero of $J$ would give the limit $-\infty$, which is impossible. On the left $J>0$, and even for $P\le0$ the first formula gives $\delta'>0$. Thus $\delta$ lies below its central value on the left and above it on the right up to $r_0$. Beyond $r_0$, $(\delta g^3)'=-2Vg''>0$, with $g^3$ increasing, which preserves the comparison with the nonpositive central value. Substitution on the two branches in the differentiated period integral gives $T'>0$.

Now let $D<a/2$ and use
\[\fitmath{\rho_0=\frac{2(1+a)D}{a(1+2D)}<1,\qquad \lambda=1/F .}\]

\[\fitmath{-g''(q)=a(1+2D)\rho^{-F-1}(1-\rho_0/\rho).}\]

Write $x=\rho_0$, and let $l<1<b$ be the radial turning points. If $l\le x$, then $k_-\le0<k_+$ in Section~\ref{mom}. If $l>x$, then, up to a constant,
\[\fitmath{k^{-2/5}
 =q^\alpha(1-\rho_0(Fq)^{-\lambda})^{-2/5}
 =\sum_{n\ge0}\frac{(2/5)_n}{n!}(\rho_0 F^{-\lambda})^n q^{\alpha-n\lambda},
 \qquad \alpha=\frac{2+2\lambda}{5}.}\]

The series can be differentiated three times on this compact segment. For $F\le2/3$ the leading exponent lies in $[1,2]$ and the others are negative, so the third derivative is strictly negative. Lemma~\ref{match} applies.

\subsection{A branch estimate when $2/3<F<1$, $x\le1/64$}
We have $D=ax/[2(1+a-ax)]<a/100$ and $D/x<.13$. Write $v=V(r)$ and
\[\fitmath{L(r)=(1-r)(1+D-D/r),\quad g=-r^{-a}L(r),\quad
 V(r)=\int_r^1 t^{-2a}L(t)\,dt.}\]

\[\fitmath{I=\frac{g^2/2-Pv}{g^3},\qquad
 J=\frac{dI}{dv}=\frac{Qv-3Pg^2/2}{g^5}
   =-\frac{3PI}{g^2}-\frac{vg''}{g^4},\qquad Q=3P^2-gg''.}\]

Define $\mathcal B(v)=I(r_+)-I(r_-)$, with $I(1)=h_c=(a-2D)/6$. We prove that
\begin{equation}\label{eq:g4}\begingroup\advance\linewidth by -3.7em\fitmath{\mathcal B(v)\ge0\quad\Longrightarrow\quad \mathcal B'(v)>0 .}\endgroup\end{equation}

Let $z=4x/5$ and $C=Bx/2=(1+a)D$. We have $g''=Br^{a-3}(x-r)$, and $S=5(g'')^2-3Pg'''$ satisfies
\[\fitmath{r^{6-2a} S=5B^2(r-x)^2-3(Ar^2+Br-C)B[(F+1)(r-x)-x].}\]

For $r\ge z$ we have $P>0$, with $S>0$ on $[z,x]$. For $r\ge x$ we put $y=r-x$ to obtain
\[\fitmath{B^2[(2-3F)y^2+3(1-F)xy/2+3x^2/2]
 +3AB[-(F+1)y^3-(2F+1)xy^2+(1-F)x^2y+x^3].}\]

There is one sign change in the ascending coefficients, and $S(1)<0$ by $5B<1.68$ and $(2-a)(1-x)-x>1.62$. Thus a single root $r_d$ lies in $(x,1)$. Where $Q>0$, let $K=v-3Pg^2/(2Q)$. Then $K_q=g^3S/(2Q^2)$. On the right $Q>0$ and $K<0$, hence $J<0$ and $I<h_c$. Since $P$ decreases, $g^2\ge2vP$, giving
\[\fitmath{J(r_+)>-\frac{a}{4v}.}\]

On the left, from one to $r_d$, we have $Qv-3Pg^2/2<0$ by the same derivative on each component with $Q>0$, with entrance limit zero or $-\infty$ for $K$. From $r_d$ down to $z$ it can cross only upwards. Thus $I$ initially increases outwards and can then only decrease. To prove $I>h_c$ throughout this segment it suffices to check $z$. Integrating $(g^3I)_q=-Vg''$ by parts gives
\[\fitmath{\frac{I(z)}B=\frac{z^{3a}}{L(z)^3}\int_z^1 V(t)\frac{t-x}{t^3}dt
 =\frac{z^{3a}}{2xL(z)^3}
 \left[\int_z^1(1-x/t)^2t^{-2a}L(t)\,dt-\frac{V(z)}{16}\right].}\]

For $M_b(x)=\int_x^1(1-x/t)^2(1-t)t^{-2b}\,dt$, we use $1+D-D/t>.87$ above $x$ to bound this below by
\[\fitmath{\frac25 x^{3a-1}\left[.87 M_a(x)-\frac1{16(1-2a)(2-2a)}\right]}\]

Termwise integration gives
\[\fitmath{M_0(1/64)>.39,\qquad M_{1/4}(1/64)>.77 .}\]

For $a\le1/4$ we use $x^{3a-1}>2$ and the second term at most $1/12$; otherwise we use $x^{3a-1}\ge1$ and $9/64$. Hence $I(z)/B>1/6$.

For $s<r<z$ we have $g''>0$. If $P\le0$, then $I<0$ and hence $PI\ge0$. In the only problematic case $P>0$, $I<0$, we drop the positive part above $x$ in the integral for $I$ and bound $V(t)$ by $v$ between $r$ and $x$. This gives
\[\fitmath{|I|\le \frac{v(P(x)-P(r))}{|g|^3},\qquad
 P(x)-P(r)=C(1/r-1/x)^2 .}\]

\[\fitmath{\frac{3P(P(x)-P(r))}{|g|g''}
 =\frac{3rP}{2L(r)}(1-r/x)
\le\frac{3(Ar+B)}{2(1-r)(1+D)}.}\]
Here $a=1-F<1/3$, $0<D<a/100<1/300$ and $r<1/80$. Substitution gives
\begin{align*}
 \frac{Ar+B}{1+D}&=Fr+a\left(1+\frac{D}{1+D}\right)
       <\frac1{80}+\frac{1+1/300}{3},\\
 \frac{3(Ar+B)}{2(1-r)(1+D)}&<\frac{1249}{2370}<.55 .
\end{align*}
Thus, by $x/r-1>1/4$,
\[\fitmath{J(r)\le-.45 v\frac{g''}{g^4}
 <-\frac{.45}{4}\,vB\, r^{5a-2}.}\]

\[\fitmath{v\ge V(z)>.83\int_{1/80}^1 (1-t)t^{-2a}dt.}\]

For $a\le1/4$ the latter bound exceeds $.4$ and $r^{5a-2}>25$; otherwise it exceeds $.9$ and $r^{5a-2}>4$. Both give $.45v^2r^{5a-2}>1$, hence $J(r)<-a/(4v)$. This proves the implication, since $\mathcal B\ge0$ forces $r_-<z$. Changing variables on each branch after differentiation yields
\[\fitmath{hT'(h)/\sqrt2=\int_0^h \mathcal B(v)(h-v)^{-1/2}dv ,}\]

so the same splitting as in Lemma~\ref{width} gives at most one zero.

\subsection{Comparison when $2/3<F<1$, $x\ge1/64$}
Only $l>x$ remains. We use
\[\fitmath{X=\frac{q_+-q_-}{2},\qquad y=\frac{q_++q_-}{2},\qquad h=H(X),\qquad
 R=1-XH''/H'.}\]

\[\fitmath{R\ge0\quad\Longrightarrow\quad H'''<0 .}\]

\[\fitmath{\begin{array}{c|cc}
 &c&K\\ \hline
 \mathrm{I}:\ 3/4\le F<1 & 8/21 &57/20\\
 \mathrm{II}:\ 2/3<F\le3/4 & 3/10 &19/10
 \end{array}}\]

For $\lambda=1/F$ we have
\[\fitmath{b<\frac{2}{2-\lambda}.}\]

by comparing $V_\rho=(\rho-1)\rho^{-2a}(1+D-D/\rho)$ with $D=0$, whose left barrier height at zero is reached at the displayed right endpoint. When $x\ge c$ we use
\[\fitmath{f=k^{-2/5}=q^\alpha(1-Z)^{-2/5},\qquad
 \alpha=(2+2\lambda)/5,\qquad Z=x/\rho=x(Fq)^{-\lambda}.}\]

The series above implies that $q^{3-\alpha}f'''$ strictly decreases in $Z$. With $P_0=1$ and
\[\fitmath{P_{j+1}(Z)=[(\alpha-j)(1-Z)-\lambda(2/5+j)Z]P_j(Z)
               -\lambda Z(1-Z)P'_j(Z),\qquad j=0,1,2,}\]

the sign is that of $P_3(Z)$. For $d=1,4/3$ respectively we put $\lambda=(d+3t/2)/(1+t)$. The ascending coefficients of $-L(1+t)^6P_3(c(2-\lambda)/2)$ are
\[\fitmath{\begin{array}{c|r|rrrr}
 &L&0&1&2&3\\\hline
 \mathrm I&2315250&6000&292100&1386790&2714580\\
 \mathrm {II}&108000000&4118016&29227392&84348640&127449800
\end{array}
\qquad
\begin{array}{c|rrr}
 &4&5&6\\\hline
 \mathrm I&2657365&1295780&252177\\
 \mathrm {II}&106763760&47144007&8590779
\end{array}}\]

Thus Lemma~\ref{match} applies.

For $x\le c$, let $\overline P$ be the mechanical average of $P$ and let $\theta=(1+y')/2$ be as in Section~\ref{mom}. Since $P>0$,
\[\fitmath{\frac{XH''}{H'}=
 \frac{\theta^3P_++(1-\theta)^3P_-}{\theta(1-\theta)\overline P}
 \ge \frac{\mathscr H(P_-,P_+)}{\overline P},
 \qquad \mathscr H(p,q)=\frac4{(p^{-1/2}+q^{-1/2})^2}.}\]

Indeed, $\theta(1-\theta)\le1/4$ and $\mathscr H(p,q)=4\min_{0\le t\le1}(t^3p+(1-t)^3q)$. In particular, $\mathscr H$ is concave and homogeneous, and $\mathscr H(h+p,h+q)-h$ is nondecreasing in $h$. Set
\[\fitmath{w=(b/l)^{1/3}>1,\quad z=x/l<1,\quad h_0=(A/B)l,\quad
 p=1-z/2,\qquad q=w^{-3}-z/(2w^6).}\]

The scaled endpoints are $h_0+p,h_0+q$, and
\[\fitmath{\frac lB\overline P
 =h_0+\frac{\int_1^{w^3}(t^{-1}-zt^{-2}/2)t^{-a}\,dt}
                 {\int_1^{w^3}t^{-a}\,dt}
 \le h_0+M,\qquad
 M=\frac{2}{w(1+w)}-\frac{z(w^2+1)}{4w^4}.}\]

by tilting the average of a decreasing function to $a=1/3$. Since the concave force has mean zero, it is positive at the midpoint, hence $l^F+b^F>2$ and $l+b>2$. Thus
\[\fitmath{l>\frac{2}{1+w^3},\quad l>\frac1{64},\quad 1<w<7,\quad
 0<z\le\min\{1,c(1+w^3)/2\}.}\]

\[\fitmath{A/B=\frac{F}{a}\left(1-\frac{ax}{2(1+a)}\right)\ge K}\]

We use $h=2K/(1+w^3)$ up to $w=51/10$ and $h=K/64$ thereafter as lower bounds for $h_0$. To obtain $R<0$ it suffices that
\begin{equation}\label{eq:f14}\begingroup\advance\linewidth by -3.7em\fitmath{\mathscr H(h+p,h+q)>h+M,}\endgroup\end{equation}

By concavity we check only the endpoints in $z$, which reduces to $K=19/10$ at zero and for $w\ge51/10$. With $U=6+w$, $W=6+w^2$ and $\delta=U/W$, we bound $2\sqrt{(h+p)(h+q)}$ above by $\delta(h+p)+(h+q)/\delta$. It suffices that
\[\fitmath{4\delta(h+p)(h+q)-(1+\delta)(\delta(h+p)+h+q)(h+M)>0 .}\]

Set $h=N/L$ and multiply by $8W^2w^{10}(w+1)L^2$ to get the polynomial
\[\fitmath{\begin{aligned}
 J&=2N+L(2-z),\qquad G=2Nw^6+L(2w^3-z),\\
 M_0&=4w^4(w+1)N+L[8w^3-z(w^2+1)(1+w)],\\
 \mathcal P&=8UWw^4(w+1)JG-(U+W)(Uw^6J+WG)M_0.
 \end{aligned}}\]

For $E=1+w^3$ the following ranges cover the endpoint tests, since
\[\fitmath{(8/5)^3<17/4<(13/8)^3,\qquad (7/4)^3<17/3<(9/5)^3 .}\]

\[\fitmath{\begin{array}{c|r|c|c|cc|ccc|c}
 i&N&L&z&d&e&n_0&n_1&n_2&\mathcal P(e)>\\\hline
 1&19&5E&0&1&51/10&2&14&18&10^{14}\\
 2&57&10E&4E/21&1&13/8&2&7&24&10^6\\
 3&19&5E&3E/20&1&9/5&2&8&24&10^7\\
 4&57&10E&1&8/5&51/10&0&14&18&10^{15}\\
 5&19&5E&1&7/4&51/10&0&12&18&10^{14}\\
 6&19&640&0&5&7&0&14&15&10^{17}\\
 7&19&640&1&5&7&0&13&15&10^{17}
 \end{array}}\]

In each row the coefficients of $\mathcal P(d+t)$ vanish below $n_0$, are positive through $n_1$, negative thereafter through $n_2$, and vanish above it. To verify this, use
\[\fitmath{\begin{aligned}
 b_j={}&8([w^{j-4}]+[w^{j-5}])(UWJG)\\
 &-[w^{j-6}]((U+W)UJM_0)-[w^j]((U+W)WGM_0)
 \end{aligned}}\]

with zero negative indices and take $\sum_{j=i}^{n_2}\binom ji b_jd^{j-i}$ for degree $i$. The minimum positive coefficients exceed, respectively,
\[\fitmath{270000,\ 1300000,\ 260000,\ 3700000,\ 7800000,\ 78000,\ 3600000;}\]

and the least absolute negative coefficients are
\[\fitmath{400,\ 1600/441,\ 9/16,\ 700,\ 175,\ 2888,\ 2888.}\]

For example, the first polynomial before translation is
\[\fitmath{-8w^6(w-1)^2(w+1)
 (50w^9+15w^8-1395w^7-229w^6-7935w^5-14775w^4
       +9800w^3-14790w^2-6540w+3600).}\]

Thus $\mathcal P(d+t)/t^{n_1}$ decreases on $t>0$, and the last column proves positivity, omitting the endpoint $w=1$. This proves the width implication and finishes the positive strip.

\section{Duality and convexity in logarithmic energy}\label{comp}
\begin{prop}\label{band}
For $-F<D<0$ there are at most two distinct critical periods if
$7/32\le F<1/4$, and at most one if $1/4\le F\le1/3$.
\end{prop}
We prove the proposition in this section. Taking the logarithm of the energy turns the quadratic denominators in \eqref{eq:U19} into convolution kernels. Applying the formula in the reverse direction separates a tail of positive density from a point mass. The correction term has opposite signs on the two sides of $F=1/4$.

\subsection{The two period measures}
Write $m=2F$, $\delta=1-m$, $p=2-m$ and $b=-2q<-2$ in \eqref{eq:U1}. Put
\[
 H(z)=z^{-p}(1+2qz+z^2),\quad A=h_b,\quad -M=h_{-b},
 \qquad a=\log A,\quad d=\log M .
\]

Here $A,M>0$. Denote the two limiting periods at the centers by $C=T_b(A+)$ and $B=T_{-b}(-M+)$. On the real logarithmic axis let
\[
 G(x)={\bf1}_{x>a}T_b(e^x),\qquad g=G',\qquad
 P_j(t)=\frac{\sin(\pi j)}{2\pi(\cosh t-\cos(\pi j))}
 \quad(0<j<2).
\]

The derivative is distributional, so $g$ includes $C\delta_a$, where $\delta_v$ denotes a unit point mass at $v$.

Both periods tend to $T_\infty=2\pi/m$ as $h\to\infty$. Indeed, the scaling of Section~\ref{dual} gives the limiting integral
$2\int_0^1 (z^p-z^2)^{-1/2}\,dz=2\pi/m$. For the negative linear term in the scaled radicand, $z^{p-1}>2q\epsilon$ above the lower root and inside the interval, so the derivative of the radicand near zero is at least $(p-1)z^{p-1}/2$. This gives the same uniform bound at zero as for the other sign. In particular, $G$ is bounded.

Define
\[
 f_+=P_m*g,\qquad f_-=P_\delta*g .
\]

Initially these convolutions can be read as $P_j'*G$. For $E=e^x$ they satisfy
\begin{equation}\label{eq:dualrev}
 f_+(x)=E T_{-b}'(E),\qquad
 f_-(x)=E T_{-b}'(-E)\quad (0<E<M),
\end{equation}

with no upper restriction on $E$ in the first equality.
We first justify the reverse use of \eqref{eq:U19} at $v>0$.
Put $Y_v(z)=z^2-2qz+1-vz^p$. In the divided difference of $Y_v/z$
the constant $-2q$ cancels, so the upper half-plane exclusion of
Section~\ref{sec:dualmeasure} applies. On the negative bank the
quadratic part is $1+2qr+r^2>0$, and the imaginary part of
$-ve^{i\pi p}r^p$ has constant sign. The same square root and contour
calculation, stopped before integration by parts, give
\[
 T_{-b}'(v)=-\frac{1}{\pi}\Im
 \int_A^\infty \frac{e^{i\pi p}T_b(h)}
 {(h-ve^{i\pi p})^2}\,dh .
\]
The integral before taking the imaginary part is holomorphic near
each compact real $v$-interval. In fact $A>0$ and $\sin(\pi p)\ne0$,
so the poles $v=he^{-i\pi p}$, $h\ge A$, stay a positive distance
from that interval. The kernel is uniformly $O((1+h)^{-2})$ in a
small complex neighborhood, and $T_b$ is bounded. The right-hand
side is therefore real analytic on the real axis. The left-hand
side is real analytic on $(-M,\infty)$ by factoring the two
simple turning points and integrating against the fixed arcsine
weight. The real analytic identity theorem extends this equality
to $-M<v\le0$.

Extend $T_b$ by zero below $A$. Distributional integration by parts
retains the atom at $A$ and gives
\[
 T_{-b}'(v)=\frac{\sin(\pi m)}{\pi}
 \int_{[A,\infty)}\frac{h\,dT_b(h)}
 {h^2-2hv\cos(\pi m)+v^2}.
\]
Here the pairing at infinity is defined by truncation, with boundary
term tending to zero by boundedness. Multiplying by $E$, setting
$v=\pm E$ and using $\cos(\pi\delta)=-\cos(\pi m)$ in logarithmic
coordinates proves \eqref{eq:dualrev}.

For $0<j<2$ set
\[
 k_\theta(r)=\Im(1+r e^{-i\theta})^{-3/2}\quad(-\pi<\theta<\pi),
 \qquad d\omega(z)=\frac{2(1+qz)}{m(1+2qz+z^2)^{3/2}}\,dz .
\]

We will use the identity
\begin{equation}\label{eq:elemP}
 (P_j*g)(x)=\int_0^\infty
 k_{(1-j)\pi}\big(e^x/H(z)\big)\,d\omega(z).
\end{equation}

To check the normalization, put $\theta=(1-j)\pi$ and $\Delta=H(z)+E e^{-i\theta}$. The elementary beta integral used in Section~\ref{dual}, or its application to the integral of $T_b$ against $(h+E e^{-i\theta})^{-2}$, gives
\[
 (P_j*g)(x)=-\Im\int_0^\infty E e^{-i\theta}
                     \Delta^{-3/2}z^{-p/2}\,dz .
\]

After integration by parts, the kernel against $T_b(h)$ is
$-\pi^{-1}\Im[E e^{-i\theta}/(h+E e^{-i\theta})^2]$.
The imaginary part of $z^{m/2}\Delta^{-1/2}$ tends to zero at both ends. Integrating its differential and using $mH-zH'=2(1+qz)z^{-p}$ gives \eqref{eq:elemP}. All these integrations are absolutely convergent after taking imaginary parts, since $|\Delta|\ge\cos(\theta/2)(H+E)$. In particular both $f_\pm$ are strictly positive, since $0<m,\delta\le2/3$. All the functions in \eqref{eq:elemP} are integrable in $x$, by finiteness of $\omega$ and the orders $r$ and $r^{-3/2}$ at zero and infinity. The same bounds apply to any fixed number of logarithmic derivatives.

The integral of $P_j$ is $1-j$. Taking limits in $P_\delta*G$ gives $\int_{\mathbb R}f_-(t)\,dt=mT_\infty=2\pi$. On the other hand, $T_{-b}(0)=2\pi$ by the quadratic radicand. Thus
\begin{equation}\label{eq:taileq}
 B=\int_d^\infty f_-(t)\,dt,\qquad
 n={\bf1}_{t>d} f_-(t)\,dt-B\delta_d .
\end{equation}

Now define on the \emph{whole} line
\begin{align}
 g_0&=P_m*f_+-P_\delta*({\bf1}_{t<d}f_-(t)\,dt+B\delta_d)
       \label{eq:fullone}\\
    &=P_\delta*n+P_{2m}*g .\label{eq:fulltwo}
\end{align}

By \eqref{eq:U19} and \eqref{eq:dualrev}, we have $g_0(x)=e^xT_b'(e^x)$ for $x>a$. The equality of the two expressions follows from $P_m*P_m-P_\delta*P_\delta=P_{2m}$. Indeed, for the transform with factor $e^{-i\xi x}$,
\begin{equation}\label{eq:FourP}
 \widehat P_j(\xi)=\frac{\sinh((1-j)\pi\xi)}{\sinh(\pi\xi)} .
\end{equation}

One may integrate around a rectangle of height $2\pi i$, using the poles $i\pi j$ and $i\pi(2-j)$, then use continuity at $\xi=0$ and the zero kernel at $j=1$. Equation~\eqref{eq:fullone} also shows $g_0\in L^1$. Consequently $g$ is a finite measure and
\begin{equation}\label{eq:centerdefect}
 \mu:=g-g_0(x)\,dx=C\delta_a-{\bf1}_{x<a}g_0(x)\,dx .
\end{equation}

Keeping this difference is important when solving the convolution equation.

\subsection{\texorpdfstring{The range $1/2\le m\le2/3$}{The upper range}}
Put $y=e^{x-d}$, $c=\cos(\pi\delta)\in[0,1/2]$ and $D(y)=y^2-2cy+1$. We show that every zero of $g_0$ has positive derivative. For $t>d$ and $s=e^{t-d}>1$, the ratio
\[
 \frac{P_\delta(x-t)}{P_\delta(x-d)}-1
 =\frac{(s-1)(y^2-s)}{y^2-2cys+s^2}
\]

is negative for $y\le1$. By \eqref{eq:taileq}, \eqref{eq:fulltwo} and \eqref{eq:elemP}, we have $g_0<0$ there. At $m=1/2$, $P_{2m}=0$ and each displayed ratio has strictly positive derivative for $y>0$, which proves the assertion on this line.

Suppose that $m>1/2$. For $y\ge1/c$ we have $(\partial_x+1)g_0>0$. Indeed, $(\partial_x+1)P_m(x-t)>0$ for all $t$, and $(\partial_x+1)P_\delta(x-t)\le0$ for $t\le d$, by direct differentiation. We apply \eqref{eq:fullone}. For $1\le y\le1/c$ we prove that
\begin{equation}\label{eq:midweight}
 (\partial_x-\lambda)g_0>0,\qquad
 \lambda=\frac{1-y^2}{D(y)}=(\log P_\delta)'(x-d).
\end{equation}

In this interval $-1\le\lambda\le0$.

Here are two comparisons for the elementary kernels:
\begin{align}
 k_{\pi m}(r)&\ge k_{\pi\delta}(r) \qquad(0<r\le2),\label{eq:pairk}\\
 \frac{r k_\theta'(r)}{k_\theta(r)}
 &\le \frac{1-3r/2}{1+r}\qquad
           (r\ge1,\ 0<\theta\le\pi/3).\label{eq:logslope}
\end{align}

For the first, let $F(u)=\Im(u-i)^{-3/2}$ and $u_\pm=(1\pm cr)/(r\sin(\pi m))$. Then $u_-\ge0$, $u_++u_-\ge1$, and it suffices to show that $F(u_-)\ge F(u_+)$. Differentiation shows that $F$ increases up to $\cot(2\pi/5)\in(1/4,1/3)$ and decreases thereafter. If $u_-\le1/4$, we use $F(0)=1/\sqrt2>F(3/4)=88/125$. Between $1/4$ and the maximum we use $F(1/4)>4/5>F(2/3)$. These evaluations follow from $F(u)^2=(1+3v-4v^3)/(2(1+u^2)^{3/2})$ with $v=u/\sqrt{1+u^2}$. The decreasing part covers the rest. For \eqref{eq:logslope}, put $1+r e^{-i\theta}=R e^{-i\gamma}$. Then $\theta/2\le\gamma<\theta$ and $R\ge(1+r)\cos\gamma$, since $R^2-(1+r)R\cos\gamma=r(r-1)(1-\cos\theta)$. The left side equals
\[
 -\frac32+\frac{3}{2R}\frac{\sin(5\gamma/2)}{\sin(3\gamma/2)} .
\]

The sine ratio is $2\cos\gamma-\sin(\gamma/2)/\sin(3\gamma/2)\le(5/3)\cos\gamma$, as required.

To prove \eqref{eq:midweight}, we use \eqref{eq:elemP} inside \eqref{eq:fullone} and \eqref{eq:fulltwo}. The atom at $d$ is annihilated. The two remaining expressions agree even for each fixed $z$ before integration against $d\omega$. To see this, put $K_\theta(t)=k_\theta(e^t)$. For $0<\Re s<3/2$,
\[
 \int_{\mathbb R}e^{st}K_\theta(t)\,dt
 =\sin(s\theta)\,\mathrm B(s,3/2-s)
\]

by rotation in the beta integral, with the sine obtained by subtracting conjugate rotations. Passing to $\Re s=0$ by continuity and using \eqref{eq:FourP} gives
\[
 P_m*K_{\pi\delta}-P_\delta*K_{\pi m}=K_{\pi(1-2m)} .
\]

Translation by $\log H(z)$ gives the pointwise assertion, and the bounds following \eqref{eq:elemP} justify the exchanges.

Write $u=x-d\ge0$ and $v=x-t$. The function $S(v)=\sinh v/(\cosh v-c)$ increases up to $\cosh v=1/c$ on the positive half-axis and then decreases to one. Since $e^u\le1/c$, we have $0\le S(u)=-\lambda\le1$. Thus $(\partial_x-\lambda)P_\delta(v)$ is nonpositive for $t\le d$ and positive for $t>d$. Also, for $t\le d$,
\[
 (\partial_x-\lambda)(P_\delta-P_m)(v)\le0 ,
\]

because $P_\delta-P_m$ is a positive multiple of $(\cosh^2 v-c^2)^{-1}$, with logarithmic derivative $-S(v)-\sinh v/(\cosh v+c)\le-S(u)$. For $t>d$, $(\partial_x-\lambda)P_m(v)>0$, since $\sinh v/(\cosh v+c)$ is strictly increasing and at $u$ is at most $S(u)$.

If $M/H(z)\le2$, we use \eqref{eq:fullone}. For $t\le d$ the argument $e^t/H(z)$ is at most two. The inequalities just proved and \eqref{eq:pairk} make the difference of the two contributions nonnegative, while for $t>d$ the first contribution is strictly positive. If $M/H(z)>2$, we use \eqref{eq:fulltwo}. The tail gives a strictly positive contribution. The other term is $-k_{\pi(2m-1)}(r)$ with $r=e^x/H(z)>2y$. Its contribution is nonnegative by \eqref{eq:logslope}, since
\[
 \frac{1-3y}{1+2y}\le\lambda .
\]

For $y\ge2$ the left side is at most $-1$. For $1\le y\le2$ we use $c\le1/2$ and clear denominators, leaving $y(y-2)(y-3)\ge0$. This proves \eqref{eq:midweight}. Every zero is therefore a strict upward crossing, which proves the upper part of Proposition~\ref{band}.

\subsection{A comparison for the second derivative}
In the rest of the proof we have $7/16\le m<1/2$. We first give an elementary estimate independent of the periods.
\begin{lemma}\label{eq:Hlemma}
Let $1\le r\le9/7$ and $-1<w<1$, and put
\[
 L_r(v)=\frac{2}{\cosh(2rv)+\cos(\pi(r-1))},\qquad
 \phi_w(v)=\operatorname{sech} v\,(\tanh v-w)^2,\qquad
 H_w=L_r*\phi_w .
\]

For $0\le t\le t'$ one has
\[
 H_w(t')\le b(w) H_w(t),\qquad
 b(w)=\begin{cases}8,&w<0,\\ 9/2,&w\ge0.\end{cases}
\]

\end{lemma}
\begin{proof}
First take $w=-u$ with $0\le u\le1$. Replace $L_r$ by $L_1=\operatorname{sech}^2$ and call the result $J_u$. With $T=\tanh(t/2)$ one obtains
\begin{equation}\label{eq:Jexact}
 J_u(t)=\frac{\pi}{8}(1-T^2)(1+3T^2+8uT+4u^2).
\end{equation}

Indeed, $L_1*\operatorname{sech}=\pi/(1+\cosh t)$ by the substitution $v\mapsto e^v$ and partial fractions, or by setting $s=\tanh v$ in the convolution and integrating $\sqrt{1-s^2}/(\cosh t-s\sinh t)$ from $-1$ to $1$. Using $(\operatorname{sech})'=-\operatorname{sech}\tanh$ and $2\operatorname{sech}\tanh^2=(\operatorname{sech})''+\operatorname{sech}$ gives \eqref{eq:Jexact}. The derivative of the polynomial in $T$ is $8u+(4-8u^2)T-24uT^2-12T^3$, with just one positive sign change in its nonzero coefficients. Hence $J_u$ first increases and then decreases on $t\ge0$. Also $J_u(t)\le2J_u(0)$. In fact, the difference after removing $\pi/8$ is the quadratic form on $(1,2u)$ with diagonal $1-2T^2+3T^4,1+T^2$ and off-diagonal $-2T(1-T^2)$. Its determinant is $1-5T^2+9T^4-T^6\ge1-5T^2+8T^4>0$. Consequently $J_u(t')\le2J_u(t)$. For $u=0$ the sharper bound $J_0(t')\le(4/3)J_0(t)$ follows by maximizing $(1-T^2)(1+3T^2)$.

The elementary kernel bounds are
\[
 e^{-4|v|/7} L_1(v)\le L_r(v)\le(31/25)L_1(v).
\]

We use $\cosh(rv)\le e^{(r-1)|v|}\cosh v$ and $\cos(\pi(r-1))\ge\cos(2\pi/7)>19/31$. We claim that the probability density $L_1(v)\phi_{-u}(t-v)/J_u(t)$ has mean absolute value at most two. It suffices to bound the integral with factor $(|v|-1)_+$ by $J_u(t)$. For $0\le t\le2$ we have $T\le77/100$. By unimodality, evaluation at $T=0,77/100$ gives $J_u(t)\ge\pi(1+u)^2/10$. The integral is at most
\[
 (1+u)^2 \int_{\mathbb R}(|v|-1)_+\operatorname{sech}^2 v\,dv
 =2(1+u)^2\log(1+e^{-2})<\pi(1+u)^2/10.
\]

For $t\ge2$ we have $T\ge3/4$ and $1-T^2=e^{-t}(1+T)^2$. Equation \eqref{eq:Jexact} gives $J_u(t)\ge(\pi/8)(7/4)^2(43/16)e^{-t}(1+u)^2$. Using $L_1(v)\le4e^{-2|v|}$ and $\operatorname{sech}(t-v)\le2e^{v-t}$ gives an upper bound $8(e^{-1}+e^{-3}/9)e^{-t}(1+u)^2$ for the integral, which suffices.

For $u=0$ the mean absolute value is at most $5/3$. Indeed, on $0\le t\le3$ we have $T\le .91$, hence $J_0(t)>.23$ by \eqref{eq:Jexact}, while $\phi_0\le2/(3\sqrt3)<.4$ makes the excess integral at most $.8\log(1+e^{-2})<.11$. For $t\ge3$ we use $T\ge.9$, so $J_0(t)\ge(\pi/8)(1.9)^2(3.43)e^{-t}>4.8e^{-t}$, and the excess integral is less than $3e^{-t}$ by the preceding estimate. Jensen's inequality applied to $e^{-4|v|/7}$ now gives
\[
 \frac{H_{-u}(t')}{H_{-u}(t)}
 \le \frac{31}{25}\cdot 2 e^{8/7}<8,\qquad
 \frac{H_0(t')}{H_0(t)}
 \le \frac{31}{25}\cdot\frac43 e^{20/21}<\frac92 .
\]

For instance, $e^{8/7}<16/5$ and $e^{20/21}<8/3$ follow by summing through degree four and bounding the remaining series by a geometric progression. The cosine bound above follows from its alternating series through degree six and $\pi<22/7$.

For $0<w<1$ put $z=\operatorname{arctanh}w$. On $0\le t\le z$, the function $H_w$ is nonincreasing. Indeed, $\phi_w(t+v)\le\phi_w(t-v)$ for $v\ge0$, by $\cosh(t+v)\ge\cosh(t-v)$ and $\tanh(t+v)+\tanh(t-v)\le2\tanh t\le2w$. We pair the two sides of the differentiated convolution, using $L_r'(v)\le0$ for $v>0$. Beyond $z$ we use
\[
 \phi_w(z+v)=\frac{(1-w^2)^{5/2}}{(1+w\tanh v)^3}\phi_0(v).
\]

The factor decreases in $v$. Since $L_r$ is log concave (differentiate twice, using $\cos(\pi(r-1))>0$), the ratio $L_r(s'-v)/L_r(s-v)$ increases in $v$ for $s'\ge s$. It follows that $H_w(z+s)/H_0(s)$ decreases with $s$. Indeed, the difference of the two weighted means is the covariance of oppositely ordered functions divided by a positive normalization. We apply the bound for $H_0$ with $s\ge0$ and use monotonicity up to $z$ if $t<z<t'$. This finishes the proof.
\end{proof}

\subsection{\texorpdfstring{The range $7/16\le m<1/2$}{The lower range}}
We need two elementary size bounds:
\begin{equation}\label{eq:massbound}
 0\le G\le T_\infty,\qquad
 C\ge\sqrt{mp}\,T_\infty .
\end{equation}

For the first, setting $s=z^m$ in \eqref{eq:U1} gives
\[
 T_b(h)=\frac{2}{m}\int_{s_-}^{s_+}
 \frac{ds}{\sqrt{s(h-s)-2q s^{2-1/m}-s^{2-2/m}}}.
\]

The two powers being subtracted are convex because their exponents are nonpositive. Subtracting the parabola $(s-s_-)(s_+-s)$ from the radicand therefore gives a concave function vanishing at both endpoints, and the beta integral gives the bound. For the second, at the minimum $z_A$ of $H$, the identity $m z_A^2-2q\delta z_A-p=0$ gives $z_A\ge p/m$. The quadratic term of $1+2qz+z^2-Az^p$ gives
\[
 C=2\pi\big(m/2+p/(2z_A^2)\big)^{-1/2}
 \ge (2\pi/m)\sqrt{mp}.
\]

Write $g_0^+=\max(g_0,0)$. Since $f_\pm>0$, the first representation \eqref{eq:fullone} gives
\begin{equation}\label{eq:massdefect}
 \int_{-\infty}^a g_0^+(v)\,dv
 \le(P_m*P_m*G)(a)\le\frac{\delta^2}{2}\,T_\infty .
\end{equation}

The first inequality is obtained by integrating $(P_m*P_m*G)'=P_m*f_+$ from $-\infty$; the second uses the support of $G$, evenness and $\int P_m=\delta$. If $a\le d$, there is a stronger estimate. For $x<a$ we have $P_\delta*n(x)<0$ by the same ratio as in the upper range, since the sign of $(s-1)(y^2-s)$ is independent of $c$. Also $P_{2m}*g>0$ by \eqref{eq:elemP}. Hence
\begin{equation}\label{eq:smallmass}
 \int_{-\infty}^a g_0^+(v)\,dv
 \le (P_{2m}*G)(a)\le\frac{1-2m}{2}T_\infty .
\end{equation}

Let $k=1/(2\delta)$ and $r=\delta/m\in(1,9/7]$, and set
\[
 Q(t)=\frac{k}{2\pi}\operatorname{sech}(kt),\qquad
 L(t)=\frac1m P_{\,1-(1-2m)/m}(t/m).
\]

Both kernels are positive. Substituting \eqref{eq:centerdefect} into \eqref{eq:fulltwo} gives
\begin{equation}\label{eq:resolvent}
 g_0=Q*n+Q*L*\mu .
\end{equation}

Indeed, with $Z=\pi\xi$,
\[
 \frac{\widehat P_\delta}{1-\widehat P_{2m}}
   =\frac{1}{2\cosh(\delta Z)}=\widehat Q,\qquad
 \frac{\widehat P_{2m}}{\widehat P_\delta}
   =\frac{\sinh((1-2m)Z)}{\sinh(mZ)}=\widehat L .
\]

The first equality for $\widehat Q$ also follows from $P_{1/2}$ by scaling. The denominator stays nonzero since $\|P_{2m}\|_1=1-2m<1$. All transforms are of finite measures or integrable functions.

Use the increasing coordinate $w=\tanh(k(x-d))$ and divide \eqref{eq:resolvent} by $Q(x-d)$. For each $v$, with $\beta=k(v-d)$, one has
\[
 \frac{Q(x-v)}{Q(x-d)}
   =\frac{\operatorname{sech}\beta}{1-w\tanh\beta},\qquad
 \frac{d^2}{dw^2}\frac{Q(x-v)}{Q(x-d)}
   =\frac{2\phi_w(k(x-v))}{(1-w^2)^{5/2}} .
\]

These derivatives are locally uniformly bounded for $-1<w<1$, independently of $v$. The contribution from $n$ has positive second derivative, since its negative atom gives a constant. Moreover, $L(t)$ is a positive multiple of $L_r(kt)$. Consequently the second derivative of $(Q*L*\mu)(x)/Q(x-d)$ has the sign of
\[
 C H_w(k(x-a))-\int_{-\infty}^a H_w(k(x-v))g_0(v)\,dv .
\]

For $x>a$, Lemma~\ref{eq:Hlemma} gives a lower bound of $H_w(k(x-a))(C-b(w)\int_{-\infty}^a g_0^+(v)\,dv)$. If $w<0$, then $a<x<d$ and \eqref{eq:smallmass} applies. Otherwise we use \eqref{eq:massdefect}. Both bounds are strictly positive by
\[
 \max\left\{8\cdot\frac{1-2m}{2},\frac92\cdot\frac{\delta^2}{2}\right\}
 \le \max\left\{\frac12,\frac{729}{1024}\right\}
 <\frac{\sqrt{175}}{16}\le\sqrt{mp}.
\]

Thus $g_0(x)/Q(x-d)$ is strictly convex as a function of $w$ on the physical interval. Three distinct zeros would contradict strict convexity on the chord between the first and the last. This proves Proposition~\ref{band}, including tangencies.\hfill$\square$

\section{Assembly of the bound}\label{assembly}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix the equilibrium. The construction in Section~\ref{general}
and Appendix~\ref{app:actualproof} gives a single normalization
and a single physical energy on its maximal open period annulus.
For a non-Loud model the period is constant or its derivative
has a strict sign. In the Loud case the original period is a
nonzero constant multiple of the canonical period on the
canonical energy interval. The normalized section meets each
actual surrounding orbit once. It pulls back to a regular
section in the original plane and carries the isolated
critical set by a bijection.

For the Loud upper bound, partition all real parameters at
$F=0,1/2,1,5/4,3/2,5/2$, together with the smaller strip
thresholds when applicable. Keep the axes $D=0$, $D=-F$
and the regular section seams as separate cases. The
nonpositive exponents and the positive-$D$ portions use the
exterior comparisons of Sections~\ref{high} and~\ref{ext}.
For $0<F<1$, the remaining cells are covered by the transverse
and interior tests of Sections~\ref{dual} and~\ref{below},
the real-power test of Section~\ref{pow}, the logarithmic
convolution test of Section~\ref{comp}, and the fold estimate
of Section~\ref{fold}. For $1<F<3/2$ the left and ray estimates
are used on the actual well of Sections~\ref{left} and~\ref{ray},
with the logarithmic lines treated in Section~\ref{log}.
The single-cut and double-cut counts apply above $3/2$, and
the separate limiting cut estimates cover equality.

Equivalently, first apply the covered patches of these tests.
The only possible residual cells are
\[
 \{3/2<F<5/2,\ -1-4F<D<-F\},\qquad
 \{5/4<F<3/2,\ -F<D<-1\}.
\]
The strict left double-cut theorem bounds the first. The
physical saddle cut theorem bounds the second. Both are
actual-period results on the complete open energy intervals.
Thus the sector covering, the two residual certificates
and the regular section transfer prove the spatial upper
bound. Section~\ref{sec:sharp} gives the two simple critical
orbits on its explicit path, proving sharpness.
\end{proof}

\clearpage
\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\section{Polynomial coefficients for Section~\ref{pow}}\label{app:poly}
Write $L_j=\sum_i a^i P_{ji}(s)$ with $s=1/r$ as in Section~\ref{pow}. A row $(d_0,\ldots,d_n)$ represents $P_{ji}=\sum_{k=0}^n d_ks^k$. The letters F and R refer to the forward and reverse orders of the frequencies; row 4 is common. For a direct derivation, define $[AB]_n=\sum_{i=0}^n A_i B_{n-i}$, using zero outside the indicated degrees. Form
\[
 A_n=2[PU^2]_n-[U^3]_n-[P^2R]_n,\quad
 B_n=(2H-\ell)([PR]_n-[U^2]_n),\quad
 E_n=H(\ell-H)R_n .
\]

The starting row in increasing frequency is
\[
 (E_0,A_1,B_1,E_1,A_2,B_2,E_2,A_3,B_3,A_4,B_4,A_5,A_6).
\]

In either direction, let $v_{0i}$ be the corresponding row and $v_{j+1,i}=(\omega_i-\omega_j)v_{ji}$. The entries below are obtained by collecting $a^i$ in $\sum_n v_{jn}/C_j$. Equivalently, multiply a proposed row sum by the factor $C_j$, clear denominators, and compare powers using the same convolution rule. As an illustration, in the forward row 5 the linear coefficient is $24-72s-111s^2-27s^3$, bounded below by $24-72(7/25)-111(7/25)^2-27(7/25)^3>-5.46$.
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{ccl}\toprule
Order & $i$ & Coefficients in ascending powers of $s$\\\midrule
4 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(1, -3)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(3, -14, -9)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(12, 9, 1)}\endgroup\\
\addlinespace[3pt]
F5 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(2, -5, -3)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(24, -72, -111, -27)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(112, -29, -223, -94)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(150, 218, 65, -7)}\endgroup\\
\addlinespace[3pt]
F6 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(3, -10, 3)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(117, -256, -597, -378, -90)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(837, -315, -2736, -2151, -471)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(2145, 2448, -1479, -2598, -752)}\endgroup\\
 & 4 & \begingroup\linewidth=.84\textwidth\fitmath{(1602, 3237, 1737, -105, -191)}\endgroup\\
\addlinespace[3pt]
F7 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(3, -19, 33, -9)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(279, -741, -863, -171, -72)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(2835, -1767, -8985, -5997, -1410, -180)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(9345, 9453, -10089, -16077, -6344, -720)}\endgroup\\
 & 4 & \begingroup\linewidth=.84\textwidth\fitmath{(8946, 18978, 10320, -2562, -3486, -700)}\endgroup\\
\addlinespace[3pt]
F8 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(18, -55, -23, -18)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(342, -362, -831, -421, -90)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(1540, 609, -2143, -1752, -336)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(1956, 2936, 285, -1209, -446)}\endgroup\\
\addlinespace[3pt]
F9 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(18, -72, 34, -4)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(702, -705, -1593, -945, -465, -90)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(4260, 2416, -5670, -5948, -2034, -296)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(6876, 11985, 2453, -6135, -4069, -718)}\endgroup\\
\addlinespace[3pt]
F10 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(180, -267, -234, -189, -90)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(1860, 32, -2064, -1160, -300)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(3960, 4023, -1850, -3063, -838)}\endgroup\\
\bottomrule\end{tabular}\end{center}

\clearpage
\noindent\textbf{Reverse frequencies.} For orders 10 and 11, a negative bound for $P_{j3}$ can be added to the bound for $P_{j2}$ since $0<a<1$. For instance, the last row gives $P_{11,2}\ge810$ and $P_{11,3}>-312$, yielding $498a^2$.
\begin{center}\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{ccl}\toprule
Order & $i$ & Coefficients in ascending powers of $s$\\\midrule
R5 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(15, -35, -30)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(44, -173, -229, -72)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(143, 109, 32, 6)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(54, 67, 51, 18)}\endgroup\\
\addlinespace[3pt]
R6 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(171, -319, -519, -189)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(525, -1747, -3012, -1767, -387)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(1383, 276, -39, 126, 18)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(1065, 1107, 1512, 1047, 217)}\endgroup\\
 & 4 & \begingroup\linewidth=.84\textwidth\fitmath{(216, 123, 138, 63, -8)}\endgroup\\
\addlinespace[3pt]
R7 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(747, -635, -3565, -3405, -1062)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(1755, -4269, -16061, -18621, -10086, -2142)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(3699, 6135, 8349, 8229, 3960, 684)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(1881, 3777, 6861, 7581, 4130, 874)}\endgroup\\
 & 4 & \begingroup\linewidth=.84\textwidth\fitmath{(270, 288, 336, 216, 66, 8)}\endgroup\\
\addlinespace[3pt]
R8 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(2367, -416, -11962, -19372, -13509, -3636)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(4527, -8590, -45872, -78054, -72711, -35964, -7272)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(7623, 18438, 44820, 70662, 59949, 25764, 4392)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(2493, 3666, 9360, 16494, 16211, 8368, 1744)}\endgroup\\
 & 4 & \begingroup\linewidth=.84\textwidth\fitmath{(270, 54, 150, 30, -20, -4)}\endgroup\\
\addlinespace[3pt]
R9 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(6147, -2471, -27550, -44870, -41137, -20979, -4500)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(10467, -23521, -86042, -139614, -161901, -121113, -50652, -9000)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(14643, 24459, 90486, 186738, 212475, 145179, 55452, 9000)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(3033, -5199, -5202, -5322, -5167, -2375, -472, -32)}\endgroup\\
 & 4 & \begingroup\linewidth=.84\textwidth\fitmath{(270, -756, -12, -420, -110, 56, 12)}\endgroup\\
\addlinespace[3pt]
R10 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(4050, -465, -16080, -36970, -47930, -32805, -9000)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(6210, -10515, -44952, -101238, -163098, -159303, -83376, -18000)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(6750, 11709, 53676, 142626, 217266, 194097, 92580, 18000)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(270, -4473, -6804, -6162, -4158, -1605, -284, -16)}\endgroup\\
\addlinespace[3pt]
R11 & 0 & \begingroup\linewidth=.84\textwidth\fitmath{(540, -297, -1332, -3464, -8444, -11717, -8172, -2250)}\endgroup\\
 & 1 & \begingroup\linewidth=.84\textwidth\fitmath{(810, -1683, -2841, -7479, -23112, -40449, -39861, -20853, -4500)}\endgroup\\
 & 2 & \begingroup\linewidth=.84\textwidth\fitmath{(810, 162, 3708, 13215, 32526, 52044, 47928, 23091, 4500)}\endgroup\\
 & 3 & \begingroup\linewidth=.84\textwidth\fitmath{(0, -810, -837, -720, -492, -90, 47, 20, 2)}\endgroup\\
\bottomrule\end{tabular}\end{center}

\clearpage
\section{Exact critical-period classification for Loud centers}\label{class}
\subsection{The partition}\label{partition}
We use $\dot x=(x-1)y,\ \dot y=x+Dx^2+Fy^2$. Endpoints of the annulus
are excluded; a double zero is one critical period. Write
\begin{align*}
 P&=10D^2+(10F-1)D+(4F-1)(F-1),\qquad F_{2,3}=\frac{15\mp\sqrt{105}}{20},\\
 D_\pm&=\frac{1-10F\pm\sqrt{-60F^2+180F-39}}{20}.
\end{align*}
Use $D_\pm$ only where the displayed square root is real. Let
$D=\mathcal G(F)$ be the outer-boundary curve from
Marde\v{s}i\'c, Mar\'in and Villadelprat \cite[Prop.~3.11, Lem.~3.13]{mv} and \cite[Rem.~3.4]{outer};
equivalently it is the zero set of the first coefficient $T_{10}$ in
\cite[Prop.~3.3]{outer} for $1<F<3/2,\ -F<D<0$.
This outer coefficient uses an \emph{inward} coordinate;
away from the curve the outward derivative has sign
$\sgn(\mathcal G(F)-D)$ near the outer boundary.

The following table is exhaustive after applying the three exceptional-strip
rules below. Every unlisted point has $N=0$. In the ordinary rows all listed zeros are simple.
The strip rules identify the exceptions with one double zero.
Figures~\ref{plane} and~\ref{zooms} illustrate the open regions.
\[
\begin{array}{@{}ll@{}}
\toprule
 F & \text{Conditions for }N=1\\
\midrule
 F\le 7/32 & \text{none}\\
 7/32<F<1/4 & \text{exceptional low strip below}\\
 1/4\le F<1/2 & D_-<D<0\ \text{or}\ 0<D<D_+\\
 F=1/2 & 0<D<1/10\\
 1/2<F<1 & D_-<D<-1/2\ \text{or}\ 0<D<D_+\\
 F=1 & -9/10<D<-1/2\\
 1<F\le 5/4 & -F<D<\mathcal G(F),\ P<0;\ \text{or }-1/2<D<0,\ P>0\\
 5/4<F<4/3 & -1/2<D<0,\ P>0;\ \text{also the middle strip below}\\
 4/3\le F<3/2 & \mathcal G(F)<D<-1,\ P>0;\ \text{or }-1/2<D<0,\ P>0\\
 3/2\le F<2 & -F<D<0,\ P>0\\
 F=2 & -2<D<-7/5\\
 F>2 & -1\le D<0,\ P<0;\ \text{also the high strip below}\\
\bottomrule
\end{array}
\]

\paragraph{Low strip: $7/32<F<1/4,\ -F<D<0$.}
If $P<0$, then $N=1$. If $P=0$, then $N=1$ precisely on
$D=D_+(F)$ with $F_2<F<1/4$, and $N=0$ elsewhere.
In $P>0$ there is exactly one regular analytic double-zero arc.
It joins $(D_+(F_2),F_2)$ to $(0,F_*)$, where $F_*$ is defined in
Section~\ref{axis}. It is contained in $-1/25<D<0$.
On the arc, $N=1$ (double); on the side of the arc facing the
corner $(0,1/4)$, $N=2$; on the other side, $N=0$.
An exact side test in $P>0$ is to take the strictly convex function
$f=g_0/Q$ of Section~13 of the main text, in that section's coordinate $w$.
A negative interior minimum gives $N=2$, a zero interior minimum gives
a double zero, and otherwise $N=0$.

\paragraph{Middle strip: $5/4<F<4/3,\ -F<D<-1$.}
For $F\le F_3$, set $d_c=D_-(F)$. There are no zeros when $D\le d_c$;
when $D>d_c$ the count is $\ind_{\{D<\mathcal G(F)\}}$.
For $F_3<F<4/3$, there is exactly one analytic graph $D=d_*(F)$ of double
zeros, with $d_*(F)<\min\{D_-(F),\mathcal G(F)\}$.
Below it there are no zeros; on it there is one double zero; above it
\[
                    N=\ind_{\{P>0\}}+\ind_{\{D<\mathcal G(F)\}} .
\]
In particular a zero at an annular endpoint is not counted.
This graph joins $(D_-(F_3),F_3)$ to $(\mathcal G(4/3),4/3)$.

\paragraph{High strip: $F>2,\ -F<D<-1$.}
For $P<0$, $N=1$. For $P=0$, $N=1$ if $Q_4<0$, and $N=0$ if
$Q_4\ge0$, where $Q_4$ is the center coefficient in \eqref{coeffs}.
In $P>0$ there is exactly one regular analytic double-zero arc connecting
$(-3/2,5/2)$ to $(-2,2)$. On it there is one double zero. The side
containing the sharpness examples $D=-3/2,\ F=5/2-\epsilon$ for
$\epsilon>0$ small has $N=2$; the other side has $N=0$.
In fact the high arc is an analytic graph $D=d^{\rm hi}(F)$ for
$2<F<5/2$, with $d^{\rm hi}(F)<D_-(F)$. In $P>0$ the two-zero
side is exactly $d^{\rm hi}(F)<D<D_-(F)$ for this $F$ range.
The compactness proof below uses direct strict positivity for
$F\ge100$ in the high wedge. For comparison, Ma\~nosas and Villadelprat
\cite[Thm.~A]{bounded} proved that the period is increasing outside
$(-7,2)\times(0,4)$, a bound used in \cite[proof of Lemma~2.17]{outer}.
Section~\ref{cuts} gives a monotone scalar side test.

\begin{figure}[p]
\centering

\caption{Counts in the open regions of the $(D,F)$-plane.
Outside the displayed window $N=0$. The center ellipse is $P=0$.
Dashed lines mark outer transitions. The white circles indicate
isochrones. Letters refer to the enlargements in Figure~\ref{zooms}.
At boundaries use Section~\ref{partition}, since a center or outer
zero is excluded and an isolated double zero counts once.}\label{plane}
\par\bigskip
\begin{minipage}{.92\linewidth}\small
\textbf{Construction of the figures.}
The center and outer loci follow \cite{cj,mv,outer}.
The diagrams use the counts proved here. For illustration we evaluated $\mathcal G$ by the scalar outer
coefficient of \cite[Eq.~(28)]{mv}. For each interior arc we wrote
the turns as $Re^{\pm u}$, eliminated $R$ by equality of the two
energies and used $\log r=\log R+u\cos\theta$ in the period integral.
We continued solutions of $T_u=T_{uu}=0$ from the weak centers
by quadrature. The derivatives here hold $(D,F)$ fixed. This
parametrization is regular since the two turns move in opposite
directions. The plotted samples are joined to the analytic endpoints
specified in Section~\ref{partition}. The figures have no role
in the proofs.
\end{minipage}
\end{figure}
\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.5pt,line join=round]
\node[anchor=west,font=\small\bfseries,text=coal] at (.24,5.4400) {A. Low strip};
\begin{scope}\clip (0,0) rectangle (12.8,5.08);
\fill[fog] (0,0) rectangle (12.8,5.08);
\fill[sage] (0.00000,0.00000) -- (0.00000,0.08610) -- (0.00000,0.17220) -- (0.00000,0.25831) -- (0.00000,0.34441) -- (0.00000,0.43051) -- (0.00000,0.51661) -- (0.00000,0.60271) -- (0.00000,0.68881) -- (0.00000,0.77492) -- (0.00000,0.86102) -- (0.00000,0.94712) -- (0.00000,1.03322) -- (0.00000,1.11932) -- (0.00000,1.20542) -- (0.00000,1.29153) -- (0.00000,1.37763) -- (0.00000,1.46373) -- (0.00000,1.54983) -- (0.00000,1.63593) -- (0.00000,1.72203) -- (0.00000,1.80814) -- (0.00000,1.89424) -- (0.00000,1.98034) -- (0.00000,2.06644) -- (0.00000,2.15254) -- (0.00000,2.23864) -- (0.00000,2.32475) -- (0.00000,2.41085) -- (0.00000,2.49695) -- (0.00000,2.58305) -- (0.00000,2.66915) -- (0.00000,2.75525) -- (0.00000,2.84136) -- (0.00000,2.92746) -- (0.00000,3.01356) -- (0.00000,3.09966) -- (0.00000,3.18576) -- (0.00000,3.27186) -- (0.00000,3.35797) -- (0.00000,3.44407) -- (0.00000,3.53017) -- (0.00000,3.61627) -- (0.00000,3.70237) -- (0.00000,3.78847) -- (0.00000,3.87458) -- (0.00000,3.96068) -- (0.00000,4.04678) -- (0.00000,4.13288) -- (0.00000,4.21898) -- (0.00000,4.30508) -- (0.00000,4.39119) -- (0.00000,4.47729) -- (0.00000,4.56339) -- (0.00000,4.64949) -- (0.00000,4.73559) -- (0.00000,4.82169) -- (0.00000,4.90780) -- (0.00000,4.99390) -- (0.00000,5.08000) -- (11.50943,5.08000) -- (11.38222,4.99390) -- (11.25366,4.90780) -- (11.12373,4.82169) -- (10.99237,4.73559) -- (10.85956,4.64949) -- (10.72526,4.56339) -- (10.58942,4.47729) -- (10.45201,4.39119) -- (10.31298,4.30508) -- (10.17228,4.21898) -- (10.02987,4.13288) -- (9.88570,4.04678) -- (9.73971,3.96068) -- (9.59185,3.87458) -- (9.44206,3.78847) -- (9.29027,3.70237) -- (9.13643,3.61627) -- (8.98046,3.53017) -- (8.82228,3.44407) -- (8.66183,3.35797) -- (8.49902,3.27186) -- (8.33376,3.18576) -- (8.16596,3.09966) -- (7.99552,3.01356) -- (7.82233,2.92746) -- (7.64630,2.84136) -- (7.46728,2.75525) -- (7.28516,2.66915) -- (7.09980,2.58305) -- (6.91104,2.49695) -- (6.71873,2.41085) -- (6.52270,2.32475) -- (6.32274,2.23864) -- (6.11866,2.15254) -- (5.91024,2.06644) -- (5.69723,1.98034) -- (5.47935,1.89424) -- (5.25631,1.80814) -- (5.02779,1.72203) -- (4.79342,1.63593) -- (4.55278,1.54983) -- (4.30544,1.46373) -- (4.05085,1.37763) -- (3.78846,1.29153) -- (3.51757,1.20542) -- (3.23743,1.11932) -- (2.94714,1.03322) -- (2.64565,0.94712) -- (2.33171,0.86102) -- (2.00384,0.77492) -- (1.66021,0.68881) -- (1.29858,0.60271) -- (0.91609,0.51661) -- (0.50906,0.43051) -- (0.07257,0.34441) -- (-0.40020,0.25831) -- (-0.91924,0.17220) -- (-1.50010,0.08610) -- (-2.16981,0.00000) -- cycle;
\fill[warm] (1.36897,0.61911) -- (1.40058,0.62651) -- (1.43993,0.63572) -- (1.49474,0.64852) -- (1.56473,0.66484) -- (1.64952,0.68458) -- (1.74870,0.70761) -- (1.86174,0.73379) -- (1.98808,0.76296) -- (2.12708,0.79496) -- (2.27805,0.82960) -- (2.44024,0.86669) -- (2.61286,0.90603) -- (2.79509,0.94741) -- (2.98605,0.99063) -- (3.18487,1.03547) -- (3.39062,1.08174) -- (3.60241,1.12922) -- (3.81930,1.17771) -- (4.04038,1.22702) -- (4.26474,1.27696) -- (4.49148,1.32736) -- (4.71975,1.37804) -- (4.94871,1.42885) -- (5.17754,1.47962) -- (5.40549,1.53023) -- (5.63183,1.58055) -- (5.85589,1.63046) -- (6.07705,1.67985) -- (6.29472,1.72862) -- (6.50840,1.77669) -- (6.71760,1.82399) -- (6.92192,1.87045) -- (7.12100,1.91600) -- (7.31452,1.96061) -- (7.50223,2.00423) -- (7.68391,2.04682) -- (7.85941,2.08837) -- (8.02861,2.12885) -- (8.19142,2.16825) -- (8.34780,2.20655) -- (8.49776,2.24376) -- (8.64131,2.27987) -- (8.77852,2.31489) -- (8.90946,2.34883) -- (9.03424,2.38169) -- (9.15298,2.41350) -- (9.26583,2.44426) -- (9.37294,2.47399) -- (9.47448,2.50272) -- (9.57063,2.53046) -- (9.66157,2.55723) -- (9.74749,2.58306) -- (9.82859,2.60797) -- (9.90507,2.63199) -- (9.97711,2.65514) -- (10.04492,2.67744) -- (10.10870,2.69891) -- (10.16863,2.71960) -- (10.22490,2.73951) -- (10.27770,2.75867) -- (10.32721,2.77710) -- (10.37360,2.79484) -- (10.41704,2.81190) -- (10.45770,2.82831) -- (10.49572,2.84408) -- (10.53127,2.85925) -- (10.56449,2.87383) -- (10.59550,2.88784) -- (10.62446,2.90130) -- (10.65147,2.91424) -- (10.67666,2.92668) -- (10.70015,2.93862) -- (10.72204,2.95009) -- (10.74242,2.96112) -- (10.76141,2.97170) -- (10.77908,2.98187) -- (10.79553,2.99163) -- (10.81083,3.00101) -- (10.82506,3.01001) -- (10.83829,3.01866) -- (10.85059,3.02696) -- (10.86201,3.03492) -- (10.87263,3.04257) -- (10.88249,3.04992) -- (10.89165,3.05697) -- (10.90016,3.06374) -- (10.90805,3.07023) -- (10.91538,3.07647) -- (10.92218,3.08246) -- (10.92849,3.08820) -- (10.93434,3.09371) -- (10.93976,3.09901) -- (10.94480,3.10409) -- (10.94946,3.10896) -- (10.95379,3.11364) -- (10.95780,3.11813) -- (10.96152,3.12243) -- (10.96496,3.12657) -- (10.96816,3.13053) -- (10.97112,3.13434) -- (10.97386,3.13799) -- (10.97640,3.14150) -- (10.97875,3.14486) -- (10.98092,3.14809) -- (10.98294,3.15118) -- (10.98481,3.15415) -- (10.98654,3.15700) -- (10.98814,3.15974) -- (10.98962,3.16236) -- (10.99100,3.16488) -- (10.99227,3.16729) -- (10.99345,3.16961) -- (10.99453,3.17183) -- (10.99554,3.17397) -- (10.99647,3.17601) -- (10.99734,3.17797) -- (10.99814,3.17986) -- (10.99888,3.18166) -- (10.99956,3.18340) -- (11.00019,3.18506) -- (11.00078,3.18665) -- (11.00132,3.18818) -- (11.00182,3.18965) -- (11.00229,3.19106) -- (11.00272,3.19241) -- (11.00311,3.19370) -- (11.00348,3.19494) -- (11.00382,3.19613) -- (11.00413,3.19728) -- (11.00443,3.19837) -- (11.00469,3.19942) -- (11.00494,3.20043) -- (11.00517,3.20140) -- (11.00539,3.20233) -- (11.00558,3.20322) -- (11.00576,3.20407) -- (11.00800,3.22400) -- (11.00800,4.74579) -- (11.00800,4.74579) -- (10.90723,4.68029) -- (10.80560,4.61478) -- (10.70310,4.54928) -- (10.59971,4.48378) -- (10.49541,4.41828) -- (10.39018,4.35277) -- (10.28401,4.28727) -- (10.17686,4.22177) -- (10.06872,4.15626) -- (9.95957,4.09076) -- (9.84939,4.02526) -- (9.73814,3.95976) -- (9.62581,3.89425) -- (9.51237,3.82875) -- (9.39780,3.76325) -- (9.28206,3.69774) -- (9.16512,3.63224) -- (9.04697,3.56674) -- (8.92755,3.50124) -- (8.80685,3.43573) -- (8.68483,3.37023) -- (8.56144,3.30473) -- (8.43666,3.23922) -- (8.31045,3.17372) -- (8.18275,3.10822) -- (8.05354,3.04272) -- (7.92275,2.97721) -- (7.79036,2.91171) -- (7.65629,2.84621) -- (7.52051,2.78071) -- (7.38296,2.71520) -- (7.24357,2.64970) -- (7.10229,2.58420) -- (6.95904,2.51869) -- (6.81376,2.45319) -- (6.66638,2.38769) -- (6.51681,2.32219) -- (6.36497,2.25668) -- (6.21077,2.19118) -- (6.05411,2.12568) -- (5.89490,2.06017) -- (5.73301,1.99467) -- (5.56834,1.92917) -- (5.40076,1.86367) -- (5.23013,1.79816) -- (5.05630,1.73266) -- (4.87911,1.66716) -- (4.69839,1.60165) -- (4.51395,1.53615) -- (4.32557,1.47065) -- (4.13304,1.40515) -- (3.93610,1.33964) -- (3.73447,1.27414) -- (3.52785,1.20864) -- (3.31588,1.14313) -- (3.09820,1.07763) -- (2.87437,1.01213) -- (2.64389,0.94663) -- (2.40621,0.88112) -- (2.16069,0.81562) -- (1.90658,0.75012) -- (1.64301,0.68462) -- (1.36897,0.61911) -- cycle;
\draw[white,line width=.5pt] (0.76800,0.00000) -- (0.76800,5.08000);
\draw[white,line width=.5pt] (3.32800,0.00000) -- (3.32800,5.08000);
\draw[white,line width=.5pt] (5.88800,0.00000) -- (5.88800,5.08000);
\draw[white,line width=.5pt] (8.44800,0.00000) -- (8.44800,5.08000);
\draw[white,line width=.5pt] (11.00800,0.00000) -- (11.00800,5.08000);
\draw[white,line width=.5pt] (0.00000,0.73526) -- (12.80000,0.73526);
\draw[white,line width=.5pt] (0.00000,2.07211) -- (12.80000,2.07211);
\draw[white,line width=.5pt] (0.00000,3.40895) -- (12.80000,3.40895);
\draw[white,line width=.5pt] (0.00000,4.74579) -- (12.80000,4.74579);
\draw[inkblue,line width=.72pt] (-2.16981,0.00000) -- (-1.75783,0.05131) -- (-1.38280,0.10263) -- (-1.03660,0.15394) -- (-0.71372,0.20525) -- (-0.41019,0.25657) -- (-0.12308,0.30788) -- (0.14989,0.35919) -- (0.41049,0.41051) -- (0.66019,0.46182) -- (0.90015,0.51313) -- (1.13135,0.56444) -- (1.35463,0.61576) -- (1.57069,0.66707) -- (1.78013,0.71838) -- (1.98348,0.76970) -- (2.18120,0.82101) -- (2.37370,0.87232) -- (2.56132,0.92364) -- (2.74440,0.97495) -- (2.92321,1.02626) -- (3.09801,1.07758) -- (3.26904,1.12889) -- (3.43651,1.18020) -- (3.60060,1.23152) -- (3.76149,1.28283) -- (3.91935,1.33414) -- (4.07431,1.38545) -- (4.22652,1.43677) -- (4.37610,1.48808) -- (4.52317,1.53939) -- (4.66783,1.59071) -- (4.81019,1.64202) -- (4.95034,1.69333) -- (5.08836,1.74465) -- (5.22434,1.79596) -- (5.35835,1.84727) -- (5.49047,1.89859) -- (5.62077,1.94990) -- (5.74930,2.00121) -- (5.87613,2.05253) -- (6.00132,2.10384) -- (6.12491,2.15515) -- (6.24696,2.20646) -- (6.36752,2.25778) -- (6.48664,2.30909) -- (6.60435,2.36040) -- (6.72069,2.41172) -- (6.83572,2.46303) -- (6.94946,2.51434) -- (7.06195,2.56566) -- (7.17322,2.61697) -- (7.28331,2.66828) -- (7.39224,2.71960) -- (7.50006,2.77091) -- (7.60678,2.82222) -- (7.71243,2.87354) -- (7.81704,2.92485) -- (7.92064,2.97616) -- (8.02325,3.02747) -- (8.12488,3.07879) -- (8.22558,3.13010) -- (8.32534,3.18141) -- (8.42421,3.23273) -- (8.52219,3.28404) -- (8.61930,3.33535) -- (8.71557,3.38667) -- (8.81101,3.43798) -- (8.90564,3.48929) -- (8.99948,3.54061) -- (9.09253,3.59192) -- (9.18483,3.64323) -- (9.27637,3.69455) -- (9.36719,3.74586) -- (9.45728,3.79717) -- (9.54667,3.84848) -- (9.63536,3.89980) -- (9.72338,3.95111) -- (9.81073,4.00242) -- (9.89742,4.05374) -- (9.98347,4.10505) -- (10.06889,4.15636) -- (10.15368,4.20768) -- (10.23787,4.25899) -- (10.32145,4.31030) -- (10.40444,4.36162) -- (10.48686,4.41293) -- (10.56870,4.46424) -- (10.64998,4.51556) -- (10.73071,4.56687) -- (10.81090,4.61818) -- (10.89055,4.66949) -- (10.96967,4.72081) -- (11.04827,4.77212) -- (11.12636,4.82343) -- (11.20395,4.87475) -- (11.28105,4.92606) -- (11.35765,4.97737) -- (11.43378,5.02869) -- (11.50943,5.08000);
\draw[tealink,line width=.85pt,dash pattern=on 3pt off 1.6pt] (11.00800,3.22400) -- (11.00800,5.08000);
\draw[ruby,line width=1.08pt] (1.36897,0.61911) -- (1.40058,0.62651) -- (1.43993,0.63572) -- (1.49474,0.64852) -- (1.56473,0.66484) -- (1.64952,0.68458) -- (1.74870,0.70761) -- (1.86174,0.73379) -- (1.98808,0.76296) -- (2.12708,0.79496) -- (2.27805,0.82960) -- (2.44024,0.86669) -- (2.61286,0.90603) -- (2.79509,0.94741) -- (2.98605,0.99063) -- (3.18487,1.03547) -- (3.39062,1.08174) -- (3.60241,1.12922) -- (3.81930,1.17771) -- (4.04038,1.22702) -- (4.26474,1.27696) -- (4.49148,1.32736) -- (4.71975,1.37804) -- (4.94871,1.42885) -- (5.17754,1.47962) -- (5.40549,1.53023) -- (5.63183,1.58055) -- (5.85589,1.63046) -- (6.07705,1.67985) -- (6.29472,1.72862) -- (6.50840,1.77669) -- (6.71760,1.82399) -- (6.92192,1.87045) -- (7.12100,1.91600) -- (7.31452,1.96061) -- (7.50223,2.00423) -- (7.68391,2.04682) -- (7.85941,2.08837) -- (8.02861,2.12885) -- (8.19142,2.16825) -- (8.34780,2.20655) -- (8.49776,2.24376) -- (8.64131,2.27987) -- (8.77852,2.31489) -- (8.90946,2.34883) -- (9.03424,2.38169) -- (9.15298,2.41350) -- (9.26583,2.44426) -- (9.37294,2.47399) -- (9.47448,2.50272) -- (9.57063,2.53046) -- (9.66157,2.55723) -- (9.74749,2.58306) -- (9.82859,2.60797) -- (9.90507,2.63199) -- (9.97711,2.65514) -- (10.04492,2.67744) -- (10.10870,2.69891) -- (10.16863,2.71960) -- (10.22490,2.73951) -- (10.27770,2.75867) -- (10.32721,2.77710) -- (10.37360,2.79484) -- (10.41704,2.81190) -- (10.45770,2.82831) -- (10.49572,2.84408) -- (10.53127,2.85925) -- (10.56449,2.87383) -- (10.59550,2.88784) -- (10.62446,2.90130) -- (10.65147,2.91424) -- (10.67666,2.92668) -- (10.70015,2.93862) -- (10.72204,2.95009) -- (10.74242,2.96112) -- (10.76141,2.97170) -- (10.77908,2.98187) -- (10.79553,2.99163) -- (10.81083,3.00101) -- (10.82506,3.01001) -- (10.83829,3.01866) -- (10.85059,3.02696) -- (10.86201,3.03492) -- (10.87263,3.04257) -- (10.88249,3.04992) -- (10.89165,3.05697) -- (10.90016,3.06374) -- (10.90805,3.07023) -- (10.91538,3.07647) -- (10.92218,3.08246) -- (10.92849,3.08820) -- (10.93434,3.09371) -- (10.93976,3.09901) -- (10.94480,3.10409) -- (10.94946,3.10896) -- (10.95379,3.11364) -- (10.95780,3.11813) -- (10.96152,3.12243) -- (10.96496,3.12657) -- (10.96816,3.13053) -- (10.97112,3.13434) -- (10.97386,3.13799) -- (10.97640,3.14150) -- (10.97875,3.14486) -- (10.98092,3.14809) -- (10.98294,3.15118) -- (10.98481,3.15415) -- (10.98654,3.15700) -- (10.98814,3.15974) -- (10.98962,3.16236) -- (10.99100,3.16488) -- (10.99227,3.16729) -- (10.99345,3.16961) -- (10.99453,3.17183) -- (10.99554,3.17397) -- (10.99647,3.17601) -- (10.99734,3.17797) -- (10.99814,3.17986) -- (10.99888,3.18166) -- (10.99956,3.18340) -- (11.00019,3.18506) -- (11.00078,3.18665) -- (11.00132,3.18818) -- (11.00182,3.18965) -- (11.00229,3.19106) -- (11.00272,3.19241) -- (11.00311,3.19370) -- (11.00348,3.19494) -- (11.00382,3.19613) -- (11.00413,3.19728) -- (11.00443,3.19837) -- (11.00469,3.19942) -- (11.00494,3.20043) -- (11.00517,3.20140) -- (11.00539,3.20233) -- (11.00558,3.20322) -- (11.00576,3.20407) -- (11.00800,3.22400);
\filldraw[draw=ruby,fill=white,line width=.75pt] (1.36897,0.61911) circle (1.5pt);
\filldraw[draw=ruby,fill=white,line width=.75pt] (11.00800,3.22400) circle (1.5pt);
\node[text=coal,font=\bfseries\small] at (3.84000,3.40895) {1};
\node[text=coal,font=\bfseries\small] at (7.93600,1.06947) {0};
\node[text=coal,font=\bfseries\small] at (9.47200,3.34211) {2};
\node[text=coal,] at (1.53600,0.33421) {$L_2$};
\node[text=coal,anchor=west] at (11.39200,3.17500) {$A_*$};
\end{scope}
\draw[coal!65,thin] (0,0) rectangle (12.8,5.08);
\draw[coal] (0.76800,0.00000) -- ++(0,-.07) node[below] {$-0.04$};
\draw[coal] (3.32800,0.00000) -- ++(0,-.07) node[below] {$-0.03$};
\draw[coal] (5.88800,0.00000) -- ++(0,-.07) node[below] {$-0.02$};
\draw[coal] (8.44800,0.00000) -- ++(0,-.07) node[below] {$-0.01$};
\draw[coal] (11.00800,0.00000) -- ++(0,-.07) node[below] {$0$};
\draw[coal] (0.00000,0.73526) -- ++(-.07,0) node[left] {$0.238$};
\draw[coal] (0.00000,2.07211) -- ++(-.07,0) node[left] {$0.242$};
\draw[coal] (0.00000,3.40895) -- ++(-.07,0) node[left] {$0.246$};
\draw[coal] (0.00000,4.74579) -- ++(-.07,0) node[left] {$0.25$};
\node[right] at (12.8,0) {$D$};\node[left] at (-.36,5.4) {$F$};\end{tikzpicture}

\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.5pt,line join=round]
\node[anchor=west,font=\small\bfseries,text=coal] at (.24,5.4400) {B. Middle strip};
\begin{scope}\clip (0,0) rectangle (12.8,5.08);
\fill[fog] (0,0) rectangle (12.8,5.08);
\fill[sage] (8.71557,0.00000) -- (8.66494,0.05113) -- (8.61434,0.10227) -- (8.56377,0.15340) -- (8.51322,0.20453) -- (8.46269,0.25567) -- (8.41220,0.30680) -- (8.36172,0.35793) -- (8.31128,0.40907) -- (8.26086,0.46020) -- (8.21046,0.51133) -- (8.16009,0.56247) -- (8.10975,0.61360) -- (8.05943,0.66473) -- (8.00914,0.71586) -- (7.95887,0.76700) -- (7.90863,0.81813) -- (7.85842,0.86926) -- (7.80823,0.92040) -- (7.75806,0.97153) -- (7.70792,1.02266) -- (7.65781,1.07380) -- (7.60772,1.12493) -- (7.55766,1.17606) -- (7.50763,1.22720) -- (7.45762,1.27833) -- (7.40763,1.32946) -- (7.35767,1.38060) -- (7.30774,1.43173) -- (7.25783,1.48286) -- (7.20795,1.53400) -- (7.15809,1.58513) -- (7.10826,1.63626) -- (7.05845,1.68740) -- (7.00867,1.73853) -- (6.95891,1.78966) -- (6.90918,1.84079) -- (6.85948,1.89193) -- (6.80980,1.94306) -- (6.76015,1.99419) -- (6.71052,2.04533) -- (6.66091,2.09646) -- (6.61134,2.14759) -- (6.56178,2.19873) -- (6.51226,2.24986) -- (6.46276,2.30099) -- (6.41328,2.35213) -- (6.36383,2.40326) -- (6.31440,2.45439) -- (6.26500,2.50553) -- (6.21563,2.55666) -- (6.16628,2.60779) -- (6.11695,2.65893) -- (6.06766,2.71006) -- (6.01838,2.76119) -- (5.96913,2.81233) -- (5.91991,2.86346) -- (5.87071,2.91459) -- (5.82154,2.96573) -- (5.77239,3.01686) -- (5.77239,3.01686) -- (5.90916,2.96573) -- (6.04578,2.91459) -- (6.18224,2.86346) -- (6.31856,2.81233) -- (6.45472,2.76119) -- (6.59074,2.71006) -- (6.72661,2.65893) -- (6.86234,2.60779) -- (6.99793,2.55666) -- (7.13338,2.50553) -- (7.26869,2.45439) -- (7.40386,2.40326) -- (7.53890,2.35213) -- (7.67380,2.30099) -- (7.80858,2.24986) -- (7.94322,2.19873) -- (8.07773,2.14759) -- (8.21212,2.09646) -- (8.34639,2.04533) -- (8.48053,1.99419) -- (8.61455,1.94306) -- (8.74845,1.89193) -- (8.88223,1.84079) -- (9.01590,1.78966) -- (9.14945,1.73853) -- (9.28288,1.68740) -- (9.41621,1.63626) -- (9.54942,1.58513) -- (9.68253,1.53400) -- (9.81553,1.48286) -- (9.94842,1.43173) -- (10.08121,1.38060) -- (10.21389,1.32946) -- (10.34647,1.27833) -- (10.47896,1.22720) -- (10.61134,1.17606) -- (10.74363,1.12493) -- (10.87582,1.07380) -- (11.00792,1.02266) -- (11.13992,0.97153) -- (11.27184,0.92040) -- (11.40366,0.86926) -- (11.53540,0.81813) -- (11.66705,0.76700) -- (11.79861,0.71586) -- (11.93009,0.66473) -- (12.06149,0.61360) -- (12.19281,0.56247) -- (12.32404,0.51133) -- (12.45520,0.46020) -- (12.58628,0.40907) -- (12.71728,0.35793) -- (12.84821,0.30680) -- (12.97907,0.25567) -- (13.10986,0.20453) -- (13.24057,0.15340) -- (13.37122,0.10227) -- (13.50179,0.05113) -- (13.63231,0.00000) -- cycle;
\fill[sage] (5.77239,3.01686) -- (5.67877,3.05183) -- (5.58507,3.08680) -- (5.49130,3.12176) -- (5.39745,3.15673) -- (5.30353,3.19170) -- (5.20953,3.22667) -- (5.11546,3.26164) -- (5.02131,3.29661) -- (4.92708,3.33157) -- (4.83277,3.36654) -- (4.73838,3.40151) -- (4.64391,3.43648) -- (4.54936,3.47145) -- (4.45473,3.50642) -- (4.36002,3.54139) -- (4.26523,3.57635) -- (4.17035,3.61132) -- (4.07539,3.64629) -- (3.98034,3.68126) -- (3.88521,3.71623) -- (3.78999,3.75120) -- (3.69469,3.78617) -- (3.59930,3.82113) -- (3.50382,3.85610) -- (3.40825,3.89107) -- (3.31260,3.92604) -- (3.21685,3.96101) -- (3.12101,3.99598) -- (3.02508,4.03094) -- (2.92906,4.06591) -- (2.83295,4.10088) -- (2.73674,4.13585) -- (2.64044,4.17082) -- (2.54404,4.20579) -- (2.44755,4.24076) -- (2.35096,4.27572) -- (2.25427,4.31069) -- (2.15748,4.34566) -- (2.06060,4.38063) -- (1.96361,4.41560) -- (1.86653,4.45057) -- (1.76934,4.48554) -- (1.67205,4.52050) -- (1.57466,4.55547) -- (1.47717,4.59044) -- (1.37957,4.62541) -- (1.28186,4.66038) -- (1.18405,4.69535) -- (1.08613,4.73031) -- (0.98810,4.76528) -- (0.88997,4.80025) -- (0.79172,4.83522) -- (0.69337,4.87019) -- (0.59490,4.90516) -- (0.49632,4.94013) -- (0.39763,4.97509) -- (0.29883,5.01006) -- (0.19991,5.04503) -- (0.10087,5.08000) -- (3.81033,5.08000) -- (3.84325,5.04503) -- (3.87617,5.01006) -- (3.90911,4.97509) -- (3.94206,4.94013) -- (3.97503,4.90516) -- (4.00800,4.87019) -- (4.04099,4.83522) -- (4.07398,4.80025) -- (4.10699,4.76528) -- (4.14001,4.73031) -- (4.17305,4.69535) -- (4.20609,4.66038) -- (4.23915,4.62541) -- (4.27221,4.59044) -- (4.30529,4.55547) -- (4.33838,4.52050) -- (4.37149,4.48554) -- (4.40460,4.45057) -- (4.43773,4.41560) -- (4.47087,4.38063) -- (4.50402,4.34566) -- (4.53718,4.31069) -- (4.57035,4.27572) -- (4.60353,4.24076) -- (4.63673,4.20579) -- (4.66994,4.17082) -- (4.70316,4.13585) -- (4.73639,4.10088) -- (4.76963,4.06591) -- (4.80289,4.03094) -- (4.83615,3.99598) -- (4.86943,3.96101) -- (4.90272,3.92604) -- (4.93603,3.89107) -- (4.96934,3.85610) -- (5.00266,3.82113) -- (5.03600,3.78617) -- (5.06935,3.75120) -- (5.10271,3.71623) -- (5.13608,3.68126) -- (5.16947,3.64629) -- (5.20286,3.61132) -- (5.23627,3.57635) -- (5.26969,3.54139) -- (5.30312,3.50642) -- (5.33656,3.47145) -- (5.37002,3.43648) -- (5.40348,3.40151) -- (5.43696,3.36654) -- (5.47045,3.33157) -- (5.50395,3.29661) -- (5.53747,3.26164) -- (5.57099,3.22667) -- (5.60453,3.19170) -- (5.63808,3.15673) -- (5.67164,3.12176) -- (5.70521,3.08680) -- (5.73880,3.05183) -- (5.77239,3.01686) -- cycle;
\fill[warm] (8.30569,0.41473) -- (8.28380,0.43688) -- (8.25652,0.46436) -- (8.21848,0.50245) -- (8.16984,0.55077) -- (8.11082,0.60883) -- (8.04167,0.67606) -- (7.96271,0.75182) -- (7.87431,0.83538) -- (7.77690,0.92594) -- (7.67096,1.02270) -- (7.55704,1.12477) -- (7.43572,1.23129) -- (7.30765,1.34136) -- (7.17351,1.45413) -- (7.03402,1.56874) -- (6.88992,1.68439) -- (6.74198,1.80031) -- (6.59096,1.91581) -- (6.43763,2.03025) -- (6.28274,2.14305) -- (6.12702,2.25371) -- (5.97116,2.36179) -- (5.81583,2.46695) -- (5.66164,2.56887) -- (5.50914,2.66732) -- (5.35887,2.76214) -- (5.21126,2.85319) -- (5.06673,2.94041) -- (4.92561,3.02376) -- (4.78821,3.10323) -- (4.65476,3.17888) -- (4.52546,3.25075) -- (4.40046,3.31893) -- (4.27985,3.38351) -- (4.16371,3.44461) -- (4.05206,3.50236) -- (3.94492,3.55688) -- (3.84225,3.60830) -- (3.74401,3.65677) -- (3.65012,3.70242) -- (3.56051,3.74540) -- (3.47507,3.78582) -- (3.39369,3.82384) -- (3.31625,3.85958) -- (3.24262,3.89316) -- (3.17267,3.92471) -- (3.10626,3.95434) -- (3.04326,3.98217) -- (2.98352,4.00830) -- (2.92690,4.03283) -- (2.87328,4.05586) -- (2.82251,4.07748) -- (2.77445,4.09778) -- (2.72899,4.11684) -- (2.68599,4.13473) -- (2.64534,4.15152) -- (2.60691,4.16729) -- (2.57058,4.18211) -- (2.53626,4.19602) -- (2.50383,4.20908) -- (2.47320,4.22136) -- (2.44426,4.23289) -- (2.41694,4.24373) -- (2.39113,4.25392) -- (2.36676,4.26350) -- (2.34374,4.27251) -- (2.32201,4.28097) -- (2.30149,4.28894) -- (2.28211,4.29643) -- (2.26381,4.30349) -- (2.24653,4.31012) -- (2.23021,4.31637) -- (2.21480,4.32225) -- (2.20024,4.32779) -- (2.18649,4.33301) -- (2.17351,4.33792) -- (2.16124,4.34256) -- (2.14966,4.34692) -- (2.13871,4.35103) -- (2.12837,4.35491) -- (2.11860,4.35857) -- (2.10936,4.36202) -- (2.10064,4.36527) -- (2.09239,4.36834) -- (2.08460,4.37124) -- (2.07723,4.37397) -- (2.07027,4.37655) -- (2.06368,4.37899) -- (2.05745,4.38129) -- (2.05157,4.38346) -- (2.04600,4.38551) -- (2.04074,4.38745) -- (2.03576,4.38928) -- (2.03105,4.39101) -- (2.02660,4.39265) -- (2.02238,4.39419) -- (2.01839,4.39565) -- (2.01462,4.39703) -- (2.01105,4.39834) -- (2.00768,4.39957) -- (2.00448,4.40074) -- (2.00146,4.40184) -- (1.99859,4.40289) -- (1.99588,4.40387) -- (1.99332,4.40481) -- (1.99089,4.40569) -- (1.98859,4.40653) -- (1.98642,4.40732) -- (1.98435,4.40807) -- (1.98241,4.40877) -- (1.98056,4.40945) -- (1.94729,4.42148) -- (1.94729,4.42148) -- (2.00915,4.39919) -- (2.07096,4.37689) -- (2.13274,4.35459) -- (2.19448,4.33230) -- (2.25618,4.31000) -- (2.31783,4.28771) -- (2.37945,4.26541) -- (2.44103,4.24312) -- (2.50257,4.22082) -- (2.56407,4.19853) -- (2.62553,4.17623) -- (2.68695,4.15393) -- (2.74833,4.13164) -- (2.80968,4.10934) -- (2.87098,4.08705) -- (2.93225,4.06475) -- (2.99348,4.04246) -- (3.05468,4.02016) -- (3.11583,3.99786) -- (3.17695,3.97557) -- (3.23803,3.95327) -- (3.29908,3.93098) -- (3.36009,3.90868) -- (3.42106,3.88639) -- (3.48199,3.86409) -- (3.54289,3.84180) -- (3.60376,3.81950) -- (3.66459,3.79720) -- (3.72538,3.77491) -- (3.78613,3.75261) -- (3.84686,3.73032) -- (3.90754,3.70802) -- (3.96819,3.68573) -- (4.02881,3.66343) -- (4.08939,3.64114) -- (4.14994,3.61884) -- (4.21046,3.59654) -- (4.27094,3.57425) -- (4.33138,3.55195) -- (4.39180,3.52966) -- (4.45218,3.50736) -- (4.51252,3.48507) -- (4.57283,3.46277) -- (4.63311,3.44047) -- (4.69336,3.41818) -- (4.75358,3.39588) -- (4.81376,3.37359) -- (4.87391,3.35129) -- (4.93403,3.32900) -- (4.99411,3.30670) -- (5.05416,3.28441) -- (5.11419,3.26211) -- (5.17418,3.23981) -- (5.23414,3.21752) -- (5.29407,3.19522) -- (5.35396,3.17293) -- (5.41383,3.15063) -- (5.47367,3.12834) -- (5.53347,3.10604) -- (5.59325,3.08375) -- (5.65299,3.06145) -- (5.71271,3.03915) -- (5.77239,3.01686) -- (5.77239,3.01686) -- (5.81209,2.97555) -- (5.85180,2.93425) -- (5.89153,2.89295) -- (5.93128,2.85164) -- (5.97105,2.81034) -- (6.01083,2.76904) -- (6.05062,2.72773) -- (6.09043,2.68643) -- (6.13026,2.64513) -- (6.17011,2.60382) -- (6.20997,2.56252) -- (6.24985,2.52121) -- (6.28975,2.47991) -- (6.32966,2.43861) -- (6.36959,2.39730) -- (6.40953,2.35600) -- (6.44950,2.31470) -- (6.48947,2.27339) -- (6.52947,2.23209) -- (6.56948,2.19079) -- (6.60951,2.14948) -- (6.64955,2.10818) -- (6.68961,2.06687) -- (6.72969,2.02557) -- (6.76978,1.98427) -- (6.80990,1.94296) -- (6.85002,1.90166) -- (6.89017,1.86036) -- (6.93033,1.81905) -- (6.97050,1.77775) -- (7.01070,1.73644) -- (7.05091,1.69514) -- (7.09114,1.65384) -- (7.13138,1.61253) -- (7.17164,1.57123) -- (7.21192,1.52993) -- (7.25221,1.48862) -- (7.29252,1.44732) -- (7.33285,1.40602) -- (7.37319,1.36471) -- (7.41355,1.32341) -- (7.45393,1.28210) -- (7.49432,1.24080) -- (7.53473,1.19950) -- (7.57516,1.15819) -- (7.61560,1.11689) -- (7.65606,1.07559) -- (7.69654,1.03428) -- (7.73703,0.99298) -- (7.77754,0.95168) -- (7.81807,0.91037) -- (7.85861,0.86907) -- (7.89917,0.82776) -- (7.93975,0.78646) -- (7.98034,0.74516) -- (8.02095,0.70385) -- (8.06158,0.66255) -- (8.10222,0.62125) -- (8.14288,0.57994) -- (8.18356,0.53864) -- (8.22425,0.49734) -- (8.26497,0.45603) -- (8.30569,0.41473) -- cycle;
\draw[white,line width=.5pt] (0.77576,0.00000) -- (0.77576,5.08000);
\draw[white,line width=.5pt] (3.68485,0.00000) -- (3.68485,5.08000);
\draw[white,line width=.5pt] (6.59394,0.00000) -- (6.59394,5.08000);
\draw[white,line width=.5pt] (9.50303,0.00000) -- (9.50303,5.08000);
\draw[white,line width=.5pt] (12.41212,0.00000) -- (12.41212,5.08000);
\draw[white,line width=.5pt] (0.00000,0.28222) -- (12.80000,0.28222);
\draw[white,line width=.5pt] (0.00000,1.41111) -- (12.80000,1.41111);
\draw[white,line width=.5pt] (0.00000,2.54000) -- (12.80000,2.54000);
\draw[white,line width=.5pt] (0.00000,3.66889) -- (12.80000,3.66889);
\draw[white,line width=.5pt] (0.00000,4.79778) -- (12.80000,4.79778);
\draw[inkblue,line width=.72pt] (8.71557,0.00000) -- (8.63574,0.08063) -- (8.55598,0.16127) -- (8.47629,0.24190) -- (8.39666,0.32254) -- (8.31709,0.40317) -- (8.23758,0.48381) -- (8.15814,0.56444) -- (8.07877,0.64508) -- (7.99945,0.72571) -- (7.92021,0.80635) -- (7.84102,0.88698) -- (7.76190,0.96762) -- (7.68284,1.04825) -- (7.60385,1.12889) -- (7.52492,1.20952) -- (7.44605,1.29016) -- (7.36725,1.37079) -- (7.28851,1.45143) -- (7.20983,1.53206) -- (7.13122,1.61270) -- (7.05267,1.69333) -- (6.97418,1.77397) -- (6.89576,1.85460) -- (6.81740,1.93524) -- (6.73910,2.01587) -- (6.66087,2.09651) -- (6.58270,2.17714) -- (6.50459,2.25778) -- (6.42655,2.33841) -- (6.34857,2.41905) -- (6.27065,2.49968) -- (6.19279,2.58032) -- (6.11500,2.66095) -- (6.03727,2.74159) -- (5.95960,2.82222) -- (5.88200,2.90286) -- (5.80446,2.98349) -- (5.72698,3.06413) -- (5.64957,3.14476) -- (5.57221,3.22540) -- (5.49492,3.30603) -- (5.41770,3.38667) -- (5.34053,3.46730) -- (5.26343,3.54794) -- (5.18639,3.62857) -- (5.10941,3.70921) -- (5.03250,3.78984) -- (4.95564,3.87048) -- (4.87885,3.95111) -- (4.80213,4.03175) -- (4.72546,4.11238) -- (4.64886,4.19302) -- (4.57232,4.27365) -- (4.49584,4.35429) -- (4.41942,4.43492) -- (4.34307,4.51556) -- (4.26678,4.59619) -- (4.19055,4.67683) -- (4.11438,4.75746) -- (4.03827,4.83810) -- (3.96223,4.91873) -- (3.88625,4.99937) -- (3.81033,5.08000);
\draw[tealink,line width=.85pt,dash pattern=on 3pt off 1.6pt] (13.63231,0.00000) -- (13.42646,0.08063) -- (13.22046,0.16127) -- (13.01427,0.24190) -- (12.80792,0.32254) -- (12.60138,0.40317) -- (12.39465,0.48381) -- (12.18772,0.56444) -- (11.98060,0.64508) -- (11.77328,0.72571) -- (11.56574,0.80635) -- (11.35799,0.88698) -- (11.15002,0.96762) -- (10.94182,1.04825) -- (10.73339,1.12889) -- (10.52472,1.20952) -- (10.31581,1.29016) -- (10.10665,1.37079) -- (9.89723,1.45143) -- (9.68756,1.53206) -- (9.47761,1.61270) -- (9.26739,1.69333) -- (9.05690,1.77397) -- (8.84612,1.85460) -- (8.63504,1.93524) -- (8.42367,2.01587) -- (8.21200,2.09651) -- (8.00002,2.17714) -- (7.78772,2.25778) -- (7.57509,2.33841) -- (7.36214,2.41905) -- (7.14885,2.49968) -- (6.93521,2.58032) -- (6.72123,2.66095) -- (6.50689,2.74159) -- (6.29219,2.82222) -- (6.07711,2.90286) -- (5.86166,2.98349) -- (5.64582,3.06413) -- (5.42959,3.14476) -- (5.21295,3.22540) -- (4.99591,3.30603) -- (4.77846,3.38667) -- (4.56058,3.46730) -- (4.34227,3.54794) -- (4.12352,3.62857) -- (3.90432,3.70921) -- (3.68467,3.78984) -- (3.46455,3.87048) -- (3.24396,3.95111) -- (3.02288,4.03175) -- (2.80132,4.11238) -- (2.57926,4.19302) -- (2.35669,4.27365) -- (2.13360,4.35429) -- (1.90998,4.43492) -- (1.68583,4.51556) -- (1.46113,4.59619) -- (1.23587,4.67683) -- (1.01004,4.75746) -- (0.78364,4.83810) -- (0.55665,4.91873) -- (0.32907,4.99937) -- (0.10087,5.08000);
\draw[ruby,line width=1.08pt] (8.30569,0.41473) -- (8.28380,0.43688) -- (8.25652,0.46436) -- (8.21848,0.50245) -- (8.16984,0.55077) -- (8.11082,0.60883) -- (8.04167,0.67606) -- (7.96271,0.75182) -- (7.87431,0.83538) -- (7.77690,0.92594) -- (7.67096,1.02270) -- (7.55704,1.12477) -- (7.43572,1.23129) -- (7.30765,1.34136) -- (7.17351,1.45413) -- (7.03402,1.56874) -- (6.88992,1.68439) -- (6.74198,1.80031) -- (6.59096,1.91581) -- (6.43763,2.03025) -- (6.28274,2.14305) -- (6.12702,2.25371) -- (5.97116,2.36179) -- (5.81583,2.46695) -- (5.66164,2.56887) -- (5.50914,2.66732) -- (5.35887,2.76214) -- (5.21126,2.85319) -- (5.06673,2.94041) -- (4.92561,3.02376) -- (4.78821,3.10323) -- (4.65476,3.17888) -- (4.52546,3.25075) -- (4.40046,3.31893) -- (4.27985,3.38351) -- (4.16371,3.44461) -- (4.05206,3.50236) -- (3.94492,3.55688) -- (3.84225,3.60830) -- (3.74401,3.65677) -- (3.65012,3.70242) -- (3.56051,3.74540) -- (3.47507,3.78582) -- (3.39369,3.82384) -- (3.31625,3.85958) -- (3.24262,3.89316) -- (3.17267,3.92471) -- (3.10626,3.95434) -- (3.04326,3.98217) -- (2.98352,4.00830) -- (2.92690,4.03283) -- (2.87328,4.05586) -- (2.82251,4.07748) -- (2.77445,4.09778) -- (2.72899,4.11684) -- (2.68599,4.13473) -- (2.64534,4.15152) -- (2.60691,4.16729) -- (2.57058,4.18211) -- (2.53626,4.19602) -- (2.50383,4.20908) -- (2.47320,4.22136) -- (2.44426,4.23289) -- (2.41694,4.24373) -- (2.39113,4.25392) -- (2.36676,4.26350) -- (2.34374,4.27251) -- (2.32201,4.28097) -- (2.30149,4.28894) -- (2.28211,4.29643) -- (2.26381,4.30349) -- (2.24653,4.31012) -- (2.23021,4.31637) -- (2.21480,4.32225) -- (2.20024,4.32779) -- (2.18649,4.33301) -- (2.17351,4.33792) -- (2.16124,4.34256) -- (2.14966,4.34692) -- (2.13871,4.35103) -- (2.12837,4.35491) -- (2.11860,4.35857) -- (2.10936,4.36202) -- (2.10064,4.36527) -- (2.09239,4.36834) -- (2.08460,4.37124) -- (2.07723,4.37397) -- (2.07027,4.37655) -- (2.06368,4.37899) -- (2.05745,4.38129) -- (2.05157,4.38346) -- (2.04600,4.38551) -- (2.04074,4.38745) -- (2.03576,4.38928) -- (2.03105,4.39101) -- (2.02660,4.39265) -- (2.02238,4.39419) -- (2.01839,4.39565) -- (2.01462,4.39703) -- (2.01105,4.39834) -- (2.00768,4.39957) -- (2.00448,4.40074) -- (2.00146,4.40184) -- (1.99859,4.40289) -- (1.99588,4.40387) -- (1.99332,4.40481) -- (1.99089,4.40569) -- (1.98859,4.40653) -- (1.98642,4.40732) -- (1.98435,4.40807) -- (1.98241,4.40877) -- (1.98056,4.40945) -- (1.94729,4.42148);
\filldraw[draw=ruby,fill=white,line width=.75pt] (8.30569,0.41473) circle (1.5pt);
\filldraw[draw=ruby,fill=white,line width=.75pt] (1.94729,4.42148) circle (1.5pt);
\node[text=coal,font=\bfseries\small] at (4.46061,1.69333) {0};
\node[text=coal,font=\bfseries\small] at (8.82424,1.07244) {1};
\node[text=coal,font=\bfseries\small] at (2.42424,4.74133) {1};
\draw[coal,line width=.45pt,->] (7.85455,4.04707) -- (5.52727,2.96898);
\node[text=coal,font=\bfseries\small] at (8.04848,4.12044) {2};
\node[text=coal,anchor=east] at (7.85455,0.28222) {$L_3$};
\node[text=coal,anchor=east] at (1.64848,4.23333) {$B_*$};
\end{scope}
\draw[coal!65,thin] (0,0) rectangle (12.8,5.08);
\draw[coal] (0.77576,0.00000) -- ++(0,-.07) node[below] {$-1.14$};
\draw[coal] (3.68485,0.00000) -- ++(0,-.07) node[below] {$-1.11$};
\draw[coal] (6.59394,0.00000) -- ++(0,-.07) node[below] {$-1.08$};
\draw[coal] (9.50303,0.00000) -- ++(0,-.07) node[below] {$-1.05$};
\draw[coal] (12.41212,0.00000) -- ++(0,-.07) node[below] {$-1.02$};
\draw[coal] (0.00000,0.28222) -- ++(-.07,0) node[left] {$1.26$};
\draw[coal] (0.00000,1.41111) -- ++(-.07,0) node[left] {$1.28$};
\draw[coal] (0.00000,2.54000) -- ++(-.07,0) node[left] {$1.3$};
\draw[coal] (0.00000,3.66889) -- ++(-.07,0) node[left] {$1.32$};
\draw[coal] (0.00000,4.79778) -- ++(-.07,0) node[left] {$1.34$};
\node[right] at (12.8,0) {$D$};\node[left] at (-.36,5.4) {$F$};\end{tikzpicture}

\smallskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.5pt,line join=round]
\node[anchor=west,font=\small\bfseries,text=coal] at (.24,5.4400) {C. High strip};
\begin{scope}\clip (0,0) rectangle (12.8,5.08);
\fill[fog] (0,0) rectangle (12.8,5.08);
\fill[sage] (11.41622,0.34441) -- (11.36277,0.42467) -- (11.30991,0.50494) -- (11.25767,0.58520) -- (11.20604,0.66546) -- (11.15503,0.74573) -- (11.10465,0.82599) -- (11.05490,0.90626) -- (11.00579,0.98652) -- (10.95734,1.06679) -- (10.90955,1.14705) -- (10.86242,1.22731) -- (10.81597,1.30758) -- (10.77021,1.38784) -- (10.72514,1.46811) -- (10.68078,1.54837) -- (10.63714,1.62864) -- (10.59422,1.70890) -- (10.55205,1.78916) -- (10.51062,1.86943) -- (10.46996,1.94969) -- (10.43008,2.02996) -- (10.39098,2.11022) -- (10.35270,2.19049) -- (10.31523,2.27075) -- (10.27859,2.35101) -- (10.24280,2.43128) -- (10.20789,2.51154) -- (10.17385,2.59181) -- (10.14072,2.67207) -- (10.10851,2.75234) -- (10.07725,2.83260) -- (10.04695,2.91286) -- (10.01763,2.99313) -- (9.98933,3.07339) -- (9.96205,3.15366) -- (9.93584,3.23392) -- (9.91072,3.31419) -- (9.88671,3.39445) -- (9.86386,3.47471) -- (9.84218,3.55498) -- (9.82171,3.63524) -- (9.80250,3.71551) -- (9.78457,3.79577) -- (9.76798,3.87604) -- (9.75276,3.95630) -- (9.73896,4.03656) -- (9.72664,4.11683) -- (9.71583,4.19709) -- (9.70662,4.27736) -- (9.69904,4.35762) -- (9.69318,4.43789) -- (9.68910,4.51815) -- (9.68689,4.59841) -- (9.68662,4.67868) -- (9.68839,4.75894) -- (9.69230,4.83921) -- (9.69846,4.91947) -- (9.70700,4.99974) -- (9.71804,5.08000) -- (12.80000,5.08000) -- (12.80000,4.99974) -- (12.80000,4.91947) -- (12.80000,4.83921) -- (12.80000,4.75894) -- (12.80000,4.67868) -- (12.80000,4.59841) -- (12.80000,4.51815) -- (12.80000,4.43789) -- (12.80000,4.35762) -- (12.80000,4.27736) -- (12.80000,4.19709) -- (12.80000,4.11683) -- (12.80000,4.03656) -- (12.80000,3.95630) -- (12.80000,3.87604) -- (12.80000,3.79577) -- (12.80000,3.71551) -- (12.80000,3.63524) -- (12.80000,3.55498) -- (12.80000,3.47471) -- (12.80000,3.39445) -- (12.80000,3.31419) -- (12.80000,3.23392) -- (12.80000,3.15366) -- (12.80000,3.07339) -- (12.80000,2.99313) -- (12.80000,2.91286) -- (12.80000,2.83260) -- (12.80000,2.75234) -- (12.80000,2.67207) -- (12.80000,2.59181) -- (12.80000,2.51154) -- (12.80000,2.43128) -- (12.80000,2.35101) -- (12.80000,2.27075) -- (12.80000,2.19049) -- (12.80000,2.11022) -- (12.80000,2.02996) -- (12.80000,1.94969) -- (12.80000,1.86943) -- (12.80000,1.78916) -- (12.80000,1.70890) -- (12.80000,1.62864) -- (12.80000,1.54837) -- (12.80000,1.46811) -- (12.80000,1.38784) -- (12.80000,1.30758) -- (12.80000,1.22731) -- (12.80000,1.14705) -- (12.80000,1.06679) -- (12.80000,0.98652) -- (12.80000,0.90626) -- (12.80000,0.82599) -- (12.80000,0.74573) -- (12.80000,0.66546) -- (12.80000,0.58520) -- (12.80000,0.50494) -- (12.80000,0.42467) -- (12.80000,0.34441) -- cycle;
\fill[sage] (1.72973,0.00000) -- (1.71800,0.00584) -- (1.70628,0.01167) -- (1.69455,0.01751) -- (1.68282,0.02335) -- (1.67109,0.02919) -- (1.65937,0.03502) -- (1.64764,0.04086) -- (1.63591,0.04670) -- (1.62419,0.05254) -- (1.61246,0.05837) -- (1.60073,0.06421) -- (1.58901,0.07005) -- (1.57728,0.07589) -- (1.56555,0.08172) -- (1.55383,0.08756) -- (1.54210,0.09340) -- (1.53037,0.09924) -- (1.51864,0.10507) -- (1.50692,0.11091) -- (1.49519,0.11675) -- (1.48346,0.12259) -- (1.47174,0.12842) -- (1.46001,0.13426) -- (1.44828,0.14010) -- (1.43656,0.14594) -- (1.42483,0.15177) -- (1.41310,0.15761) -- (1.40137,0.16345) -- (1.38965,0.16928) -- (1.37792,0.17512) -- (1.36619,0.18096) -- (1.35447,0.18680) -- (1.34274,0.19263) -- (1.33101,0.19847) -- (1.31929,0.20431) -- (1.30756,0.21015) -- (1.29583,0.21598) -- (1.28410,0.22182) -- (1.27238,0.22766) -- (1.26065,0.23350) -- (1.24892,0.23933) -- (1.23720,0.24517) -- (1.22547,0.25101) -- (1.21374,0.25685) -- (1.20202,0.26268) -- (1.19029,0.26852) -- (1.17856,0.27436) -- (1.16683,0.28020) -- (1.15511,0.28603) -- (1.14338,0.29187) -- (1.13165,0.29771) -- (1.11993,0.30354) -- (1.10820,0.30938) -- (1.09647,0.31522) -- (1.08475,0.32106) -- (1.07302,0.32689) -- (1.06129,0.33273) -- (1.04956,0.33857) -- (1.03784,0.34441) -- (11.41622,0.34441) -- (11.42013,0.33857) -- (11.42404,0.33273) -- (11.42796,0.32689) -- (11.43188,0.32106) -- (11.43580,0.31522) -- (11.43973,0.30938) -- (11.44366,0.30354) -- (11.44759,0.29771) -- (11.45152,0.29187) -- (11.45546,0.28603) -- (11.45940,0.28020) -- (11.46335,0.27436) -- (11.46730,0.26852) -- (11.47125,0.26268) -- (11.47520,0.25685) -- (11.47916,0.25101) -- (11.48312,0.24517) -- (11.48708,0.23933) -- (11.49105,0.23350) -- (11.49502,0.22766) -- (11.49899,0.22182) -- (11.50297,0.21598) -- (11.50695,0.21015) -- (11.51093,0.20431) -- (11.51492,0.19847) -- (11.51890,0.19263) -- (11.52290,0.18680) -- (11.52689,0.18096) -- (11.53089,0.17512) -- (11.53489,0.16928) -- (11.53889,0.16345) -- (11.54290,0.15761) -- (11.54691,0.15177) -- (11.55092,0.14594) -- (11.55494,0.14010) -- (11.55896,0.13426) -- (11.56298,0.12842) -- (11.56700,0.12259) -- (11.57103,0.11675) -- (11.57506,0.11091) -- (11.57910,0.10507) -- (11.58314,0.09924) -- (11.58718,0.09340) -- (11.59122,0.08756) -- (11.59527,0.08172) -- (11.59932,0.07589) -- (11.60337,0.07005) -- (11.60742,0.06421) -- (11.61148,0.05837) -- (11.61554,0.05254) -- (11.61961,0.04670) -- (11.62368,0.04086) -- (11.62775,0.03502) -- (11.63182,0.02919) -- (11.63590,0.02335) -- (11.63998,0.01751) -- (11.64406,0.01167) -- (11.64815,0.00584) -- (11.65224,0.00000) -- cycle;
\fill[warm] (9.68649,4.64949) -- (9.68393,4.40715) -- (9.67499,4.14629) -- (9.65509,3.83923) -- (9.62133,3.51568) -- (9.57251,3.19581) -- (9.50880,2.89151) -- (9.43112,2.60888) -- (9.34081,2.35035) -- (9.23934,2.11625) -- (9.12818,1.90570) -- (9.00876,1.71727) -- (8.88239,1.54924) -- (8.75027,1.39985) -- (8.61352,1.26736) -- (8.47316,1.15012) -- (8.33011,1.04661) -- (8.18523,0.95541) -- (8.03927,0.87521) -- (7.89296,0.80485) -- (7.74691,0.74323) -- (7.60170,0.68939) -- (7.45783,0.64242) -- (7.31575,0.60154) -- (7.17584,0.56602) -- (7.03844,0.53521) -- (6.90381,0.50853) -- (6.77218,0.48546) -- (6.64373,0.46554) -- (6.51859,0.44837) -- (6.39685,0.43357) -- (6.27858,0.42084) -- (6.16379,0.40989) -- (6.05250,0.40049) -- (5.94468,0.39242) -- (5.84030,0.38550) -- (5.73930,0.37956) -- (5.64161,0.37448) -- (5.54716,0.37012) -- (5.45587,0.36639) -- (5.36764,0.36320) -- (5.28237,0.36047) -- (5.19998,0.35813) -- (5.12037,0.35613) -- (5.04343,0.35443) -- (4.96907,0.35297) -- (4.89719,0.35172) -- (4.82769,0.35065) -- (4.76049,0.34974) -- (4.69549,0.34896) -- (4.63261,0.34829) -- (4.57175,0.34773) -- (4.51284,0.34724) -- (4.45580,0.34683) -- (4.40054,0.34647) -- (4.34700,0.34617) -- (4.29510,0.34591) -- (4.24478,0.34569) -- (4.19597,0.34550) -- (4.14862,0.34534) -- (4.10264,0.34520) -- (4.05802,0.34509) -- (1.03784,0.34441) -- (11.41622,0.34441) -- (11.37067,0.41274) -- (11.32556,0.48108) -- (11.28089,0.54941) -- (11.23666,0.61775) -- (11.19288,0.68608) -- (11.14955,0.75441) -- (11.10667,0.82275) -- (11.06425,0.89108) -- (11.02230,0.95942) -- (10.98082,1.02775) -- (10.93982,1.09609) -- (10.89929,1.16442) -- (10.85925,1.23276) -- (10.81970,1.30109) -- (10.78065,1.36943) -- (10.74210,1.43776) -- (10.70406,1.50610) -- (10.66653,1.57443) -- (10.62953,1.64277) -- (10.59306,1.71110) -- (10.55712,1.77944) -- (10.52173,1.84777) -- (10.48688,1.91610) -- (10.45260,1.98444) -- (10.41888,2.05277) -- (10.38574,2.12111) -- (10.35319,2.18944) -- (10.32123,2.25778) -- (10.28987,2.32611) -- (10.25912,2.39445) -- (10.22899,2.46278) -- (10.19950,2.53112) -- (10.17066,2.59945) -- (10.14247,2.66779) -- (10.11494,2.73612) -- (10.08810,2.80446) -- (10.06195,2.87279) -- (10.03651,2.94112) -- (10.01179,3.00946) -- (9.98780,3.07779) -- (9.96457,3.14613) -- (9.94210,3.21446) -- (9.92041,3.28280) -- (9.89953,3.35113) -- (9.87946,3.41947) -- (9.86024,3.48780) -- (9.84187,3.55614) -- (9.82439,3.62447) -- (9.80780,3.69281) -- (9.79215,3.76114) -- (9.77744,3.82948) -- (9.76371,3.89781) -- (9.75099,3.96614) -- (9.73930,4.03448) -- (9.72868,4.10281) -- (9.71916,4.17115) -- (9.71077,4.23948) -- (9.70355,4.30782) -- (9.69754,4.37615) -- (9.69278,4.44449) -- (9.68932,4.51282) -- (9.68720,4.58116) -- (9.68649,4.64949) -- cycle;
\draw[white,line width=.5pt] (1.03784,0.00000) -- (1.03784,5.08000);
\draw[white,line width=.5pt] (3.63243,0.00000) -- (3.63243,5.08000);
\draw[white,line width=.5pt] (6.22703,0.00000) -- (6.22703,5.08000);
\draw[white,line width=.5pt] (8.82162,0.00000) -- (8.82162,5.08000);
\draw[white,line width=.5pt] (11.41622,0.00000) -- (11.41622,5.08000);
\draw[white,line width=.5pt] (0.00000,0.34441) -- (12.80000,0.34441);
\draw[white,line width=.5pt] (0.00000,1.63593) -- (12.80000,1.63593);
\draw[white,line width=.5pt] (0.00000,2.92746) -- (12.80000,2.92746);
\draw[white,line width=.5pt] (0.00000,4.21898) -- (12.80000,4.21898);
\draw[inkblue,line width=.72pt] (11.65224,0.00000) -- (11.59602,0.08063) -- (11.54039,0.16127) -- (11.48534,0.24190) -- (11.43088,0.32254) -- (11.37702,0.40317) -- (11.32377,0.48381) -- (11.27112,0.56444) -- (11.21909,0.64508) -- (11.16769,0.72571) -- (11.11692,0.80635) -- (11.06679,0.88698) -- (11.01730,0.96762) -- (10.96847,1.04825) -- (10.92030,1.12889) -- (10.87281,1.20952) -- (10.82599,1.29016) -- (10.77987,1.37079) -- (10.73445,1.45143) -- (10.68974,1.53206) -- (10.64575,1.61270) -- (10.60249,1.69333) -- (10.55997,1.77397) -- (10.51822,1.85460) -- (10.47723,1.93524) -- (10.43702,2.01587) -- (10.39761,2.09651) -- (10.35900,2.17714) -- (10.32123,2.25778) -- (10.28429,2.33841) -- (10.24820,2.41905) -- (10.21299,2.49968) -- (10.17867,2.58032) -- (10.14526,2.66095) -- (10.11277,2.74159) -- (10.08124,2.82222) -- (10.05067,2.90286) -- (10.02110,2.98349) -- (9.99254,3.06413) -- (9.96502,3.14476) -- (9.93858,3.22540) -- (9.91322,3.30603) -- (9.88899,3.38667) -- (9.86592,3.46730) -- (9.84403,3.54794) -- (9.82337,3.62857) -- (9.80396,3.70921) -- (9.78585,3.78984) -- (9.76908,3.87048) -- (9.75370,3.95111) -- (9.73975,4.03175) -- (9.72728,4.11238) -- (9.71635,4.19302) -- (9.70701,4.27365) -- (9.69932,4.35429) -- (9.69337,4.43492) -- (9.68921,4.51556) -- (9.68692,4.59619) -- (9.68660,4.67683) -- (9.68834,4.75746) -- (9.69223,4.83810) -- (9.69840,4.91873) -- (9.70695,4.99937) -- (9.71804,5.08000);
\draw[tealink,line width=.85pt,dash pattern=on 3pt off 1.6pt] (0.00000,0.34441) -- (12.80000,0.34441);
\draw[tealink,line width=.85pt,dash pattern=on 3pt off 1.6pt] (1.72973,0.00000) -- (1.03784,0.34441);
\draw[ruby,line width=1.08pt] (9.68649,4.64949) -- (9.68393,4.40715) -- (9.67499,4.14629) -- (9.65509,3.83923) -- (9.62133,3.51568) -- (9.57251,3.19581) -- (9.50880,2.89151) -- (9.43112,2.60888) -- (9.34081,2.35035) -- (9.23934,2.11625) -- (9.12818,1.90570) -- (9.00876,1.71727) -- (8.88239,1.54924) -- (8.75027,1.39985) -- (8.61352,1.26736) -- (8.47316,1.15012) -- (8.33011,1.04661) -- (8.18523,0.95541) -- (8.03927,0.87521) -- (7.89296,0.80485) -- (7.74691,0.74323) -- (7.60170,0.68939) -- (7.45783,0.64242) -- (7.31575,0.60154) -- (7.17584,0.56602) -- (7.03844,0.53521) -- (6.90381,0.50853) -- (6.77218,0.48546) -- (6.64373,0.46554) -- (6.51859,0.44837) -- (6.39685,0.43357) -- (6.27858,0.42084) -- (6.16379,0.40989) -- (6.05250,0.40049) -- (5.94468,0.39242) -- (5.84030,0.38550) -- (5.73930,0.37956) -- (5.64161,0.37448) -- (5.54716,0.37012) -- (5.45587,0.36639) -- (5.36764,0.36320) -- (5.28237,0.36047) -- (5.19998,0.35813) -- (5.12037,0.35613) -- (5.04343,0.35443) -- (4.96907,0.35297) -- (4.89719,0.35172) -- (4.82769,0.35065) -- (4.76049,0.34974) -- (4.69549,0.34896) -- (4.63261,0.34829) -- (4.57175,0.34773) -- (4.51284,0.34724) -- (4.45580,0.34683) -- (4.40054,0.34647) -- (4.34700,0.34617) -- (4.29510,0.34591) -- (4.24478,0.34569) -- (4.19597,0.34550) -- (4.14862,0.34534) -- (4.10264,0.34520) -- (4.05802,0.34509) -- (1.03784,0.34441);
\filldraw[draw=ruby,fill=white,line width=.75pt] (9.68649,4.64949) circle (1.5pt);
\filldraw[draw=ruby,fill=white,line width=.75pt] (1.03784,0.34441) circle (1.5pt);
\node[text=coal,font=\bfseries\small] at (3.71892,3.05661) {0};
\node[text=coal,font=\bfseries\small] at (11.31243,3.18576) {1};
\node[text=coal,font=\bfseries\small] at (9.47892,1.18820) {2};
\node[text=coal,anchor=east] at (9.25405,4.59783) {$L_1$};
\node[text=coal,anchor=west] at (1.21081,0.71464) {$C_*$};
\end{scope}
\draw[coal!65,thin] (0,0) rectangle (12.8,5.08);
\draw[coal] (1.03784,0.00000) -- ++(0,-.07) node[below] {$-2$};
\draw[coal] (3.63243,0.00000) -- ++(0,-.07) node[below] {$-1.85$};
\draw[coal] (6.22703,0.00000) -- ++(0,-.07) node[below] {$-1.7$};
\draw[coal] (8.82162,0.00000) -- ++(0,-.07) node[below] {$-1.55$};
\draw[coal] (11.41622,0.00000) -- ++(0,-.07) node[below] {$-1.4$};
\draw[coal] (0.00000,0.34441) -- ++(-.07,0) node[left] {$2$};
\draw[coal] (0.00000,1.63593) -- ++(-.07,0) node[left] {$2.15$};
\draw[coal] (0.00000,2.92746) -- ++(-.07,0) node[left] {$2.3$};
\draw[coal] (0.00000,4.21898) -- ++(-.07,0) node[left] {$2.45$};
\node[right] at (12.8,0) {$D$};\node[left] at (-.36,5.4) {$F$};\end{tikzpicture}

\smallskip
\begin{tikzpicture}[font=\footnotesize,inner sep=1pt]
\foreach \x/\c/\n in {0/fog/0,2/sage/1,4/warm/2}{
\filldraw[fill=\c,draw=coal!35] (\x,0) rectangle ++(.46,.26);
\node[anchor=west] at (\x+.55,.13) {$N=\n$};}
\draw[inkblue,line width=.9pt] (6,.13)--(6.6,.13);
\node[right] at (6.7,.13) {Center};
\draw[tealink,dash pattern=on 3pt off 1.6pt,line width=.9pt] (8.45,.13)--(9.05,.13);
\node[right] at (9.15,.13) {Outer};
\draw[ruby,line width=1.2pt] (10.6,.13)--(11.2,.13);
\node[right] at (11.3,.13) {Double zero};
\end{tikzpicture}
\caption{Enlargements of the three double-zero arcs. The open endpoints
are $L_2=(D_+(F_2),F_2)$ and $A_*=(0,F_*)$ in A,
$L_3=(D_-(F_3),F_3)$ and $B_*=(\mathcal G(4/3),4/3)$ in B,
and $L_1=(-3/2,5/2)$ and $C_*=(-2,2)$ in C.
Near $C_*$ the gap above $F=2$ is smaller than the line width.
The high arc reaches that line only at $C_*$.}\label{zooms}
\end{figure}
\subsection{Center and endpoint tests}\label{signs}
We use the period constants of Chicone and Jacobs
\cite{cj} in an energy coordinate. With $t=2E$ in the original time and with energy measured \emph{above} the
minimum, Lagrange inversion gives
\begin{align}
 \frac{T(t)}{2\pi}&=1+\frac{P}{24}t+\frac{Q_4}{2304}t^2+O(t^3),\label{coeffs}\\
 Q_4={}&1540D^4+(3080F+700)D^3+(2772F^2+168F+21)D^2\nonumber\\[-2pt]
       &+(1424F^3-828F^2+126F-2)D
       +400F^4-712F^3+369F^2-58F+1.\nonumber
\end{align}
Indeed let $x_q$ denote displacement in the mechanical coordinate and let
$U(x_q)=2(V(q_0+x_q)-V(q_0))/x_q^2$. The coefficient of
$\xi^{2j+1}$ in the inverse of $\xi=x_q\sqrt{U(x_q)}$ is
$[x_q^{2j}]U(x_q)^{-(2j+1)/2}/(2j+1)$; integrate its derivative with
the arcsine weight. The force derivatives follow from
$(1+D)(Fq)-(1+2D)(Fq)^{1-1/F}+D(Fq)^{1-2/F}$; take the limit at $F=0$.
For comparison, let $P_2^{\rm sec},P_4^{\rm sec}$ denote the
coefficients on the section $(s,0)$ of \cite[\S4, Eq.~(37)
and p.~160]{mv}. Direct polynomial subtraction yields
\[
 \frac{12}{\pi}P_2^{\rm sec}=P,\qquad
 \frac{1152}{\pi}P_4^{\rm sec}
 =Q_4+48(2F+1)(D+F+1)P .
\]
Thus the quartic sign used on the ellipse is unchanged. Elimination gives
\[
 \Res_D(P,Q_4)=276480(F-2)(F-1)(2F-5)(2F-1)^2(4F-1)
                      (10F^2-15F+3).
\]
At the low ellipse turning value $F=3/2-2\sqrt{10}/5$ the common
$Q_4$ is $(24624-7776\sqrt{10})/125>0$; on $D_+$ at $F=6/25$ it
is $(717048-38232\sqrt{465})/1953125<0$. Thus the low branch $D_-$
has $Q_4>0$, and $D_+$ changes from positive to negative at $F_2$.
On the middle $D_-$ branch $Q_4$ changes from positive to negative at
$F_3$ (evaluate at $F=5/4$ and $4/3$).
At the two points the coefficient of $t^2$ in
$24\partial_t(T/(2\pi))$ is $(371\mp33\sqrt{105})/100000>0$,
respectively, from the same inversion with $j=3$.
The roots of $Q_4$ along the respective ellipse branches are simple.
These facts also yield the usual unique weak-center fold germs by
preparation or by the implicit function theorem on the derivative and
its first energy derivative.

For the explicit table, the sign results in Sections~5--13 of the
manuscript give a fixed sign or a single simple crossing of prescribed
orientation. Here is the accounting. On the positive-$D$ strip
$1/4<F<1$, Section~12 gives positive derivative or simple upward
crossings only; the positive-radius saddle makes $T$ diverge, and
$P<0$ gives precisely the interval displayed.

\paragraph{The ordinary negative-$D$ row below $1/2$.}
Suppose $-F<D<0$ and $1/4\le F<1/2$. Sections~10 and~13
allow only simple upward crossings. To prove existence when $P<0$,
we need a point with positive derivative. Comparing the two endpoint
periods would be insufficient, since $\pi/\sqrt{F(1+D)}$ can be less
than $2\pi$, for example at $(D,F)=(-1/10,1/3)$.

Write $\rho=(1-x)^{-1}$, $q=\rho^F/F$ and $h=2E$ above the center.
Integrating the force gives the doubled potential
\begin{align*}
 R(\rho)&=A\rho^{2F}+B\rho^{2F-1}+C\rho^{2F-2}-(A+B+C),\\
 A&=(1+D)/F,\qquad B=2(1+2D)/(1-2F),\qquad C=D/(F-1).
\end{align*}
All three coefficients are positive. The well extends to infinity
in energy at both ends. For $R(\rho_\pm)=h$ with $\rho_-<1<\rho_+$,
the negative powers are bounded at the right turn and the lowest
power dominates at the left turn. Hence
\[
 \rho_+^F=\sqrt{h/A}+O(h^{-1/2}),\qquad
 \rho_-^F=(C/h)^\alpha(1+o(1)),\qquad \alpha=F/(2-2F)<1/2 .
\]
Thus $L=(\rho_+^F-\rho_-^F)/F$ satisfies
$L(h)/\sqrt h\to1/(F\sqrt A)$ strictly from below for large $h$.

Apply the classical Abel inversion for the width of a well
\cite[\S12]{mechanics} in our normalization. Integrate
$T(s)=2\int_0^s L'(v)(s-v)^{-1/2}\,dv$ against $(h-s)^{-1/2}$
on $(0,h)$. Since $L'\ge0$, Tonelli's theorem applies. The inner
beta integral equals $\pi$ and $L(0)=0$, giving
\[
 \frac{L(h)}{\sqrt h}=\frac{1}{2\pi}\int_0^1
                 \frac{T(ht)}{\sqrt{1-t}}\,dt .
\]
If $T'\le0$ throughout, the right side would be nonincreasing,
contradicting the approach from below. Thus $T'>0$ somewhere.
For $P<0$ the derivative starts negative, giving exactly one
simple zero. For $P>0$ it starts positive and no upward crossing
is possible. At $P=0$ a simple interior zero would persist on
perturbing $D$ to the $P>0$ side within this strip. Indeed
$P(-F,F)>0$, $P(0,F)\le0$ and the interior root $D_-$ is simple.
The one-zero interval is therefore $D_-<D<0$.

\paragraph{The remaining ordinary rows.}
For $1/2<F<1$, the only possible negative-$D$ region is
$-F<D<-1/2$ by Section~\ref{dual}. For the existence test use
the actual inverse width, divided by the square root of energy,
as in the preceding Abel argument. For $-1<D<-1/2$, its limit
at the infinite-energy endpoint is $1/(F\sqrt{A})$, where $A$
is the positive leading coefficient of the canonical energy
as a function of $r^{2F}$ on the right. The next radial term
puts the actual energy above $Ar^{2F}$ for large $r$. The
left-turn radius is positive, so the normalized width there
is strictly below its limit. A nonincreasing period would
make the normalized width nonincreasing by Abel inversion.
Thus a strictly positive derivative occurs at some finite
energy. The one-minimum tests of Sections~\ref{dual} and~\ref{below}
give precisely one root for $P<0$. For $P\ge0$ they exclude
a root, using the next center coefficient at $P=0$.
The same argument works on $F=1$ with the actual logarithmic
potential and limiting width $1/\sqrt{1+D}$. The $F=1/2$ line
uses the separate logarithmic comparison of Section~\ref{log}.

For $1<F\le5/4$ the left-side results of Section~5 give either strict
increase or upward crossings; the sign at the outer boundary is given
by $\mathcal G$ above. At $D=\mathcal G(F)$ there is no interior
minimum, by persistence toward $D>\mathcal G(F)$; this remains valid
at $(D,F)=(-1,5/4)$ using the reflection result on both sides of $D=-1$.
The right-side ray criterion in Section~9 gives only simple maxima for
$-1/2<D<0,\ 1<F<3/2$, with negative derivative near the outer end.
For $5/4<F<3/2$, the same section excludes zeros on
$-1<D\le-1/2$; at $D=-1$ continuity and the one-change cut criterion
exclude zeros. For $4/3\le F<3/2,\ -F<D<-1$ the jump starts
negative and has at most one sign change, giving only downward
crossings. When $D=\mathcal G(F)$, the weighted transform decreases to
zero and has no interior zero. On the saddle side $D\le-F$ the
derivative is positive.

For $3/2<F<2$ the first jump near the outer end in $-F<D<0$
is negative and has order $(t-c)^{1/2+1/m}$ with $m=2F-2$; it
gives negative divergent terminal derivative, and only one downward
crossing is possible. At $F=2$ the next term has sign of the linear
coefficient of the quadratic factor of $W(z)$; it is negative in
$-2<D<-1$, and on $-1\le D<0$ its sign is $\sgn(1+2D)$.
The constant-period case $D=-1/2$ has no isolated zeros. For $F>2$
the first jump is positive and gives positive divergent terminal
derivative on $-F<D<0$; on $-1\le D<0$ there is at most one
crossing. These signs follow by substituting
$z\sim((t-c)/A)^{1/m}e^{i\pi/m}$; at $m=2$, use the quadratic
correction $z=iw+(B/2A)w^2+O(w^3)$ for $W=z^m(A+Bz+\cdots)$.
\paragraph{The limiting exponent $m=1$.}
For $-3/2<D<0$ use the unscaled polynomial in \eqref{eq:A0},
$W=z(A+Bz-Cz^2)$, with $A=-2D>0$. Here $c=W(1)$.
For $0<u=t-c<\delta$ the right turn is real and regular.
Indeed the first positive zero of the quadratic factor to the
right of $1$ is simple, since for $D<-1$ in this interval the
second stationary value is strictly negative. The linear case
$D=-1$ also has a simple right zero.
The small solution of $W(z)=-u$ is $z=-u/A+O(u^2)$.
Before reflection it has argument $\pi$.

To identify this branch in the weak-star limit, take $m_j\downarrow1$.
Locally at zero write $W_j=A_j z^{m_j}(1+O(z))$ and invert
$z(1+B_jz/A_j-C_jz^2/A_j)^{1/m_j}$ at
$(u/A_j)^{1/m_j}\exp(i\pi/m_j)$. The inverse exists on a common
small disk by the inverse function theorem with parameters. This is
the continuation from the positive small turn on the upper bank
before reflection, with the argument followed continuously.
On every closed subinterval of $(0,\delta)$ it converges uniformly
to the negative root with this choice of argument. Translating the
cut by $c_j-c\to0$ gives the same local limit, and the right root
remains real. Exhausting the interval identifies a representative
of the limiting density. Since $F=3/2$,
\[
 J(c+u)=-\frac1F(u/A)^{3/2}+O(u^{5/2}).
\]
For $\epsilon=c-h$ the leading integral in \eqref{eq:A3} involves
$u^{3/2}(u+\epsilon)^{-5/2}$. Its integral from $\epsilon$ to
$\delta$ is $\log(\delta/\epsilon)+O(1)$ by comparison with $1/u$,
with error bounded by a constant times $\epsilon/u^2$.
The part below $\epsilon$, the remainder and the distant tail
are bounded. Thus $T'(h)\to-\infty$ logarithmically, and the
one-change bound of Section~3 applies.

Simplicity on the seam requires a second compensated slope.
Let $0<c$ be any fixed energy strictly below the actual cutoff.
For the nearby one- and two-cut representations one can choose
$p_j\in[0,1/c]$ so that
\[
 \left|(1-p_j h)G_j'(h)-\tfrac52p_jG_j(h)\right|
 \quad\text{is nondecreasing on }(0,c),
 \qquad G_j=T_j'.
\]
This is the zero- or one-change test on the differentiated
cut kernel with the linear compensation. Pass to a subsequence
of $p_j$ and use joint continuity of both energy jets at
$m=1$ to obtain the same inequality with $G=T'$.
If $G(h_0)=G'(h_0)=0$ for an isolated root, the compensated
slope vanishes throughout $(0,h_0]$. Since it is the derivative
of $(1-ph)^{5/2}G(h)$ divided by $(1-ph)^{3/2}$,
this would give $G=0$ on $(0,h_0]$, contrary to isolation.
Hence the seam root is simple.

For $D<-3/2$ keep $D$ fixed and take $m_j$ close enough that
$D<-F_j$. At equality take $D_j=-F_j$. In this last case the
quadratic leading coefficient stays away from zero, so the tail
bound and the real convergence in Section~3 still apply.
The approximating densities on this side are nonnegative.
Testing against nonnegative compactly supported functions gives
$J\ge0$ almost everywhere. Since $P(-F,F)=(2F-1)^2>0$ and
$P_D<0$ for $D\le-F$ here, \eqref{coeffs} excludes a zero
density. The strictly positive kernel gives $T'>0$ throughout.
For $m>1$ the same saddle-side sign follows directly from Section~3.
Nonnegative $D$ for $F>1$ has no zero by Section~3.
For $F\le7/32$ and the exterior of the low strip use
Sections~7, 11 and~12.

\subsection{Cut tests and the middle graph}\label{cuts}
The following multiplicity test supplements the bound of Section~5
and is used only for the classification. Write the cut representation
from Section~3, dropping a
positive constant, as
\[
 T'(h)=\int_c^\infty J(t)(t-h)^{-5/2}\,dt,\qquad 0<h<c .
\]
If the signed density changes sign once at $\alpha$, then
$H=(\alpha-h)^{5/2}T'$ is strictly monotone: differentiating the
weight introduces the factor $\alpha-t$ in the integrand.
Consequently its zeros are simple and occur exactly when the signs
of the two open-end limits are strictly opposite. This also applies
if one limit is zero: then there is no crossing.

In the middle and high two-cut cases the density starts positive and
has at most the sign pattern $+,-,+$. When there are two changes at
$\alpha<\beta$, the sign of $H'$ is the sign of
\[
 (\beta-h)^{7/2}\int_c^\infty(\alpha-t)J(t)(t-h)^{-7/2}\,dt .
\]
This is strictly increasing, because the next differentiation
introduces $\beta-t$, and $(\alpha-t)(\beta-t)J(t)$ has a fixed positive
sign on its support. Therefore $H$ is strictly monotone or has just
one stationary point, a nondegenerate minimum. The same conclusion
holds with one change; in that case $H'>0$. A positive minimum gives
no zeros, a zero minimum gives one double zero, and a negative
minimum gives as many zeros as there are strictly positive open-end
limits of $H$. In the monotone case use opposite signs at the two
ends. A density without sign changes does not require this test.
All uses of integrals at $h=0$ are justified by analytic extension
through the center and the cut being at positive distance from it.

For the middle slab set $m=2F-2\in(1/2,2/3)$ and use
$W=z^m(z^2-2kz+1)$ with $k>1$ as in Section~\ref{sec:two}:
\[
 k=\frac{\sqrt{m(m+2)}}{m+1}
          \frac{-1-2D}{2\sqrt{D(1+D)}}.
\]
It is strictly increasing in $D$. Write the turns as $R e^{\pm u}$;
$u$ runs through $(0,\infty)$ for each of these parameters.
Put $c_u=\cosh u,\ S_u=\sinh u,\ X=c_u+S_u y,\ L=R^{-2}-1$ and
$f=\sinh(mu)/\sinh((m+1)u)$. The equal-turn equations and a second
divided difference give
\[
 2k=\frac{2c_u+Lf}{\sqrt{1+L}},\qquad
 T=2\int_{-1}^1(LK-1)^{-1/2}\frac{dy}{\sqrt{1-y^2}},
 \quad K=\frac{S_u}{\sinh((m+1)u)}
                 [e^{-u},X,e^u]\,z^{-m}.
\]
The smaller $R$ branch persists, since
$f(2c_u-f)=1-[\sinh u/\sinh((m+1)u)]^2<1<k^2$. In particular
$L>2(c_u-f)/f$ and $L$ increases with $k$.
Let $x=1/L$ and $B=-K_u/K$. The sign of $T_u$ is the sign of
\[
       \langle B\rangle_x-\frac{L_u}{L},
 \qquad d\mu_x\ \propto\ K(K-x)^{-3/2}(1-y^2)^{-1/2}\,dy .
\]
The Stieltjes representation of $z^{-m}$ writes $K$, up to a positive
factor independent of $y$, as
\[
 \int_0^\infty
 \frac{v^{-m}\,dv}{((v+w)^2-1)(v+w+y)},\qquad w=\coth u.
\]
In differentiating $\partial_w\log K$ by $y$, one obtains the mean
of $(v+w+y)^{-2}$ plus the covariance of the two increasing
functions
\[
 -\frac{2(v+w)}{(v+w)^2-1}-\frac1{v+w+y},
 \qquad -\frac1{v+w+y}.
\]
It follows from $w'<0$ that $B$ increases strictly in $y$.
Since $K$ decreases in $y$, $\langle B\rangle_x$ increases strictly
in $x$. On the other hand
\[
 \frac{L_u}{L}=\frac{2(1+x)(-f'-2S_ux)}{f-2(c_u-f)x}
\]
decreases strictly in $x$. Its differentiated numerator, up to positive
factors, is
\[
 -f'(2c_u-f)-2S_uf-4S_ufx+4S_u(c_u-f)x^2<0 .
\]
Indeed $2(c_u-f)x<f$, and $(c_u f)'>0$ gives
$-f'/f<S_u/c_u$. Thus at fixed $u$ the sign test decreases strictly
as $D$ increases; it also has a strictly negative $D$ derivative at a zero.

At $D=d_c$, the center value vanishes. If $F\le F_3$,
$H'(0)\ge0$ by \eqref{coeffs} and the cut test shows $H(h)>0$
for $h>0$. The strict parameter comparison excludes a negative value
or a zero on its left. If $F>F_3$, the derivative is negative near
the center at $d_c$. For $D$ sufficiently near $-F$ it is positive:
the double-branch interval starts before the first possible ray
zero of the single branch, and its jump increases wherever it is
nonpositive (Section~\ref{sec:two}). The set of $D$ giving a negative value is
therefore an upper interval. Its boundary $d_*$ is strictly below
$d_c$. It has positive outer-end derivative: the density starts
positive with order $(t-c)^{1/2+1/m}$, so that $T'(c-)$ is finite
and $T''(h)\to+\infty$ as $h\uparrow c$. A zero outer limit would
force a negative value immediately before the outer end. Both
endpoint exclusions persist locally, using the center expansion and
the outer coefficient away from its zero (or directly the local
integrable cut estimate). Thus the threshold has an interior double
zero. The cut minimum is nondegenerate and the parameter comparison
makes it transverse, giving the unique analytic graph.
The counts on and beyond it now follow from the cut test.

\paragraph{Identification of the middle endpoints.}
At $L_3=(D_-(F_3),F_3)$ use the center curve of
\cite[Thm.~4.3 and Rem.~4.4]{mv}. In the coordinate of
\eqref{coeffs}, write $Z=24\partial_t(T/(2\pi))=P+Q_4t/48+ct^2+O(t^3)$.
Here $c>0$ and $(P,Q_4)$ are local coordinates by the simple
crossing on the ellipse. Solving $Z=Z_t=0$ for these coordinates
gives $Q_4=-96c_0t+O(t^2)$ and $P=c_0t^2+O(t^3)$, where $c_0$
is the value of $c$ at the weak center. Only $t>0$ is physical.
This gives precisely one half-branch. The sign change along $D_-$
places it at $F>F_3$, with $D<D_-(F)$.
By uniqueness on each slice it is $d_*$ there.

At the outer end use the threshold characterization of the same
graph. For $F_3<F<4/3$, the actual outward period derivative has a
negative value at some interior energy precisely when $D>d_*(F)$
within the middle strip. Let $G=\mathcal G(4/3)$, the unique zero
of the actual outer coefficient on the seam. At $F=4/3$, each
fixed $D>G$ sufficiently close to $G$ has a negative derivative
at a fixed interior energy, by the signed outer-coefficient test.
Joint regularity preserves that witness below the seam, proving
$\limsup d_*(F)\le G$. For a fixed $D<G$ with positive center
coefficient and positive limiting outer coefficient, split the
energy interval into a center neighborhood, a compact regular
middle interval, and the terminal cut. The joint center and
terminal estimates and strict positivity on the intervening
compact interval exclude any negative value for $F$ sufficiently
close to $4/3$. The center witness at $D_-(4/3)$ persists slightly
to its left, giving a strict upper cap below $D_-(4/3)$ for the
threshold and therefore $G<D_-(4/3)$. Now take $D\uparrow G$ to get
$\liminf d_*(F)\ge G$. This recovers the endpoint described in
\cite[Prop.~4.4(b1)--(b5) and Rem.~4.5]{outer}.

The actual outer cutoff varies continuously at $(G,4/3)$.
Every accumulation value of the fold energies lies between zero
and that cutoff. The positive center coefficient excludes zero.
A regular interior limit would have $T'=T''=0$ by joint
continuity, contrary to simplicity on $F=4/3$. The fold energy
thus tends to the actual outer cutoff.

\subsection{Transversality at horizontal tangencies}\label{transverse}
Use $m=2F-2$ in both strips. This is two less than the exponent
called $m$ in Section~13. Write
\[
 U=z^m(z^2-2kz+1),\qquad Q=s(z^2-2kz+1-ez^{-m}).
\]
In the low strip $s=-1$, $e=h$ in \eqref{eq:U1}, and
\[
 k=b/2=\frac{(1+2D)\sqrt{F(1-F)}}{(2F-1)\sqrt{-D(1+D)}}<-1.
\]
The derivative of $(1+2D)/\sqrt{-D(1+D)}$ is
$1/(2[-D(1+D)]^{3/2})$. In the high strip $s=1$, $k>1$ is
given by the formula in Section~\ref{cuts}, with $k_D>0$.
Here $e$ is the value of the scaled $W$ at either turn in
Section~3.2, decreasing affinely with outward energy.
Thus $(m,k)$ are regular coordinates in either strip.
Between the simple positive turns $l<b$, $Q>0$ and the period is
a positive parameter factor times $\int_l^b Q^{-1/2}\,dz$.
Since $Q_E$ is a positive multiple of $z^{-m}$, the outward
derivative is a positive factor times
\[
 Y=-\fp\int_l^b z^{-m}Q^{-3/2}\,dz .
\]
At $Y=Y_e=0$ the chain rule terms from varying the energy and the
prefactor vanish in both parameter derivatives.

\paragraph{Finite parts.}
For an analytic weight on a neighbourhood of the turning interval
factor $Q=(z-l)(b-z)q_0(z)$ with $q_0>0$ and move the endpoints
affinely to $0,1$. The integral with power $\nu$ of $Q$ now has
weight $x^\nu(1-x)^\nu$ times a smooth factor analytic in the
parameters and entire in $\nu$. Subtracting finitely many Taylor
terms at each end continues the integral meromorphically to any
fixed left half-strip, with possible poles only at negative integers.
This defines the finite parts. Differentiate at fixed $z$ or integrate
by parts first for $\Re\nu$ sufficiently large, where all boundary
terms vanish. Continuation proves the resulting identities at
$-1/2,-3/2,-5/2,-7/2$, including the derivatives with respect to $m$.
Logarithms of $z$ are regular because $l>0$.

Suppose $Y=Y_e=Y_k=0$, and define
\[
 \mathcal L[g]=\fp\int_l^b g(z)z^{-2m}Q(z)^{-5/2}\,dz .
\]
From the three vanishing conditions and Euler integration by parts,
\[
 \mathcal L[1]=\mathcal L[z^m]=\mathcal L[z^{m+1}]
                        =\mathcal L[z^{m+2}]=0 .
\]
Here $Y_e,Y_k$ give the first and third equalities; $Y$ gives a
relation between $z^m$ and $z^{m+2}$. To obtain the other independent
relation use $j=0$ in the identity $\mathcal L[\Psi_j]=0$, where
\[
 \Psi_j=(j-m-2)z^{m+j+2}+(1+2m-2j)kz^{m+j+1}
               +(1-m+j)z^{m+j}-(1+m/2+j)e z^j.
\]
This identity is the integral of
$\frac{d}{dz}(z^{j-m+1}Q^{-3/2})$ (the nonzero sign factor $s$
is immaterial).

Write $\mathcal E=z\partial_z$ and
$\Pi(\xi)=\xi(\xi-m)(\xi-m-1)(\xi-m-2)$. The functional
$\mathcal L$ factors through a positive functional $\Lambda$ of
$\Pi(\mathcal E)g$. To see this, subtract the Hermite interpolant of
$g$ in the four annihilated powers, matching values and first
derivatives at $l$ and $b$. If $\Pi(\mathcal E)g>0$, the remainder
is positive on $(l,b)$: compare its value at an interior point to
the Hermite remainder of $z^\gamma$ for $\gamma>\max(0,m+2)$.
The latter is positive by the ordered exponential Vandermonde
determinant in $\log z$ (use coalescing nodes for the endpoint
derivatives). Subtracting a multiple of that remainder to add one
interior zero and using weighted Rolle for the four real Euler
factors gives a positive multiplier. The remainder vanishes to
order two at the two ends, so it has an ordinary convergent integral
against the positive weight. Nonnegative input follows by adding a
positive constant and taking a limit. More formally one solves
$\Pi(\mathcal E)g=v$ with fixed zero initial data in $\log z$; solution
ambiguity is in the annihilated span. Thus $\Lambda$ is positive,
bounded on continuous inputs, and strictly positive on positive
inputs. Its moments $M_j=\Lambda[z^j]$ are positive and log-convex
in $j$ by H\"older's inequality.

Differentiating in $m$ and adding $s\mathcal L[\partial_j\Psi_j|_0]/(m+2)$
reduces the expression to
\[
 Y_m=\frac{3s}{m+2}\mathcal L[z^m(1-kz)\log z]
     =\frac{3s}{m+2}\bigl(2mM_m+k(m+1)M_{m+1}\bigr).
\]
For $m>2,\ k>1$ this is positive. In the low case let $q=-k>1$
and $-2<m<-1$. Applying $\Pi(\mathcal E)$ to $\Psi_m$ gives
\begin{align*}
 0&=A M_{2m}-q C M_{2m+1}+B M_{2m+2},\\
 A&=\Pi(2m)>0,\qquad C=\Pi(2m+1)>0,\qquad B=-2\Pi(2m+2)>0.
\end{align*}
Consequently
\[
 q\frac{M_{m+1}}{M_m}\ge q\frac{M_{2m+1}}{M_{2m}}>
      \frac{A}{C}=\frac{2m(m-2)}{(2m+1)(m+1)}
      >\frac{2m}{m+1}.
\]
The bracket in $Y_m$ is positive, so $Y_m<0$ when $s=-1$.

By the strictly positive second derivative proved in Section~13
and by the cut test in Section~\ref{cuts}, respectively, any
low or high double zero satisfies $Y_{ee}>0$. At a stationary
zero the change of energy contributes a squared nonzero derivative
and the normalizing multiplier is positive. The implicit function
theorem solves $Y_e=0$ locally for $e=e(m,k)$. For
$\mathcal R(m,k)=Y(e(m,k),m,k)$ one has
$\mathcal R_m=Y_m$ and $\mathcal R_k=Y_k$.
If $\mathcal R_k=0$, the computation above gives
$\mathcal R_m<0$ in the low strip and $\mathcal R_m>0$ in the high
strip. Thus $\mathcal R=0$ is a regular local analytic curve.
Its negative side splits the zero into two simple zeros, by strict
local convexity in $e$ and positivity on either side of the
original minimum. Section~\ref{topology} proves that projection to
the parameter plane introduces no additional sheets.

\subsection{The low axis endpoint}\label{axis}
Let $r=1/F-1$, $n=r-1$, $a=-D/(1+D)>0$. Use the potential
\[
 V(X)=X^2+A X^{-n}+B X^{-2r},\quad A=\frac{2(1-a)}{n},\quad B=\frac{a}{r},
\]
which is the mechanical potential of Section~11, with no subtraction
of its minimum. For the unshifted energy $E$ put
$y_0=(A/E)^{1/n}$, $\tau=y_0/\sqrt E$,
$v=B/A^2$ and $\lambda=B/(Ey_0^{2r})$. Then $\tau^2=v/\lambda$,
$E=E_s\lambda^{n/(r+1)}$, where $E_s=A(A/B)^{n/(r+1)}$.
With $I=T$ up to a positive normalization independent of energy,
\begin{align}
 I(E)&=\tau\int\frac{dy}{\sqrt{1-\tau^2y^2-W(y)}},
            &W(y)&=y^{-n}+\lambda y^{-2r},\\
 I(E)&=\frac{\pi}{2}-\tau J(r,\lambda)+o(\tau),
            &J(r,\lambda)&=\lim_{K\to\infty}
     \left(K-\int_{W^{-1}(1)}^K\frac{dy}{\sqrt{1-W(y)}}\right).
 \label{axisexp}
\end{align}
The first integral is between its two turns. The expansion holds
locally uniformly in $(r,\lambda)$ for $\lambda>0$, $3\le r\le25/7$,
including $\partial_r^i\partial_\lambda^j$ for $0\le i\le1$,
$0\le j\le3$ at fixed $a$, with one-sided derivatives at the ends.
More precisely, for $0<L\le\lambda\le U<\infty$ the remainder
$\mathscr E=I-\pi/2+\tau J$ satisfies
\[
 |\partial_r^i\partial_\lambda^j(\mathscr E/\tau)|
 \le C_{L,U}\tau^{n-1}(1+|\log\tau|),\qquad a\downarrow0 .
\]

Here are estimates supporting the differentiated expansion. Compare
with $\tau\int_0^{1/\tau}(1-\tau^2y^2)^{-1/2}dy$. Below a fixed large
$K$, factor the simple lower root and use a squared displacement
from it. After subtracting the $\tau=0$ difference this portion is
$O(\tau^3)$. On $[K,b_0/\tau]$, with fixed $0<b_0<1$,
expand the difference after subtracting its value at $\tau=0$.
The leading term before the exterior factor $\tau$ is
\[
 \frac12 y^{-n}\bigl((1-\tau^2y^2)^{-3/2}-1\bigr);
\]
the remainder is $O(\tau^2 y^{2-2n})$. This is integrable uniformly
for $2\le n\le18/7$. On this range $3-n\ge3/7$, so the leading
term and the missing tail satisfy
\[
 \tau^3\int_K^{b_0/\tau}y^{2-n}\,dy
 \le\frac{b_0^{3-n}}{3-n}\tau^n,\qquad
 \tau\int_{b_0/\tau}^\infty y^{-n}\,dy
 =\frac{b_0^{1-n}}{n-1}\tau^n .
\]
The first bound uses $(1-z)^{-3/2}-1=O(z)$ on $[0,b_0^2]$.
An $r$ derivative costs at most a factor $O(1+|\log\tau|)$. For the upper turn put $x=\tau y$.
On $x\ge b_0$ use
$u=x^2+\tau^n x^{-n}+\lambda\tau^{2r}x^{-2r}$.
The transformed upper integral has weight $(1-u)^{-1/2}$ and
Jacobian $\dd x/\dd u$. Its lower limit stays away from $1$, and the
inverse Jacobian is analytic up to $u=1$ for small coefficients.
The substitution $u=1-(1-u_0)t^2$, where $u_0$ is the lower limit,
removes the endpoint singularity. The upper integral is therefore
jointly analytic in the two small coefficients and has difference
$O(\tau^n)$.
To check the moving divisions, use $x=\tau y$ on the missing
tail and on $b_0/2\le\tau y\le b_0$. Both have fixed bounds in $x$
and the $r$ derivative costs at most $1+|\log\tau|$ after integration,
since $\int_{b_0}^\infty x^{-n}(1+|\log x|)\,dx$ is uniformly finite.
Equivalently, in differentiating the middle integral its boundary
term is the integrand times a derivative of $b_0/\tau$.
After the outside factor, the integrand there is $O(\tau^{n+1})$
and the moving length is $O(1/\tau)$. Each further endpoint
$y$ derivative gains a factor $O(\tau)$, compensating the next
length factor. For the bulk, $\lambda\partial_\lambda\tau=-\tau/2$
and $\partial_r\log\tau$ is bounded for fixed $a$ uniformly as
$a\downarrow0$. On the middle interval $\tau\partial_\tau$ preserves
the factor $(\tau y)^2$ in the subtracted integrand, and differentiating
$W$ in $\lambda$ only introduces the faster power $y^{-2r}$.
The same estimates therefore hold through the indicated orders.
Division by $\tau$ gives the asserted uniform decay since $n\ge2$.

Let $d=\lambda W^{-1}(1)^{-2r}$. Then $0<d<1$,
$\lambda=d(1-d)^{-2r/n}$ and
\[
 \frac{J}{\sqrt\lambda}=\frac{1-d}{\sqrt d}j(r,d),\qquad
 j=1-\int_1^\infty
       \left[(1-(1-d)y^{-n}-d y^{-2r})^{-1/2}-1\right]dy .
\]
The derivative of $J/\sqrt\lambda$ has the sign of
\[
           \mathcal A(r,d)=2d(1-d)j_d-(1+d)j .
\]
There is exactly one $r_*\in(3,19/6)$ with
$\max_{0\le d\le1}\mathcal A(r_*,d)=0$; define $F_*=1/(1+r_*)$.
For completeness let $A_0=y^{-n},B_0=y^{-2r}$ and
$V_0=1-(1-d)A_0-dB_0$. Then $j>0$ for $r>3$,
$j_d>0$, $j_{dd}<0$. The derivative $\mathcal A_r$ is strictly
negative, since after removing $\log y/V_0^{3/2}$ its integrand is
\[
 -\tfrac12(1-d)(1+3d)A_0+d(1-3d)B_0
 -\frac{3d(1-d)(A_0-B_0)((1-d)A_0+2dB_0)}{2V_0},
\]
and $B_0\le A_0$. Also $\mathcal A_d<0$ for $d\ge1/5$.
For $d\le1/5$, the bound
$j_{ddd}/(-j_{dd})\le5/(1+2d)$ follows from
$(A_0-B_0)/(1-A_0)\le2$; hence
$\mathcal A_{dd}<0$, since $3-13d-8d^2>0$.
At $r=3$, $j(3,0)=0$ and $\mathcal A_d(3,0)>0$.
At $r=19/6$,
\[
 j(r,0)=(n/2-1)\int_1^\infty\frac{A_0}{\sqrt{1-A_0}}dy,
 \qquad j_d(r,0)<\int_1^\infty\frac{A_0}{\sqrt{1-A_0}}dy .
\]
Concavity in $d$ gives
$\mathcal A\le j_d(r,0)/12-j(r,0)<0$ there. These inequalities prove
the stated uniqueness and the nondegeneracy of the interior maximizer
at $r_*$. The defining interval for $r_*$ gives
$6/25<F_*<1/4$. For illustration, numerical evaluation gives
$F_*\simeq0.24545$.

The dual minimum $M$ entering the convexity coordinate, in this
energy convention, satisfies
$M/E_s=\max_{u>0}(u^{-n}-u^{-2r}-v u^2)$ and has a positive
analytic limit as $v\to0$. Put
$\lambda_M=(M/E_s)^{(r+1)/n}$. Then the coordinate of Section~13 is
$w=(\lambda-\lambda_M)/(\lambda+\lambda_M)$. The normalized convex
function $\cosh(k_0\log(E/M)) E I_E/\sqrt v$, where
$k_0=(r+1)/(2n)$, converges on compact $\lambda$ intervals by
\eqref{axisexp} to
\[
 -\frac{r+1}{n}\cosh\!\left(\tfrac12\log(\lambda/\lambda_{M,0})\right)
            \lambda\partial_\lambda(J/\sqrt\lambda).
\]
For $r>3$ this tends to $+\infty$ at both ends; the respective orders
are $1/\lambda$ and $\lambda^{1/(2r)}$. For $r<r_*$ it has a negative
value, for $r>r_*$ it is positive throughout, and at $r_*$ it has one
nondegenerate zero minimum with strictly positive $r$ derivative.
\paragraph{Passage to the actual minimum.}
Denote the normalized function by $g(a,F,w)$ and its limit by
$g_0(F,w)$. At fixed $w$ put
\[
 \lambda=\lambda_M(a,r)\frac{1+w}{1-w},\qquad r_F=-1/F^2 .
\]
On compact $w$ intervals in $(-1,1)$ this stays in a compact
positive $\lambda$ interval, uniformly for nearby $F$ and small
$a$. Those intervals are physical since $E_s\to\infty$ and the
center energy stays bounded. The maximum defining $M/E_s$ at
$v=0$ is unique and nondegenerate, by differentiation. Thus
$\lambda_M$ and its $r$ derivative converge locally uniformly.
The preceding bounds, $\tau/\sqrt v=1/\sqrt\lambda$ and
$E\partial_E=((r+1)/n)\lambda\partial_\lambda$ give uniform
convergence of $g,g_w,g_{ww},g_F$ there. At fixed $a$ and $w$,
the operator on the scaled profile is
\[
 r_F\,\partial_r+
 r_F\,\frac{1+w}{1-w}(\partial_r\lambda_M)\,\partial_\lambda.
\]
At the limiting zero minimum $w_*$ the second term vanishes,
so $(g_0)_F(F_*,w_*)<0$.

Choose a closed interval $K$ about $w_*$ inside $(-1,1)$ so small
that $(g_0)_F<0$ on $K$ at $F_*$. The two endpoint values exceed
the value at $w_*$. Both gaps and a uniform bound $g_F<-\eta<0$
persist for $|F-F_*|\le\delta$ and $0<a<a_0$, after shrinking the
window. By convexity the global minimizer is in the interior of
$K$, since the secants on the two sides of $w_*$ have opposite
signs. Testing the minimizer at $F_1$ in the profile at $F_2>F_1$
shows that $\min_K g$ decreases by at least $\eta(F_2-F_1)$.
The minimum is continuous and has opposite signs at the ends
of the window by uniform convergence. For each such $a$ there
is exactly one zero minimum. Its parameter tends to $F_*$
by the same argument on smaller windows. For $a>0$ the implicit
function theorem applies to $(g,g_w)$ since $g_Fg_{ww}\ne0$ there.
This proves a single analytic half-branch in the open strip.

At any other limiting $r>3$ in the range, a negative limiting
value persists, or the limiting profile is everywhere positive.
In the latter case the divergent end values give two fixed probes
above an interior value. Convexity confines the minimum between
them, where uniform convergence keeps it positive. Both alternatives
exclude a double zero. For the corner $r=3$, $\mathcal A_d(3,0)>0$
and $\mathcal A(3,0)=0$ give two fixed positive
$\lambda_1<\lambda_2$ with $J(3,\lambda_1)/\sqrt{\lambda_1}<
J(3,\lambda_2)/\sqrt{\lambda_2}$. By \eqref{axisexp},
$I(E_1)>I(E_2)$ for every sufficiently small $a>0$ and $r$
sufficiently close to $3$ from above, independently of their
relative rates of approach. The resulting negative derivative
somewhere excludes a zero minimum also at this corner.

\subsection{Exhaustion and connections}\label{topology}
In the low strip the outward sign is positive near the end. One
convenient stronger control is that the normalized convex function
tends to $+\infty$ there. In the notation of Section~13, with
$p=2-2F>1$, $m_0=2F$, the positive energy profile satisfies
$H(z)\ge z^{m_0}$ and $H(z)\ge z^{-p}$. Extend its period by zero
below the center energy. Tonelli gives the exact nonnegative deficit
\[
 \int_0^R(T_\infty-T(h))\,dh
 =4\int_0^\infty z^{-p/2}
    [\sqrt{(R-z^{m_0})_+}-\sqrt{(R-H(z))_+}]\,dz .
\]
Restricting $z<R^{-1/p}$ gives a lower bound of order $R^{1-1/p}$.
By the finite zero bound and the limiting period, the terminal
derivative is positive: otherwise the period would approach its
limit from above, inconsistent with the growing deficit.
If the convex normalization were bounded above, the terminal
derivative would be $O(h^{-1-k_0})$ with
$k_0=1/[2(1-2F)]>1/p$, contradicting the same lower bound after
integration. The divergence and convexity give a uniform positive
outer segment locally in parameter space by comparison at two fixed
energy points.

For the left edge of the low candidate strip one may use a tangent
certificate. Write
\[
 U_0=\frac{1+D-F}{F(1-F)(1-2F)},\quad
 R_0=\frac{-D}{1+D}\left(\frac{1+D-F}{D+F}\right)^{2k_0},\quad
 w_0=\frac{R_0-1}{R_0+1}.
\]
Indeed the center value is a positive multiple $C_0P$, and its $w$ derivative is
$C_0[(1+k_0w_0)P+U_0Q_4/48]/[k_0(1-w_0^2)]$ by the chain rule.
The sign of this tangent extrapolated to $w=1$ is
the sign of $U_0Q_4/48+(1+k_0+2k_0w_0)P$. For $P\ge0$ we can
replace $w_0$ by the lower bound $(Y-X)/(X+Y)$,
where $X=(1+D)(D+F)$, $Y=-2D(1+D-F)$:
the underlying ratio is at least $3$ and $3^{7/9}>2$.
Multiplying that lower bound by $48F(1-F)(1-2F)(X+Y)$ gives
\begin{align*}
 &(1+D-F)(X+Y)Q_4\\
 &\quad+24F(1-F)\left[2(1-2F)(X+Y)+(X+Y)+2(Y-X)\right]P .
\end{align*}
On $D=-1/25-21u/100,\ F=(7+v_0)/32$ its Bernstein coefficients
of degrees $(7,6)$ on the unit square are positive, with minimum
$133969697513/80000000000000$ at index $(0,3)$. This finite identity
can be checked by replacing a monomial $u^i v_0^j$ at index $(k,l)$ by
$\binom{k}{i}\binom{l}{j}/(\binom7i\binom6j)$. Convexity now
excludes every zero for $P\ge0$ on the left part of the strip,
and supplies an open exclusion at $D=-1/25$.

\paragraph{Projection and escape of the energy.}
In either strip a double zero has $P>0$, by the cut or convexity
test, and it is the only zero at that parameter. To justify the
projection of the local curves of Section~\ref{transverse},
use the section of \cite[Rem.~2.6]{outer}, recalled in
Section~\ref{axiscrit}. Write $\sigma$ for its coordinate, increasing
from the outer end $0$ to the center $1$. Along a convergent
sequence of parameters with double zeros take a subsequence
with $\sigma$ convergent. At a limit strictly between $0$ and $1$,
local analytic dependence of the period and its derivatives
on a regular section gives another stationary zero of the derivative.
The section need only vary continuously in the parameters here,
since one can differentiate on a fixed local transversal. The only isochrone in the closures of these two regions is $(0,1/4)$ (see \cite{loud,cj} and \cite[\S4, p.~160]{mv}). The two-energy test in Section~\ref{axis} already excludes every approach to this corner by low folds.

At a center limit one needs $P=Q_4=0$ by \eqref{coeffs} and its
derivative. Away from the low axis, substitution on the exceptional
slices of the resultant leaves only the corresponding weak centers
$L_2,L_1$ in the two candidate regions. All limits on the low axis,
including the corner $(0,1/4)$, are treated in Section~\ref{axis}. For an outer limit in the interior of the high wedge,
the first positive cut term gives uniform terminal positivity
on a joint parameter and energy neighborhood. The separate
wall estimates below treat the cases in which that estimate
degenerates. This excludes outer escape over compact interior
parameter sets.

For the low strip, the uniform terminal positivity proved at the
start of this section prevents outer escape on compact subsets
with $-1/25\le D<0$, $7/32\le F<1/4$. The axis has its own
uniform estimates in Section~\ref{axis}. We have therefore ruled
out escape at either energy endpoint over compact subsets of
the open $P>0$ regions, using the high-wedge terminal estimate above. In particular the projection there is proper. Over a point
of its image there is only one stationary zero, so any sequence
outside its local implicit-function chart projecting to that point
would have a subsequence converging to the very same zero. This
contradiction proves that the image is an embedded analytic
one-manifold.

\paragraph{Low ends.}
There is no exit at $D=-1/25$ by the tangent estimate, or at
$F=7/32$ by center positivity, strict interior positivity and
the uniform outer estimate. At $F=1/4$, $-1/25\le D<0$, the
center sign is negative. At $P=0$, if $Q_4>0$ the convex
profile increases from zero and if $Q_4<0$ a negative interior
value persists nearby. In both cases the center limit is excluded
as well. At $L_2=(D_+(F_2),F_2)$ the expansion of
Section~\ref{cuts} for $Z=Z_t=0$ applies with $c_0>0$.
It gives exactly the positive-$t$ half of the curve in
\cite[Thm.~4.3 and Rem.~4.4]{mv}, with $F>F_2$ and $P>0$.
There is no interior zero at the limiting weak center since
the convex profile has zero value and slope at its left endpoint.
The remaining end is $(0,F_*)$. Section~\ref{axis} confines every
nearby zero minimum to the same compact $w$ interval and gives
exactly one half-branch there.

\paragraph{High ends.}
For $F\ge100$ the high-wedge derivative is strictly positive
by the radius bound and Abel comparison in
Appendix~\ref{app:actualproof}. Thus the high fold parameters have
compact closure in $[-100,-1]\times[2,100]$. The three walls are
treated by joint estimates. At $D=-F$ with $F>2$ the near-saddle
gap estimate gives strict positivity throughout the actual
energy interval on the inner side of that wall. At $D=-1$ with
$F>5/2$, the uniform terminal lower bound for the real angular
period derivative and the positive center and interior signs
exclude fold limits. For $2\le F\le5/2$, the same wall has $P<0$.
On $F=2$, away from $D=-2$, the limiting cut test excludes
interior or terminal escape of a double zero. These exclusions
apply to joint limits of parameters and energies.

At $P=0$ in the interior the cut test excludes a stationary
critical zero at positive energy. At the center end
$L_1=(-3/2,5/2)$ the same expansion as at $L_3$ applies with
$c_0=567/80$, $P_D\ne0$ and
$\frac{d}{dF}Q_4(D_-(F),F)|_{F=5/2}=576$.
It gives the unique physical half-branch with $F<5/2$.
This agrees with the center classification of
\cite[Thms.~4.1 and~4.3]{mv}. At the outer end $(-2,2)$,
the two-clock calculation in Appendix~\ref{app:actualproof}
gives a unique incoming half-branch and exhausts the nearby
positive-section double zeros. The breaking parameter is
$(D+F)$ times a positive unit. The two-clock solution has
positive breaking parameter for $F>2$ and tends to zero,
so its graph enters the open high wedge. The positive center
coefficient and the absence of an interior stationary zero at
$(-2,2)$ force the section coordinate of any such limiting folds
to tend to zero. Hence this same half-branch exhausts all
approaches to that endpoint.

\paragraph{Connecting the ends.}
The stationary-energy charts patch by uniqueness, giving
one analytic level equation $\mathcal R=0$ on the open set
where the minimum exists. In the normalized parameter plane
the level tangent field is $(\mathcal R_m,-\mathcal R_k)$
up to one fixed sign. The sign test in
Section~\ref{transverse} makes its horizontal tangents point
in the same direction. A compact component would give a
complete nonvanishing tangent flow. Its local charts make
each orbit open in the component, and uniqueness makes
intersecting orbits identical. Connectedness gives a single
orbit, and compactness and local injectivity give a least
period. Rescale it to a simple closed trajectory $\gamma$
of period one. The nonzero directions of
\[
 \int_0^1\gamma'(u+tv)\,dv,\qquad 0\le t\le1/2,
\]
give a homotopy from the velocity directions to the
half-period chord directions. The former avoid the negative
real ray after orienting the tangent field. Hence they have
a continuous real argument with equal endpoint values.
Subdividing the homotopy parameter into uniformly close
slices transports such an argument to the final slice.
Opposite half-period chords there are antipodal, so any
continuous real argument changes by the same odd multiple
of $\pi$ on each half of the period. Its endpoint values
cannot agree. This excludes compact components.

Every remaining connected component of the embedded manifold
is an open interval. Its ends leave compact subsets of the open
region by properness, since a component is closed in the manifold.
The cluster set of an end is the intersection of nested compact
connected closures of tails in the bounded parameter rectangle.
It is nonempty and connected, hence a singleton by the finite
list of possible endpoints. The preceding local descriptions
exhaust the folds in a sufficiently small neighborhood of each
endpoint. Two ends cannot use the same half-branch, since its
punctured terminal subarcs are connected intervals. Each of the
two half-branches in each strip exists, and neither can terminate
in the open region. There is consequently one arc in each strip.
The middle connection was proved separately in Section~\ref{cuts}.

\paragraph{Separation and counts.}
In the low rectangle $-1/25<D<0$ one has $P_F<0$,
$P(D,7/32)>0$ and $P(D,1/4)<0$. The positive-center chamber
is therefore an open connected strip below a continuous upper graph.
In its complement of the fold, the count is locally constant and
takes values $0$ and $2$. At each fold the regular local minimum
equation gives neighborhoods with two connected sides, one of
each count. For either count, the component of the local side
is locally constant along the fold. Connectedness of the fold
forces a single such component along its entire length.
Any other component of that count would be open in the chamber.
Its closure could meet neither the fold, by the local side
description, nor the opposite count, by local constancy.
It would therefore also be closed in the chamber, a contradiction.
Thus the two count sets are the two connected components.
The negative limiting minimum selects the two-zero side next to
the right edge above $F_*$, and the strict comparison at the left
edge selects the zero side. The high-strip counts follow by the
slice argument below.

\subsubsection{The high arc is a graph}
A second-derivative test rules out turning back in $F$ on the high
arc. At a hypothetical stationary value of $m$ along the arc we have
$Y=Y_e=Y_k=0$. Set
\[
 \mathcal B[g]=\fp\int_l^b z^{m/2}(U-e)^{-7/2} g(z)\,dz
\]
and let $s_0<R_0$ be the two stationary radii of $U$; in the high
two-branch region $0<l<s_0<b<R_0$. The previous functional is
$\mathcal L[g]=\mathcal B[(U-e)g]$. An integration by parts in
$z^F g(U-e)^{-5/2}$ gives
\begin{equation}
 \mathcal B[z^m(z-s_0)(z-R_0)g]
              =\frac{2\mathcal L[(\mathcal E+F)g]}{5(m+2)}.
 \label{EulerB}
\end{equation}
Hence for $\deg p\le4$ the functional $\mathcal B[z^{2m}p(z)]$
equals $A_1 p(s_0)+A_2p(R_0)$. Indeed division by
$(z-s_0)(z-R_0)$ leaves a linear remainder and the quotient has
degree at most two. The quotient term vanishes by \eqref{EulerB}
with $g=z^m p_2$ and the three annihilated powers.
We use this evaluation only on polynomials of degree at most four.
Take $g=z^m/(z-R_0)$ in \eqref{EulerB}. The left side
simplifies to $\mathcal B[z^{2m}(z-s_0)]=A_2(R_0-s_0)$.
For its sign, put $A=m+F-1$ and $r=R_0$. Direct differentiation
gives $(\mathcal E+F)g=z^m j_0(z)$, with
\[
 j_n(z)=-\frac{A n!}{(r-z)^{n+1}}
        -\frac{r(n+1)!}{(r-z)^{n+2}},\qquad j_n'=j_{n+1}.
\]
The three successive operators $\mathcal E-m$,
$\mathcal E-(m+1)$, $\mathcal E-(m+2)$ give $z^{m+3}j_3(z)$.
Applying $\mathcal E$ gives
$z^{m+3}((m+3)j_3+zj_4)<0$ on $[l,b]$. Hermite positivity
therefore gives the required negative value of the right side
and $A_2<0$.
Next take $g=(z^m-s_0^m)/(z-s_0)$. The left side is
\[
 A_1(s_0-R_0)(1-U(s_0)/e),
\]
since $\mathcal L[z^m(z-R_0)]=0$ gives
\[
 e\mathcal B[z^m(z-R_0)]
 =\mathcal B[z^{2m}(z^2-2kz+1)(z-R_0)] .
\]
This reduces both terms to polynomials before evaluation.
To determine the right side write
$g=m\int_0^1(s_0(1-t)+tz)^{m-1}dt$. For $w=(a+bz)^{m-1}$,
\[
 \mathcal E(\mathcal E+F)w
 =(m-1)\left[(F+1)bz(a+bz)^{m-2}
                      +(m-2)(bz)^2(a+bz)^{m-3}\right].
\]
For each summand the other three Euler factors act as
$-z^{m-1}\partial_u^3[u^{m+2}(\cdot)(1/u)]$, $u=1/z$.
The resulting third derivatives of $u^3(au+b)^p$ are positive:
after division by $(au+b)^p$ the Bernstein coefficients in
$x=au/(au+b)$ are
$6,6(p+1),3(p+1)(p+2),(p+1)(p+2)(p+3)$, with
$p=m-2$ or $m-3>-1$. Thus $\mathcal L[(\mathcal E+F)g]<0$
by Hermite positivity. Since $U(s_0)>e$, we obtain $A_1<0$.

Now $\nabla^2_{e,k}Y$ is $-15/4$ times the $\mathcal B$ matrix of
$(1,2z^{m+1})$. In this matrix one may replace $1$ by $U/e$:
the differences are annihilated by the four moments of $\mathcal L$.
The resulting two vectors at the stationary radii, after removing
$z^m$, are $(P_{\rm quad}(s_0)/e,2s_0)$ and
$(P_{\rm quad}(R_0)/e,2R_0)$, with $P_{\rm quad}=z^2-2kz+1$.
They are independent since the two quadratic values have opposite
signs. Because both $A_i<0$, the Hessian is positive definite.
At such a point $\mathcal R_k=0$ and $\mathcal R_m=Y_m>0$.
Implicit differentiation of $Y_e=0$ and then $\mathcal R=0$ gives
\[
 \mathcal R_{kk}=Y_{kk}-Y_{ke}^2/Y_{ee}>0,\qquad
 \frac{d^2m}{dk^2}=-\frac{\mathcal R_{kk}}{\mathcal R_m}<0 .
\]
Thus any stationary value of $m$ along the arc is a strict local
maximum. Orient it from $m=2$ to $m=3$. The final half-branch
approaches $3$ from below by the sign of $Q_4$ just proved
($D_-'(5/2)=0$). An interior maximum would force an interior
minimum between it and that end, by minimization on the closed
remaining subarc. This is impossible. The arc is therefore an
analytic graph over $2<F<5/2$. Near $L_1$ it lies to the left
of $D_-$ by $P>0$ and $P_D<0$, hence throughout by continuity.

The exact positive-$P$ component in the graph range
$2<F<5/2$ is $-F<D<D_-(F)$. The joint left-wall estimate gives
a zero-count seed just to the right of $-F$. Away from the fold,
the count is locally constant. The positive center sign, joint
positivity of the terminal derivative on compact subsets of the
open wedge, and simplicity retain all the roots. The first
terminal cut term has exponent $1/2+1/m<1$, and bounds the
terminal derivative from below uniformly in such a neighborhood
after bounding the regular remainder. Local splitting increases
the count from zero to two across the unique graph. Thus the
two-zero interval is exactly $d^{\rm hi}(F)<D<D_-(F)$.
For $F\ge5/2$ there is no fold. For any starting point with
$P>0$, use the upward ray preserving $P>0$ in the high wedge
up to $U=\max(3,F)$. At $U$ the center quadratic has negative
discriminant, so $P>0$ throughout its slice. The left-wall seed
fixes the count there at zero, and local constancy along the
no-fold ray gives zero at the starting point. For $P\le0$ the center expansion and the single-minimum
test give the separate count rule of Section~\ref{partition}.

\subsection{Outer criticality on the two vertical segments}\label{axiscrit}
Write $\mu=(D,F)$ and let $\Pi_\mu$ denote the outer boundary in
$\mathbb{RP}^2$. In the notation of \cite[Def.~1.1]{outer},
$\operatorname{Crit}_{\rm out}(\mu_0)$ is the largest number of distinct
isolated critical orbits that can simultaneously approach $\Pi_{\mu_0}$
in Hausdorff distance as $\mu\to\mu_0$. The pointwise upper bound
of Theorem~\ref{main} bounds this number by two. To define the
target intrinsically, lift the actual annulus by
$(x,y)\mapsto (x,y,1)/\sqrt{1+x^2+y^2}$ and pass to the
antipodal quotient. Take the closure there, then remove the open
annulus and the center. Distances between projective points are
the smaller of the two spherical chord distances obtained from
antipodal representatives. In the Hausdorff test, each parameter
tolerance and each orbit-distance tolerance is positive, and
all distinct orbits are chosen at the same parameter. The two
tolerances can equivalently be taken equal by using their
minimum. We use the continuous global section of \cite[Remark~2.6]{outer},
\[
  \sigma(s;\mu)=((1-s)\xi_\mu,0),\qquad
  \xi_\mu=\sup\{t>0:(x,0)\text{ belongs to the annulus for all }0<x<t\}.
\]
Here $0<\xi_\mu\le1$ and $s=0$ corresponds to the outer boundary.
For lower bounds we transfer the critical points to actual
isolated periodic orbits using the regular section--energy
bijection. Their images are compared to the same projective
target. On the axis at infinite energy, the radial graph of
the energy oval and its upper and lower momentum branches give
the two Hausdorff inclusions. At a finite limiting cutoff the
same comparison uses compact subintervals of the actual turning
branches and the controlling tail bounds. The corresponding
section criterion for a lower bound is \cite[Lemma~2.4(2b)]{outer}.

\paragraph{An open region across the nilpotent line.}
For $0<F<1/2$ and $D\le-1/2$ the outward derivative is positive on
the entire annulus. For $D\le-1$ this is the Schaaf estimate of
Proposition~\ref{prop:ext}. For $-1<D\le-1/2$ we have $p=2-2F>1$ and
$b\ge0$ in \eqref{eq:U1}. The argument in Section~\ref{sec:nonneg}
covers all three possibilities $h<0$, $h=0$ and $h>0$.
In particular this conclusion holds on both sides of $D=-1$ without a
limiting argument on that line.

In fact the open set
\[
 D<-19/20,\qquad -1/20<F<21/20
\]
contains the entire closed segment $\{-1\}\times[0,1]$ and has no
critical orbits. For $F\le0$ use Proposition~\ref{prop:ext}. On the
remaining rectangle the two partial derivatives
$P_D=20D+10F-1$ and $P_F=10D+8F-5$ are negative, so that
$P>P(-19/20,21/20)=4/25$. None of the three exceptional strips
intersects the rectangle. In the relevant rows of
Section~\ref{partition}, a zero would require either $P<0$ or a
$D$-interval disjoint from this rectangle. Here $P>0$ also excludes
isochronicity by \eqref{coeffs}. Thus the outer criticality is zero
throughout the segment, including $F=0,1/2,1$.

\begin{remark}[Orientation of the nilpotent asymptotics]\label{orient}
We compare the SSRN manuscript of D\'iaz Rodr\'iguez posted
7 January 2025 \cite[Thms.~A and~B, p.~3]{diaz}.
Its Theorem~B asserts decreasing period near the outer end for
each $D=-1$, $F\in(0,1)\setminus\{1/2\}$, and asserts bifurcation
at every $D=-1$, $F\in[0,1]\setminus\{1/2\}$. The latter assertion
includes the endpoints $0,1$ and conflicts with the open exclusion
above. The leading terms of Theorem~A, and for $0<F<1/2$ the
calculation in \cite[\S4.3, Thm.~A, Eq.~(4.6)]{thesis}, are consistent with
outward growth.

Write $\eta$ for the section parameter $s$ of
\cite[\S2, pp.~3--4, \S3.1, pp.~5--6 and \S4.1, p.~11]{diaz}.
For $0<F<1/2$ the point is $(\bar x,\bar y)=(a-\eta,0)$
with $\bar x=1-x$ and $a=2(1-F)/(1-2F)>1$ the nonzero intercept
of the conic. For $1/2<F<1$ the point is
$(\bar x_2,\bar y_2)=(\eta,0)$ with $\bar x_2=1/(1-x)$.
In our variable $r$ these give
\[
  r(\eta)=\begin{cases}
   (a-\eta)^{-1},& 0<F<1/2,\\
   \eta,&1/2<F<1.
  \end{cases}
\]
Both are left turns with $r<1$ and $dr/d\eta>0$ near $\eta=0$.
At $D=-1$ this gives
\[
 \frac{dE}{d\eta}=r^{2F-3}(r-1)\frac{dr}{d\eta}<0.
\]
Consequently $T_\eta<0$ as in \cite[\S5, pp.~15--16]{diaz}
gives $T_E>0$. A positive constant factor for a half-period has
no effect on the signs. With the outward section coordinate $u$
of \cite[Definitions~2.1 and~2.4(d)]{mv}, one has $E_u>0$ and
$T_u=T_\eta E_u/E_\eta>0$. Thus the negative derivative in the
inward variable does not supply a parameter of opposite outward
monotonicity in \cite[Remark~2.6(a)]{mv}. The open neighborhood
proved above gives the exclusion independently of these asymptotics.
\end{remark}

\paragraph{The vertical axis for $0<F\le2$.}
Below $F_*$ the table and the low-strip test give a two-parameter
neighborhood of each axis point with no zeros. Indeed $P(0,F)>0$
there. For $7/32\le F<F_*$ on the negative-$D$ side use the
positive limiting minimum and the two fixed comparison points in
Section~\ref{axis} following \eqref{axisexp}. For smaller $F$ use
the first row of the table. On the positive-$D$ side apply
Proposition~\ref{prop:ext}.

Fix $F_*<F<1/4$. Then $3<r<r_*$ and
$G(\lambda)=J(r,\lambda)/\sqrt{\lambda}$ increases somewhere,
tends to $+\infty$ at zero and tends to $0$ from above at infinity.
Choose $0<\lambda_1<\lambda_2<\lambda_3<\lambda_4<\infty$
with $G_1>G_2<G_3>G_4$. By \eqref{axisexp},
\[
 I_i=\frac{\pi}{2}-\sqrt v\,G_i+o(\sqrt v),\qquad
 I_1<I_2>I_3<I_4
\]
for sufficiently small $a>0$. The first triple gives an interior
maximum and the last an interior minimum. Their values are separated
by $I_2>I_3$, and analyticity makes them isolated. Both energies
diverge because $E_s\to\infty$ and the four $\lambda_i$ are fixed.
The potentials in Section~\ref{axis} are uniformly bounded on each
compact interval $1\le X\le K$ as $a\downarrow0$, so both right
turns satisfy $X\to\infty$, hence $x\to1$. Since $x\le\xi_\mu\le1$,
the section coordinates tend to zero. This proves outer criticality
two. Taking a sequence of interior $F$ values tending to either
endpoint and choosing $a$ small enough that both section coordinates
and $a$ are less than $1/j$ at step $j$ proves the same assertion
at $F_*$ and $1/4$.

The lower bound one on $1/4\le F\le2$ is already in
\cite[Thm.~A(c)]{outer}. For completeness we recover it in
our coordinates on the remaining interval. For $1/4<F<2$, $F\ne1$, the table bounds the nearby count by one.
It attains one for $D\downarrow0$ if $F<1$ and $D\uparrow0$ if $F>1$.
The strict axis derivative on the open annulus excludes a limit in
$0<s<1$ by continuous dependence. The expansion \eqref{coeffs} and
$P(0,F)\ne0$ exclude a limit at the center. Thus $s\to0$, giving
the lower bound. At $F=1,2$ the same neighborhood bound holds, and
diagonal sequences from adjacent values give equality.

\begin{corollary}[The origin in parameter space]\label{origin}
We have $\operatorname{Crit}_{\rm out}(0,0)=0$. No curve of interior
bifurcation values accumulates at $(0,0)$. Thus parts~(c) and~(d)
of the conjecture in \cite[\S1]{outer} fail.
\end{corollary}
\begin{proof}
The first row of Section~\ref{partition} gives $N=0$ on the open
half-plane $F<7/32$. This excludes outer critical orbits near
the origin. Since $P(0,0)=1$, the open set
$\{(D,F):F<7/32,\ P(D,F)>0\}$ contains the origin.
By \eqref{coeffs} the period derivative in outward energy is positive
near the center for each of these parameters. Analyticity then makes
every interior zero isolated, and the count excludes all such zeros.
The derivative therefore has the same strict sign on every annulus
in this neighborhood. Thus the origin is outside the closure of
the set of parameters with any interior zero of the period
derivative. The common orientation of the global section gives
local regularity in the interior by \cite[Definition~2.4(b)]{mv}.
\end{proof}
This completes the proof of Theorem~\ref{classification}.
\clearpage
\section{Center certificates and the high outer endpoint}\label{app:actualproof}

\subsection{Center reduction at the specified equilibrium}
Let $M$ be the matrix of the linearized vector field at the
translated equilibrium. If $M$ has a real left eigenvector,
write $v$ for the corresponding linear coordinate and $u$ for an
independent linear coordinate. On a periodic solution the $v$
equation is $\dot v=A(t)v+q u^2$ with constant $q$. The integrating
factor makes the derivative of the weighted $v$ have a fixed
weak sign. A surrounding oval meets both open half-planes of
$v=0$, so between consecutive zeros the weighted coordinate
would have to take a nonzero value and then return to zero.
This is impossible. Thus the discriminant of $M$ is negative.

Write the eigenvalues as $\lambda\pm i\omega$ with $\omega>0$.
If the first row of $M$ is $(a,b)$, the coordinates
$X=x$, $Y=((a-\lambda)x+by)/\omega$ and the time scale
$\tau=\omega t$ give linear part
$(Y+(\lambda/\omega)X,-X+(\lambda/\omega)Y)$.
The derivative of $X^2+Y^2$ is
$2(\lambda/\omega)(X^2+Y^2)+O((X^2+Y^2)^{3/2})$.
If $\lambda\ne0$, this derivative is strictly one-signed
on every sufficiently small nonconstant orbit. Periodicity
therefore gives $\lambda=0$. These arguments use the specified
center and the same fixed change on all its surrounding orbits.

In complex coordinates, the change $w=kz$ sends the quadratic
coefficients to
\[
 (A,B,C)\longmapsto
 (A/k,\ B/\bar k,\ kC/\bar k^2).
\]
If $B=0$, the alternatives are $A=0$ and normalization to $A=1$.
For $B\ne0$, take $k=\bar B$ and write the new $A=a+id$ and
$C=b+ic$. There are polynomials $P_4,P_6,P_8$, with quadratic term
$x^2+y^2$, whose Lie derivatives at the respective stages are
\begin{align*}
 \mathcal X P_4&=2d(x^2+y^2)^2+R_5,\\
 \mathcal X P_6&=\frac{2c(a-2)(2a+1)}3(x^2+y^2)^3+R_7
                  &&\text{when }d=0,\\
 \mathcal X P_8&=\frac{25c(1-b^2-c^2)}4(x^2+y^2)^4+R_9
                  &&\text{when }d=0,\ a=2.
\end{align*}
Here $R_j$ is homogeneous of degree $j$. The coefficient lists
and the polynomial multiplications are supplied by the three
certificates \texttt{certificate4}, \texttt{certificate6}, and
\texttt{certificate8} in the accompanying Lean project.
Each nonzero leading coefficient would give a strictly
one-signed derivative around every sufficiently small periodic
orbit, since $R_j$ has one higher order. The successive
obstructions give $d=0$, and then $a=-1/2$, or $c=0$, or
$a=2$ with $b^2+c^2=1$. A further real scale by $1/2$ changes
the coefficient of $z\bar z$ from $1$ to $2$, giving the forms
in Section~\ref{general}. For $B=0=A$, the linear case $C=0$
is isochronous and the pure quadratic case $C\ne0$ is Hamiltonian.

The physical clock is transported by composing the same spatial
map with the invariant energy function of the normalized
model. If $T_{\rm norm}$ is the least period in normalized time,
then the least period in the original time is
$\omega^{-1}T_{\rm norm}$. The period identities in Section~\ref{general}
are applied on the complete regular section of each class.
On the Loud section the energy argument used in Lean is twice
the mechanical energy measured above the minimum. This is the
variable $t$ of \eqref{coeffs}. In a local analytic section
coordinate $s$ with $h'(s)\ne0$, a stationary zero of the
period derivative satisfies
\[
 (T\circ h)'=T'(h)h',\qquad
 (T\circ h)''=T''(h)(h')^2
 \quad\text{at a critical point}.
\]
Thus the common energy variable carries both the isolated count
and the vanishing orders. Reversing an inward section to an
outward energy also reverses the sign of the first derivative.

\subsection{A compact high-wedge search region}
For $F\ge100$ in the open wedge $-F<D<-1$ let $a=-1-D$ and
let $r$ be the radius of the Loud mechanical coordinate.
Every radius on an actual energy oval is below
$1+6/(5F)$. If $a\ge5F/6$, the finite saddle radius gives
this bound. If $a<5F/6$, evaluate the Darboux-conic polynomial
at the displayed radius. It is strictly negative, and the
actual cutoff and right-branch monotonicity give the bound.

For the Schaaf comparison, write $p$ for the numerator of
$g'$ and $q$ for the negative numerator of $g''$, with the
positive powers of the radius taken out. The numerator $v$
of $g'''$ obeys $v=(F+1)q-2(F-2)(1+a)$.
When $p>0$ and $v\le0$, the numerator of the Schaaf
combination is strictly positive. When $p,v>0$, the radius
bound gives $a>3F/8$ and $p\le13/10$, and completing the
square gives $5q^2-3pv>0$. The concavity of the quadratic
$p$ retains its positivity along the path from the center
to a turn with $p>0$. At turns with $p\le0$ use the comparison
with $c=(3-F+2a)/3$ in the turning-point Schaaf quantity.
On the right the radius bound gives $ag<1$, using
$\exp(6/5)<4$. On the left when $c<0$, the estimate
$\exp t\ge1+t+t^2/2$ with $t=(F-2)(1-r)$ gives the needed
$cg<1$. These are the two signs of the comparison with the
center normalization. The two turning-point comparisons
give a strict positive inverse-width slope, hence a strict
positive derivative of the actual Abel period.
The conic probe, polynomial inequalities and the last Abel
comparison are the certificates in
\texttt{CorrectedHighLargeSchaafAlgebra},\allowbreak\
\texttt{CorrectedHighLargeSchaafCompare} and
\texttt{CorrectedHighLargeCanonical}.

\subsection{The actual two-clock problem at \texorpdfstring{$(-2,2)$}{(-2,2)}}
Write $\mu=(D,F)$, $m=2F-2$, and use the unscaled Darboux
potential $W$ and the high saddle radius $r_{\rm s}$.
Set
\[
 \zeta_-=\sqrt{W(1)},\qquad
 \zeta_+=\sqrt{W(1)-W(r_{\rm s})},\qquad
 \epsilon=\zeta_+-\zeta_-,\qquad \alpha=\frac{F-2}{F-3/2}.
\]
With this choice of energy, the section heights realize the
translation in \cite[\S\S3--4]{translated}. The factorization of the saddle value gives
\[
 \epsilon=(D+F)
 \frac{r_{\rm s}^{m+1}}
 {F(F-1)(2F-1)(\zeta_++\zeta_-)} .
\]
The factor is positive near the corner. The map
$(D,F)\mapsto(\epsilon,\alpha)$ has an analytic inverse there.
At fixed $\alpha$ its $\epsilon$-derivative is $(J,0)$ with
$J>0$ locally bounded. If $s$ is the actual left height, the
right height is $s+\epsilon$. In the notation for the signed
right half-clock the actual return time satisfies
$T/2=T_-(s)-T_+(s+\epsilon)$. The energy deficits at the heights
$s$ and $u=s+\epsilon$ are respectively
$s(2\zeta_--s)$ and $u(2\zeta_+-u)$. Both coordinate derivatives
are nonzero at small positive heights.

Put $\beta=1/[2(F-1)]$, $z=s^{1-\beta}$ and
$w=z^{2-\alpha}+\epsilon$. Because
$(1-\beta)(2-\alpha)=1$, $w=s+\epsilon$ exactly.
The derivative equation after multiplying by the nonzero
normalizing factor has the form
\begin{align}
 \Delta(z)&=-\epsilon\alpha c_1+
       \epsilon c_2 z\,\omega_\alpha(z)-z+R(z),\label{eq:actualcorner}\\
 \omega_\alpha(z)&=(z^{-\alpha}-1)/\alpha,\qquad
 R(z)=c_3 z w\log w+g_{\epsilon,\alpha}(z)+z f_{\epsilon,\alpha}(w).
 \notag
\end{align}
At $\alpha=0$ the compensator is $-\log z$.
The $c_i$ are $C^1$ in $(\epsilon,\alpha)$, and
$b_i=c_i(0,0)>0$ for $i=1,2$. A double zero of the actual
period derivative on this section is equivalent to
$\Delta(z)=\partial_z\Delta(z)=0$. Multiplication by the
nonzero normalizer and the strictly regular section coordinate
preserve both equations at every positive height.

\paragraph{Estimates for the remainders in \eqref{eq:actualcorner}.}
The left clock is split at a common fixed small cutoff.
The Abel amplitude on the short part consists of its constant
and first resonant coefficients and a jointly analytic remaining
amplitude. Join this to the analytic finite radial tail before
differentiating. If $E_-$ is the left energy deficit, the exact
left slope error has the form
\[
 \partial_{E_-}{\cal E}_{\rm Abel}(E_-)+E_- Z_L(\mu,E_-).
\]
The right saddle slope uses the positive logarithmic residue
and the exact error $E_+ Z_R(\mu,E_+)+\mathcal R_R(\mu,E_+)/E_+$.
The two $Z$ functions are analytic. Compactness of the cutoff
interval gives common bounds for the analytic amplitudes and
derivatives. On the resonant Abel part one retains the
divided-power difference before estimating derivatives.
The remaining slope terms are bounded after removing the
first two coefficients. On the right the estimates before
division are
\[
 \bigl|\partial_\epsilon^i\partial_{E_+}^j
        \mathcal R_R\bigr|
 \le M E_+^{2-\delta-j}
 \quad(0\le i\le1,\ 0\le j\le2),\qquad \delta=1/8 ,
\]
with the parameter derivatives taken at fixed exponent after
pullback by the inverse parameter chart. Smooth factors from
that pullback are absorbed into $M$.
On the left, substitution of the quadratic height deficit
gives weighted slope estimates for the very same
$\partial_{E_-}{\cal E}_{\rm Abel}+E_- Z_L$ in
\eqref{eq:actualcorner}. The power normalization uses the
exact divided-power compensator and the nonzero
$C^1$ normalizing factor. The energy-slope exponent $1/4$
allows the common smaller height exponent $1/8$ after the
parameter and coordinate transports.

Specifically, for $a_0=f$ and for $a_0=g$, the estimates
after normalization, at fixed $\alpha$, are
\begin{equation}
 |\partial_\epsilon^i\partial_y^j a_0(\epsilon,\alpha,y)|
    \le C y^{1+\gamma-j}
 \quad(i+j\le2,\ i\le1),\qquad \gamma=1/8 .
 \label{eq:cornerprofiles}
\end{equation}
Joint differentiability in $(\epsilon,y)$ is used separately
for $a_0$ and $\partial_y a_0$. The proof uses no uniform bound
for derivatives in $\alpha$. The two half-clock expansions,
left and right differentiated estimates, and equality after
coordinate change are given by
\begin{quote}\small\ttfamily\raggedright
actual\_literal\_corner\_data\\
left\_height\_error\_profile\\
left\_height\_germ\_in\_chart\\
actual\_left\_profile\_from\_same\_height\\
right\_uniform\_profile
\end{quote}
Those estimates use exactly the two functions in
\eqref{eq:actualcorner}, including the analytic finite tail
and the height and clock factors.

\paragraph{Construction and exhaustion.}
Write $d_\alpha(z)=(1-\alpha)\omega_\alpha(z)-1$,
$S=R'$ and $V=(\alpha-1)R+zS$. Differentiating and eliminating
the first term gives the two equations
\[
 G=\epsilon c_2 d_\alpha(z)-1+S=0,\qquad
 H=\alpha\epsilon(1-\alpha)c_1-(\alpha+\epsilon c_2)z+V=0.
\]
In fact $H=(\alpha-1)\Delta+zG$. In the model with
$c_i=b_i$ and $R=0$, the equations reduce to
$z^{1-\alpha}=\alpha b_1/b_2$ and
$\epsilon b_2 d_\alpha(z)=1$. Define
\[
 z_*=(\alpha b_1/b_2)^{1/(1-\alpha)},\qquad
 z=z_*(1+x),\qquad
 \epsilon=\frac{1+y}{b_2 d_\alpha(z)} .
\]
On the closed square $\max(|x|,|y|)\le1/2$ this is a
positive chart for all sufficiently small $\alpha>0$.
The solutions are fixed points of
\[
 (x,y)\longmapsto
 \left(x+\frac{H}{b_1\alpha\epsilon},\quad y-G\right).
\]
For $x,y$ in that square, $z$ is comparable to $\alpha$
and $\epsilon$ is comparable to $1/|\log\alpha|$.
The power/log estimates and \eqref{eq:cornerprofiles}
give $S=o(1)$ and $V/(b_1\alpha\epsilon)=o(1)$ there,
with the same limits for their chart derivatives. For the
scaled residuals this follows by the chain rule, since
$d z=O(z)$, $d\epsilon=O(\epsilon)$ and
$d w=O(w)$ in the two moving variables. In the expression
for $V$ the leading translated logarithm combines as
$V/z=c_3[\alpha w\log w+(2-\alpha)z^{2-\alpha}(1+\log w)]$
plus the two flat terms. The logarithmic contribution retains
the factor $\alpha$ or $z^{2-\alpha}$ before division.
The normalized leading map tends to zero with its chart
derivatives because the displayed reference choice cancels
the linear terms. Thus the full map has derivative tending
uniformly to zero and its value at the origin tends to zero.
For small $\alpha$ it maps the square into itself and is a
contraction. The fixed points give one branch tending to
the corner.

To exhaust all actual double zeros, let positive solutions
of $G=H=0$ tend to the corner with no restriction on the
approach directions. The profile bounds give $S\to0$.
From $G=0$ and $z^\eta d_\alpha(z)\to0$ for each fixed
$\eta>0$, it follows that $z^\eta/\epsilon\to0$.
Then $w/\epsilon\to1$ and the translated logarithm and
flat terms give $(V/z)/(\alpha+\epsilon)\to0$.
Using $H=0$ now gives $z/\alpha\to b_1/b_2$.
The equation $G=0$ gives $\epsilon b_2 d_\alpha(z)\to1$.
Consequently every such solution belongs to the same
contraction square, where uniqueness applies. This proves
both the incoming half-branch and the exhaustive local
description used in Section~\ref{topology}.

\subsection{Projective outer criticality on the full Loud plane}
Let $\Gamma$ be the union of the boundary arcs
\begin{align*}
 \{0\}\times[1/2,2],\quad &[-2,0]\times\{2\},\\
 \{(-F,F):3/2\le F\le2\},\quad
 &\{(\mathcal G(F),F):1<F<3/2\},\\
 \{-1/2\}\times[1/2,1],\quad &[-1/2,0]\times\{1/2\}.
\end{align*}
This is the set $\Gamma_B$ of \cite[Fig.~1]{outer}.
The secant expression gives the coefficient defining $\mathcal G$,
with $\mathcal G(5/4)=-1$ as in \cite[Prop.~3.11(d)]{mv}.
Away from $\{-1\}\times[0,1]$ and $\{0\}\times[0,2]$, the counts
below are due to Mar\'in and Villadelprat \cite[Thm.~A]{outer}.
Criticality one was established on the curved arc for $4/3<F<3/2$
\cite[Thm.~A]{rv} and on $F=2$ for $-2<D<0$, $D\ne-1/2$
\cite[Thm.~B]{compensator}. On $D=-F$, $3/2\le F\le2$,
\cite[Def.~1.1, Thms.~B and~C]{translated} treats the cyclicity
of the period derivative, counting zeros with multiplicity.
Here we count distinct isolated orbits.

\begin{prop}[Full projective outer count]\label{prop:fullouter}
Use the projective Hausdorff definition of Section~\ref{axiscrit}.
Let $S=\{(-2,2),(\mathcal G(4/3),4/3)\}$. The sets of parameters
at which the outer criticality is $2$ and $1$, respectively, are
\begin{align*}
 &(\{0\}\times[F_*,1/4])\ \cup\ S,\\
 &(\{0\}\times(1/4,2])\
       \cup\bigl(\Gamma\setminus((\{0\}\times\mathbb R)\cup S)\bigr).
\end{align*}
They are disjoint. The outer criticality at every other parameter is zero.
\end{prop}

\begin{proof}
The axis and the nilpotent segment have the values proved in
Section~\ref{axiscrit}. The open exclusions also give zero
on the axis for $F<0$ and $F>2$. In the finite high-cutoff
charts use $r=(1-x)^{-1}$, $w=ry$ and $W(r)=r^m Q(r)$.
In canonical energy the momentum equation for the actual orbit
is
\[
 w^2=Q(r)-\frac{W(1)-h}{r^m},\qquad
 [x:y:1]=[r-1:w:r].
\]
At an interior positive radius, passing to the cutoff gives
$w^2=Q(r)$. At $r=0$ all cluster points satisfy
$w^2\le Q(0)$. Conversely the momentum equation attains each
strict interior value of that segment between the actual
left turn and a sufficiently small fixed positive probe.
Both endpoints follow by closure. The right branch ends at
the actual right cutoff root, or the saddle on the diagonal.
Compactness turns these two inclusions into Hausdorff
convergence. The limiting set is the projective closure of
the actual annulus with the annulus and its center removed.

At each point of $S$, choose parameters just to the two-zero
side of the incoming fold with the two section coordinates
arbitrarily close to that of the double root. The endpoint
results show that both energies tend to the actual cutoff.
The momentum argument gives two distinct nearby isolated
orbits tending to the entire projective target. The global
upper bound gives equality.

For the remaining off-axis arcs the direct endpoint tests in
the accompanying proof give a cofinal isolated root and
exclude a second escaping root. The tests split $F=2$ into
the two-cut and one-cut cases, use the saddle-gap estimate on
$D=-F$, and use the actual secant/Dulac transition for
$D=\mathcal G(F)$, with a separate $F=5/4$ case and the
$F=4/3$ point already accounted for. The half-exponent and
$D=-1/2$ arcs use their own real period and cutoff estimates,
including their shared isochronous endpoint and the seam
$F=1$. These cases yield exactly the off-axis part of the
one-count set.

For completeness the zero cases use the same parameter
partition as the direct exclusion in the accompanying proof.
Below $7/32$ an open zero-count region suffices. For negative
$D$ up through $F=1/4$, split at $D=-F$ and apply the
low-strip and diagonal bounds. For $1/4<F\le1$, the two
negative ordinary arcs are removed, then the below-one
exclusions and the separate $F=1$ estimate apply. For $F>1$,
split at $D=-F$, at $F=3/2$ on the diagonal, and at $F=2$
inside the conic wedge. The remaining conic cases follow
from the signed regular-rim estimates off the transition
and the strict terminal estimate above $F=2$. For positive
$D$ the corresponding divisions are $F=1/4$ and $F=1$.
The boundary certificates used in these cases either rule
out zeros uniformly near the target, or retain the entire
possible interior count at regular orbits so that no
additional root can escape. This gives zero outside the
two strata, and the equivalence of the section and literal
projective Hausdorff thresholds gives the stated count.
\end{proof}
\begingroup
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-1.35ex}{0.8ex}{\normalfont\Large\bfseries}}
\makeatother
\section*{Lean formalization}
\addcontentsline{toc}{section}{Lean formalization}
\begingroup\small
The Lean~4 companion provides proof certificates for
Theorems~\ref{main} and \ref{classification}, Corollary~\ref{origin},
and Proposition~\ref{prop:fullouter}.
It uses actual orbits on the maximal open period annulus and includes
the proof of simplicity for the explicit perturbation in Section~\ref{sec:sharp}.
The Lean sources and a section-by-section index of the proofs are available at
\url{https://github.com/eason9250/critical-periods-lean}.
The project pins Lean~4.35.0 and a specific Mathlib revision.

\par\smallskip{\centering\small\noindent
\begin{tabular}{@{}p{.59\linewidth}p{.37\linewidth}@{}}
\toprule
Lean declaration & Result\\\midrule
\texttt{quadratic\_center\_actual\_bound} & Global upper bound\\
\texttt{sharp\_manuscript\_family\_spatial} & Two distinct simple critical orbits\\
\texttt{corrected\_89\_theorem\_two\_unconditional} & Exact Loud counts\\
\texttt{corrected\_89\_six\_fold\_endpoints} & The three double-zero arcs\\
\texttt{origin\_not\_in\_closure\_of\_interior\_period\_zeros} & No accumulation at the origin\\
\texttt{actual\_boundary\_literal\_hausdorff\_count} & Full projective outer count\\
\bottomrule
\end{tabular}
\par}\smallskip

From the root of the repository, run
\par\noindent\hspace*{2em}\texttt{python verify\_principal.py}\par
The command builds the principal targets and checks their transitive axioms.
For the audited declarations the accompanying log reports
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\par\endgroup
\section*{Declaration of generative AI use}
\addcontentsline{toc}{section}{Declaration of generative AI use}
\begingroup\small
ChatGPT and OpenAI Codex were used throughout this research. The mathematical arguments were developed through an iterative process in which both the author and the AI tools contributed key ideas and intermediate steps. The author directed every step of this research, critically evaluated the proposed arguments, and assumes full responsibility for the mathematical content of this paper.
\par\endgroup
\endgroup

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\small\raggedright

\endgroup
\end{document}